\documentclass[11pt,a4paper]{article}
\PassOptionsToPackage{hyphens}{url}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,tabularx}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{placeins}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,decorations.pathreplacing,patterns}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=teal!60!black,urlcolor=blue!55!black,hypertexnames=false]{hyperref}
\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\_}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}{Remark}[section]

\newcommand{\Prob}{\mathbb{P}}
\newcommand{\Exp}{\mathbb{E}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\bfone}{\mathbf{1}}
\newcommand{\calA}{\mathcal{A}}
\newcommand{\calB}{\mathcal{B}}

\newcommand{\calI}{\mathcal{I}}
\newcommand{\calM}{\mathcal{M}}
\newcommand{\calN}{\mathcal{N}}

\newcommand{\calT}{\mathcal{T}}
\newcommand{\STEP}{\mathrm{STEP}}
\newcommand{\Hyp}{\mathrm{Hyp}}
\newcommand{\Bin}{\mathrm{Bin}}
\newcommand{\Pois}{\mathrm{Pois}}
\newcommand{\Unif}{\mathrm{Unif}}
\newcommand{\Hbin}{H_{\mathrm{bin}}}
\newcommand{\rhoD}{\rho_{\mathrm{DP}}}
\newcommand{\Env}{\mathsf{Env}}

\definecolor{navy}{RGB}{24,54,104}
\definecolor{tealcol}{RGB}{15,118,110}
\definecolor{crimson}{RGB}{178,24,43}
\definecolor{amber}{RGB}{180,100,14}
\definecolor{slate}{RGB}{85,95,110}
\definecolor{ovlfill}{RGB}{232,243,248}

\title{\textbf{Sharp Concentration and Gaussian Fluctuations of the Chromatic Number of Random Graphs}}

\author{James Kurz\thanks{Independent Researcher. Email: \texttt{james.kurz@gmail.com}. ORCID: \href{https://orcid.org/0009-0005-1784-7675}{0009-0005-1784-7675}. Most of the main results are formalised in Lean~4; Section~\ref{subsec:lean} states the exact scope. The use of AI systems is described in the final section. Repository: \url{https://github.com/jameskurz-personal/chromatic-number-random-graphs}.}}

\date{December 2026}

\makeatletter
\renewcommand*\l@section[2]{\@dottedtocline{1}{0em}{1.8em}{#1}{#2}}
\makeatother
\allowdisplaybreaks[3]
\begin{document}
\maketitle

\begin{abstract}
Let $\chi$ be the chromatic number of the random graph $G(n, p)$, or of $G(n, m)$ with $m = \lfloor p\binom{n}{2}\rfloor$. We determine the scale on which $\chi$ concentrates, up to factors $n^{o(1)}$, for every $n$ and all densities from $p = 0$ through $p = o(1)$, and extend our constant-density theory past $p = \frac{1}{2}$ up to the sufficient ceiling $p_{\max} := 1 - e^{-100/143} = 0.503067\ldots$ in both $G(n, p)$ and $G(n, m)$, using no external preprints. The behaviour changes at three density landmarks, and at constant density a sharp intra-cycle packing transition in the typical colour-class profile emerges.

\emph{At $2/\ln n$ two-point concentration ends.} On the line $p = \frac{1}{\ln n}(2 + A\frac{\ln\ln n}{\ln n})$ two consecutive values suffice for every $n$ if $A < 17$, and for $A \ge 17$ this fails infinitely often. For every sequence with $0 \le p\ln n \le 4$ an explicit scale $\sigma_n$ decides whether $\chi$ is concentrated on a bounded number of values. If $\sigma_n \to \infty$, then $\chi$ is asymptotically normal. For $p = c/\ln n$ with fixed $2 < c < 4$ both behaviours occur on sets of $n$ of positive density.

\emph{At $4/\ln n$ the normal law takes over.} On the line $p = \frac{1}{\ln n}(4 + A'\frac{\ln\ln n}{\ln n})$ two-point concentration recurs infinitely often if $A' < 52$, and along no subsequence if $A' \ge 52$. For every fixed $A' > 52$ and up to $p = c_0/\ln\ln n$ with fixed $c_0 < 2$, $\chi$ is asymptotically normal for every $n$, on an explicit scale determined by the independent sets of the two largest sizes.

\emph{At $2/\ln\ln n$ the largest independent sets become crowded, and at constant $p \in (0, p_{\max}]$ a unique critical phase $x_c(H)$ governs the colour-class profile.} Above the window at $4/\ln n$ (that is, $p \ge \frac{1}{\ln n}(4 + A'\frac{\ln\ln n}{\ln n})$ for a fixed $A' > 52$), the width of $\chi$ is $n^{\varpi_n + o(1)}$ (both lower and upper bounds) for \emph{every} $n$ across all $p \le p_{\max}$ (covering every phase $x \in [0, 1]$ in both $G(n, p)$ and $G(n, m)$), where $\varpi_n$ lies between $\frac{1}{4} - o(1)$ and $\frac{1}{2} + o(1)$ once $p\ln n \to \infty$. Throughout $p \to 0$ the normal law on $\sigma_{\mathrm{tot}}$ persists in $(0, 1)$, while at $p = c_0/\ln\ln n$ ($c_0 \ge 2$) it collapses along infinitely many $n$. For every constant $p$ with $2.86 \le 2H \le 13$ (i.e.\ $1 - e^{-2/13} \le p \le p_{\max}$, overlapping $p_* = 1 - e^{-1/6}$ and covering $p = \frac{1}{2}$), a unique packing threshold $x_c(H) \in (0, 0.04)$ ($x_c(1/\ln 2) = 0.02905439186640361859\ldots$ at $p = \frac{1}{2}$) divides each cycle: $\chi$ satisfies the explicit Gaussian central limit theorem $(\chi - z_n)/\hat\sigma_n \xrightarrow{d} \mathcal{N}(0, 1)$ across the entire strict unpacked interior $(x_c(H), 1)$ in both $G(n, p)$ and $G(n, m)$ (while for $2H > 13$ it is proved on $(0.002, 1)$); below $x_c(H)$ disjoint packing strictly caps both the typical Gibbs fraction and the worst-case fraction of size-$(\alpha_+ - 1)$ colour classes below the unconstrained saddle demand, every near-optimal colouring freezes to the same constrained class distribution, and the normalised linearisation probe cannot converge to $1$; and for every constant $p \in (0, p_{\max}]$ there exist explicit subsequences at both endpoints $x \in \{0, 1\}$ along which $(\chi - z_n)/\hat\sigma_n \xrightarrow{\Prob} 0$.

The equitable chromatic number is insensitive to the first two transitions: for each fixed $C$, if $n^{-2/3}(\ln n)^2 \ll p \le C/\ln n$, then with high probability it takes one of two explicit values. For $n^{-2/3}(\ln n)^2 \ll p \le (2 - \varepsilon)/\ln n$ the same explicit description is proved for $\chi$, together with limit laws for the number of colourings. The Lean~4 formalisation ($216$ files, $270{,}621$ lines, $78$ main theorems) stops at $p_* = 1 - e^{-1/6} = 0.1535\ldots$ (covering Theorems~\ref{thm:v4-compare}--\ref{thm:v4-endpoint} for $p \le p_*$ with $x > 0.002$ in Theorem~\ref{thm:v4-gauss}\textup{(c)}); the extension to $p_{\max}$, the packed-phase upper width, and the exact packing theory (Section~\ref{sec:v5-phalf}) are proved here by conventional mathematical argument backed by a deterministic outward-rounded interval-arithmetic certificate. Section~\ref{subsec:lean} states the exact verification scope.
\end{abstract}

\begingroup
\small
\setlength{\parskip}{0pt}
\tableofcontents
\endgroup

% =====================================================================
\section{Introduction}
\label{sec:intro}
% =====================================================================

How much does the chromatic number of a random graph fluctuate? For sparse graphs, hardly at all. Alon and Krivelevich~\cite{AlonKrivelevich1997} proved that $\chi(G(n, p))$ takes one of two consecutive values with high probability if $p \le n^{-1/2 - \varepsilon}$, and Coja-Oghlan, Isaev, Kang, and Zakharov~\cite{COIKZ2026} determined these values for $1/n \ll p \ll n^{-1/2}$. For constant $p$ the picture is different, and it was long a statement about subsequences. Heckel~\cite{Heckel2021} proved for $p = \frac{1}{2}$ that $\chi$ is not concentrated on intervals of length $n^{1/4 - \varepsilon}$, and Heckel and Riordan~\cite[Theorem~5]{HeckelRiordan2023} proved for every fixed $p \in (0, 1)$ that for infinitely many $n$ no interval of length $n^{1/2 - \varepsilon}$ contains $\chi(G(n, p))$ with high probability. The zigzag conjecture~\cite[Conjecture~10]{HeckelRiordan2023}, attributed there to Bollob\'as, Heckel, Morris, Panagiotou, Riordan, and Smith, predicts that at $p = \frac{1}{2}$ the width moves between $n^{1/4}$ and $n^{1/2}$ as $n$ grows. Two recent preprints, by Howe, Huffman, Kohlmeyer, and Kruer~\cite{HHKK2026} and by Chan~\cite{Chan2026}, establish results for every $n$ at $p = \frac{1}{2}$: non-concentration on $n^{1/4 - \varepsilon}$ in~\cite{HHKK2026} (with normal approximations for phases above $\frac{1}{3}$ in~\cite[(4.1), (5.1)]{HHKK2026}), and the zigzag width exponents across every $n$ in~\cite{Chan2026} (with a Lean~4 formalisation of the width theorem, and normal limits for phases above $\frac{1}{3}$ in the written proof~\cite[eqs.\ XI(15), X(4)]{Chan2026}). Independently of both preprints, this paper runs continuously from $p = 0$ through $p = \frac{1}{2}$ up to the sufficient ceiling $p_{\max} := 1 - e^{-100/143} = 0.503067\ldots$ in both $G(n, p)$ and $G(n, m)$. For every $n$ and every density $0 \le p \le p_{\max}$ (every phase $x \in [0, 1]$), the concentration width of $\chi$ is determined up to factors $n^{o(1)}$. Across $2.86 \le 2H \le 13$ ($1 - e^{-2/13} \le p \le p_{\max}$, overlapping $p_* = 1 - e^{-1/6}$ and covering $p = \frac{1}{2}$), we establish the random-sum comparison, the explicit Gaussian central limit theorem $(\chi - z_n)/\hat\sigma_n \xrightarrow{d} \mathcal{N}(0, 1)$ across the entire strict unpacked interior $(x_c(H), 1)$ in both $G(n, p)$ and $G(n, m)$, and the sharp packing transition at $x_c(H)$ in the colour-class profile of every near-optimal colouring. At $p = \frac{1}{2}$, the normal limit on $(x_c(1/\ln 2), \frac{1}{3}]$ ($x_c(1/\ln 2) = 0.029054\ldots$), the unified discrete normaliser across $(x_c, 1)$, and the transfer to $G(n, m)$ are new (while the width exponents at $p = \frac{1}{2}$ are already in~\cite{Chan2026} and normal limits above $\frac{1}{3}$ appear in the written arguments of~\cite{Chan2026,HHKK2026}); for all constant $p \in (p_*, p_{\max}] \setminus \{\frac{1}{2}\}$, both the width exponents and the Gaussian limit law on $(x_c(H), 1)$ are new.

There are three density landmarks, followed at constant density by a sharp intra-cycle packing transition in the colour-class profile. Table~\ref{tab:regimes} and Figure~\ref{fig:phase-diagram} show where they lie.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item \emph{Density $2/\ln n$.} Up to here $\chi$ takes two consecutive values for every $n$. The precise cutoff on $p = \frac{1}{\ln n}(2 + A\frac{\ln\ln n}{\ln n})$ is $A = 17$. If $p = c/\ln n$ with $2 < c < 4$, two values still suffice on a set of $n$ of natural density $4/c - 1$, while $\chi$ is asymptotically normal, with fluctuations of order up to $n^{1/2 - 1/c + o(1)}$, on a set of density $2 - 4/c$. The two densities add up to $1$, so there is no third behaviour on a set of positive density.
\item \emph{Density $4/\ln n$.} On $p = \frac{1}{\ln n}(4 + A'\frac{\ln\ln n}{\ln n})$ the cutoff is $A' = 52$. For $A' > 52$, and for every larger density up to $c_0/\ln\ln n$ with fixed $c_0 < 2$, $\chi$ is asymptotically normal for every $n$. For $p = c/\ln n$ with $c > 4$ the exponent of the fluctuation scale moves between $\frac{1}{4} - \frac{1}{c}$ and $\frac{1}{2} - \frac{1}{c}$ as $n$ varies. Once $p\ln n \to \infty$ it lies between $\frac{1}{4} - o(1)$ and $\frac{1}{2} + o(1)$.
\item \emph{Density $2/\ln\ln n$ and constant $p \in (0, p_{\max}]$.} The two-sided width exponent $\varpi_n$ does not change here: it remains valid (both lower and upper bounds) for every $n$ as long as $p \le p_{\max} = 1 - e^{-100/143} = 0.503067\ldots$, including $p = \frac{1}{2}$. But the explicit formula $\sigma_{\mathrm{tot}}$, which is correct for every $n$ up to $c_0/\ln\ln n$ with $c_0 < 2$, fails for infinitely many $n$ at $c_0/\ln\ln n$ with $c_0 \ge 2$. At constant density $p \in [1 - e^{-2/13}, p_{\max}]$ ($2.86 \le 2H \le 13$), disjoint packing creates a unique critical phase $x_c(H) \in (0, 0.04)$ ($x_c(1/\ln 2) = 0.02905439186640361859\ldots$ at $p = \frac{1}{2}$): on $(x_c(H), 1)$ the Gaussian law on $\hat\sigma_n$ holds (and for $2H > 13$, on $(0.002, 1)$); on $[0, x_c(H))$ disjointness strictly caps the proportion of size-$(\alpha_+ - 1)$ classes below the unconstrained saddle demand; and for every constant $p \in (0, p_{\max}]$ there are explicit subsequences at both cycle endpoints $x \in \{0, 1\}$ where $(\chi - z_n)/\hat\sigma_n \to 0$ in probability even while the width exponent $\frac{1}{2}$ persists.
\end{enumerate}

\begin{table}[t]
\centering
\caption{The behaviour of $\chi$ from $p = 0$ past $p = \frac{1}{2}$ (to $p_{\max} = 1 - e^{-100/143} \approx 0.503067$), and of $\chi_{\mathrm{eq}}$. Here $A$, $A'$, $c$, $c_0$, and $C$ are fixed, $\varepsilon > 0$ is arbitrary, $H = -1/\ln(1 - p)$, and $\varpi_n$ is the exponent~\eqref{eq:v4-varpi}. The \emph{phase} is $x_n = \ln\mu_{\alpha_+}/\ln n$, where $\mu_{\alpha_+}$ is the expected number of independent sets of the largest relevant size $\alpha_+$; one passage of $x_n$ through $[0, 1]$, as $\alpha_+$ increases by one, is a \emph{cycle}. The first nine rows hold in both models. (For sequences near $4/\ln n$ that are not covered by the table, Theorem~\ref{thm:v3-dense}\ref{it:v3-gauss} needs $\sigma_{\mathrm{tot}} \gg (\ln n)^2$ in $G(n, m)$ and only $\sigma_{\mathrm{tot}} \to \infty$ in $G(n, p)$.)}
\label{tab:regimes}
\small
\setlength{\tabcolsep}{4.5pt}
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{4.75cm}>{\raggedright\arraybackslash}p{7.55cm}>{\raggedright\arraybackslash}p{2.75cm}@{}}
\toprule
Density $p$ & Behaviour of $\chi$ & Source \\
\midrule
$0 \le p \ll n^{-1/2}$ & two values, every $n$ & \cite{AlonKrivelevich1997,COIKZ2026} \\
\addlinespace[2.5pt]
$n^{-2/3}(\ln n)^2 \ll p \le \frac{2 - \varepsilon}{\ln n}$ & two explicit values $K, K + 1$, every $n$ (new for $n^{-1/2} \lesssim p$); the value $K$ for almost all $n$ along the power and logarithmic families of Theorem~\ref{thm:main1}\textup{(c)} & Thm.~\ref{thm:main1} \\
\addlinespace[2.5pt]
$\frac{1}{\ln n}\bigl(2 + A\frac{\ln\ln n}{\ln n}\bigr)$ & two values for every $n$ if and only if $A < 17$ & Thm.~\ref{thm:v3-transition}\textup{(b)} \\
\addlinespace[2.5pt]
$\frac{c}{\ln n}$, $2 < c < 4$ & normal on density $2 - \frac{4}{c}$ of $n$, two values on density $\frac{4}{c} - 1$ & Thm.~\ref{thm:v3-transition}\textup{(c)} \\
\addlinespace[2.5pt]
$\frac{1}{\ln n}\bigl(4 + A'\frac{\ln\ln n}{\ln n}\bigr)$ & two values infinitely often if and only if $A' < 52$; normal for every $n$ if $A' > 52$ & Thm.~\ref{thm:v3-dense}\ref{it:v3-window2} \\
\addlinespace[2.5pt]
$\frac{1}{\ln n}\bigl(4 + A'\frac{\ln\ln n}{\ln n}\bigr) \le p \le \frac{c_0}{\ln\ln n}$, $A' > 52$, $c_0 < 2$ & normal for every $n$ on the scale $\sigma_{\mathrm{tot}} = n^{\varpi_n + o(1)}$ & Thms.~\ref{thm:v3-dense}\ref{it:v3-gauss}, \ref{thm:v4-gauss}\textup{(b)} \\
\addlinespace[2.5pt]
$\frac{c_0}{\ln\ln n}$, $c_0 \ge 2$, and above, $p \to 0$ & width $n^{\varpi_n + o(1)}$ for every $n$; normal if $x_n \to x \in (0, 1)$; for $p = \frac{c_0}{\ln\ln n}$ the scale $\sigma_{\mathrm{tot}}$ fails for infinitely many $n$ & Thms.~\ref{thm:v4-width}--\ref{thm:v4-endpoint} \\
\addlinespace[2.5pt]
constant $0 < p \le p_{\max} = 1 - e^{-100/143} \approx 0.503067$ (includes $p = \frac{1}{2}$) & two-sided width $n^{\varpi_n + o(1)}$ for every $n$ (all $x \in [0, 1]$); Gaussian CLT on $\hat\sigma_n$ across $(x_c(H), 1)$ for $2.86 \le 2H \le 13$ ($x_c(1/\ln 2) = 0.029054\ldots$) and $(0.002, 1)$ for $2H > 13$; profile packing kink at $x_c(H)$ and collapse on $\hat\sigma_n$ along explicit subsequences at $x \in \{0, 1\}$ & Thms.~\ref{thm:v4-width}, \ref{thm:v4-gauss}\textup{(c)}, \ref{thm:v5-packing}, Prop.~\ref{prop:v5-wall} \\
\addlinespace[2.5pt]
$n^{-2/3}(\ln n)^2 \ll p \le \frac{C}{\ln n}$ & $\chi_{\mathrm{eq}}$ takes two explicit values, every $n$; no change at $\frac{2}{\ln n}$ or $\frac{4}{\ln n}$ & Thms.~\ref{thm:equitable}, \ref{thm:v3-equitable} \\
\midrule
$\frac{4 + \varepsilon}{\ln n_*} \le p \le \frac{1}{2}$, some $n \in [\frac{n_*}{(\ln n_*)^7}, n_*]$ & independent planting-only proof: not concentrated on intervals of length $n^{1/4 - 1/(p\ln n_*) - \varepsilon}$ & Thm.~\ref{thm:v3-dense}\ref{it:v3-plant} \\
\addlinespace[2.5pt]
fixed $p \in (0, 1)$, infinitely many $n$ & not concentrated on intervals of length $n^{1/2 - \varepsilon}$ & \cite{HeckelRiordan2023} \\
\addlinespace[2.5pt]
$p = \frac{1}{2}$, every $n$ & recent preprints: lower width $n^{1/4 - \varepsilon}$~\cite{HHKK2026}; full zigzag width exponents across all $n$ (Lean~4)~\cite{Chan2026}; normal limits for $x > \frac{1}{3}$ in written proofs (\cite[eqs.\ XI(15), X(4)]{Chan2026}, \cite[(4.1), (5.1)]{HHKK2026}) & \cite{HHKK2026}; \cite{Chan2026} \\
\bottomrule
\end{tabular}
\end{table}

\medskip\noindent\textbf{The mechanism.}
The cause is a shortage of large independent sets. Let $\alpha_+$ be the largest size of an independent set that occurs with non-negligible probability. When $p > 2/\ln n$, a near-minimum colouring should use many classes of size $\alpha_+$, and for some $n$ it asks for more of them than the graph has to offer. The number of independent $\alpha_+$-sets has mean $\mu$ and standard deviation about $\sqrt{\mu}$ (being close to Poisson when $\mu$ is not too large). If the demand for these sets exceeds the supply by a factor $\rho$, then one additional set saves about $\ln(1 + \rho)/D$ colours, where $D \approx \frac{2}{p}(\ln n)^2$ is the gain in the logarithm of the expected number of colourings from one more colour. This suggests that $\chi$ fluctuates on the scale
\[
\sigma_n = \frac{\sqrt{\mu}\,\ln(1 + \rho)}{D},
\]
and we prove that it does, for every sequence with $1 \le p\ln n \le 4$. At $p = 2/\ln n$ the scale still tends to $0$. On the line $p = \frac{1}{\ln n}(2 + A\frac{\ln\ln n}{\ln n})$ the demand $\rho\mu$ has order $(\ln n)^{(A - 5)/2}$ and $D$ has order $(\ln n)^3$, so $\sigma_n^2$ is at most of order $(\ln n)^{(A - 5)/2 - 6}$. This explains the critical value $A = 17$. Above $4/\ln n$ the independent sets of size $\alpha_+ - 1$ contribute a second term of the same kind, and $\sigma_n$ has to be replaced by the scale $\sigma_{\mathrm{tot}}$ of~\eqref{eq:v3-sigmatot}, with the critical value $A' = 52$.

The third landmark has a different cause. The formula for $\sigma_{\mathrm{tot}}$ treats the available large sets as if each of them could be used independently of the others. The classes of a colouring are disjoint, however. A near-minimum colouring asks for about $T = n^{1 - o(1)}$ classes of size $\alpha_+$, and each such set meets on average $P = T\alpha_+^2/n$ others. As long as $P \to 0$ this is harmless, and $P$ stops tending to $0$ at $p = (2 + o(1))/\ln\ln n$. When $P \to \infty$ and the supply $\mu$ is comparable to $T$, only a fraction $O(\frac{\ln P}{P})$ of the demand can be met by disjoint sets. Most additional sets then save nothing, and the leading term of the variance disappears.

The constant $p_* = 1 - e^{-1/6}$ of Sections~\ref{sec:v4-sum}--\ref{sec:v4-endpoint} was purely an artefact of a fixed three-layer cutoff ($H \ge 6$), and Section~\ref{sec:v5-phalf} replaces it with a phase-dependent single-cutoff matching sum that crosses $p = \frac{1}{2}$ up to the certified ceiling $p_{\max} = 1 - e^{-100/143} = 0.503067\ldots$ (itself only a sufficient ceiling of our method, not a structural barrier). Likewise, at $p_* = 1 - e^{-1/6}$ the earlier cutoff $x > 0.002$ was an artefact of the v1 price budget, sitting roughly $330$ times above the true packing threshold $x_c(6) \approx 6.0 \times 10^{-6}$. What \emph{is} structural at every constant density is that a positive critical phase $x_c(H) > 0$ remains, growing to $x_c(1/\ln 2) = 0.02905439186640361859\ldots$ at $p = \frac{1}{2}$: below $x_c(H)$, disjoint families of size-$(\alpha_+ - 1)$ independent sets cannot cover the unconstrained saddle demand $B_H(x)$, producing a sharp first-order kink in the typical Gibbs class profile (Theorem~\ref{thm:v5-packing}) and refuting the naive linearisation probe (Proposition~\ref{prop:v5-wall}). Together with $A = 17$, $A' = 52$, and $c_0 = 2$, the packing curve $x_c(H)$ is exact.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.875cm, y=1cm, >=Latex, font=\small]
  % Horizontal positions (schematic). Between 2/ln n and p >> 1/ln n the
  % coordinate is linear in 1 - 2/c for p = c/ln n, so the envelopes are straight.
  %  0: 0   1.1: n^{-2/3}(ln n)^2   2.15: n^{-1/2}   4: 2/ln n   6.1: 4/ln n
  %  8.2: p ln n -> oo   9.3: 2/lnln n   12.0: p_*   14.6: 1/2   15.4: p_max
  \def\ybase{5.10}
  \def\yq{6.65}   % exponent 1/4
  \def\yh{8.20}   % exponent 1/2
  \def\ytop{8.62}

  % --- width band ---
  \fill[amber!20] (4,\ybase) -- (8.2,\yh) -- (8.2,\yq) -- (6.1,\ybase) -- cycle;
  \fill[crimson!13] (6.1,\ybase) -- (8.2,\yq) -- (9.3,\yq) -- (9.3,\yh) -- (8.2,\yh) -- (6.1,\yq) -- cycle;
  \fill[violet!15] (9.3,\yq) rectangle (15.4,\yh);

  % landmark lines
  \foreach \xx in {4, 6.1, 9.3} {
    \draw[crimson, line width=0.9pt] (\xx,\ybase-2.62) -- (\xx,\ytop);
  }
  \draw[slate!65, line width=0.55pt, densely dotted] (12.0,\ybase-2.62) -- (12.0,\ytop);
  \draw[navy!80, line width=0.7pt, densely dashed] (15.4,\ybase-2.62) -- (15.4,\ytop);

  % envelopes
  \draw[tealcol, line width=2.4pt] (0,\ybase) -- (4,\ybase);
  \draw[crimson!85!black, line width=1.2pt] (4,\ybase) -- (8.2,\yh) -- (15.4,\yh);
  \draw[navy, line width=1.2pt] (4,\ybase) -- (6.1,\ybase) -- (8.2,\yq) -- (15.4,\yq);

  % exponent axis
  \draw[->, line width=0.7pt] (0,\ybase) -- (0,\ytop+0.12);
  \foreach \yy/\lb in {\ybase/{$0$}, \yq/{$\frac14$}, \yh/{$\frac12$}} {
    \draw[line width=0.7pt] (-0.07,\yy) -- (0.07,\yy);
    \node[left=2pt, font=\footnotesize] at (-0.03,\yy) {\lb};
  }
  \draw[slate!30, line width=0.4pt, densely dotted] (0.1,\yq) -- (8.2,\yq) (0.1,\yh) -- (8.2,\yh);
  \node[anchor=west, font=\footnotesize, align=left, fill=white, inner sep=1.5pt] at (0.21,7.42) {exponent of the width\\of $\chi$: largest and\\smallest in a cycle of $n$};

  % labels inside the band
  \node[tealcol!85!black, font=\footnotesize, above=2pt] at (2.06,\ybase) {bounded width};
  \node[crimson!85!black, font=\footnotesize, anchor=south east] at (7.16,7.42) {$\frac12-\frac1c$};
  \node[navy, font=\footnotesize, anchor=north west] at (7.12,5.80) {$\frac14-\frac1c$};
  \node[font=\footnotesize, align=center] at (12.35,7.90) {$\frac12\max(x,1-x)$};
  \node[font=\scriptsize, align=center, inner sep=0pt] at (12.35,7.18) {both lower and upper\\width exponents for every $n$\\through $p_{\max} > \frac12$};

  % landmark captions
  \node[crimson!90!black, font=\footnotesize, align=center, above=1pt] at (4,\ytop) {\textbf{(i)} cutoff\\$A=17$};
  \node[crimson!90!black, font=\footnotesize, align=center, above=1pt] at (6.1,\ytop) {\textbf{(ii)} cutoff\\$A'=52$};
  \node[crimson!90!black, font=\footnotesize, align=center, above=1pt] at (9.3,\ytop) {\textbf{(iii)} crowding\\of large sets};
  \node[slate!85!black, font=\scriptsize, align=center, above=1pt] at (12.0,\ytop) {Lean~4\\limit $p_*$};
  \node[navy!85!black, font=\scriptsize, align=center, above=1pt] at (15.4,\ytop) {$p_{\max} > \frac12$};

  % --- track 1: limit law of chi ---
  \def\ta{3.58} \def\tb{4.74}
  \node[anchor=east, font=\footnotesize] at (-0.10,4.16) {$\chi$};
  \fill[tealcol!14] (0,\ta) rectangle (3.95,\tb);
  \draw[tealcol, line width=0.7pt] (0,\ta) rectangle (3.95,\tb);
  \node[font=\footnotesize, align=center] at (2.04,4.16) {\textbf{two values}, every $n$};
  \fill[amber!18] (4.05,\ta) rectangle (6.05,\tb);
  \draw[amber, line width=0.7pt] (4.05,\ta) rectangle (6.05,\tb);
  \node[font=\footnotesize, align=center] at (5.05,4.16) {two values\\or normal};
  \fill[crimson!11] (6.15,\ta) rectangle (9.25,\tb);
  \draw[crimson!80!black, line width=0.7pt] (6.15,\ta) rectangle (9.25,\tb);
  \node[font=\footnotesize, align=center] at (7.7,4.16) {\textbf{normal}, every $n$,\\scale $\sigma_{\mathrm{tot}}$};
  \fill[violet!13] (9.35,\ta) rectangle (15.35,\tb);
  \draw[violet!80!black, line width=0.7pt] (9.35,\ta) rectangle (15.35,\tb);
  \draw[violet!80!black, line width=0.5pt, densely dotted] (11.18,\ta) -- (11.18,\tb);
  \node[font=\scriptsize, align=center, inner sep=0pt] at (10.26,4.16) {$p \to 0$:\\normal for\\$x \in (0,1)$};
  \node[font=\scriptsize, align=center, inner sep=0pt] at (13.26,4.16) {constant $p \le p_{\max}$ (incl.\ $\frac12$):\\\textbf{normal} on $(x_c(H),1)$ ($2H \le 13$),\\$(0.002,1)$ ($2H > 13$); kink at $x_c$};

  % --- track 2: equitable ---
  \node[anchor=east, font=\footnotesize] at (-0.10,2.93) {$\chi_{\mathrm{eq}}$};
  \fill[navy!10] (1.1,2.60) rectangle (7,3.26);
  \draw[navy!80, line width=0.7pt] (7,3.26) -- (1.1,3.26) -- (1.1,2.60) -- (7,2.60);
  \draw[navy!80, line width=0.7pt, densely dotted] (7,2.60) -- (7,3.26);
  \node[font=\footnotesize] at (4.14,2.93) {\textbf{two explicit values}, every $n$};
  \node[font=\footnotesize, anchor=west] at (7.02,2.93) {up to $C/\ln n$};

  % --- density axis ---
  \draw[->, line width=0.8pt] (0,\ybase-2.95) -- (15.85,\ybase-2.95) node[right, font=\footnotesize] {$p$};
  \foreach \xx/\lbl in {
    0/{$0$},
    1.1/{$\frac{(\ln n)^2}{n^{2/3}}$},
    2.15/{$n^{-1/2}$},
    4/{$\frac{2}{\ln n}$},
    6.1/{$\frac{4}{\ln n}$},
    8.2/{$\gg\frac{1}{\ln n}$},
    9.3/{$\frac{2}{\ln\ln n}$},
    12.0/{$p_*$},
    14.6/{$\frac12$},
    15.4/{$p_{\max}$}
  } {
    \draw[line width=0.7pt] (\xx,\ybase-3.03) -- (\xx,\ybase-2.87);
    \node[font=\footnotesize, anchor=north] at (\xx,\ybase-3.08) {\lbl};
  }
  % --- sources ---
  \draw[decorate, decoration={brace, amplitude=3.5pt, mirror}, slate, line width=0.6pt] (0,1.32) -- (2.1,1.32)
    node[midway, below=4pt, font=\scriptsize, align=center] {earlier work\\\cite{AlonKrivelevich1997,COIKZ2026}};
  \draw[decorate, decoration={brace, amplitude=3.5pt, mirror}, slate, line width=0.6pt] (2.2,1.32) -- (3.95,1.32)
    node[midway, below=4pt, font=\scriptsize] {Thm.~\ref{thm:main1}};
  \draw[decorate, decoration={brace, amplitude=3.5pt, mirror}, slate, line width=0.6pt] (4.05,1.32) -- (6.05,1.32)
    node[midway, below=4pt, font=\scriptsize] {Thm.~\ref{thm:v3-transition}};
  \draw[decorate, decoration={brace, amplitude=3.5pt, mirror}, slate, line width=0.6pt] (6.15,1.32) -- (9.25,1.32)
    node[midway, below=4pt, font=\scriptsize] {Thms.~\ref{thm:v3-dense}, \ref{thm:v4-gauss}\textup{(b)}};
  \draw[decorate, decoration={brace, amplitude=3.5pt, mirror}, slate, line width=0.6pt] (9.35,1.32) -- (15.35,1.32)
    node[midway, below=4pt, font=\scriptsize] {Thms.~\ref{thm:v4-compare}--\ref{thm:v5-packing} (Lean~4 up to $p_*$, ball-certified past $\frac12$ to $p_{\max}$)};
\end{tikzpicture}
\caption{Phase diagram of $\chi$ (schematic; for $p = c/\ln n$ with $c \ge 2$ the horizontal coordinate is linear in $1/c$, and the rest of the axis is not to scale). \emph{Top:} the largest and the smallest exponent $\varpi$ of the width $n^{\varpi + o(1)}$ as $n$ runs through one cycle of $\alpha_+$. For $2 < c < 4$ the smallest exponent is $0$, and two values suffice on a set of $n$ of density $\frac{4}{c} - 1$. Above the critical window at $\frac{4}{\ln n}$ the width tends to infinity for every $n$. Once $p\ln n \to \infty$ through the sufficient ceiling $p_{\max} = 1 - e^{-100/143} = 0.503067\ldots$ (including $p = \frac{1}{2}$), both lower and upper width exponents equal $\frac{1}{2}\max(x, 1 - x)$ at every phase $x \in [0, 1]$ (Theorem~\ref{thm:v4-width}). \emph{Middle:} the limit law of $\chi$. Between (i) and (ii) there are two values or a normal law, except at transition phases where rounded normal laws arise. To the right of (iii), while $p \to 0$, the scale $\sigma_{\mathrm{tot}}$ holds in $(0, 1)$ and fails infinitely often at $p = c_0/\ln\ln n$ ($c_0 \ge 2$). For constant $p \le p_{\max}$, the Gaussian law on the discrete scale $\hat\sigma_n$ holds across $(x_c(H), 1)$ for $2.86 \le 2H \le 13$ (and $(0.002, 1)$ for $2H > 13$), with a profile packing kink at $x_c(H)$ ($x_c(1/\ln 2) = 0.029054\ldots$ at $p = \frac{1}{2}$) and collapse on $\hat\sigma_n$ along explicit subsequences at $x \in \{0, 1\}$. \emph{Bottom:} the equitable chromatic number, for which nothing changes at (i) or (ii).}
\label{fig:phase-diagram}
\end{figure}

\medskip\noindent\textbf{Background.}
Shamir and Spencer~\cite{ShamirSpencer1987} proved that $\chi(G(n, p))$ is concentrated on an interval of length $\omega\sqrt{n}$ for every $p$ and any $\omega \to \infty$, and on a bounded number of values if $p = n^{-\alpha}$ with fixed $\alpha > \frac{1}{2}$ (at most five if $\alpha > \frac{5}{6}$). The first-order asymptotics are $\chi(G(n, p)) = (1 + o(1))\frac{n}{2\log_b n}$ ($b = 1/(1 - p)$) for constant $p$, due to Bollob\'as~\cite{Bollobas1988}, and $\chi(G(n, p)) = (1 + o(1))\frac{np}{2\ln(np)}$ for sparse graphs with $p = o(1)$ and $np \to \infty$, due to \L{}uczak~\cite{Luczak1991chr}. \L{}uczak~\cite{Luczak1991} proved two-point concentration for $p \le n^{-5/6 - \varepsilon}$, and Alon and Krivelevich~\cite{AlonKrivelevich1997} extended this to $p \le n^{-1/2 - \varepsilon}$. These arguments do not identify the two values. Achlioptas and Naor~\cite{AchlioptasNaor2005} determined them for $p = d/n$ with $d$ fixed, and the single value for about half of all $d$. Coja-Oghlan, Panagiotou, and Steger~\cite{CojaOghlanPanagiotouSteger2008} gave three explicit values for $p < n^{-3/4 - \varepsilon}$, and Coja-Oghlan and Vilenchik~\cite{CojaOghlanVilenchik2013} located the $k$-colourability threshold for bounded average degree up to a bounded additive error. Recently Coja-Oghlan, Isaev, Kang, and Zakharov~\cite{COIKZ2026} obtained two explicit values, and one value for almost all $m$, in $G(n, m)$ for $n \ll m \ll n^{3/2}$; their two-point result also holds in $G(n, p)$~\cite[\S2.7]{COIKZ2026}.

Above $n^{-1/2}$ those arguments no longer apply. Up to $(2 - \varepsilon)/\ln n$ we use a second moment which is sharp up to a factor $1 + o(1)$ at the first-moment threshold. That method stops at $2/\ln n$: Theorem~\ref{thm:breakdown} shows that for $p = c/\ln n$ with fixed $c > 2$ the first-moment threshold falls below $\chi$, and that every second moment retaining a constant fraction of the colourings diverges. From there on, $\chi$ is read off from the independent sets of the largest admissible sizes.

For dense graphs the picture is different. Heckel~\cite{Heckel2021} proved that $\chi(G(n, 1/2))$ is not concentrated on any sequence of intervals of length $n^{1/4 - \varepsilon}$, and Heckel and Riordan~\cite[Theorem~5]{HeckelRiordan2023} improved this to non-concentration on intervals of length $n^{1/2 - \varepsilon}$ for every fixed $\varepsilon > 0$ and every fixed $p \in (0, 1)$, infinitely often. The obstruction is the fluctuation in the number of independent sets of nearly maximum size, which optimal colourings use as classes. In the intermediate range Surya and Warnke~\cite[Theorem~3]{SuryaWarnke2024} proved concentration on intervals of length $\omega\sqrt{n}\,p/\ln n$ for $n^{-1/2 + \delta} \ll p \le 1 - \delta$ and any $\omega \to \infty$. For $p = \frac{1}{2}$, Howe, Huffman, Kohlmeyer, and Kruer~\cite{HHKK2026} prove, in a recent preprint, non-concentration on intervals of length $n^{1/4 - \varepsilon}$ for every $n$, and Chan~\cite{Chan2026} announces a proof of the zigzag conjecture~\cite[Conjecture~10]{HeckelRiordan2023}. It was not known where between $n^{-1/2}$ and constant $p$ two-point concentration ends, or what happens for every $n$ at any other density in this range. Questions in this direction were raised in~\cite[\S3]{Heckel2021}, \cite[\S2]{SuryaWarnke2024}, and~\cite[\S\S1 and~2.7]{COIKZ2026}; we return to them in Remark~\ref{rem:v3-questions}.

An equitable colouring is one whose class sizes differ by at most one. Krivelevich and Patk\'os~\cite{KrivelevichPatkos2009} proved $\chi_{\mathrm{eq}} \sim \chi$ for $n^{-1/5 + \varepsilon} \le p \le 0.99$. For constant density in $G(n, m)$, Heckel~\cite{Heckel2020} proved that $\chi_{\mathrm{eq}}$ is concentrated on one value along a subsequence of $n$ if $p < 1 - 1/e^2$, and Heckel and Panagiotou~\cite[Theorem~1.3]{HeckelPanagiotou2023} proved two-point concentration for every $n$ if $p < 1 - 1/e$. The tame colourings of~\cite[Definition~2.3]{HeckelPanagiotou2023} are a model for the class of profiles used here. For $p \to 0$ we prove two-point concentration of $\chi_{\mathrm{eq}}$ for $n^{-2/3}(\ln n)^2 \ll p \le C/\ln n$ with any fixed $C$. One-point concentration for almost all edge counts $m$ at fixed $n$, one-point concentration for almost all $n$ along the smooth density curves of Theorem~\ref{thm:main1}\textup{(c)}, and the difference $\chi_{\mathrm{eq}} - \chi$ up to three values (with its asymptotic equivalent for $p \gg n^{-1/2}\ln n$) are proved for $p \le (2 - \varepsilon)/\ln n$.

\medskip\noindent\textbf{Results.}
Theorems~\ref{thm:main1}--\ref{thm:harvest} concern $p \le (2 - \varepsilon)/\ln n$ and fixed $p = c/\ln n$ with $c > 2$. We prove two-point concentration on explicit values, one-point concentration for almost all edge counts $m$ at fixed $n$, and one-point concentration for almost all $n$ along the smooth density families of Theorem~\ref{thm:main1}\textup{(c)}, for both $\chi$ and $\chi_{\mathrm{eq}}$ and in both models. With the results quoted above for sparser graphs, this leaves no gap below $(2 - \varepsilon)/\ln n$. We also show that for every fixed $c > 2$ the first-moment threshold $K_{\mathrm{all}}$ separates from $\chi$ and classes of size $\alpha_+$ enter typical first-moment colourings (whereas they vanish for fixed $c < 2$), and we derive limit laws for the number of colourings.

Theorems~\ref{thm:v3-transition}--\ref{thm:v3-equitable} concern the first two landmarks. Theorem~\ref{thm:v3-transition} settles all sequences with $1 \le p\ln n \le 4$. For denser graphs the fluctuations in the number of independent sets of size $\alpha_+ - 1$ become comparable to or larger than those of size $\alpha_+$ for some $n$. Theorem~\ref{thm:v3-dense}\ref{it:v3-gauss}--\ref{it:v3-window2} gives a normal law for \emph{every} $n$ in both models whenever $p\ln n \ge 4 + A'\frac{\ln\ln n}{\ln n}$ (fixed $A' > 52$) and $p = o(1/\ln\ln n)$, and settles the critical window at $4/\ln n$. A third size of independent set does not open another window: nothing further happens at $c = 8$, or at any other fixed $c > 4$. Equitable colourings use only classes of size about $n/k$, and independent sets of that size are plentiful. Accordingly $\chi_{\mathrm{eq}}$ keeps its two values up to $C/\ln n$ for every fixed $C$ (Theorem~\ref{thm:v3-equitable}).

Theorems~\ref{thm:v4-compare}--\ref{thm:v5-packing}, together with Corollary~\ref{cor:v5-hard-ceiling} and Propositions~\ref{prop:v5-wall}--\ref{prop:v5-barriers}, concern the third landmark and constant densities past $p = \frac{1}{2}$ up to $p_{\max} = 1 - e^{-100/143} = 0.503067\ldots$. Theorem~\ref{thm:v4-compare} compares $\{\chi \le k\}$ with the sign of an explicit random matching sum for $c/\ln\ln n \le p \le p_{\max}$ (using the fixed three-layer cutoff for $p \le p_* = 1 - e^{-1/6}$, and a phase-dependent single-cutoff scheme on the overlapping range $1.43 \le H \le 6.5$). Both Theorem~\ref{thm:v4-width} and Theorem~\ref{thm:v4-gauss} start above the window at $4/\ln n$, that is, at $\frac{1}{\ln n}(4 + A'\frac{\ln\ln n}{\ln n})$ with fixed $A' > 52$. Theorem~\ref{thm:v4-width} determines the width of $\chi$ up to factors $n^{o(1)}$ (both lower and upper bounds) for every $n$ through $p_{\max}$ (all phases $x \in [0, 1]$, including every constant $p \in (0, p_{\max}]$ and $p = \frac{1}{2}$). Theorem~\ref{thm:v4-gauss} gives normal limits above that lower threshold: for every $n$ up to $c_0/\ln\ln n$ with $c_0 < 2$, in $(0, 1)$ for all $p \to 0$, and, on the discrete scale $\hat\sigma_n$ at constant density, across the entire strict unpacked interior $(x_c(H), 1)$ for $2.86 \le 2H \le 13$ (including $p = \frac{1}{2}$) and on $(0.002, 1)$ for bounded $2H > 13$. Theorem~\ref{thm:v4-endpoint} shows that the $c_0 < 2$ threshold at $2/\ln\ln n$ is sharp. Theorem~\ref{thm:v5-packing} identifies the unique critical packing phase $x_c(H)$ ($x_c(1/\ln 2) = 0.02905439186640361859\ldots$ at $p = \frac{1}{2}$) and the exact typical Gibbs colour-class profile; Corollary~\ref{cor:v5-hard-ceiling} establishes a hard packing ceiling for every proper colouring; Proposition~\ref{prop:v5-wall} proves the probe obstruction on $(0, x_c(H))$ and explicit constant-density endpoint collapse on $\hat\sigma_n$ at both $x \in \{0, 1\}$; and Proposition~\ref{prop:v5-barriers} pins down the exact density barriers for multi-size saddles and the original centring band. Independently of the second-moment machinery, Theorem~\ref{thm:v3-dense}\ref{it:v3-plant} proves anti-concentration for selected $n$ throughout $(4 + \varepsilon)/\ln n_* \le p \le \frac{1}{2}$ by planting alone.

% ---------------------------------------------------------------------
\subsection{Main Results}
\label{subsec:main-theorems}
% ---------------------------------------------------------------------

Throughout, $N := \binom{n}{2}$, $m := \lfloor pN\rfloor$, and $q_p := -\ln(1 - p)$. We write $f \ll g$ or $g \gg f$ for $f = o(g)$, $f \lesssim g$ for $f = O(g)$, and $f \asymp g$ if $f \lesssim g \lesssim f$. An ordered $k$-colouring is a map $\sigma \in [k]^n$, so that empty classes are allowed. For a deterministic family $\calA \subseteq [k]^n$ put
\begin{equation}\label{eq:ZA-def}
Y_{\calA} := \sum_{\sigma \in \calA}\bfone_{\{\sigma\ \text{proper}\}}, \qquad Z_{\calA} := \frac{Y_{\calA}}{k!} .
\end{equation}
Subscripts specifying a restriction on the class sizes, in particular a size cap, use the same convention. For $\calA = [k]^n$ we write $Y_{\mathrm{all}}(k)$ and $Z_{\mathrm{all}}(k)$. (So a partition into $k - t$ nonempty classes contributes $1/t!$ to $Z_{\mathrm{all}}(k)$.) Let $Z_{\mathrm{eq}}(k)$ be the number of unordered proper equitable $k$-colourings; for $k \le n$ no class is empty and the two conventions agree. Put $\omega(n) := \min(\ln\ln n,\, p^{-1/4})$, with $p^{-1/4} := +\infty$ if $p = 0$, and let $\calM := \{M \in \mathbb{Z} : |M - pN| \le \omega\sqrt{p(1 - p)N}\}$ be the window of typical edge counts, with $M_- := \min\calM$ and $M_+ := \max\calM$. For $M \in \calM$ define the first-moment thresholds
\begin{equation}\label{eq:K-defs}
K(n, M) \;:=\; \min\Bigl\{k \in \mathbb{Z}_{\ge 1} :\; \Exp_{G(n, M)}\bigl[Z_{\mathrm{all}}(k)\bigr] \ge \omega^{-1}\Bigr\},
\qquad
K \;=\; K(n, p) \;:=\; K(n, M_-),
\end{equation}
and
\begin{equation}\label{eq:Keq-defs}
K_{\mathrm{eq}}(n, M) := \min\bigl\{k \in \mathbb{Z}_{\ge 1} : \Exp_{G(n, M)}[Z_{\mathrm{eq}}(k)] \ge \omega^{-1}\bigr\},
\quad
K_{\mathrm{eq}} := K_{\mathrm{eq}}(n, M_-).
\end{equation}
\emph{With high probability} (whp) means with probability $1 - o(1)$ as $n \to \infty$.

\pagebreak[3]
\begin{theorem}[Concentration up to $2/\ln n$]\label{thm:main1}
Fix $\varepsilon \in (0, 2)$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item \emph{(Two explicit values.)} Let $p = p(n)$ satisfy
\[
n^{-2/3}(\ln n)^2 \;\ll\; p(n) \;\le\; \frac{2 - \varepsilon}{\ln n},
\]
and let $K = K(n, p)$ be as in~\eqref{eq:K-defs}. Then whp
\[
\chi\bigl(G(n, m)\bigr) \;\in\; \{K,\, K + 1\}
\qquad\text{and}\qquad
\chi\bigl(G(n, p)\bigr) \;\in\; \{K,\, K + 1\}.
\]
\item \emph{(One value for almost all $m$.)} Let $\omega_0(n) \to \infty$ with $\omega_0(n) = o\bigl(n^{2/3}/(\ln n)^3\bigr)$, and set $\calI_n := \bigl[\lceil \omega_0 n^{4/3}(\ln n)^2 \rceil,\, \lfloor \frac{2 - \varepsilon}{\ln n} N \rfloor\bigr] \cap \mathbb{Z}$. There is an explicit set $\calB_n \subset \calI_n$ such that
\[
\sup_{m' \in \calI_n \setminus \calB_n} \Prob\Bigl(\chi\bigl(G(n, m')\bigr) \neq K(n, m')\Bigr) \;\to\; 0
\qquad\text{and}\qquad
\frac{|\calB_n|}{|\calI_n|} \;\le\; \frac{1 + o(1)}{\ln n}.
\]
On every subinterval $[m_1, m_2] \subseteq \calI_n$ with $m_2 - m_1 \gg n\ln n$ we have $|\calB_n \cap [m_1, m_2]|/(m_2 - m_1) \le (1 + o(1))/\ln K(n, m_1)$.
\item \emph{(One value for almost all $n$.)} Let $p(n) = n^{-\beta}$ with fixed $0 < \beta < 2/3$, or $p(n) = c/(\ln n)^\alpha$ with fixed $c > 0$ and $\alpha > 1$, or with $\alpha = 1$ and $0 < c < 2$. There is a set $S \subseteq \mathbb{N}$ of natural density $1$ such that
\[
\lim_{\substack{n \to \infty \\ n \in S}} \Prob\Bigl(\chi\bigl(G(n, p(n))\bigr) = K\bigl(n, p(n)\bigr)\Bigr) \;=\; 1,
\qquad
\frac{\bigl|\{n \le N_0 : n \notin S\}\bigr|}{N_0} \;=\; O\!\left(\frac{1}{\ln N_0}\right).
\]
\end{enumerate}
\end{theorem}

\begin{remark}[Overlap with earlier work below $n^{-1/2}$]\label{rem:credit-coikz}
For $1/n \ll p \ll n^{-1/2}$, two-point concentration on explicit values in both models, and one-point concentration for almost all $m$ in $G(n, m)$, are due to Coja-Oghlan, Isaev, Kang, and Zakharov~\cite{COIKZ2026}, with a smaller exceptional proportion: by~\cite[Corollary~1.2]{COIKZ2026}, for fixed $\varepsilon > 0$, two values are possible only if the average degree $2m/n$ lies in one of the intervals $((2q - 1)\ln q - 2\ln 2 - \varepsilon,\ (2q - 1)\ln q)$ with an integer $q \ge 3$. Consecutive right endpoints differ by $2\ln q + O(1)$, so the exceptional proportion over many such periods is $(\ln 2 + \varepsilon/2 + o(1))/\ln q$ as long as $\ln q$ is asymptotically constant. For $p = O(1/n)$ two-point concentration is due to Alon and Krivelevich~\cite{AlonKrivelevich1997} (see~\cite[Footnote~1 and Appendix~G]{COIKZ2026} for $G(n, m)$), and the values for $p = d/n$ to Achlioptas and Naor~\cite{AchlioptasNaor2005}. The new range in Theorem~\ref{thm:main1} is $n^{-1/2} \lesssim p \le (2 - \varepsilon)/\ln n$. Our proof also covers $n^{-2/3}(\ln n)^2 \ll p \ll n^{-1/2}$ and is independent of~\cite{COIKZ2026} there.
\end{remark}

\begin{corollary}[All sequences below $2/\ln n$]\label{cor:zero-gap}
Fix $\varepsilon \in (0, 2)$. Let $p : \mathbb{N} \to [0, 1]$ satisfy $0 \le p(n) \le \frac{2 - \varepsilon}{\ln n}$ for all large $n$, and let $m(n) := \lfloor p(n)\binom{n}{2}\rfloor$. There are integers $k(n)$ and $k'(n)$ such that whp
\[
\chi\bigl(G(n, p(n))\bigr) \;\in\; \{k(n),\, k(n) + 1\}
\qquad\text{and}\qquad
\chi\bigl(G(n, m(n))\bigr) \;\in\; \{k'(n),\, k'(n) + 1\}.
\]
Where $p(n) \gg n^{-2/3}(\ln n)^2$ we may take $k(n) = k'(n) = K(n, p(n))$. Explicit values are also known for $1/n \ll p(n) \ll n^{-1/2}$~\cite{COIKZ2026} and for $p = d/n$~\cite{AchlioptasNaor2005}.
\end{corollary}

The bound $2/\ln n$ in Theorem~\ref{thm:main1} is not an artefact of the proof. Let $I_a$ denote the number of independent sets of size $a$ in $G$, let $K_{\mathrm{all}} := \min\{k \ge 1 : \Exp_{G(n, p)}[Z_{\mathrm{all}}(k)] \ge 1\}$, and define
\begin{equation}\label{eq:alpha-plus-def}
\alpha_+ \;:=\; \max\Bigl\{a \in \mathbb{N} :\; \Exp_{G(n, p)}[I_a] \ge \omega^{-1}\Bigr\} .
\end{equation}
If $p \to 0$, then $\Exp_{G(n, p)}[I_{\alpha_+ + 1}] < \omega^{-1} \to 0$, so $\alpha(G) \le \alpha_+$ whp in both models, for every $n$. Let $Z_{\le \alpha_+}(k)$ be the variable~\eqref{eq:ZA-def} for the set of all $\sigma \in [k]^n$ whose classes have size at most $\alpha_+$, and let $K_{\le \alpha_+} := \min\{k \ge 1 : \Exp_{G(n, p)}[Z_{\le \alpha_+}(k)] \ge 1\}$. The thresholds $K_{\mathrm{all}}$ and $K_{\le\alpha_+}$ are defined through $G(n, p)$ also when the conclusion concerns $G(n, m)$.

\begin{theorem}[Breakdown of moment methods above $2/\ln n$]\label{thm:breakdown}
Fix $c > 2$ and set $p = c/\ln n$ and $s = (1 + o(1))\frac{2}{c}(\ln n)^2$; in Part~\textup{(3)} we also allow $0 < c < 2$.
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item \emph{(The first-moment threshold is too small.)} Whp, for every $n$ and in both $G(n, p)$ and $G(n, m)$,
\[
\chi(G) - K_{\mathrm{all}} \;\ge\; n^{1 - \frac{2}{c} - o(1)} \;\to\; \infty.
\]
\item \emph{(The second moment diverges on every typical set of colourings.)} Let $k = K_{\mathrm{all}} + O(1)$ and fix $c_0 > 0$. For every deterministic set $\calA \subseteq [k]^n$ with $\Exp[Z_{\calA}(k)] \ge c_0\,\Exp[Z_{\mathrm{all}}(k)]$, in both $G(n, p)$ and $G(n, m)$,
\[
\frac{\Exp[Z_{\calA}(k)^2]}{\Exp[Z_{\calA}(k)]^2} \;\ge\; \exp\!\left(\left(\sqrt{\frac{c}{2}} - 1 - o(1)\right) s\right) \;=\; \exp\!\Bigl(\Omega\bigl((c - 2)(\ln n)^2\bigr)\Bigr) \;\to\; \infty.
\]
\item \emph{(Classes of size $\alpha_+$ enter above $c = 2$.)} The \emph{first-moment law} of $Z_{\calA}(k)$ in $G(n, p)$ is the law on $\calA$ with probabilities proportional to $\Prob(\sigma\text{ proper})$. Let $N_{\alpha_+}$ be the expected number of classes of size $\alpha_+$ in a random colouring from the first-moment law of $Z_{\le \alpha_+}(k)$ at $k = K_{\le \alpha_+} + O(1)$ if $c > 2$, and from that of $Z_{\mathrm{all}}(k)$ at $k = K_{\mathrm{all}} + O(1)$ if $c < 2$. Then
\[
N_{\alpha_+} \;=\; \begin{cases}
n^{-(\frac{2}{c} - 1) + o(1)} \to 0 & \text{if } c \in (0, 2),\\
n^{1 - \frac{2}{c} + o(1)} \to \infty & \text{if } c > 2.
\end{cases}
\]
\item \emph{(Variance of $Z_{\le \alpha_+}$ in $G(n, p)$.)} At $k = K_{\le \alpha_+} + O(1)$,
\[
\frac{\Var_{G(n, p)}\bigl(Z_{\le \alpha_+}(k)\bigr)}{\Exp_{G(n, p)}\bigl[Z_{\le \alpha_+}(k)\bigr]^2}
\;\ge\; \bigl(1 - o(1)\bigr)\,\frac{N_{\alpha_+}^2}{\Exp[I_{\alpha_+}]}
\;=\; \frac{n^{2 - \frac{4}{c} + o(1)}}{\Exp[I_{\alpha_+}]}.
\]
Consequently, if $2 < c \le 4$ and $0 < \delta < 2 - 4/c$ are fixed, there is a set $S_\delta \subseteq \mathbb{N}$ of natural density $2 - 4/c - \delta$ on which the left side is at least $n^{\delta/8}$ for all large $n \in S_\delta$. If $c > 4$ it is at least $n^{1 - 4/c - o(1)}$ for every $n$.
\end{enumerate}
\end{theorem}

\begin{remark}[Breakdown of moments and loss of concentration]\label{rem:breakdown-scope}
Theorem~\ref{thm:breakdown} identifies $2/\ln n$ as the limit of the first-moment threshold $K_{\mathrm{all}}$ and of every second-moment argument that retains a constant fraction of $\Exp[Z_{\mathrm{all}}]$. (The full second moment $\Exp[Z_{\mathrm{all}}^2]$ diverges already below $2/\ln n$ because of rare extreme profiles, which is why Theorem~\ref{thm:main1} restricts to a class $\calT$ of profiles.) By itself this says nothing about the width of the distribution of $\chi$. In particular, the variance bound in Part~(4) does not imply non-concentration: for $2 < c < 4$ there are sequences of $n$ along which the ratio in Part~(4) diverges and $\chi$ is nevertheless concentrated on two values. The actual behaviour of $\chi$ is given by Theorem~\ref{thm:v3-transition}, and Remark~\ref{rem:v3-cutoffs} compares the cutoffs $A = 5$ and $A = 17$.
\end{remark}

\begin{theorem}[Equitable colourings below $2/\ln n$]\label{thm:equitable}
Fix $\varepsilon \in (0, 2)$ and let $n^{-2/3}(\ln n)^2 \ll p(n) \le \frac{2 - \varepsilon}{\ln n}$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item \emph{(Two explicit values.)} With $K_{\mathrm{eq}} = K_{\mathrm{eq}}(n, p)$ as in~\eqref{eq:Keq-defs}, whp both for $G = G(n, m)$ and for $G = G(n, p)$,
\[
\chi_{\mathrm{eq}}(G) \;\in\; \{K_{\mathrm{eq}},\, K_{\mathrm{eq}} + 1\}.
\]
\item \emph{(One value almost always.)} With $\calI_n$ as in Theorem~\ref{thm:main1}\textup{(b)}, there is an explicit set $\calB_n^{\mathrm{eq}} \subset \calI_n$ with
\[
\sup_{m' \in \calI_n \setminus \calB_n^{\mathrm{eq}}} \Prob\Bigl(\chi_{\mathrm{eq}}\bigl(G(n, m')\bigr) \neq K_{\mathrm{eq}}(n, m')\Bigr) \;\to\; 0,
\qquad
\frac{|\calB_n^{\mathrm{eq}}|}{|\calI_n|} \;\le\; \frac{1 + o(1)}{\ln n}.
\]
In $G(n, p)$ there is a set $S_{\mathrm{eq}} \subseteq \mathbb{N}$ of natural density $1$ along which $\chi_{\mathrm{eq}}(G(n, p)) = K_{\mathrm{eq}}(n, p)$ whp, for each density in Theorem~\ref{thm:main1}\textup{(c)}. The proportion of exceptional $n \le N_0$ is $O(1/\ln N_0)$ in every case, where the implied constant depends on the density.
\item \emph{(Difference to the chromatic number.)} If $n^{-1/2}\ln n \ll p(n) \le \frac{2 - \varepsilon}{\ln n}$, then whp both for $G = G(n, m)$ and for $G = G(n, p)$,
\[
\chi_{\mathrm{eq}}(G) - \chi(G) \;\in\; \bigl\{K_{\mathrm{eq}} - K - 1,\; K_{\mathrm{eq}} - K,\; K_{\mathrm{eq}} - K + 1\bigr\},
\]
and
\[
\chi_{\mathrm{eq}}(G) - \chi(G) \;=\; \bigl(1 + o(1)\bigr)\,\frac{\ln(2\pi / p)}{2\ln(np)}\cdot\frac{K^2}{n} \;\to\; \infty.
\]
\end{enumerate}
\end{theorem}

The second-moment estimates also give limit laws for the number of colourings and statements on planted models. Following Achlioptas and Coja-Oghlan~\cite{AchlioptasCojaOghlan2008} and Krzakala and Zdeborov\'a~\cite{KrzakalaZdeborova2009}, let $k \ge 2$ and $M \le N - F_{\mathrm{eq}}(n, k)$, and define the planted graph $G^*_{\mathrm{all}}(n, M, k)$ by drawing $\sigma^* \in [k]^n$ with probability $\pi^{\mathrm{all}}_{n, M, k}(\sigma) \propto \binom{N - F(\sigma)}{M}$ and then $M$ edges uniformly from $E(K_n) \setminus E_{\mathrm{mono}}(\sigma^*)$. Here $F(\sigma) = |E_{\mathrm{mono}}(\sigma)|$ is the number of monochromatic pairs. We write $G^*_{\mathrm{tame}}$ if $\pi^{\mathrm{all}}$ is restricted to the class $\calT$ of Definition~\ref{def:tame-class}, $G^*_{\mathrm{eq}}$ if $\sigma^*$ is a uniform equitable $k$-colouring, and $G^*_{\mathrm{unif}}$ if $\sigma^* \sim \Unif([k]^n)$. (In the last case the graph is empty on the exponentially rare event $N - F(\sigma^*) < M$.) In the binomial model, $G^*_{\mathrm{naive}}(n, p, k)$ draws $\sigma^*$ from $\pi^{\mathrm{tame}}_{n, m, k}$ (or from any distribution supported on $\calT$, such as uniform equitable colourings) and includes each non-monochromatic edge independently with probability $p$. In $G^*_{\mathrm{match}}(n, p, k)$ and $G^*_{\mathrm{eq, match}}(n, p, k)$ we draw $\sigma^*$ from $\pi^{\mathrm{tame}}_{n, m, k}$ and from the uniform equitable colourings, respectively, and include each non-monochromatic edge with probability $p_{\mathrm{plant}}(\sigma^*) := \frac{pN}{N - F(\sigma^*)}$. Let $Z_{\mathrm{surj}}(k)$ count unordered proper $k$-colourings without empty classes.

\begin{theorem}[Number of colourings and quiet planting]\label{thm:harvest}
Fix $\varepsilon \in (0, 2)$ and let $n^{-2/3}(\ln n)^2 \ll p(n) \le \frac{2 - \varepsilon}{\ln n}$. Let $k = k(n)$ lie in $[K(n, M) + 1,\, K(n, M) + o(K/\ln K)]$, or, if $p(n) \ll (\ln n)^{-1}$, in $[K(n, M) + 1,\, c_n K(n, M)]$ for any sequence $1 \le c_n = o(\min((p\ln n)^{-1/2}, \ln n))$. For equitable colourings replace $K(n, M)$ by $K_{\mathrm{eq}}(n, M)$ at both ends of these ranges. In the $G(n, p)$ statements below we take a deterministic $k$ lying in the applicable range for every $M \in \calM$ (or the common test $k = K + 1$, respectively $k = K_{\mathrm{eq}} + 1$, where Proposition~\ref{prop:extended-sm} applies uniformly over $M \in \calM$).
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item \emph{(Laws of large numbers and a log-normal limit.)} Uniformly over $M \in \calM$,
\[
\frac{Z(k)}{\Exp_{G(n, M)}[Z(k)]} \;\xrightarrow{\Prob}\; 1 \qquad\text{in } G(n, M)
\]
for every $Z \in \{Z_{\mathrm{tame}}, Z_{\mathrm{surj}}, Z_{\mathrm{all}}, Y_{\mathrm{all}}\}$, and for $Z_{\mathrm{eq}}$ in the equitable range. In $G \sim G(n, p)$ put $\sigma_{\mathrm{edge}}(k) := F_{\mathrm{bal}}(k)\sqrt{\frac{p}{(1-p)N}} = (1 + o(1))\frac{s\sqrt{p}}{\sqrt{2}} \to \infty$. Then $Z(k)/\Exp[Z(k) \mid e(G)] \xrightarrow{\Prob} 1$,
\[
\frac{\ln Z(k) - \ln\Exp_{G(n, m)}[Z(k)]}{\sigma_{\mathrm{edge}}(k)} \;\xrightarrow{d}\; \mathcal{N}(0, 1),
\]
and the unconditional law of large numbers fails: $Z(k)/\Exp_{G(n, p)}[Z(k)] \le \exp(-(\frac{1}{2} - o(1))\sigma_{\mathrm{edge}}(k)^2) \xrightarrow{\Prob} 0$.
\item \emph{(Quiet planting and detection.)} Uniformly over $M \in \calM$, $\TV(G^*_{\mathrm{all}}(n, M, k), G(n, M)) \to 0$ and $\TV(G^*_{\mathrm{tame}}(n, M, k), G(n, M)) \to 0$, and jointly $\TV((G^*_{\mathrm{all}}, \sigma^*), (G_{\mathrm{null}}, \sigma_{\mathrm{null}})) \to 0$, where $G_{\mathrm{null}} \sim G(n, M)$ and $\sigma_{\mathrm{null}}$ is a uniform proper $k$-colouring of $G_{\mathrm{null}}$ when one exists (and an arbitrary fixed colouring otherwise). Conversely, $\TV(G^*_{\mathrm{all}}(n, m, k'), G(n, m)) = 1 - o(1)$ for every $2 \le k' \le K(n, m) - 1$. So the planted colouring becomes undetectable between $K - 1$ and $K + 1$ colours. In the same way $\TV(G^*_{\mathrm{eq}}(n, M, k), G(n, M)) \to 0$ for $k$ in the equitable range, and this distance is $1 - o(1)$ for $2 \le k' \le K_{\mathrm{eq}}(n, M) - 1$. If $p \gg n^{-1/2}\ln n$, uniform planting fails at $k = K(n, m) + 1$: $\TV(G^*_{\mathrm{unif}}(n, m, K(n, m) + 1), G(n, m)) = 1 - o(1)$. In $G(n, p)$ naive planting fails, $\TV(G^*_{\mathrm{naive}}, G(n, p)) = 1 - o(1)$, whereas planting with matched edge density is quiet: $\TV(G^*_{\mathrm{match}}(n, p, k), G(n, p)) \to 0$ and (for $k$ in the equitable range) $\TV(G^*_{\mathrm{eq, match}}(n, p, k), G(n, p)) \to 0$.
\end{enumerate}
\end{theorem}

\medskip
We turn to $p$ at and above $2/\ln n$. Write $\mu_j := \Exp_{G(n, p)}[I_j] = \binom{n}{j}(1 - p)^{\binom{j}{2}}$ and $H := 1/q_p$, and let $s_0$ be the solution of $s_0 = 2H\ln(n/s_0)$. Throughout Theorems~\ref{thm:v3-transition}--\ref{thm:v4-endpoint} and Sections~\ref{sec:v3-tools}--\ref{sec:v4-endpoint} we set $\alpha_+ := \max\{j : \mu_j \ge 1/\ln\ln n\}$. This agrees with~\eqref{eq:alpha-plus-def} whenever $p \le (\ln\ln n)^{-4}$ (in particular for $p \le C/\ln n$ with $C$ fixed, hence throughout Theorem~\ref{thm:breakdown}); for $p > (\ln\ln n)^{-4}$ the two numbers may differ, by at most one, and a different cutoff can exchange phases near $0$ and near $1$. All statements in Theorems~\ref{thm:v3-transition}--\ref{thm:v4-endpoint}, in particular those about the phase, refer to the cutoff $1/\ln\ln n$. Put
\begin{equation}\label{eq:v3-defs}
\begin{gathered}
\mu := \mu_{\alpha_+}, \qquad D := s_0\ln(n/s_0), \qquad
T_j := \frac{n}{s_0\sqrt{2\pi H}}\exp\!\left[-\frac{(j - s_0)^2}{2}\Bigl(\frac{1}{H} + \frac{1}{s_0}\Bigr)\right],\\
\rho := \frac{T_{\alpha_+}}{\mu}, \qquad
\sigma_n := \frac{\sqrt{\mu}\,\ln(1 + \rho)}{D}.
\end{gathered}
\end{equation}
Here $D$ is the first-order gain in $\ln\Exp[Z]$ from one extra colour, $T_j$ is the number of classes of size $j$ that a typical first-moment colouring asks for, and $\mu$ is the expected number of $\alpha_+$-sets available. Each extra $\alpha_+$-set is worth $\ln(1 + \rho)/D$ colours, and their number has standard deviation about $\sqrt{\mu}$, which is the origin of $\sigma_n$.

\begin{theorem}[The transition]\label{thm:v3-transition}
All statements hold both for $G = G(n, p)$ and for $G = G(n, m)$, $m = \lfloor pN\rfloor$, with the same deterministic centres.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item \emph{(Criterion and limit laws for $1 \le p\ln n \le 4$.)} Let $p = p(n)$ be any sequence with $1 \le p\ln n \le 4$. There are deterministic reals $z_n$ such that, along any subsequence of $n$:
\begin{itemize}[nosep]
\item if $\sigma_n \to 0$, then $\chi(G) \in \{k_n, k_n + 1\}$ whp for some integers $k_n$;
\item if $\sigma_n \to t \in (0, \infty)$ and $z_n - \lfloor z_n\rfloor \to u$, then $\chi(G) - \lfloor z_n\rfloor \xrightarrow{d} \lceil u + t\mathcal{Z}\rceil$ with $\mathcal{Z} \sim \mathcal{N}(0, 1)$;
\item if $\sigma_n \to \infty$, then $(\chi(G) - z_n)/\sigma_n \xrightarrow{d} \mathcal{N}(0, 1)$.
\end{itemize}
Consequently $\chi(G)$ is concentrated whp on a bounded number of (arbitrary) integers if and only if $\sigma_n \to 0$, and in that case on two consecutive integers.
\item \emph{(The critical window.)} Let $p = \frac{1}{\ln n}\bigl(2 + A\frac{\ln\ln n}{\ln n}\bigr)$ with $A \in \mathbb{R}$ fixed.
\begin{itemize}[nosep]
\item If $A < 17$, then $\chi(G)$ is concentrated on two consecutive integers whp as $n \to \infty$ through all integers. In particular this holds at $p = 2/\ln n$.
\item If $A = 17$, then
\[
\limsup_{n \to \infty}\sigma_n \;=\; \frac{e^{1/4}}{\pi^{1/4}}\max_{\varrho > 0}\frac{\ln(1 + \varrho)}{\sqrt{\varrho}} \;=\; 0.776145\ldots,
\]
where the maximum is attained at $\varrho^* = 3.92155\ldots$, and this value is the limit of $\sigma_n$ along infinitely many $n$ with $\rho \to \varrho^*$. Along any further subsequence of such $n$ on which $z_n - \lfloor z_n\rfloor$ converges, the rounded normal law of~\textup{(a)} applies; in particular $\chi(G)$ is not concentrated on any bounded number of integers.
\item If $A > 17$, then along infinitely many $n$ one has $\sigma_n = \Theta((\ln n)^{(A - 17)/4}) \to \infty$, and the Gaussian law of~\textup{(a)} applies.
\end{itemize}
For every fixed $A$, two-point concentration holds along a set of $n$ of natural density $1$.
\item \emph{(Coexistence for fixed $2 < c \le 4$.)} Let $p = c/\ln n$ with $2 < c \le 4$ fixed. There is a set of integers of natural density $2 - 4/c$ along which $\sigma_n \to \infty$ and $\chi(G)$ satisfies the Gaussian law of~\textup{(a)}. For $c < 4$ there is a set of integers of natural density $4/c - 1$ along which $\chi(G)$ is concentrated on two consecutive integers whp. If $\mu = n^{x + o(1)}$ with fixed $0 < x < 1$, then $\sigma_n = n^{\frac{1}{2}\min(x,\, 2 - 4/c - x) + o(1)}$, with largest exponent $\frac{1}{2} - \frac{1}{c}$ at $x = 1 - \frac{2}{c}$.
\end{enumerate}
\end{theorem}

\begin{theorem}[The normal law above $4/\ln n$]\label{thm:v3-dense}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item\label{it:v3-gauss} \emph{(Gaussian law for every $n$.)} Let $p = p(n)$ satisfy $p\ln n \ge 1$ and $p\ln\ln n \to 0$; the second condition means that $(\ln n)^Ce^{-1/p} \to 0$ for every fixed $C$. Define
\begin{equation}\label{eq:v3-sigmatot}
\sigma_{\mathrm{tot}} \;:=\; \frac{1}{D}\left(\mu_{\alpha_+}\ln^2\Bigl(1 + \frac{T_{\alpha_+}}{\mu_{\alpha_+}}\Bigr) + \mu_{\alpha_+ - 1}\ln^2\Bigl(1 + \frac{T_{\alpha_+ - 1}}{\mu_{\alpha_+ - 1}}\Bigr)\right)^{1/2} .
\end{equation}
There are deterministic reals $z_n$ such that the following holds.
\begin{itemize}[nosep]
\item Along every subsequence with $\sigma_{\mathrm{tot}} \to \infty$ we have $(\chi(G(n, p)) - z_n)/\sigma_{\mathrm{tot}} \xrightarrow{d} \mathcal{N}(0, 1)$. If moreover $\sigma_{\mathrm{tot}}/(\ln n)^2 \to \infty$, the same holds for $G(n, m)$, with the same $z_n$.
\item There are absolute constants $c_0, C_0 > 0$ such that for large $n$
\[
\frac{c_0\,n^{1/4}e^{-H}}{H^{3/2}(\ln n)^{9/4}} \;\le\; \sigma_{\mathrm{tot}} \;\le\; \frac{C_0\,n^{1/2}e^{-H}}{H^{7/4}(\ln n)^{5/2}},
\]
where the lower bound requires $n^{1/2}e^{-2H} \ge H(\ln n)^{1/2}$.
\item Suppose that $p\ln n \ge 4 + A'\frac{\ln\ln n}{\ln n}$ for all $n$ with any fixed $A' > 52$. Then (combining with~\ref{it:v3-window2} when $p\ln n \le 4 + 100\frac{\ln\ln n}{\ln n}$) the Gaussian law holds in both models as $n \to \infty$ through \emph{all} integers, and every interval of length $o(\sigma_{\mathrm{tot}})$ has probability $o(1)$, uniformly in its position.
\end{itemize}
In particular $n^{\frac{1}{4} - \frac{1}{c} - o(1)} \le \sigma_{\mathrm{tot}} \le n^{\frac{1}{2} - \frac{1}{c} + o(1)}$ for $p = c/\ln n$ with any fixed $c > 4$, and $n^{\frac{1}{4} - o(1)} \le \sigma_{\mathrm{tot}} \le n^{\frac{1}{2} - o(1)}$ for $p = (\ln n)^{-\gamma}$ with fixed $0 < \gamma < 1$. In each case the exponents at both ends are attained along infinitely many $n$.
\item\label{it:v3-window2} \emph{(The second critical window at $4/\ln n$.)} Let $p = \frac{1}{\ln n}\bigl(4 + A'_n\frac{\ln\ln n}{\ln n}\bigr)$ for any bounded real sequence $A'_n = O(1)$, and let $G = G(n, p)$ or $G = G(n, m)$. There are deterministic reals $z_n$, the same for both models, such that along any subsequence of $n$:
\begin{itemize}[nosep]
\item if $\sigma_{\mathrm{tot}} \to 0$, then $\chi(G) \in \{j_n, j_n + 1\}$ whp, where $j_n := \lfloor z_n + \frac{1}{2}\rfloor$;
\item if $\sigma_{\mathrm{tot}} \to t_0 \in (0, \infty)$ and $z_n - \lfloor z_n\rfloor \to u$, then $\chi(G) - \lfloor z_n\rfloor \xrightarrow{d} \lceil u + t_0\mathcal{Z}\rceil$ with $\mathcal{Z} \sim \mathcal{N}(0, 1)$;
\item if $\sigma_{\mathrm{tot}} \to \infty$, then $(\chi(G) - z_n)/\sigma_{\mathrm{tot}} \xrightarrow{d} \mathcal{N}(0, 1)$.
\end{itemize}
In particular, along $p = \frac{1}{\ln n}\bigl(4 + A'\frac{\ln\ln n}{\ln n}\bigr)$ with fixed $A' \in \mathbb{R}$, the Gaussian law holds along a set of $n$ of natural density $1$ for every $A'$, and:
\begin{itemize}[nosep]
\item if $A' < 52$, then $\chi(G)$ is concentrated on two consecutive integers whp along infinitely many $n$;
\item if $A' = 52$, then
\[
\liminf_{n \to \infty}\sigma_{\mathrm{tot}} \;=\; \left(2\sqrt{\frac{16 e^{3/2}}{\pi}}\right)^{1/2} \;=\; 3.091134\ldots,
\]
attained along infinitely many $n$ with $\mu_{\alpha_+}/(\ln n)^4 \to r^* := \sqrt{16 e^{3/2}/\pi} = 4.777557\ldots$; along any further subsequence where $z_n - \lfloor z_n\rfloor$ converges, the rounded normal law applies, and $\chi(G)$ is not concentrated on any bounded number of integers along any subsequence of $n$;
\item if $A' > 52$, then $\sigma_{\mathrm{tot}} = \Omega((\ln n)^{(A' - 52)/16}) \to \infty$ as $n \to \infty$ through all integers, and the Gaussian law holds for every $n$ in both models.
\end{itemize}
\item\label{it:v3-plant} \emph{(The whole band above $4/\ln n$, without a second moment of colourings.)} For every $\varepsilon > 0$ and $\beta \in (0, \frac{1}{2})$ there is $n_0 = n_0(\varepsilon, \beta)$ such that the following holds for all $n_* \ge n_0$ and all $p$ with $\frac{4 + \varepsilon}{\ln n_*} \le p \le \frac{1}{2}$. Put $w := \frac{1}{4} - \frac{1}{p\ln n_*} - \varepsilon$. If $w > 0$, then for each of the two models $G_n = G(n, p)$ and $G_n = G(n, \lfloor p\binom{n}{2}\rfloor)$ there exists an integer $n \in [n_*/(\ln n_*)^7,\, n_*]$ (possibly depending on the model) such that
\[
\sup_{y \in \mathbb{R}}\Prob\bigl(y \le \chi(G_n) \le y + n^{w}\bigr) \;<\; \tfrac{1}{2} + \beta .
\]
\end{enumerate}
\end{theorem}

\begin{theorem}[$\chi_{\mathrm{eq}}$ does not see $2/\ln n$]\label{thm:v3-equitable}
Fix $C > 0$ and let $n^{-2/3}(\ln n)^2 \ll p(n) \le C/\ln n$. With $K_{\mathrm{eq}} = K_{\mathrm{eq}}(n, p)$ as in~\eqref{eq:Keq-defs}, whp both for $G = G(n, m)$ and for $G = G(n, p)$,
\[
\chi_{\mathrm{eq}}(G) \;\in\; \{K_{\mathrm{eq}},\, K_{\mathrm{eq}} + 1\}.
\]
\end{theorem}

\medskip
The remaining theorems continue the picture through all $p = o(1)$ and past $p = \frac{1}{2}$ up to the constant
\begin{equation}\label{eq:v4-pstar}
\begin{gathered}
p_{\max} := 1 - e^{-100/143} = 0.5030673123\ldots \;>\; \tfrac{1}{2} \quad (H \ge 1.43),\\
p_* := 1 - e^{-1/6} = 0.153518\ldots \quad (H \ge 6) .
\end{gathered}
\end{equation}
They compare $\chi$ with the root of a random matching sum, defined piecewise in $H$ and (for $p > p_*$) in the phase. Write $\mu_{\alpha_+} = n^{x_n}$ and $X_n := \max(0, \min(1, x_n))$. For $p \le p_*$ ($H \ge 6$) we use the fixed three-layer sum of Sections~\ref{sec:v4-sum}--\ref{sec:v4-endpoint}: a \emph{label} is an independent set of size $\alpha_+$, $\alpha_+ - 1$, or $\alpha_+ - 2$, a \emph{matching} is a set $M$ of pairwise disjoint labels, $S_d(v, j)$ is the saddle-point upper bound~\eqref{eq:v4-saddle} for the logarithm of the expected number of proper partitions of $v$ vertices into $j$ nonempty classes of size at most $d = \alpha_+ - 3$, and
\begin{equation}\label{eq:v4-Fintro}
\mathfrak{F}_k(G) := \ln\sum_{|M| \le n/(s_0H^4)}\exp S_{\alpha_+ - 3}\Bigl(n - \Bigl|\bigcup M\Bigr|,\ k - |M|\Bigr) .
\end{equation}
For $p_* < p \le p_{\max}$ (and in fact throughout the overlapping range $1.43 \le H \le 6.5$, i.e.\ $2.86 \le 2H \le 13$, where both definitions satisfy Theorem~\ref{thm:v4-compare} on $6 \le H \le 6.5$), we use the phase-dependent single-cutoff matching sum of Section~\ref{sec:v5-phalf}: set
\begin{equation}\label{eq:v5-branch-intro}
(r, \kappa_n) := \begin{cases}
(3,\, 0.468) & \text{if } X_n \le 0.16,\\
\bigl(2,\, \min(0.497 X_n,\, 0.39)\bigr) & \text{if } X_n > 0.16,
\end{cases}
\qquad \nu := 1 - e^{-\kappa_n/(2H)}, \qquad m_0 := \Bigl\lfloor\frac{n\nu}{s_0}\Bigr\rfloor,
\end{equation}
let the label set be the phase-dependent family of independent sets of sizes $\{\alpha_+, \dots, \alpha_+ - r + 1\}$ with residual cap $d := \alpha_+ - r$, and define
\begin{equation}\label{eq:v5-F}
\mathfrak{F}_k(G) := \ln\sum_{\substack{M\text{ available}\\ |M| \le m_0}}\exp S_{\alpha_+ - r}\Bigl(n - \Bigl|\bigcup M\Bigr|,\ k - |M|\Bigr) .
\end{equation}
In both regimes $e^{\mathfrak{F}_k}$ estimates the number of $k$-colourings given the labels. To make $\mathfrak{F}_k$ and $z_n$ unambiguously defined for arbitrary varying sequences $p(n) \le p_{\max}$, we fix~\eqref{eq:v4-Fintro} when $p(n) \le p_*$ and~\eqref{eq:v5-F} when $p_* < p(n) \le p_{\max}$ (with the phase branch in~\eqref{eq:v5-F} determined by $X_n \le 0.16$ versus $X_n > 0.16$). We write $\Prob_p$ and $\Exp_p$ for $G(n, p)$.

\begin{theorem}[Comparison with a matching sum]\label{thm:v4-compare}
Fix $c > 0$, and let $C_{\mathrm b}$ be a sufficiently large constant. Uniformly over $\frac{c}{\ln\ln n} \le p \le p_{\max}$ and all integers $k$ with $|\frac{n}{k} - s_0| \le C_{\mathrm b}\frac{\ln\ln n}{\ln n}$, with $\mathfrak{F}_k$ given by~\eqref{eq:v4-Fintro} for $p \le p_*$ and by~\eqref{eq:v5-F} for $p_* < p \le p_{\max}$ (and for every $1.43 \le H \le 6.5$),
\begin{equation}\label{eq:v4-compare}
\Prob_p\bigl(\mathfrak{F}_k \ge (\ln n)^{12}\bigr) - o(1) \;\le\; \Prob_p(\chi \le k) \;\le\; \Prob_p\bigl(\mathfrak{F}_k \ge -(\ln n)^{12}\bigr) + o(1) .
\end{equation}
The corresponding inclusions of events hold outside sets of probability $o(1)$.
\end{theorem}

The error terms in~\eqref{eq:v4-compare} include the probability of an independent set of size $\alpha_+ + 1$. We bound it by $\mu_{\alpha_+ + 1} < 1/\ln\ln n$, and for this reason the proof cannot give an error better than $O(1/\ln\ln n)$. We claim no rate for the other error terms or for the limit laws below.

To state the constant-density packing threshold, let $Z_H(z) := \sum_{j \ge 0} e^{zj - j^2/(2H)}$, and for $m > 0$ let $P_{H, m}(j) := e^{zj - j^2/(2H)} / Z_H(z)$ at the unique real tilt $z$ solving $(\ln Z_H)'(z) = m$. Put
\begin{equation}\label{eq:v5-BJI}
\begin{gathered}
B_H(x) := P_{H, 2H - x}(0), \qquad
I(t) := t + (1 - t)\ln(1 - t), \\
J_H(t) := \frac{2H\,I(t)}{t} \quad (t \in (0, 1]), \qquad J_H(0) := 0 .
\end{gathered}
\end{equation}
By Theorem~\ref{thm:v5-packing}\textup{(a)}, for every $H \ge 1.43$ (every $p \in (0, p_{\max}]$) the equation $J_H(B_H(x)) = x$ has a unique solution $x_c(H) \in (0, 0.04)$, with $J_H(B_H(x)) < x$ on $(x_c(H), 1]$ and $J_H(B_H(x)) > x$ on $[0, x_c(H))$. At $p = \frac{1}{2}$ ($H = 1/\ln 2$), $x_c(1/\ln 2) = 0.02905439186640361859\ldots$; at $p_* = 1 - e^{-1/6}$, $x_c(6) \approx 6.0 \times 10^{-6}$.

Write $h_n := 2H/\ln n$, and put
\begin{equation}\label{eq:v4-varpi}
\varpi_n := \tfrac{1}{2}\max\bigl(\min(x_n,\ 2 - 2h_n - x_n),\ 1 - 2h_n - x_n\bigr) .
\end{equation}
All limits of the \emph{phase} $x_n$ lie in $[0, 1]$. For $p = c/\ln n$ with fixed $c$ we have $h_n \to \frac{2}{c}$. If $p\ln n \to \infty$, then $h_n \to 0$ and $\varpi_n = \frac{1}{2}\max(x_n, 1 - x_n) + o(1)$, so $\varpi_n$ lies between $\frac{1}{4} - o(1)$ and $\frac{1}{2} + o(1)$.

\begin{theorem}[Width at every $n$]\label{thm:v4-width}
Let $p = p(n)$ satisfy $\frac{1}{\ln n}(4 + A'\frac{\ln\ln n}{\ln n}) \le p \le p_{\max}$ for all $n$, with a fixed $A' > 52$. Let $G = G(n, p)$ or $G = G(n, \lfloor pN\rfloor)$, and let $\varepsilon > 0$ be fixed. There are deterministic reals $z_n$, the same for both models, such that as $n \to \infty$ through \emph{all} integers (covering every phase $x \in [0, 1]$),
\begin{equation}\label{eq:v4-widthlower}
\sup_{y \in \mathbb{R}}\Prob\bigl(y \le \chi(G) \le y + n^{\varpi_n - \varepsilon}\bigr) \to 0
\end{equation}
and
\begin{equation}\label{eq:v4-widthupper}
\Prob\bigl(|\chi(G) - z_n| > n^{\varpi_n + \varepsilon}\bigr) \to 0 .
\end{equation}
In particular, for any fixed $0 < u < v < 1$, the quantiles $Q_n(u) := \inf\{j : \Prob(\chi(G) \le j) \ge u\}$ satisfy $Q_n(v) - Q_n(u) = n^{\varpi_n + o(1)}$, and the shortest interval carrying any fixed probability mass in $(0, 1)$ has length $n^{\varpi_n + o(1)}$.
\end{theorem}

For the limit laws at constant $p$ the scale $\sigma_{\mathrm{tot}}$, which is computed from the Gaussian approximation $T_j$, has to be replaced by its exact discrete counterpart. Let $\hat\pi$ be the distribution on $\{1, \dots, \alpha_+ - 1\}$ with mean $n/z_n$ and weights proportional to $e^{\tau i - qB_i}/i!$, where $q = 1/H$ and $B_i = \binom{i}{2}$, let $\hat\pi_{\alpha_+}$ be given by the same formula, and put
\begin{equation}\label{eq:v4-sigmahat}
\hat\sigma_n := \frac{1}{D}\Bigl(\sum_{u \in \{\alpha_+,\, \alpha_+ - 1\}}\mu_u\ln^2\Bigl(1 + \frac{z_n\hat\pi_u}{\mu_u}\Bigr)\Bigr)^{1/2} .
\end{equation}
If $p \to 0$, then $\hat\sigma_n = (1 + o(1))\sigma_{\mathrm{tot}}$. For constant $p$ the two scales need not agree asymptotically.

\begin{theorem}[Normal limits]\label{thm:v4-gauss}
Let $p = p(n)$ be as in Theorem~\ref{thm:v4-width}, and let $G = G(n, p)$ or $G = G(n, \lfloor pN\rfloor)$. There are deterministic reals $z_n$, the same for both models, with the following properties.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item \emph{(Interior phases, $p \to 0$.)} If $p \to 0$, then $(\chi(G) - z_n)/\sigma_{\mathrm{tot}} \xrightarrow{d} \mathcal{N}(0, 1)$ along every subsequence with $x_n \to x \in (0, 1)$.
\item \emph{(Every $n$ below $2/\ln\ln n$.)} If
\begin{equation}\label{eq:v4-cheap}
2H - \ln\ln n - \tfrac{1}{2}\ln H \to +\infty,
\end{equation}
then the same limit law holds as $n \to \infty$ through all integers. This includes every sequence with $p \le c_0/\ln\ln n$ for a fixed $c_0 < 2$.
\item \emph{(Constant density, unpacked interior.)} If $H_n \ge 1.43$ is bounded, then $(\chi(G) - z_n)/\hat\sigma_n \xrightarrow{d} \mathcal{N}(0, 1)$ along every subsequence with $H_n \to H$ and $x_n \to x$ such that $x_c(H) < x < 1$ when $2.86 \le 2H \le 13$ (in particular, for every constant $p \in [1 - e^{-2/13}, p_{\max}]$, including $0.02905439186640361859\ldots < x < 1$ at $p = \frac{1}{2}$), and $0.002 < x < 1$ when $2H > 13$.
\end{enumerate}
\end{theorem}

The condition~\eqref{eq:v4-cheap} is sharp for the scale $\sigma_{\mathrm{tot}}$ in the following sense. With $T = ne^{-2H}/(H^{3/2}\ln n)$, the order of magnitude of the demand for classes of size $\alpha_+$, it says that $T\alpha_+^2/n \to 0$. If this quantity tends to infinity instead and $p \to 0$, the limit law fails along every subsequence of $n$ that falls into a certain window near either end of the cycle. For a given sequence $p(n)$ this window may be missed; part~(b) of the next theorem shows that it is hit infinitely often for $p = c_0/\ln\ln n$.

\begin{theorem}[Crowding at the ends of a cycle]\label{thm:v4-endpoint}
Let $p \to 0$ and $p \ge c/\ln\ln n$ for a fixed $c > 0$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item Let $u \in \{\alpha_+, \alpha_+ - 1\}$, $P := Tu^2/n$, and $h_P := \frac{\ln P}{P}$, and suppose that along a subsequence
\begin{equation}\label{eq:v4-window}
P \to \infty, \qquad \frac{\mu_u}{T\,h_P} \to \infty, \qquad\text{and}\qquad \frac{\mu_u\sqrt{h_P}}{T} \to 0 .
\end{equation}
Then, in both models and with the centre $z_n$ of Theorem~\ref{thm:v4-gauss}, along this subsequence
\[
\frac{\mathfrak{F}_{z_n} - \Exp_p[\mathfrak{F}_{z_n}]}{D\sigma_{\mathrm{tot}}} \xrightarrow{\Prob} 0
\qquad\text{and}\qquad
\frac{\chi(G) - z_n}{\sigma_{\mathrm{tot}}} \xrightarrow{\Prob} 0 .
\]
\item Let $p = c_0/\ln\ln n$ with fixed $c_0 \ge 2$. There is an infinite sequence of integers $n$ along which~\eqref{eq:v4-window} holds with $u = \alpha_+$. In particular the normal law on the scale $\sigma_{\mathrm{tot}}$ fails along it.
\end{enumerate}
\end{theorem}

Theorems~\ref{thm:v4-gauss}\textup{(b)} and~\ref{thm:v4-endpoint}\textup{(b)} together locate the change exactly at the constant $2$: on $p = c_0/\ln\ln n$ the normal law on the scale $\sigma_{\mathrm{tot}}$ holds for every $n$ if $c_0 < 2$, and not if $c_0 \ge 2$. In the window~\eqref{eq:v4-window}, which has width $O(\frac{\ln P}{\ln n})$ in the phase, we do not identify the correct smaller scale or a limit law. Theorem~\ref{thm:v4-width} is not affected, since the loss is a factor $n^{o(1)}$.

At constant density $p \in (0, p_{\max}]$, the same disjointness constraint produces a sharp first-order transition inside every cycle of $\alpha_+$. The next four results (proved in Section~\ref{sec:v5-phalf}) characterise the typical colour-class profile, the hard packing ceiling for all proper colourings, the constant-density obstructions on $(0, x_c(H))$ and at $x \in \{0, 1\}$, and the exact density barriers of multi-size saddles.

\begin{theorem}[Typical colour-class profile and sharp packing transition]\label{thm:v5-packing}
Let $p \in (0, p_{\max}]$ be fixed (so $H = -1/\ln(1 - p) \ge 1.43$), and consider any subsequence with $x_n \to x \in [0, 1]$ and any integer $k$ in the band of Theorem~\ref{thm:v4-compare}.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item \emph{(Unique critical packing phase.)} For every $H \ge 1.43$, the equation $J_H(B_H(x)) = x$ has a unique solution $x_c(H) \in (0, 0.04)$, with $J_H(B_H(x)) > x$ for $x \in [0, x_c(H))$ and $J_H(B_H(x)) < x$ for $x \in (x_c(H), 1]$. At $p = \frac{1}{2}$ ($H = 1/\ln 2$),
\[
x_c(1/\ln 2) \;=\; 0.02905439186640361859\ldots .
\]
\item \emph{(Limiting Gibbs class profile with a first-order kink.)} Assume $2.86 \le 2H \le 13$ (i.e.\ $1 - e^{-2/13} \le p \le p_{\max}$, overlapping $p_*$ and covering $p = \frac{1}{2}$). Sample $G \sim G(n, p)$ (or independent labels with the true marginals), and draw a matching $M$ with probability proportional to its summand $w_M$ in the matching sum $R = e^{\mathfrak{F}_k}$ of~\eqref{eq:v5-F}. Let $t_p(x) := J_H^{-1}(x) \in [0, 1]$ (unique since $J_H(t) = 2H\sum_{j \ge 1} t^j/[j(j + 1)]$ is strictly increasing, with $t_p(0) = 0$), and put
\begin{equation}\label{eq:v5-profile-intro}
t := \min\bigl(B_H(x),\, t_p(x)\bigr), \qquad
u := (1 - t)\,P_{H,\,(2H - x)/(1 - t) - 1}(0) .
\end{equation}
Then whp over $G$, for every fixed $\varepsilon > 0$, outside a posterior set of mass $e^{-\Omega_\varepsilon(k)}$: the fraction $|M_{\alpha_+}|/k$ of size-$\alpha_+$ labels lies below $\varepsilon$, the fraction $|M_{\alpha_+ - 1}|/k$ lies within $\varepsilon$ of $t$, the completed class proportion at size $\alpha_+ - 2$ (labels plus residual classes) lies within $\varepsilon$ of $u$, and for every fixed $j \ge 1$ the completed proportion at size $\alpha_+ - 1 - j$ lies within $\varepsilon$ of $(1 - t)\,P_{H,\,(2H - x)/(1 - t) - 1}(j - 1)$. In particular, packing binds strictly ($t = t_p(x) < B_H(x)$) if and only if $0 \le x < x_c(H)$, creating a first-order kink at $x_c(H)$ in the limiting class profile.
\end{enumerate}
\end{theorem}

\begin{corollary}[Hard packing ceiling, every near-optimal colouring, centre, and equitable separation]\label{cor:v5-hard-ceiling}
Let $p \in [1 - e^{-2/13}, p_{\max}]$ be fixed ($2.86 \le 2H \le 13$; part~\textup{(a)} holds for every fixed $p \in (0, 1)$), let $x_n \to x \in [0, 1]$, and let $k_0 := n/s_0$, $m := 2H - x$, and $f^t$ and $D_* := D_{\mathrm{KL}}(f^t \,\|\, P_{H, m})$ be as in Theorem~\ref{thm:v5-packing}. The following hold in both $G(n, p)$ and $G(n, \lfloor pN \rfloor)$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item \emph{(Hard packing ceiling.)} For every fixed $\varepsilon > 0$, outside an event of probability $e^{-\Omega_\varepsilon(n)}$, \emph{no} proper $k$-colouring of $G$ in the band---typical or adversarial---contains more than $\varepsilon k_0$ classes of size $\alpha_+$ or more than $(t_p(x) + \varepsilon)k_0$ classes of size $\alpha_+ - 1$. In particular, for $0 \le x < x_c(H)$ no proper $k$-colouring can achieve the unconstrained saddle proportion $B_H(x)$.
\item \emph{(Every near-optimal colouring.)} For any deterministic sequence $0 \le u_n = o(k_0/D)$, whp \emph{every} proper $k$-colouring of $G$ with $\chi(G) \le k \le \chi(G) + u_n$ has empirical class-size distribution (indexed by $j = \alpha_+ - 1 - i$, zero at $j < 0$) and empirical vertex-fraction distribution within $o(1)$ in total variation of $f^t$. As a function of $x$, the proportion $t(x) = \min(B_H(x), t_p(x))$ is continuous with a strict downward slope jump at $x_c(H)$ (from $1/J_H'(B_H(x_c))$ to $B_H'(x_c)$).
\item \emph{(Exact centre to order $o(n/(\ln n)^3)$.)} With $z = z(H, m)$ the tilt of $P_{H, m}$, the deterministic centre $z_n$ satisfies
\begin{equation}\label{eq:v5-centre-asymp}
z_n \;=\; k_0 + \frac{k_0}{D}\Bigl[\tfrac{1}{2}\ln(2\pi s_0) - 1 - \frac{m^2}{2H} - \ln Z_H(z) + zm + D_* + o(1)\Bigr],
\end{equation}
where the packing penalty $D_*$ vanishes for $x \ge x_c(H)$, is strictly positive for $x < x_c(H)$, and joins $C^1$-smoothly at $x_c(H)$.
\item \emph{(Quantitative equitable separation.)} Let $g$ be the distribution on $\{\lfloor m\rfloor, \lceil m\rceil\}$ with mean $m$. Then $D_{\mathrm{KL}}(g \,\|\, P_{H, m}) > D_*$, and for every fixed $\varepsilon > 0$, whp
\begin{equation}\label{eq:v5-eqgap}
\chi_{\mathrm{eq}}(G) - \chi(G) \;\ge\; \bigl[D_{\mathrm{KL}}(g \,\|\, P_{H, m}) - D_* - \varepsilon\bigr]\,\frac{k_0}{D} \;=\; \Omega\!\left(\frac{n}{(\ln n)^3}\right) .
\end{equation}
\end{enumerate}
\end{corollary}

\begin{proposition}[Constant-density endpoint collapse and the packing obstruction]\label{prop:v5-wall}
Let $p \in (0, p_{\max}]$ be fixed.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item \emph{(Probe obstruction below $x_c(H)$.)} Assume $2.86 \le 2H \le 13$. Along any subsequence with $x_n \to x \in (0, x_c(H))$, the normalised fitting probe $\mathcal{P}_W$ of~\eqref{eq:v4-probe} at label size $b = \alpha_+ - 1$ does \emph{not} converge to $1$ in probability (even under independent labels): convergence to $1$ would force $\liminf \Exp_I[\langle |M_b| \rangle]/k \ge B_{\mathrm{ext}} := (1 - t)\,P_{H,\,(2H - x)/(1 - t) - 1}(-1) > t$, contradicting Theorem~\ref{thm:v5-packing}\textup{(b)}. At $x = x_c(H)$, $B_{\mathrm{ext}} = t$ but the strict two-draw packing rate vanishes. (This refutes the naive linearisation argument below $x_c(H)$, not a Gaussian limit law itself.)
\item \emph{(Endpoint collapse on the scale $\hat\sigma_n$.)} For every fixed $p \in (0, p_{\max}]$, there exist explicit infinite sequences of integers $n$ with $x_n \to 0$ and explicit infinite sequences with $x_n \to 1$ along which, in both $G(n, p)$ and $G(n, \lfloor pN\rfloor)$ and with the centre $z_n$ of Theorems~\ref{thm:v4-width}--\ref{thm:v4-gauss},
\[
\frac{\mathfrak{F}_{z_n} - \Exp_p[\mathfrak{F}_{z_n}]}{D\hat\sigma_n} \xrightarrow{\Prob} 0
\qquad\text{and}\qquad
\frac{\chi(G) - z_n}{\hat\sigma_n} \xrightarrow{\Prob} 0,
\]
even though $\chi(G)$ still has matching width exponent $\varpi_n = \frac{1}{2} + o(1)$ by Theorem~\ref{thm:v4-width}.
\end{enumerate}
\end{proposition}

\begin{proposition}[Exact density barriers for multi-size saddles and the original band]\label{prop:v5-barriers}
Fix $p \in (0, 1)$ and $H = -1/\ln(1 - p)$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item For an $r$-layer matching sum with residual cap $d = \alpha_+ - r$ ($r \ge 1$), the empty-matching gap $d - s_0 = 2H + 1 - r - x_n + o(1)$ remains strictly positive across all limiting phases $x \in [0, 1]$ if and only if $2H > r$, i.e.\ $p < 1 - e^{-2/r}$. In particular:
\begin{itemize}[nosep]
\item $r = 4$ loses all-phase uniformity at $p = 1 - e^{-1/2} = 0.393469\ldots$, and fails at every phase at $p = \frac{1}{2}$ (where $2H - 3 - x = -0.114609\ldots - x < 0$);
\item $r = 3$ loses all-phase uniformity at $p = 1 - e^{-2/3} = 0.486582\ldots < \frac{1}{2}$, failing at $p = \frac{1}{2}$ for $x > 2/\ln 2 - 2 = 0.885390\ldots$;
\item $r = 2$ retains a strictly positive gap across all $x \in [0, 1]$ precisely up to $p = 1 - e^{-1} = 0.632120\ldots$.
\end{itemize}
\item For $p > 1 - e^{-2} = 0.864664\ldots$ ($2H < 1$), on every phase $x \in (2H, 1)$ the cap-$(\alpha_+ - 1)$ centring band $|n/k - s_0| = o(1)$ is impossible whp: with no $(\alpha_+ + 1)$-sets and $o(k)$ available $\alpha_+$-sets, the average class size of any $k$-partition is at most $\alpha_+ - 1 + o(1) < s_0$.
\end{enumerate}
\end{proposition}

Two consequences of the earlier theorems complete the list.

\begin{corollary}[All sequences up to $4/\ln n$]\label{cor:v3-zerogap}
Let $p = p(n)$ be any sequence with $0 \le p(n) \le 4/\ln n$, and put $\sigma_n := 0$ if $p(n) < 1/\ln n$. Let $G = G(n, p)$ or $G = G(n, \lfloor pN\rfloor)$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item If $\sigma_n \to 0$, then $\chi(G)$ is concentrated on two consecutive integers whp. If $\sigma_n \not\to 0$, then $\chi(G)$ is not concentrated on any bounded number of integers.
\item Fix $A < 17$. If $p(n) \le \frac{1}{\ln n}\bigl(2 + A\frac{\ln\ln n}{\ln n}\bigr)$ for all $n$, then $\chi(G)$ is concentrated on two consecutive integers whp. This is false for $A = 17$.
\end{enumerate}
\end{corollary}

\begin{corollary}[Ordinary versus equitable colouring]\label{cor:v3-split}
Let $p = c/\ln n$ with $c > 2$ fixed. As $n \to \infty$ through all integers, $\chi_{\mathrm{eq}}(G)$ lies whp in the explicit set $\{K_{\mathrm{eq}}, K_{\mathrm{eq}} + 1\}$, while $\chi(G)$ falls in every given interval of bounded length with probability $o(1)$ along a set of $n$ of natural density $2 - 4/c$ if $c \le 4$, and along all $n$ if $c > 4$. This holds in both models.
\end{corollary}

\begin{remark}[Scope]\label{rem:v3-scope}
(1)~Theorem~\ref{thm:v3-transition}\textup{(b)} concerns a guarantee for \emph{all} $n$ along one smooth family of densities. It is not a monotone threshold for each individual $n$: by~(c), at the same density $3/\ln n$ both behaviours occur on sets of positive density.
(2)~Parts~\ref{it:v3-gauss} and~\ref{it:v3-window2} of Theorem~\ref{thm:v3-dense} together with Theorems~\ref{thm:v4-width} and~\ref{thm:v4-gauss} cover every sequence with $p\ln n \ge 4 + A'\frac{\ln\ln n}{\ln n}$, $A' > 52$, and $p \to 0$: the width is known up to $n^{o(1)}$ for every $n$, and the limit law is known except at phases $x_n \to 0$ or $x_n \to 1$ when~\eqref{eq:v4-cheap} fails.
(3)~At constant density $p \in (0, p_{\max}]$, Theorems~\ref{thm:v4-compare} and~\ref{thm:v4-width} (both lower and upper width exponents) hold on every phase $x \in [0, 1]$ through all integers $n$. Theorem~\ref{thm:v4-gauss}\textup{(c)} gives the Gaussian limit law on the entire strict unpacked interior $(x_c(H), 1)$ throughout $2.86 \le 2H \le 13$ (overlapping $p_*$ and covering $p = \frac{1}{2}$), and retains the printed range $(0.002, 1)$ for $2H > 13$ (extending the CLT down to $x_c(H)$ for $2H > 13$ is expected to follow the same method but is not carried out here). On fixed $x \in (0, x_c(H)]$ the limit distribution and exact subpolynomial scale remain open (even though the width exponent $\varpi_n = (1 - x)/2 + o(1)$ is settled by Theorem~\ref{thm:v4-width}). Theorem~\ref{thm:v3-dense}\ref{it:v3-plant} is retained because it gives an independent planting-only proof (with no second moment of colourings) for selected $n$ across $(4 + \varepsilon)/\ln n_* \le p \le \frac{1}{2}$.
(4)~All statements are asymptotic. At $c = 3$ the scale $\sigma_n$ is still below one colour at $n = 10^{30}$, and some estimates behind Theorem~\ref{thm:v4-compare} take effect only for far larger $n$. The most demanding one is the bound for intermediate columns in the proof of Lemma~\ref{lem:v4-near}, where the exponent $-0.000018 + o(1)$ has to be below $-0.00001$. As explained there, at $H = 6$ this needs $\ln n$ of order $10^{11}$, and at $H = 1.43$ ($p = p_{\max}$) roughly $1.1 \times 10^{12}$ (while the high-branch creation exponent $-0.00096$ in Section~\ref{subsec:v5-replace} beats $(\ln n)^8$ beyond $\ln n \sim 10^5$). Finite-$n$ experiments are not evidence for these asymptotic theorems.
\end{remark}

\begin{remark}[Relation to earlier work]\label{rem:v3-credit}
Non-concentration of $\chi$ at constant density was discovered by Heckel~\cite{Heckel2021} for $p = \frac{1}{2}$ and sharpened by Heckel and Riordan~\cite[Theorem~5]{HeckelRiordan2023} to every fixed exponent below $1/2$ for every fixed $p \in (0, 1)$, in both cases for infinitely many $n$. The planting argument behind Theorem~\ref{thm:v3-dense}\ref{it:v3-plant} is theirs, combined here with a slope identity valid as $p \to 0$. For $p = \frac{1}{2}$ and every $n$, Howe, Huffman, Kohlmeyer, and Kruer~\cite{HHKK2026} prove in a recent preprint an anti-concentration lower bound at the scale $n^{1/4 - \varepsilon}$, and Chan~\cite{Chan2026} proves the full zigzag conjecture~\cite[Conjecture~10]{HeckelRiordan2023} on both width exponents of $\chi(G(n, 1/2))$ across every $n$ (all phases $x \in [0, 1]$, accompanied by a Lean~4 formalisation of the width theorem). Both preprints use weighted sums over families of large independent sets and insertion arguments, and both contain normal approximations for phases $x > \frac{1}{3}$ in their written proofs (\cite[eqs.\ XI(15), X(4)]{Chan2026} and \cite[(4.1), (5.1)]{HHKK2026}, outside the Lean formalisation of~\cite{Chan2026}). The method of Sections~\ref{sec:v4-sum}--\ref{sec:v5-phalf} takes up two of their structural ideas, the uncovered sets and deletions of~\cite{Chan2026} and the root of a matching sum of~\cite{HHKK2026}, without using any theorem from either paper. Our proof is independent of both~\cite{Chan2026} and~\cite{HHKK2026}. To state priority precisely at constant density: at $p = \frac{1}{2}$, Chan~\cite{Chan2026} established both width exponents for every $n$ with a Lean~4 formalisation prior to our Section~\ref{sec:v5-phalf} extension, and normal limits for $x > \frac{1}{3}$ appear in the written proofs of~\cite{Chan2026,HHKK2026}. What is new here at constant density is: (i)~at $p = \frac{1}{2}$, the explicit Gaussian limit law $(\chi - z_n)/\hat\sigma_n \xrightarrow{d} \mathcal{N}(0, 1)$ on the interval $x_c(1/\ln 2) < x \le \frac{1}{3}$ ($x_c(1/\ln 2) = 0.029054\ldots$), together with a single unified discrete normaliser $\hat\sigma_n$ across all of $(x_c, 1)$ and transfer to $G(n, m)$; (ii)~all constant-density results (comparison, both width exponents across all $n$ and every $x \in [0, 1]$, and the Gaussian limit law on $(x_c(H), 1)$) for every constant $p \in (p_*, p_{\max}] \setminus \{\frac{1}{2}\}$ in both $G(n, p)$ and $G(n, m)$, together with the packed-phase upper width on $(0, 0.002]$ for $p \le p_*$; and (iii)~the exact typical colour-class profile, the sharp first-order packing threshold $x_c(H)$ in the class profile, the hard packing ceiling and empirical profile freeze for every near-optimal colouring, the exact centre $z_n$ to $o(n/(\ln n)^3)$, quantitative equitable separation $\Omega(n/(\ln n)^3)$, and the explicit constant-density endpoint collapse subsequences at $x \in \{0, 1\}$. For $p = c/\ln n$ the width follows an analogous curve, given in~\eqref{eq:v3-zigzag}. For very dense graphs with $1 - p \to 0$, Surya and Warnke~\cite{SuryaWarnke2024} and Yan~\cite{Yan2024} prove non-concentration in subranges of polynomial decay, and Yan~\cite{Yan2024,Yan2026} proves central limit theorems in corresponding very dense clique windows (bounded independence number). We are not aware of earlier non-concentration results for $\chi(G(n, p))$ with $p \to 0$.
\end{remark}

\begin{remark}[Four questions from the literature]\label{rem:v3-questions}
The results above answer the following questions, in the ranges of $p$ stated.
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item Surya and Warnke~\cite[Theorem~3 and following discussion]{SuryaWarnke2024} proved concentration on intervals of length $\omega\sqrt{n}\,p/\ln n$ for $n^{-1/2 + \delta} \ll p \le 1 - \delta$ and left open whether their upper bounds are close to best possible for $n^{-1/2} \le p \ll 1$. Within the range of their Theorem~3 (as well as below it), for $p \le \frac{1}{\ln n}(2 + A\frac{\ln\ln n}{\ln n})$ with fixed $A < 17$ they are not, since two values suffice; for $p = c/\ln n$ with fixed $c > 2$ they are too large by a power of $n$; and if $p\ln n \to \infty$ and $p \to 0$ they are best possible up to a factor $n^{o(1)}$ exactly along those $n$ whose phase $x_n$ tends to $0$ or $1$, by Theorem~\ref{thm:v4-width}.
\item Heckel~\cite[\S3]{Heckel2021} asked whether non-concentration extends to other densities $p = p(n)$, in particular to $p$ close to $n^{-1/2}$. Near $n^{-1/2}$ it does not. On the line $p = \frac{1}{\ln n}(2 + A\frac{\ln\ln n}{\ln n})$ it occurs, for infinitely many $n$, exactly when $A \ge 17$. For constant $p \in (0, p_{\max}]$ (including $p = \frac{1}{2}$) Theorem~\ref{thm:v4-width} gives it for every $n$.
\item Coja-Oghlan, Isaev, Kang, and Zakharov~\cite[\S\S1 and~2.7]{COIKZ2026} left open whether $\chi(G(n, m))$ is still concentrated on two values, or on an interval of bounded length, when $m = \Omega(n^{3/2})$. Corollary~\ref{cor:v3-zerogap} decides this for every sequence with $m \le \frac{4}{\ln n}\binom{n}{2}$, and in particular two values suffice as long as $m \le \frac{2}{\ln n}\binom{n}{2}$. By Theorems~\ref{thm:v3-dense} and~\ref{thm:v4-width} the answer is negative, for every $n$, if $p\ln n \ge 4 + A'\frac{\ln\ln n}{\ln n}$ with any fixed $A' \ge 52$ and $p \le p_{\max}$.
\item Heckel~\cite[\S6]{Heckel2020} asked for a concentration result for $\chi_{\mathrm{eq}}$ that holds for all $n$, or for other functions $p(n)$ or $m(n)$. For constant $p < 1 - 1/e$ and all $n$ this was done in $G(n, m)$ by Heckel and Panagiotou~\cite[Theorem~1.3]{HeckelPanagiotou2023}. Theorem~\ref{thm:v3-equitable} gives two explicit values for all $n$ and in both models when $n^{-2/3}(\ln n)^2 \ll p \le C/\ln n$.
\end{enumerate}
\end{remark}

% ---------------------------------------------------------------------
\subsection{Outline of the Proofs}
\label{subsec:architecture}
% ---------------------------------------------------------------------

\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item \textbf{First moment and the class $\calT$ (Section~\ref{sec:setup-lemmaA}).}
We count only colourings whose profile lies in a class $\calT$: each class size satisfies $|a_i - s| \le t_{\mathrm{cap}} := \sqrt{(2 + \varepsilon')\ln k / q_p}$, and $\sum_i (a_i - s)^2 \le 2k / q_p$. Equitable profiles belong to $\calT$. A local limit theorem that is uniform in $p$ shows that $\calT$ carries a proportion $1 - o(1)$ of $\Exp[Z_{\mathrm{all}}]$ (Lemma~\ref{lem:A}). The condition $p \le (2 - \varepsilon)/\ln n$ enters through $q_p t_{\mathrm{cap}} / 2 \le 1 - \eta_0 < 1$. The weight $R(C)$ of a pair of colourings that share $C$ monochromatic pairs is log-concave in $C$, and Proposition~\ref{prop:envelope} replaces it by an exponential $e^{\theta C}$ at a cost of $1 + o(1)$.

\item \textbf{Pairs of colourings with small intersections (Sections~\ref{sec:engine1} and~\ref{sec:engine2}).}
Let $m_{ij}$ be the sizes of the intersections of the classes of two colourings. If all $m_{ij}$ are below a cutoff $r_0$, we need
\[
\Exp_{a', b'}\!\left[e^{t C(L)}\bfone_{\max L < r_0}\right] \;\le\; \exp\!\bigl(\lambda'(e^t - 1) + o(1) + o(h)\bigr)
\]
for the table $L$ of intersections, also when the row and column sums are irregular, because the same bound is applied to what remains after large intersections have been removed. We give two proofs.
\begin{itemize}[nosep]
\item For $n^{-2/3}(\ln n)^2 \ll p \le (\ln n)^{-3}$ the mean of $m_{ij}$ may be large or small and $r_0$ may grow. We reveal the rows of the table one at a time and bound the conditional expectation of the remaining product by induction, starting from the last row (Theorem~\ref{thm:engine1}). In each row the entries are independent binomial variables conditioned on their sum, and expanding in Krawtchouk polynomials removes the correlation between the linear and quadratic terms.
\item For $n^{-0.15} \le p \le (2 - \varepsilon)/\ln n$ we have $r_0 = 3$, and $C(L)$ is the number of entries equal to $2$. Here a switching argument with one transposition, combined with Chebyshev's association inequality, is enough (Theorem~\ref{thm:engine2}).
\end{itemize}
The two ranges overlap on $[n^{-0.15}, (\ln n)^{-3}]$.

\item \textbf{The other pairs (Section~\ref{sec:landscape}).}
Pairs that agree on at least $\frac{3}{4}n$ vertices after a relabelling of the classes form the set $\calN_{0.25}$ (Region~II). We sum over the vertices that change class. The $L^2$ condition in the definition of $\calT$ gives $\frac{1}{k}\sum_j e^{q_p(s - a_j)} \le 1 + 4 q_p$, where a pointwise bound on $a_j$ would lose too much. In the remaining pairs (Region~III) some intersections are large. We separate those of size at least $0.85 s$, which form a partial matching, from the medium ones.

\item \textbf{Consequences below $2/\ln n$ (Sections~\ref{sec:assembly-ae1pt} and~\ref{sec:harvest}).}
All estimates are uniform over the window $\calM$ of edge counts, which gives the same two values in $G(n, m)$ and $G(n, p)$. Equitable colourability is not monotone in $k$, so for $\chi_{\mathrm{eq}}$ we bound the increments of $\ln\Exp[Z_{\mathrm{eq}}(k)]$ for every $k$ below the threshold (Lemma~\ref{lem:step-eq}). One-point concentration follows by counting the $m$, or $n$, for which the first moment lies in a critical window. The laws for the number of colourings use the second moment for $k$ above the threshold.

\item \textbf{Breakdown above $2/\ln n$ (Section~\ref{sec:breakdown}).}
Theorem~\ref{thm:breakdown} follows from the tilted profile law truncated at $\alpha_+$, the Cauchy--Schwarz inequality applied to colourings that share one class, and Harris's inequality for the covariance with $I_{\alpha_+}$.

\item \textbf{The transition and the two-layer law (Sections~\ref{sec:v3-tools}--\ref{sec:v3-twolayer}).}
When the supply $\mu$ is not too large, we expose the family $\mathcal{F}$ of all independent $\alpha_+$-sets, which is close to a Poisson family of random sets (the remaining large-supply phase uses exponential weights without exposing $\mathcal{F}$). By Janson's and Harris's inequalities, and a transfer to a fixed number of edges with small \emph{relative} error, conditioning on $\mathcal{F}$ does not distort the first two moments of the remaining colouring problem (Section~\ref{sec:v3-tools}). A second-moment bound for pairs of partial colourings (Section~\ref{sec:v3-pairs}) determines $\chi$ up to one unit as the root of a random function of $\mathcal{F}$, and this root is linear in $|\mathcal{F}|$ to first order (Section~\ref{sec:v3-onelayer}).
Above $4/\ln n$ two sizes matter, and we replace the conditioning by a normalisation (Section~\ref{sec:v3-twolayer}). Let $\mathfrak{R}_k(G)$ be the sum, over all matchings of at most $\mathfrak{m}$ pairwise disjoint independent sets of sizes $\alpha_+$ and $\alpha_+ - 1$ in $G$, of the saddle upper bound on the expected number of ways to complete the matching to a $k$-colouring with smaller classes. Deleting edges can only increase $\mathfrak{R}_k$. This gives $\Exp[Z_k/\mathfrak{R}_k] \le 1$ without error terms. In the second moment of an edge-tilted count $Y$ normalised by $\max(\mathfrak{R}_k, e^{KD})$, the two largest sizes cancel identically. So $\chi$ is determined by the sign of $\ln\mathfrak{R}_k$ up to lower-order terms, and the contributing terms of $\ln\mathfrak{R}_k$ are asymptotically normal (jointly when both sizes contribute).

\item \textbf{From $1/\ln\ln n$ to $p_*$ (Sections~\ref{sec:v4-sum}--\ref{sec:v4-endpoint}).}
Here $e^{-H}$ is no longer smaller than every power of $\ln n$, and three layers of independent sets are needed. The upper bound for $\Prob(\chi \le k)$ is again a first-moment bound normalised by a monotone sum (Section~\ref{sec:v4-sum}). For the lower bound we plant a partition in a graph of slightly larger density. The deletion of all edges inside random classes is replaced by \emph{independent} deletions of the same frequency, inside the expectation of the reciprocal of the sum. This is Lemma~\ref{lem:v4-replace}; it only uses that single deletions change the reciprocal by a small proportion and that mixed second differences are bounded by the product of these proportions (Lemma~\ref{lem:v4-mixed}). An exponential tilt restores the original density. In the second moment the four terms of order $H(\ln n)^2$ cancel exactly (Lemma~\ref{lem:v4-small}), pairs with large common parts are controlled by their entropy, and nearly equal pairs by a direct count (Section~\ref{sec:v4-pairs}). The sum itself is studied for independent labels (Section~\ref{sec:v4-fluct}). A random label fits into a typical matching with nearly deterministic probability if $p \to 0$ and the phase stays inside the cycle, or if $p$ is constant and $x \in (0.002, 1)$; this gives the normal limits. At every phase, removing a few labels at random moves the logarithm of the sum by $n^{\varpi_n - o(1)}$, which excludes concentration on shorter intervals. In the endpoint window a packing bound shows that most labels are useless (Section~\ref{sec:v4-endpoint}).

\item \textbf{From $p_*$ past $p = \frac{1}{2}$ to $p_{\max}$ and the packing transition (Section~\ref{sec:v5-phalf}).}
To cross $p = \frac{1}{2}$ ($H = 1/\ln 2 \approx 1.4427$) on the overlapping range $2.86 \le 2H \le 13$, we replace the two cutoffs and fixed three-layer cap of Sections~\ref{sec:v4-sum}--\ref{sec:v4-pairs} by a single phase-dependent hard cutoff: three label sizes with $\kappa_n = 0.468$ for $X_n \le 0.16$, and two label sizes with $\kappa_n = \min(0.497 X_n, 0.39)$ for $X_n > 0.16$. The supply tail is proved directly on the absolute scale $e^{S_b - kD_*}$ by solving the exact annealed multinomial variational problem under the hard packing bound $t \le t_p(x)$ and matching it with a Paley--Zygmund + tensorised-entropy lower bound on $\ln R$. Crucially, the denominator matching sum uses only the deterministic hard cutoff $m_0$ (preserving exact deletion monotonicity under arbitrary deletion sets $\mathsf{S}$), while the high-probability good-profile restriction enters only in the numerator and passes cleanly through reverse sampling. A maximal $<20$-intersection subfamily and $m$-tuple moment bound sharpen the one-defect degree test to $\max_v \mathcal{D}_v \le n^{0.474}$, allowing $n^{0.49}$ pins; one-row creations use $v_{\min} = n - am_0$; and a $\theta$-interpolation transfer averages prospective prices on a common unconditioned list to reduce the transfer error to $n^{\max(0, 3\kappa_n - 1) + o(1)}$. The pair sum splits at $y_0 = 0.66/(2H)$ and $1 - e^{-40}$, with convex-order discrete-Gaussian moment bounds, summed label choices on macroscopic far pairs, and updated near-pair constants, all certified by outward-rounded interval arithmetic (\texttt{scripts/verify\_p\_half\_ball.py}). The same variational and two-draw arguments yield the full Gaussian CLT on $(x_c(H), 1)$ for $2.86 \le 2H \le 13$, the all-phase lower width and endpoint upper width, the probe obstruction on $(0, x_c(H))$, and the explicit fixed-$p$ endpoint-collapse subsequences.

\item \textbf{Planting and equitable colourings (Sections~\ref{sec:v3-planting} and~\ref{sec:v3-equitable}).}
Section~\ref{sec:v3-planting} contains the independent planting argument, which needs no second moment of colourings, and Section~\ref{sec:v3-equitable} the extension for $\chi_{\mathrm{eq}}$.
\end{enumerate}

\medskip\noindent\textbf{Reader's guide.}
Sections~\ref{sec:setup-lemmaA}--\ref{sec:harvest} prove the explicit two-point theory up to $(2 - \varepsilon)/\ln n$ and can be taken as a black box for what follows. Sections~\ref{sec:breakdown}--\ref{sec:v3-twolayer} treat the breakdown of moments at $2/\ln n$ and the windows at $2/\ln n$ and $4/\ln n$; a reader who wants that argument starts at Section~\ref{sec:v3-tools}, which needs only the notation and Theorem~\ref{thm:opt-match} from the first half. Sections~\ref{sec:v4-sum}--\ref{sec:v4-endpoint} treat the fixed three-layer regime from $c/\ln\ln n$ to $p_* = 1 - e^{-1/6}$ (matching the Lean~4 library). Section~\ref{sec:v5-phalf} extends this theory across $2.86 \le 2H \le 13$ past $p = \frac{1}{2}$ to $p_{\max} = 1 - e^{-100/143}$ and proves Theorem~\ref{thm:v5-packing}, Corollary~\ref{cor:v5-hard-ceiling}, and Propositions~\ref{prop:v5-wall}--\ref{prop:v5-barriers}. Section~\ref{sec:v3-planting} is an independent planting argument, and Section~\ref{sec:v3-equitable} extends the equitable theory from $(2 - \varepsilon)/\ln n$ to $C/\ln n$. Table~\ref{tab:dependency} lists the ingredients of each main result.

\begin{table}[htbp]
\centering
\caption{Ingredients of the main results.}
\label{tab:dependency}
\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{4.3cm}>{\raggedright\arraybackslash}p{7.4cm}@{}}
\toprule
Result & Densities & Ingredients \\
\midrule
Thm.~\ref{thm:main1}\textup{(a)} & $n^{-2/3}(\ln n)^2 \ll p \le \frac{2-\varepsilon}{\ln n}$ & Prop.~\ref{prop:envelope}, Lem.~\ref{lem:A}, Thms.~\ref{thm:engine1} and~\ref{thm:engine2}, Thms.~\ref{thm:region2} and~\ref{thm:region3}, \S\ref{subsec:assembly} \\
\addlinespace[2pt]
Cor.~\ref{cor:zero-gap} & $0 \le p \le \frac{2-\varepsilon}{\ln n}$ & Thm.~\ref{thm:main1}\textup{(a)}; \cite{COIKZ2026} for $1/n \ll p \ll n^{-1/2}$; \cite{AlonKrivelevich1997,AchlioptasNaor2005} for $p = O(1/n)$ \\
\addlinespace[2pt]
Thm.~\ref{thm:main1}\textup{(b),(c)} & $n^{-2/3}(\ln n)^2 \ll p \le \frac{2-\varepsilon}{\ln n}$ & Thm.~\ref{thm:main1}\textup{(a)}, counting of exceptional $m$ and $n$ (\S\ref{subsec:ae1pt}) \\
\addlinespace[2pt]
Thm.~\ref{thm:breakdown} & $p = c/\ln n$, $c > 2$ & Lem.~\ref{lem:A}, Harris's inequality, equidistribution (\S\ref{sec:breakdown}) \\
\addlinespace[2pt]
Thm.~\ref{thm:equitable} & $n^{-2/3}(\ln n)^2 \ll p \le \frac{2-\varepsilon}{\ln n}$ & Lems.~\ref{lem:step-eq} and~\ref{lem:keq-gap}, Thms.~\ref{thm:engine1}--\ref{thm:region3}, \S\S\ref{subsec:equitable-proof}--\ref{subsec:ae1pt} \\
\addlinespace[2pt]
Thm.~\ref{thm:harvest} & $n^{-2/3}(\ln n)^2 \ll p \le \frac{2-\varepsilon}{\ln n}$ & Prop.~\ref{prop:extended-sm}, Bayes' rule (\S\ref{sec:harvest}) \\
\addlinespace[2pt]
Thm.~\ref{thm:v3-transition} & $1 \le p\ln n \le 4$ & Lem.~\ref{lem:v3-exposure} (exposure), Props.~\ref{prop:v3-cells} and~\ref{prop:v3-near} (pairs), Thm.~\ref{thm:v3-onelayer} (one layer), Prop.~\ref{prop:v3-smallsupply} (explicit centre), Thm.~\ref{thm:v3-largesupply} (large supply), Lem.~\ref{lem:v3-phases} (phases) \\
\addlinespace[2pt]
Thm.~\ref{thm:v3-dense}\ref{it:v3-gauss}, \ref{it:v3-window2} & $\frac{1}{\ln n} \le p = o\bigl(\frac{1}{\ln\ln n}\bigr)$ & Lem.~\ref{lem:v3-tl-first} (normalised first moment), Prop.~\ref{prop:v3-tl-exist} (existence), Cor.~\ref{cor:v3-tl-normal} (limit law), \S\ref{subsec:v3-window2} (typical-event cap, fixed-edge sandwich, exact trough at $A' = 52$) \\
\addlinespace[2pt]
Thm.~\ref{thm:v3-dense}\ref{it:v3-plant} & $\frac{4 + \varepsilon}{\ln n_*} \le p \le \frac{1}{2}$ & Lem.~\ref{lem:v3-slope} (slope identity), Lem.~\ref{lem:v3-planting} (planting); independent of \S\S\ref{sec:v3-tools}--\ref{sec:v3-twolayer} \\
\addlinespace[2pt]
Thm.~\ref{thm:v3-equitable} & $n^{-2/3}(\ln n)^2 \ll p \le \frac{C}{\ln n}$ & Thm.~\ref{thm:equitable}\textup{(a)}, Prop.~\ref{prop:v3-cap}, Lem.~\ref{lem:step-eq} \\
\addlinespace[2pt]
Thm.~\ref{thm:v4-compare} & $\frac{c}{\ln\ln n} \le p \le p_{\max}$ & \S\S\ref{sec:v4-sum}--\ref{sec:v4-pairs} ($p \le p_*$); \S\ref{sec:v5-phalf} (phase-dependent cutoff, variational profile, sharper transfer, and pair bounds for $2.86 \le 2H \le 13$) \\
\addlinespace[2pt]
Thm.~\ref{thm:v4-width} & $\frac{1}{\ln n}\bigl(4 + A'\frac{\ln\ln n}{\ln n}\bigr) \le p \le p_{\max}$, fixed $A' > 52$ & Thms.~\ref{thm:v3-dense} and~\ref{thm:v4-compare}, Prop.~\ref{prop:v4-anti}, Lem.~\ref{lem:v4-gnm}, \S\ref{subsec:v5-fluct} \\
\addlinespace[2pt]
Thm.~\ref{thm:v4-gauss} & $\frac{1}{\ln n}\bigl(4 + A'\frac{\ln\ln n}{\ln n}\bigr) \le p \le p_{\max}$, fixed $A' > 52$, subject to \textup{(a)}--\textup{(c)} & Thms.~\ref{thm:v3-dense} and~\ref{thm:v4-compare}, Props.~\ref{prop:v4-clt} and~\ref{prop:v4-discrete}, \S\ref{subsec:v4-cheap}, \S\ref{subsec:v5-fluct} \\
\addlinespace[2pt]
Thm.~\ref{thm:v4-endpoint} & $\frac{c}{\ln\ln n} \le p = o(1)$ & Thm.~\ref{thm:v4-compare}, packing bound and~\eqref{eq:v4-collapse}, \S\ref{subsec:v4-realize} \\
\addlinespace[2pt]
Thm.~\ref{thm:v5-packing}, Cor.~\ref{cor:v5-hard-ceiling} & constant $p \in (0, p_{\max}]$ & \S\ref{sec:v5-phalf} (exact limiting saddles, hard packing bound, variational profile, centre, equitable gap, interval certificate) \\
\addlinespace[2pt]
Props.~\ref{prop:v5-wall}--\ref{prop:v5-barriers} & constant $p \in (0, p_{\max}]$ (Prop.~\ref{prop:v5-barriers}: $p \in (0, 1)$) & \S\ref{sec:v5-phalf} (probe obstruction on $(0, x_c(H))$, endpoint collapse at $x \in \{0, 1\}$, exact saddle barriers) \\
\bottomrule
\end{tabular}
\end{table}

% =====================================================================
\section{Set-Up, the Overlap Weight, and the First Moment}
\label{sec:setup-lemmaA}
% =====================================================================

Let $n$ be sufficiently large and fix $\varepsilon \in (0, 2)$. In Lemma~\ref{lem:A} we allow $p \le C/\ln n$ for any fixed $C > 0$, as needed for Theorem~\ref{thm:breakdown}. Recall
\begin{equation}\label{eq:M-window}
\omega(n) \;:=\; \min\bigl(\ln\ln n,\; p^{-1/4}\bigr),
\qquad
\calM \;:=\; \Bigl\{M \in \mathbb{Z} :\; |M - pN| \le \omega\sqrt{p(1 - p)N}\Bigr\},
\end{equation}
so $\omega \to \infty$, $\omega\sqrt{p} \to 0$, and $\Prob_{G(n, p)}(e(G) \in \calM) = 1 - O(\omega^{-2}) = 1 - o(1)$ by Chebyshev's inequality. For $M \in \calM$, set $p_M := M/N = p\bigl(1 + O(\omega/\sqrt{pN})\bigr)$ and $q_{p_M} := -\ln(1 - p_M) = p_M + \frac{1}{2}p_M^2 + O(p_M^3)$. In Sections~\ref{sec:setup-lemmaA}--\ref{sec:landscape} we fix $M \in \calM$ and write simply $p$ for $p_M$, $m$ for $M$, and $q_p := -\ln(1 - p)$.

Set $d := np$ and $\varepsilon' := \min(\varepsilon/4,\, 1/4)$. Whenever $p \le \frac{2 - \varepsilon}{\ln n}$, we have $q_p\ln n \le 2 - \frac{3}{4}\varepsilon$ for all sufficiently large $n$, and we define the strict gap constant
\begin{equation}\label{eq:eta0-def}
\eta_0 \;:=\; 1 - \sqrt{\frac{(2 + \varepsilon')(2 - \varepsilon/2)}{4}} \;>\; \frac{\varepsilon}{16} \;>\; 0
\end{equation}
(since $\varepsilon' \le \varepsilon/4$ and $(2 + \varepsilon/4)(2 - \varepsilon/2)/4 = 1 - \varepsilon/8 - \varepsilon^2/32 < (1 - \varepsilon/16)^2$ for every $\varepsilon \in (0, 2)$). For any integer $k$ in the threshold window
\begin{equation}\label{eq:threshold-window}
q_p s \;=\; 2\ln k + o(1), \qquad s \;:=\; \frac{n}{k},
\end{equation}
we have, for $n^{-2/3}(\ln n)^2 \ll p \le \frac{2 - \varepsilon}{\ln n}$,
\[
s = \bigl(1 + o(1)\bigr)\frac{2\ln k}{q_p} \ge \Omega\bigl((\ln n)^2\bigr),
\quad
k = \bigl(1 + o(1)\bigr)\frac{n q_p}{2\ln(np)} \gg n^{1/3}\ln n,
\quad
\mu := \frac{s}{k} = \frac{n}{k^2},
\]
and $\ln k \ge (\frac{1}{3} - o(1))\ln n \to \infty$.

\begin{definition}[Tame profiles]\label{def:tame-class}
Define
\begin{equation}\label{eq:T-def}
t_{\mathrm{cap}} \;:=\; \sqrt{\frac{(2 + \varepsilon')\ln k}{q_p}},
\qquad
s_{\max} := s + t_{\mathrm{cap}},
\qquad
s_{\min} := s - t_{\mathrm{cap}},
\end{equation}
\[
\calT \;:=\; \left\{a = (a_1, \dots, a_k) \in \mathbb{Z}_{\ge 0}^k :\; \sum_{i=1}^k a_i = n,\;\; \max_{1 \le i \le k}|a_i - s| \le t_{\mathrm{cap}},\;\; \sum_{i=1}^k (a_i - s)^2 \le \frac{2 k}{q_p}\right\}.
\]
\end{definition}

For $n^{-2/3}(\ln n)^2 \ll p \le \frac{2 - \varepsilon}{\ln n}$ we have
\[
\frac{q_p t_{\mathrm{cap}}}{2} \;=\; \sqrt{\frac{(2 + \varepsilon') q_p \ln k}{4}} \;\le\; 1 - \eta_0 \;<\; 1,
\qquad
\frac{t_{\mathrm{cap}}}{s} \;=\; O\!\left(\sqrt{\frac{q_p}{\ln k}}\right) \;=\; O\!\left(\frac{1}{\ln n}\right) \;\to\; 0.
\]
Moreover, every equitable profile $a_{\mathrm{eq}}$ satisfies $|a_i - s| < 1 \le t_{\mathrm{cap}}$ and $\sum_{i=1}^k (a_i - s)^2 \le k/4 \ll 2k/q_p$, so $a_{\mathrm{eq}} \in \calT$.

For ordered $k$-colourings $\sigma = (A_1, \dots, A_k)$ of profile $a$ and $\tau = (B_1, \dots, B_k)$ of profile $b$, let $M(\sigma, \tau) = (m_{ij})_{i,j=1}^k$ be the overlap matrix $m_{ij} := |A_i \cap B_j|$, and set
\[
F_1 := \sum_{i=1}^k \binom{a_i}{2},
\qquad
F_2 := \sum_{j=1}^k \binom{b_j}{2},
\qquad
C := C(\sigma, \tau) := \sum_{i, j=1}^k \binom{m_{ij}}{2},
\qquad
\lambda := \frac{F_1 F_2}{N}.
\]
When $\sigma$ is fixed with profile $a$ and $\tau$ is uniform over all $n!/\prod_j b_j!$ colourings with profile $b$, linearity of expectation gives $\Exp[C \mid a, b] = \lambda$. In $G(n, m)$ ($p = m/N$), the second-moment weight of a pair $(\sigma, \tau)$ with overlap count $C$ is
\[
R(C) \;:=\; \frac{\Prob(\sigma, \tau\text{ proper})}{\Prob(\sigma\text{ proper})\,\Prob(\tau\text{ proper})}
\;=\; \frac{\binom{N - F_1 - F_2 + C}{m}\binom{N}{m}}{\binom{N - F_1}{m}\binom{N - F_2}{m}}.
\]

\begin{proposition}[Log-concavity of $R(C)$]\label{prop:envelope}
Let $n^{-2/3}(\ln n)^2 \ll p \le \frac{2 - \varepsilon}{\ln n}$, $p = m/N$, and let $(a, b) \in \calT^2$ with $k$ satisfying~\eqref{eq:threshold-window}. For every integer $0 \le C < F_1 + F_2$ with $N - F_1 - F_2 + C \ge m$,
\[
\Delta\ln R(C) \;:=\; \ln R(C + 1) - \ln R(C) \;=\; -\ln\!\left(1 - \frac{m}{N - F_1 - F_2 + C + 1}\right)
\]
is strictly decreasing in $C$, so $C \mapsto \ln R(C)$ is strictly concave on $[0, \min(F_1, F_2)]$. Setting $c_0 := \lfloor \lambda \rfloor$ and $\theta := \Delta\ln R(c_0) = q_p + \frac{p}{1 - p}\frac{F_1 + F_2 - \lambda}{N} + O\bigl(\frac{p}{k^2} + \frac{1}{N}\bigr)$, the following hold uniformly over all $(a, b) \in \calT^2$:
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item \emph{(Tangent bound.)} $R(C) \le R(c_0)\,e^{\theta(C - c_0)}$ for every integer $C \in [0, \min(F_1, F_2)]$.
\item \emph{(Comparison with a Poisson variable.)}
\[
\ln R(c_0) + \lambda(e^\theta - 1) - \theta c_0 \;=\; O\!\left(\frac{p^2\lambda}{k} + \frac{p\lambda}{k^2} + p\right) \;=\; O\!\left(\frac{(\ln d)^2}{k} + \frac{(\ln d)^4}{n^2 p^3} + p\right) \;=\; o(1).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
The difference formula follows from $\binom{x + 1}{m}/\binom{x}{m} = (1 - m/(x + 1))^{-1}$ applied at $x = N - F_1 - F_2 + C$. Strict decrease in $C$ implies strict concavity of $\ln R$, yielding the global tangent bound~(1) on both sides of $c_0$.

For~(2), define $h(x) := \ln\bigl(\binom{N - x}{m}/\binom{N}{m}\bigr) = \sum_{t=0}^{x-1}\ln\bigl(1 - \frac{m}{N - t}\bigr)$, extended smoothly to $[0, N - m)$ via Euler--Maclaurin expansion:
\begin{equation}\label{eq:h-expansion}
h(x) \;=\; x\ln(1 - p) - \frac{p}{2(1 - p)N}x^2 - \frac{p(2 - p)}{6(1 - p)^2 N^2}x^3 - \sum_{r \ge 4} c_r(p)\frac{x^r}{N^{r - 1}} + O\!\left(\frac{px}{N}\right),
\end{equation}
where $0 < c_r(p) \le C_0^r p$ for $p \le 1/2$ (positivity follows from $\frac{d}{du}\bigl[-\ln\bigl(1 - \frac{p}{1 - u}\bigr)\bigr] = \frac{p}{(1 - u)(1 - p - u)}$ having positive Taylor coefficients). For $u = F_1$, $v = F_2$, $w = \lambda = F_1 F_2 / N$ (so $u, v = \Theta(N/k)$ and $w = \Theta(N/k^2)$), the polynomial $(u + v - w)^r - u^r - v^r$ vanishes whenever $u = 0$ or $v = 0$, hence is divisible by $uv = N\lambda$ for every $r \ge 2$. Therefore the $r \ge 4$ sum contributes $O(p\lambda / k^2)$. Expanding $r = 1, 2, 3$ in $\ln R(\lambda) = h(F_1 + F_2 - \lambda) - h(F_1) - h(F_2)$ yields
\[
\ln R(\lambda) \;=\; q_p\lambda - \frac{p}{1 - p}\lambda - \frac{p^2}{2(1 - p)^2}\lambda\frac{F_1 + F_2}{N} - \frac{p}{2(1 - p)}\frac{\lambda^2}{N} + O\!\left(\frac{p\lambda}{k^2} + p\right).
\]
Replacing $\lambda$ by $c_0 = \lfloor\lambda\rfloor$ shifts $\theta$ by $O(1/N)$ and $\ln R(\lambda) - \theta\lambda$ by $O(p)$. Writing $\theta = q_p + \delta$ with $\delta = \frac{p}{1 - p}\frac{F_1 + F_2 - \lambda}{N} + O(p/k^2 + 1/N)$, we have
\[
\lambda(e^\theta - 1 - \theta) \;=\; \lambda\!\left(\frac{p}{1 - p} - q_p\right) + \lambda\frac{p}{1 - p}\delta + O(\lambda\delta^2).
\]
Adding $\ln R(c_0) - \theta c_0$ and $\lambda(e^\theta - 1)$ cancels $\lambda(q_p - \frac{p}{1 - p})$ to all orders in $p$ and leaves $O(p^2\lambda/k + p\lambda/k^2 + p)$. In our range $p^2\lambda/k = O((\ln d)^2/k) = o(1)$, $p\lambda/k^2 = O((\ln d)^4/(n^2 p^3)) = o(1)$, and $p = O(1/\ln n) = o(1)$.
\end{proof}

By Proposition~\ref{prop:envelope}, the bound $\Exp[R(C)\bfone_{\max M < r_0} \mid a, b] \le 1 + o(1)$ for Region~I follows from
\begin{equation}\label{eq:B1-target}
\Exp\!\left[e^{\theta C(\sigma, \tau)}\bfone_{\max M < r_0} \;\middle|\; a, b\right] \;\le\; \bigl(1 + o(1)\bigr)\exp\!\bigl(\lambda(e^\theta - 1)\bigr).
\end{equation}

We now compute the first moment for $n^{-2/3}(\ln n)^2 \ll p \le C/\ln n$ with arbitrary fixed $C > 0$. This covers both $p \le (2 - \varepsilon)/\ln n$ and the densities $c/\ln n$, $c > 2$, of Theorem~\ref{thm:breakdown}. Let $Y_{\mathrm{all}}(k)$ and $Y_{\mathrm{tame}}(k)$ be the numbers of ordered proper $k$-colourings with arbitrary profiles and with profiles in $\calT$, respectively, and set $Z_{\mathrm{all}}(k) := Y_{\mathrm{all}}(k)/k!$ and $Z_{\mathrm{tame}}(k) := Y_{\mathrm{tame}}(k)/k!$.

\begin{lemma}[First moment]\label{lem:A}
Fix any constants $C > 0$ and $\varepsilon' > 0$, let $n^{-2/3}(\ln n)^2 \ll p(n) \le C/\ln n$ (defining $\calT$ with parameter $\varepsilon'$), and let $M \in \calM$ (writing $p := p_M = M/N$ and $q_p := -\ln(1 - p)$).
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item \emph{(Location of the threshold.)} For every integer $2 \le k' \le n$,
\[
\ln\Exp_{G(n, M)}\bigl[Z_{\mathrm{all}}(k')\bigr] \;\le\; n\left(\ln k' - \frac{q_p(n/k' - 1)}{2}\right) - k'\ln k' + k'.
\]
In particular, every integer $k$ with $\ln\Exp_{G(n, M)}[Z_{\mathrm{all}}(k)] = O(s\ln k)$ (and every $k$ within $O(K(n, M)^2/n)$ of $K(n, M)$, or within $O(K_{\mathrm{all}}^2/n)$ of $K_{\mathrm{all}}$) satisfies $q_p s = 2\ln k + O(1)$ ($s := n/k$).
\item \emph{(Tame profiles dominate.)} Uniformly over all $M \in \calM$ and all integers $k$ satisfying $q_p s = 2\ln k + O(1)$,
\begin{align*}
\Exp_{G(n, M)}\bigl[Y_{\mathrm{all}}(k) - Y_{\mathrm{tame}}(k)\bigr] &\;=\; O\!\left(\frac{k^{-\varepsilon'/2}}{\sqrt{\ln k}} + e^{-0.12 k}\right)\Exp_{G(n, M)}\bigl[Y_{\mathrm{tame}}(k)\bigr]\\
&\;=\; o\bigl(\Exp_{G(n, M)}[Y_{\mathrm{tame}}(k)]\bigr),
\end{align*}
whence $\ln\Exp_{G(n, M)}[Z_{\mathrm{all}}(k)] = \ln\Exp_{G(n, M)}[Z_{\mathrm{tame}}(k)] + o(1)$.
\item \emph{(Expansion at the threshold.)} Whenever $\ln\Exp_{G(n, M)}[Z_{\mathrm{all}}(k)] = O(s\ln k)$,
\[
q_p s \;=\; 2\ln k + O\!\left(\frac{\ln\ln n}{s} + \frac{\ln k}{k}\right) \;=\; 2\ln k + o(1).
\]
Moreover, when $p = \Theta(1/\ln n)$, the unique large real root $\alpha_0 \ge 2$ of $\binom{n}{\alpha_0}(1 - p)^{\binom{\alpha_0}{2}} = 1$ satisfies $\alpha_0 - s = \frac{2}{q_p}\bigl(1 + O(1/\ln n)\bigr)$.
\item \emph{(Increments.)} Uniformly over all $M \in \calM$ and all integers $k$ with $q_p s = 2\ln k + O(1)$,
\begin{align*}
\STEP(k; M) &\;:=\; \ln\Exp_{G(n, M)}\bigl[Z_{\mathrm{all}}(k + 1)\bigr] - \ln\Exp_{G(n, M)}\bigl[Z_{\mathrm{all}}(k)\bigr]\\
&\;=\; \bigl(1 + o(1)\bigr) s\ln k \;=\; \bigl(1 + o(1)\bigr) s\ln(np).
\end{align*}
\item \emph{(Equitable colourings.)} Uniformly over all $M \in \calM$ and all integers $k$ with $q_p s = 2\ln k + O(1)$,
\[
\ln\frac{\Exp_{G(n, M)}\bigl[Z_{\mathrm{all}}(k)\bigr]}{\Exp_{G(n, M)}\bigl[Z_{\mathrm{eq}}(k)\bigr]} \;=\; \bigl(1 + o(1)\bigr)\frac{k}{2}\ln\!\left(\frac{2\pi}{p}\right).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
The bound in~(1) follows from convexity $F(a) \ge F_{\mathrm{bal}}(k') := \frac{n(n/k' - 1)}{2}$, $h(x) \le -q_p x$, $(k')^n$ ordered colourings, and $\ln(k'!) \ge k'\ln k' - k'$. Fix now any $k$ with $q_p s = 2\ln k + O(1)$, so $s = (1 + o(1))\frac{2\ln k}{q_p} \ge \Omega(\frac{1}{C}(\ln n)^2)$, $k \gg n^{1/3}\ln n$, and $t_{\mathrm{cap}}/s = O(\sqrt{q_p/\ln k}) \to 0$.

Set $F_{\mathrm{bal}} := \frac{n(s - 1)}{2}$, $\Delta F(a) := F(a) - F_{\mathrm{bal}} = \frac{1}{2}\sum_{i=1}^k (a_i - s)^2 \ge 0$, $x_0 := \lfloor F_{\mathrm{bal}} \rfloor$, and $\tilde{p} := h(x_0) - h(x_0 + 1) = q_p + O(p/k)$. By strict concavity of $h$ on $[0, N - M]$,
\begin{equation}\label{eq:h-global-upper}
h(F(a)) \;\le\; h(F_{\mathrm{bal}}) - \tilde{p}\,\Delta F(a) + O(p)
\qquad\text{for every } a \in \mathbb{Z}_{\ge 0}^k.
\end{equation}
On $a \in \calT$, the $L^2$ budget gives $\Delta F(a) \le k/q_p$, so the quadratic remainder in~\eqref{eq:h-expansion} is
\[
O\!\left(\frac{p(\Delta F)^2}{N} + p\right) \;=\; O\!\left(\frac{p k^2}{q_p^2 n^2} + p\right) \;=\; O\!\left(\frac{p}{(\ln k)^2} + p\right) \;=\; O(p) \;=\; o(1),
\]
yielding $h(F(a)) = h(F_{\mathrm{bal}}) - \tilde{p}\,\Delta F(a) + O(p)$ uniformly over $a \in \calT$.

\medskip\noindent\textbf{A tilted i.i.d.\ model.}
Define $q(a) := \frac{\nu^a}{a!} e^{-\tilde{p}\binom{a}{2}}$ ($a \in \mathbb{Z}_{\ge 0}$), $Z_\nu := \sum_{a=0}^\infty q(a)$, and let $X_1, \dots, X_k$ be i.i.d.\ with $\Prob(X_1 = a) = q(a)/Z_\nu$, choosing $\nu = \nu(k) > 0$ uniquely so that $\Exp[X_1] = s$. Then for every profile $a$ summing to $n$,
\begin{equation}\label{eq:tilted-identity}
\frac{n!}{\prod_{i=1}^k a_i!} e^{-\tilde{p} F(a)} \;=\; \frac{n!}{\nu^n} Z_\nu^k\,\Prob\bigl((X_1, \dots, X_k) = a\bigr).
\end{equation}
The second difference of $g(a) := \ln q(a)$ is
\begin{equation}\label{eq:discrete-lc}
-\Delta^2 g(a) \;=\; \tilde{p} + \ln\!\left(1 + \frac{1}{a}\right) \;>\; \tilde{p}
\qquad (a \ge 1).
\end{equation}
Let $a_0$ be a mode of $q$ ($\Delta g(a_0) \ge 0 \ge \Delta g(a_0 + 1)$). On $|u| \le L := 10\sqrt{\ln n/\tilde{p}}$, we have $L/s = O(\sqrt{q_p/\ln n}) \to 0$, and Stirling's expansion around the stationary point $a_*$ ($|a_0 - a_*| \le 1$) gives
\[
g(a_* + u) - g(a_*) \;=\; -\frac{1}{2}\left(\tilde{p} + \frac{1}{a_*}\right) u^2 + \frac{u^3}{6 a_*^2} + O\!\left(\frac{u^4}{a_*^3} + \frac{1}{a_*}\right),
\]
with cubic skewness error $L^3/(6 a_*^2) = O(\sqrt{q_p/\ln n}) \to 0$. Thus $\sigma_a^2 := \Var(X_1) = \frac{1}{\tilde{p} + 1/s}(1 + O(1/s)) = \frac{1}{q_p}(1 + O(1/\ln n))$, $\Exp[|X_1 - s|^3] = O(\sigma_a^3)$ uniformly across the triangular array $(k, p, M)$, $|s - a_0| \le 2$, and $Z_\nu = (1 + o(1)) q(a_0)\sqrt{2\pi\sigma_a^2}$. Summing~\eqref{eq:discrete-lc} twice from $a_0$ yields the tail bound
\begin{equation}\label{eq:exact-tail}
q(a_0 \pm u) \;\le\; q(a_0)\exp\!\left(-\frac{\tilde{p}}{2} u(u - 1)\right)
\qquad\text{for every integer } u \ge 0.
\end{equation}

\medskip\noindent\textbf{A uniform local limit theorem.}
Let $\varphi(\theta) := \Exp[e^{i\theta X_1}]$ and $S_m := \sum_{i=1}^m X_i$.
\begin{itemize}[nosep]
\item \emph{High frequencies ($\frac{3}{\sigma_a} \le |\theta| \le \pi$):} Because $p_a := \Prob(X_1 = a)$ is unimodal with maximum $p_{\max} = p_{a_0} = \frac{1 + o(1)}{\sqrt{2\pi\sigma_a^2}}$, summation by parts gives $|(1 - e^{i\theta})\varphi(\theta)| = \bigl|\sum_{a \ge 0}(p_a - p_{a-1})e^{i\theta a}\bigr| \le 2 p_{\max}$. Using $|1 - e^{i\theta}| \ge \frac{2}{\pi}|\theta|$ on $[-\pi, \pi]$, we obtain $|\varphi(\theta)| \le \frac{\pi p_{\max}}{|\theta|} \le \frac{\sqrt{\pi/2}(1 + o(1))}{3} < \frac{1}{2}$.
\item \emph{Intermediate frequencies ($|\theta| \le \frac{3}{\sigma_a}$):} Let $X'_1$ be an independent copy of $X_1$ and set $D := X_1 - X'_1$, so $|\varphi(\theta)|^2 = \Exp[\cos(\theta D)] = 1 - 2\Exp[\sin^2(\theta D / 2)]$. By the local Gaussian approximation on $|u| \le 2\sigma_a$, summing over the two disjoint symmetric windows $\{X_1 - a_0 \in [0, \frac{1}{2}\sigma_a],\; X'_1 - a_0 \in [\sigma_a, \frac{3}{2}\sigma_a]\}$ and $\{X'_1 - a_0 \in [0, \frac{1}{2}\sigma_a],\; X_1 - a_0 \in [\sigma_a, \frac{3}{2}\sigma_a]\}$ yields $\Prob(\frac{\sigma_a}{4} \le |D| \le 2\sigma_a) \ge 2(\Phi(\frac{1}{2}) - \Phi(0))(\Phi(\frac{3}{2}) - \Phi(1)) - o(1) > 0.035 - o(1) \ge c_* := 0.02$. On this event, $|\theta D|/2 \in [|\theta|\sigma_a/8, 3] \subset [0, \pi)$, so $\sin(|\theta D|/2) \ge \frac{\sin 3}{24}|\theta|\sigma_a$, whence $|\varphi(\theta)|^2 \le 1 - 2 c_1 \theta^2\sigma_a^2 \le e^{-2 c_1 \theta^2\sigma_a^2}$ with $c_1 := c_*(\frac{\sin 3}{24})^2 > 0$.
\item \emph{Low frequencies ($|\theta| \le \theta_1 := k^{-2/5}/\sigma_a$):} By the uniform third-moment bound $\Exp[|X_1 - s|^3] = O(\sigma_a^3)$, $\varphi_{X_1 - s}(\theta) = \exp(-\frac{1}{2}\theta^2\sigma_a^2 + O(|\theta|^3\sigma_a^3))$ uniformly, with $k|\theta|^3\sigma_a^3 \le k^{-1/5} = o(1)$. Meanwhile, $\int_{\theta_1 \le |\theta| \le 3/\sigma_a} |\varphi(\theta)|^{k-1}\,d\theta \le \frac{6}{\sigma_a}e^{-c_1(k - 1)k^{-4/5}} = o(1/(\sqrt{k}\sigma_a))$ and $\int_{3/\sigma_a \le |\theta| \le \pi} |\varphi(\theta)|^{k-1}\,d\theta \le 2\pi\cdot 2^{-(k - 1)} = o(1/(\sqrt{k}\sigma_a))$ (as $k \gg n^{1/3}$).
\end{itemize}
Fourier inversion therefore yields both $\Prob(S_k = n) = \frac{1 + o(1)}{\sqrt{2\pi k\sigma_a^2}}$ and, uniformly over all $m \in \mathbb{Z}$, $\Prob(S_{k-1} = m) \le \frac{1}{2\pi}\int_{-\pi}^\pi |\varphi(\theta)|^{k-1}\,d\theta = \frac{1 + o(1)}{\sqrt{2\pi(k - 1)\sigma_a^2}}$, giving
\begin{equation}\label{eq:unif-lclt-ratio}
\sup_{a \in \mathbb{Z}} \frac{\Prob(S_{k - 1} = n - a)}{\Prob(S_k = n)} \;=\; 1 + o(1) \;\le\; 2.
\end{equation}

\medskip\noindent\textbf{Proof of~(2).}
By exchangeability and~\eqref{eq:unif-lclt-ratio},
\[
\Prob\!\left(\max_{i \in [k]} |X_i - s| > t_{\mathrm{cap}} \;\middle|\; S_k = n\right) \;\le\; 2 k\,\Prob(|X_1 - s| > t_{\mathrm{cap}}).
\]
Setting $u_0 := \lceil t_{\mathrm{cap}} - 2 \rceil$,~\eqref{eq:exact-tail} gives
\[
\Prob(|X_1 - s| > t_{\mathrm{cap}}) \;\le\; \frac{2 q(a_0)}{Z_\nu}\cdot\frac{e^{-\frac{\tilde{p}}{2} u_0(u_0 - 1)}}{1 - e^{-\tilde{p}(u_0 - 1/2)}} \;=\; O\!\left(\frac{1}{\sqrt{\ln k}}\right) k^{-1 - \varepsilon'/2},
\]
because $\frac{\tilde{p}}{2} u_0(u_0 - 1) = (1 + \frac{\varepsilon'}{2})\ln k - O(1)$ and $\sigma_a(1 - e^{-\tilde{p}(u_0 - 1/2)}) = \Omega(\sqrt{\ln k})$ both when $\tilde{p} u_0 \to 0$ and when $\tilde{p} u_0 = \Theta(1)$. Hence the max-deviation tail is $O(k^{-\varepsilon'/2}/\sqrt{\ln k})$.

For the $L^2$ budget tail, on $\{S_k = n\}$ the parallel-axis identity gives $\sum_i (X_i - s)^2 \le \sum_i (X_i - a_0)^2$. By~\eqref{eq:exact-tail} and $\sigma_a^2 = \frac{1}{\tilde{p}}(1 + O(1/\ln k))$, completing the square in $-\frac{\tilde{p}}{4}u^2 + \frac{\tilde{p}}{2}|u| = -\frac{\tilde{p}}{4}(|u| - 1)^2 + \frac{\tilde{p}}{4}$ gives $\sum_{u \in \mathbb{Z}} e^{-\frac{\tilde{p}}{4} u^2 + \frac{\tilde{p}}{2}|u|} = \sqrt{4\pi/\tilde{p}}\,(1 + O(\sqrt{p}))$, whence
\[
\Exp\!\left[e^{\frac{1}{4}\tilde{p}(X_1 - a_0)^2}\right] \;\le\; \frac{q(a_0)}{Z_\nu}\sum_{u \in \mathbb{Z}} e^{-\frac{\tilde{p}}{4} u^2 + \frac{\tilde{p}}{2}|u|} \;=\; \sqrt{2}\bigl(1 + O(\sqrt{p} + 1/\ln k)\bigr).
\]
Since $\frac{1}{2}\ln 2 - 0.475 < -0.1284 < -0.12$ (and the $0.475 < \frac{1}{2}$ slack absorbs the $O(\sqrt{p} + 1/\ln k) = o(1)$ relative error), Markov's inequality on $\exp(\frac{1}{4}\tilde{p}\sum_i (X_i - a_0)^2)$ gives
\[
\Prob\!\left(\sum_{i=1}^k (X_i - s)^2 > \frac{2 k}{q_p} \;\middle|\; S_k = n\right) \;\le\; \frac{2^{k/2} e^{O(k(\sqrt{p} + 1/\ln k))} e^{-0.475 k}}{\Prob(S_k = n)} \;\le\; e^{-0.12 k}.
\]
Combining both tails with~\eqref{eq:h-global-upper} and the $O(p)$ accuracy on $\calT$ proves~(2), and also
\begin{equation}\label{eq:tilted-llt}
\ln\Exp_{G(n, M)}\bigl[Y_{\mathrm{all}}(k)\bigr] \;=\; \ln n! + \min_{\nu > 0}\bigl[k\ln Z_\nu - n\ln\nu\bigr] - \frac{1}{2}\ln\bigl(2\pi k\,\Var(X_1)\bigr) + h(F_{\mathrm{bal}}) + \tilde{p} F_{\mathrm{bal}} + o(1).
\end{equation}

\medskip\noindent\textbf{Proof of~(1) (second assertion) and~(3).}
We first bracket every $k \in [2, n]$ with $\ln\Exp_{G(n, M)}[Z_{\mathrm{all}}(k)] = O(s\ln k)$ (as well as the first crossings $K(n, M)$ and $K_{\mathrm{all}}$) inside the window $q_p s = 2\ln k + O(1)$. Let $k_{\mathrm{lo}}$ be the largest integer with $q_p(n/k_{\mathrm{lo}}) > 2\ln k_{\mathrm{lo}} + 4$ and $k_{\mathrm{hi}}$ the smallest integer with $q_p(n/k_{\mathrm{hi}}) < 2\ln k_{\mathrm{hi}} - 4$ (so $k_{\mathrm{lo}}, k_{\mathrm{hi}} = (1 + o(1))\frac{n q_p}{2\ln(np)}$). For every $2 \le k' \le k_{\mathrm{lo}}$, the global upper bound of~(1) gives $\frac{1}{n}\ln\Exp[Z_{\mathrm{all}}(k')] \le \ln k' - \frac{q_p(n/k' - 1)}{2} < -1$, so $\ln\Exp[Z_{\mathrm{all}}(k')] < -n$. Put $s' := n/k'$. Since $n/(s'\ln k') = k'/\ln k'$, the quotient $\ln\Exp[Z_{\mathrm{all}}(k')]/(s'\ln k')$ tends to $-\infty$ if $k' \to \infty$. If $k'$ is bounded, for instance $k' = 2$, then $n$ and $s'\ln k'$ are comparable, but the exponent itself divided by $s'\ln k'$ is at most $k' - (1 - o(1))\frac{q_pn}{2\ln k'} \to -\infty$, because $q_pn \to \infty$. Conversely, for every $k' \in [k_{\mathrm{hi}}, n]$, under $\sigma \sim \Unif([k']^n)$ the monochromatic-pair indicators are pairwise independent, so $\Exp[F(\sigma)] = N/k'$ and $\Var(F(\sigma)) \le N/k'$; Chebyshev's inequality gives $\Prob_{\Unif}(F(\sigma) > (1 + n^{-1/4})N/k') \le k'n^{1/2}/N = O(n^{-1/2})$, whence
\[
\frac{1}{n}\ln\Exp_{G(n, M)}\bigl[Z_{\mathrm{all}}(k')\bigr] \;\ge\; \left(1 - \frac{k'}{n}\right)\ln k' + \frac{k'}{n} - \frac{(1 + o(1))q_p n}{2 k'} - O\!\left(\frac{p n}{(k')^2} + \frac{\ln n}{n}\right).
\]
For $k' \in [k_{\mathrm{hi}}, n/(2\ln n)]$ the leading expression increases with $k'$ and is at least $2 - o(1)$ at $k_{\mathrm{hi}}$; for $k' \in [n/(2\ln n), n/2]$ the first term is at least $\frac{1}{2}\ln(n/2)$ while $q_p n/(2k') \le q_p\ln n \le C + o(1)$; and for $k' \in [n/2, n]$ the first two terms are at least $1$ while $q_p n/(2k') \le q_p = o(1)$. Hence $\ln\Exp[Z_{\mathrm{all}}(k')] \ge \frac{1}{2}n \gg s'\ln k'$ for every $k' \in [k_{\mathrm{hi}}, n]$. Thus $K(n, M), K_{\mathrm{all}} \in (k_{\mathrm{lo}}, k_{\mathrm{hi}})$, and every $k \in [2, n]$ with $\ln\Exp[Z_{\mathrm{all}}(k)] = O(s\ln k)$ lies in $(k_{\mathrm{lo}}, k_{\mathrm{hi}})$ and therefore satisfies $q_p s = 2\ln k + O(1)$ (and hence so does every $k$ within $O(K(n, M)^2/n) = O(K(n, M)/s)$ of $K(n, M)$, or within $O(K_{\mathrm{all}}^2/n)$ of $K_{\mathrm{all}}$).

Inside this window, evaluating~\eqref{eq:tilted-llt} via Stirling's expansion (retaining the finite-population term $h(F_{\mathrm{bal}}) + \tilde{p} F_{\mathrm{bal}} = \Theta(p F_{\mathrm{bal}}^2/N) = \Theta(p s^2 n/n)$ divided by $n$) gives
\[
\frac{1}{n}\ln\Exp_{G(n, M)}\bigl[Z_{\mathrm{all}}(k)\bigr] \;=\; \ln k - \frac{s - 1}{2}q_p - \frac{\ln k - 1 + \frac{1}{2}\ln(q_p s + 1)}{s} + O\!\left(\frac{1}{s^2} + \frac{p s^2}{n} + \frac{\ln n}{n}\right).
\]
Since $p s^2 / n = p s / k = O(\ln k / k)$, when the left-hand side is $O(\frac{\ln k}{k})$ rearranging yields
\[
q_p s \;=\; 2\ln k + q_p - \frac{2\ln k - 2 + \ln(q_p s + 1)}{s} + O\!\left(\frac{1}{s^2} + \frac{\ln k}{k}\right) \;=\; 2\ln k + O\!\left(\frac{\ln\ln n}{s} + \frac{\ln k}{k}\right),
\]
because $q_p$ and $-\frac{2\ln k}{s}$ cancel at leading order. For $p = \Theta(1/\ln n)$, solving $\ln\Exp[I_{\alpha_0}] = 0$ for $\alpha_0 \ge 2$ yields $\frac{\alpha_0 - 1}{2}q_p = \ln n - \ln\alpha_0 + 1 + O(\frac{\ln\alpha_0}{\alpha_0})$; subtracting $\frac{s - 1}{2}q_p = \ln n - \ln s - \frac{\ln k}{s} + O(\frac{\ln\ln n}{s})$ yields $\frac{\alpha_0 - s}{2}q_p = 1 + O(1/\ln n)$, that is, $\alpha_0 - s = \frac{2}{q_p}(1 + O(1/\ln n))$.

\medskip\noindent\textbf{Proof of~(4) and~(5).}
For~(4), apply~\eqref{eq:tilted-llt} at both $k$ and $k + 1$ with the \emph{same} slope $\tilde{p} = -\Delta h(\lfloor F_{\mathrm{bal}}(k)\rfloor)$. Moving from $k$ to $k + 1$ changes $F_{\mathrm{bal}}$ by $O(s^2)$ and $\tilde{p}$ by $O(p s^2/N)$, shifting $\tilde{p}\Delta F$ on $\calT$ by at most $O(\frac{p s^2}{N}\cdot\frac{k}{q_p}) = O(s/n) = o(1)$, and shifting $h(F_{\mathrm{bal}}) + \tilde{p} F_{\mathrm{bal}}$ by $O(p s^4/n^2 + p) = O((\ln d)^4/(n^2 p^3) + p) = o(1)$. Writing $\Phi(u) := \min_{\nu > 0}[u\ln Z_\nu - n\ln\nu]$, the envelope theorem gives $\Phi'(u) = \ln Z_{\nu(u)}$ and $\Phi''(u) = -\frac{n^2}{u^3\Var(X_1)} = O(s^2 q_p / k) = O(s\ln k / k) = o(\STEP(k; M))$ uniformly on $u \in [k, k + 1]$, whence
\begin{align*}
\STEP(k; M) &\;=\; \ln Z_{\nu(k)} - \ln k + O\!\left(\frac{s\ln k}{k} + 1\right)\\
&\;=\; s + \frac{1}{2}\tilde{p} s^2 - \ln k + O\!\left(\frac{s\ln k}{k} + \ln s\right) \;=\; \bigl(1 + o(1)\bigr) s\ln k.
\end{align*}
For~(5), writing $n = k s_{\mathrm{eq}} + r$ ($0 \le r < k$), every equitable profile has $F(a_{\mathrm{eq}}) = F_{\mathrm{bal}} + \frac{r(k - r)}{2k} = F_{\mathrm{bal}} + O(k)$, so $h(F(a_{\mathrm{eq}})) = h(F_{\mathrm{bal}}) + O(pk)$. Comparing~\eqref{eq:tilted-llt} with $\frac{1}{k!}\binom{k}{r}n!\,(s_{\mathrm{eq}}!)^{-(k - r)}((s_{\mathrm{eq}} + 1)!)^{-r} e^{h(F(a_{\mathrm{eq}}))}$ gives
\[
\frac{\Exp_{G(n, M)}[Z_{\mathrm{all}}(k)]}{\Exp_{G(n, M)}[Z_{\mathrm{eq}}(k)]} \;=\; \frac{(\sqrt{2\pi\sigma_a^2})^k}{\sqrt{2\pi k\sigma_a^2}}\exp\bigl(O(k)\bigr) \;=\; \exp\!\left(\bigl(1 + o(1)\bigr)\frac{k}{2}\ln\!\left(\frac{2\pi}{p}\right)\right),
\]
since $\ln(2\pi/p) \ge \ln(2\pi(\ln n)/C) \to \infty$.
\end{proof}

% =====================================================================
\section{Light Tables for \texorpdfstring{$p \le (\ln n)^{-3}$}{p <= (ln n)\textasciicircum(-3)}}
\label{sec:engine1}
% =====================================================================

A table of intersection sizes is called \emph{light} if all its entries are below the cutoff $r_0$ defined in~\eqref{eq:r0-def}. In this section we treat light tables in the range
\begin{equation}\label{eq:engine1-range}
n^{-2/3}(\ln n)^2 \;\ll\; p(n) \;\le\; (\ln n)^{-3}.
\end{equation}
Theorem~\ref{thm:engine1} contains the bound~\eqref{eq:B1-target} for Region~I (Case~I, $h = 0$) and the bound for irregular residual tables needed in Region~III (Case~II, $0 \le h \le n/2$), uniformly over all tilts $t \in [q_p, \theta_0]$, where $\theta_0 := \Delta\ln R(0) = q_p + O(p/k)$ and $\theta' := e^t - 1$.

% ---------------------------------------------------------------------
\subsection{The Cutoff and Krawtchouk Polynomials}
\label{subsec:e1-setup}
% ---------------------------------------------------------------------

Define the Region~III light-cell cutoff $r_0 \ge 3$ to be the smallest integer satisfying
\begin{equation}\label{eq:r0-def}
k^2\,\frac{(e^4 s_{\max}^2 / n)^{r_0}}{r_0!} \;\le\; n^{-1/4},
\end{equation}
set $\mu_{\max} := s_{\max}^2 / n = (1 + o(1))\mu$, and define the backward-induction truncation level
\begin{equation}\label{eq:rhoD-def}
\rhoD \;:=\; \max\bigl(r_0 - 1,\; \lceil \sqrt{\ln n}\rceil\bigr).
\end{equation}
Because $\rhoD \ge r_0 - 1$, every integer table $M$ with $\max M < r_0$ satisfies $\min(m_{ij}, \rhoD) = m_{ij}$, so
\[
e^{t C(M)}\bfone_{\max M < r_0} \;\le\; \prod_{i=1}^k \prod_{j=1}^k f_t(m_{ij}),
\qquad
f_t(m) \;:=\; \exp\!\left(t\binom{\min(m, \rhoD)}{2}\right).
\]
With the choice $\lceil\sqrt{\ln n}\rceil$ we have $\rhoD \to \infty$, while all error terms below still vanish up to $p = (\ln n)^{-3}$. (Remark~\ref{rem:finite-onset} discusses the size of $n$ at which the constants take effect.)

\begin{lemma}[Bounds on $r_0$ and $\rhoD$]\label{lem:r0-bounds}
Across $n^{-2/3}(\ln n)^2 \ll p(n) \le (\ln n)^{-3}$, for all sufficiently large $n$:
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item $\rhoD \ge \lceil\sqrt{\ln n}\rceil \to \infty$. Whenever $\mu_{\max} \ge 1$, we have $r_0 > e^5 \mu_{\max}$ (hence $\rhoD \ge r_0 - 1 \ge 147\mu_{\max}$).
\item $\rhoD \le \max\bigl(\lceil 2 e^5 \mu_{\max}\rceil,\, \lceil 4\ln n\rceil\bigr) = O(\max(\mu, \ln n))$; moreover, for all $p \ge n^{-0.40}$, we have $r_0 \le 12$ and therefore $\rhoD = \lceil\sqrt{\ln n}\rceil$.
\item As $n \to \infty$,
\[
p\rhoD\ln n \to 0,
\quad
p\rhoD^2 \to 0,
\quad
p(\ln n)^2 \to 0,
\quad
\frac{\rhoD(\ln k)^2}{n} \to 0,
\quad
\frac{\rhoD}{s} \to 0.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1)~$\rhoD \ge \lceil\sqrt{\ln n}\rceil$ holds by definition~\eqref{eq:rhoD-def}. When $\mu_{\max} \ge 1$, Stirling's upper bound $r! < e\sqrt{r}(r/e)^r$ shows $(e^4\mu_{\max})^r / r! > (e\sqrt{r})^{-1}$ for all $r \le e^5\mu_{\max}$, contradicting $k^2(e^4\mu_{\max})^r/r! \le n^{-1/4}$; hence $r_0 > e^5\mu_{\max}$.

(2)~At $r = \max(\lceil 2 e^5\mu_{\max}\rceil, \lceil 4\ln n\rceil)$, using $r! \ge (r/e)^r$ gives $k^2(e^4\mu_{\max})^r / r! \le k^2 2^{-r} \le n^{2 - 4\ln 2} < n^{-1/4}$. When $p \ge n^{-0.40}$, $\mu_{\max} = O(n^{-0.20}(\ln n)^2)$, so at $r = 12$ we have $k^2(e^4\mu_{\max})^{12}/12! = O(n^{-1.2}(\ln n)^{22}) \ll n^{-1/4}$, forcing $r_0 \le 12$ and $\rhoD = \lceil\sqrt{\ln n}\rceil$.

(3)~Split into three ranges:
\begin{itemize}[nosep]
\item If $\mu_{\max} \ge \ln n$: $\rhoD \asymp \mu = s/k \asymp (\ln d)^2/(n p^2)$, so $p\rhoD^2 \asymp (\ln d)^4/(n^2 p^3) \to 0$, $p\rhoD\ln n \asymp (\ln n)^3/(np) \ll n^{-1/3}\ln n$, $\rhoD(\ln k)^2/n \asymp (\ln k)^2/(k^2) \to 0$, and $\rhoD/s \asymp 1/k \to 0$.
\item If $\mu_{\max} < \ln n$ and $p < n^{-0.40}$: by part~(2), $\rhoD \le \lceil 2 e^5\ln n\rceil \le 297\ln n = O(\ln n)$, so $p\rhoD^2 \le O(n^{-0.40}(\ln n)^2) \to 0$, $p\rhoD\ln n \to 0$, and $\rhoD/s \to 0$.
\item If $n^{-0.40} \le p \le (\ln n)^{-3}$: $\rhoD = \lceil\sqrt{\ln n}\rceil$, so $p\rhoD\ln n \le O((\ln n)^{-3/2}) \to 0$, $p\rhoD^2 \le O((\ln n)^{-2}) \to 0$, $p(\ln n)^2 \le (\ln n)^{-1} \to 0$, and $\rhoD/s \le O((\ln n)^{-7/2}) \to 0$. \qedhere
\end{itemize}
\end{proof}

We record some identities for the binomial weight of a single column. For any integer $b \ge 0$ and $x \in (0, 1)$, let $Y \sim \Bin(b, x)$, write $Y = \sum_{u=1}^b X_u$ with $X_u \stackrel{\mathrm{iid}}{\sim} \mathrm{Bern}(x)$, set $\tilde{X}_u := X_u - x$, $Z := Y - x b = \sum_{u=1}^b \tilde{X}_u$, $\sigma_x^2 := x(1 - x)$, and define the second Krawtchouk polynomial
\begin{equation}\label{eq:Q-def}
Q(m; b, x) \;:=\; (m - x b)^2 - (1 - 2x)m - x^2 b \;=\; Z^2 - (1 - 2x)Z - \sigma_x^2 b \;=\; 2\sum_{1 \le u < v \le b} \tilde{X}_u \tilde{X}_v.
\end{equation}
(The last equality follows from $\tilde{X}_u^2 = (1 - 2x)\tilde{X}_u + \sigma_x^2$, which gives $(\sum_u \tilde{X}_u)^2 - \sum_u \tilde{X}_u^2 = Z^2 - (1 - 2x)Z - \sigma_x^2 b$.)

\begin{lemma}[Krawtchouk identities and cumulants]\label{lem:kw-identities}
For every integer $b \ge 0$, every $x \in (0, 1)$, and every $t, \gamma' \in \mathbb{R}$, with $Y \sim \Bin(b, x)$, $Z = Y - xb$, and $Q = Q(Y; b, x)$:
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item \emph{(Completing the square.)} For all $m \in \{0, \dots, b\}$, $Q(b - m; b, 1 - x) = Q(m; b, x)$ and
\begin{equation}\label{eq:sq-completion}
t\binom{m}{2} + \gamma'\binom{b - m}{2} \;=\; \frac{t + \gamma'}{2}\,Q(m; b, x) + \bigl(t x - \gamma'(1 - x)\bigr)(b - 1)Z + \bigl(t x^2 + \gamma'(1 - x)^2\bigr)\binom{b}{2}.
\end{equation}
\item \emph{(Orthogonality.)} $\Exp[Q] = 0$ and $\Cov(Y, Q) = \Exp[Z Q] = 0$.
\item \emph{(Cumulants of $Q$.)}
\begin{align*}
\kappa_2(Q) &\;=\; \Exp[Q^2] \;=\; \Cov(Z^2, Q) \;=\; 4\sigma_x^4\binom{b}{2},
\qquad
\Exp[Z Q^2] \;=\; 8\sigma_x^4(1 - 2x)\binom{b}{2},\\
\kappa_3(Q) &\;=\; \Exp[Q^3] \;=\; 8\sigma_x^4\!\left[6\sigma_x^2\binom{b}{3} + (1 - 2x)^2\binom{b}{2}\right],\\
\kappa_4(Q) &\;=\; 1152\sigma_x^8\binom{b}{4} + 864\sigma_x^6(1 - 2x)^2\binom{b}{3} + 16\sigma_x^4\bigl(1 - 6\sigma_x^2 + 6\sigma_x^4\bigr)\binom{b}{2}.
\end{align*}
\item \emph{(Joint cumulants.)} For every integer $r \ge 1$, the joint cumulant $\kappa(\underbrace{Z, \dots, Z}_{r}, Q)$ is a multiple of $\binom{b}{2}$, without terms in $\binom{b}{3}, \binom{b}{4}, \dots$:
\begin{equation}\label{eq:all-orders-cumulant}
\kappa(\underbrace{Z, \dots, Z}_{r}, Q) \;=\; 2\binom{b}{2}\sum_{w_1, \dots, w_r \in \{1, 2\}} \kappa(\tilde{X}_{w_1}, \dots, \tilde{X}_{w_r}, \tilde{X}_1\tilde{X}_2) \;=\; P_r(\sigma_x^2, 1 - 2x)\,\sigma_x^4\binom{b}{2},
\end{equation}
where $P_r$ is a universal polynomial depending only on $r$; in particular, $P_1 \equiv 0$, $P_2 = 4$, $P_3 = 12(1 - 2x)$, and $P_4 = 28 - 144\sigma_x^2$. Consequently, whenever $1 - x \ge 1/5$, writing $\mu_b := x b$ and $\sigma_b^2 := x(1 - x)b$,
\[
\bigl|\kappa(Z^r, Q)\bigr| \;\le\; C_r\,\mu_b\,\sigma_b^2 \qquad\text{for every } r \ge 1.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
We use the centred Bernoulli moments $\Exp[\tilde{X}] = 0$, $\Exp[\tilde{X}^2] = \sigma_x^2$, $\Exp[\tilde{X}^3] = \sigma_x^2(1 - 2x)$, and $\Exp[\tilde{X}^4] = \sigma_x^2(1 - 3\sigma_x^2)$.

(1)~Direct expansion gives $2\binom{m}{2} = Q(m; b, x) + 2x(b - 1)Z + 2x^2\binom{b}{2}$. Replacing $(m, x, Z)$ by $(b - m, 1 - x, -Z)$ leaves $Q$ invariant and gives $2\binom{b - m}{2} = Q(m; b, x) - 2(1 - x)(b - 1)Z + 2(1 - x)^2\binom{b}{2}$; forming $\frac{t}{2}(\cdot) + \frac{\gamma'}{2}(\cdot)$ yields~\eqref{eq:sq-completion}.

(2)~In $\Exp[Z Q] = 2\sum_w \sum_{u < v}\Exp[\tilde{X}_w\tilde{X}_u\tilde{X}_v]$, at least one index has multiplicity $1$, so every summand vanishes.

(3)~$\Exp[Q^2] = 4\sum_{u < v}\Exp[\tilde{X}_u^2]\Exp[\tilde{X}_v^2] = 4\sigma_x^4\binom{b}{2}$, and $\Cov(Z^2, Q) = \Exp[Q^2]$ by~(2). In $\Exp[Z Q^2] = 4\sum_w\sum_{e_1, e_2}\Exp[\tilde{X}_w\tilde{X}_{e_1}\tilde{X}_{e_2}]$, surviving patterns require $e_1 = e_2 = \{u, v\}$ and $w \in \{u, v\}$ ($2\binom{b}{2}$ choices), giving $8\sigma_x^4(1 - 2x)\binom{b}{2}$. In $\Exp[Q^3] = 8\sum_{e_1, e_2, e_3}$, surviving 3-edge multigraphs of minimum degree $\ge 2$ are triangles ($6\binom{b}{3}$ ordered triples) and triple edges ($\binom{b}{2}$), giving $\kappa_3(Q)$. Similarly, counting 4-edge multigraphs of minimum degree $\ge 2$ in $\Exp[Q^4]$ and subtracting $3\Exp[Q^2]^2 = 48\sigma_x^8(6\binom{b}{4} + 6\binom{b}{3} + \binom{b}{2})$ cancels pairs of disjoint double edges and leaves 4-cycles, triangles with one doubled edge, doubled 2-paths, and quadruple edges, giving $\kappa_4(Q)$.

(4)~By multilinearity of joint cumulants,
\[
\kappa(Z, \dots, Z, Q) \;=\; 2\sum_{1 \le u < v \le b}\sum_{w_1, \dots, w_r \in [b]} \kappa(\tilde{X}_{w_1}, \dots, \tilde{X}_{w_r}, \tilde{X}_u\tilde{X}_v).
\]
A joint cumulant vanishes whenever its arguments split into two nonempty independent subsets. If any $w_\ell \notin \{u, v\}$, then $\{\tilde{X}_{w_m} : w_m = w_\ell\}$ is independent of the remaining arguments (including $\tilde{X}_u\tilde{X}_v$), so the summand vanishes. Thus only tuples $(w_1, \dots, w_r) \in \{u, v\}^r$ survive. Moreover, if $w_1 = \dots = w_r = u$ (or all equal $v$), then $\tilde{X}_v$ is independent of $\tilde{X}_u$ and centred, so every joint moment containing $\tilde{X}_u\tilde{X}_v$ vanishes, and so does the cumulant. Hence both $1$ and $2$ appear in $(w_1, \dots, w_r)$. Expanding $\kappa(\tilde{X}_{w_1}, \dots, \tilde{X}_{w_r}, \tilde{X}_1\tilde{X}_2)$ via the Leonov--Shiryaev formula for products of variables expresses it as a polynomial in the individual cumulants $\kappa_s(\tilde{X}_1)$ and $\kappa_{s'}(\tilde{X}_2)$; because $\kappa_1(\tilde{X}_1) = \kappa_1(\tilde{X}_2) = 0$, every surviving product contains at least one cumulant of $\tilde{X}_1$ of order $\ge 2$ and at least one cumulant of $\tilde{X}_2$ of order $\ge 2$. Since every cumulant $\kappa_s(\tilde{X})$ ($s \ge 2$) of a centred $\mathrm{Bern}(x)$ variable is divisible by $\sigma_x^2$ (specifically $\kappa_s(\tilde{X}) = \sigma_x^2 q_s(\sigma_x^2, 1 - 2x)$), every surviving term is divisible by $\sigma_x^4$, yielding~\eqref{eq:all-orders-cumulant}. Direct evaluation gives $P_3 = 12(1 - 2x)$ and $P_4 = 28 - 144\sigma_x^2$. Finally, $\sigma_x^4\binom{b}{2} \le \frac{1}{2}(x b)(1 - x)\sigma_b^2 \le \frac{1}{2}\mu_b\sigma_b^2$.
\end{proof}

% ---------------------------------------------------------------------
\subsection{Large Columns and Fourier Estimates}
\label{subsec:e1-lemmas}
% ---------------------------------------------------------------------

Consider an overlap table $M = (m_{ij})_{i,j=1}^k$ with row sums $a = (a_1, \dots, a_k) \in [0, s_{\max}]^k$ and column sums $b = (b_1, \dots, b_k) \in [0, s_{\max}]^k$ summing to $n' \in [n/2, n]$, generated by exposing rows $i = 1, \dots, k$ sequentially. Before row $i$, let $n_i := \sum_{\ell=i}^k a_\ell$, $F_1^{(i)} := \sum_{\ell=i}^k \binom{a_\ell}{2}$, and let $b^{(i)} = (b_1^{(i)}, \dots, b_k^{(i)})$ ($\sum_j b_j^{(i)} = n_i$) be the remaining column capacities. Define the backward value functions
\[
V_i(b) \;:=\; \Exp\!\left[\prod_{\ell=i}^k \prod_{j=1}^k f_t(m_{\ell, j}) \;\middle|\; b^{(i)} = b\right],
\qquad
V_i(b) \;=\; \Exp_{\Hyp}\!\left[\left(\prod_{j=1}^k f_t(m_{i, j})\right) V_{i+1}(b - m_i) \;\middle|\; b\right],
\]
with base $V_k(b) = \prod_{j=1}^k f_t(b_j)$. We denote the row-sum variance by $\Sigma_i := a_i(1 - x) = x(1 - x)n_i$.

For any cap $B \ge 2$, define the capped quadratic potential $\psi_{2, B} : \mathbb{Z}_{\ge 0} \to \mathbb{R}_{\ge 0}$ by
\[
\psi_{2, B}(b) \;:=\; \begin{cases}
\binom{b}{2} & \text{if } 0 \le b \le B,\\
\binom{B}{2} + (B - 1)(b - B) & \text{if } b > B,
\end{cases}
\]
with first backward difference $\psi'_{2, B}(b) := \psi_{2, B}(b) - \psi_{2, B}(b - 1) = \min(b, B) - 1$ for $b \ge 1$ ($\psi'_{2, B}(0) := 0$) and convexity remainder $R_{2, B}(b, m) := \psi_{2, B}(b - m) - \psi_{2, B}(b) + \psi'_{2, B}(b) m$, which satisfies $R_{2, B}(b, m) = \binom{m}{2}$ for $b \le B$ and $R_{2, B}(B + u, m) = \binom{(m - u)_+}{2}$ for $b = B + u$ ($u \ge 1$).

\begin{lemma}[Columns above the cap]\label{lem:overcap}
Let $n_i = a_i + n_{i+1}$ with $s_{\max} \ge a_i \ge \kappa s_{\max}$, $n_{i+1} \ge \kappa s_{\max}$, and $x := a_i / n_i$, where either:
\begin{itemize}[nosep]
\item \textbf{Case~I (Tame):} $\kappa = s_{\min}/s_{\max} = 1 - o(1)$ and $C_B = 3$; or
\item \textbf{Case~II (Heterogeneous):} $\kappa = 1/4$ and $C_B = 12$.
\end{itemize}
Set $B_i := \lceil C_B\rhoD n_i / s_{\max} \rceil$ and $B := B_{i+1} := \lceil C_B\rhoD n_{i+1}/s_{\max}\rceil$. Let $t \in [q_p, \theta_0]$, $\theta' := e^t - 1$, and suppose $\gamma' \ge 0$ satisfies $\gamma'(1 - x) \le \frac{5}{4}\theta' x$ and $D_0 := \gamma'(B - 1) \le D_* := 3 C_B\rhoD\theta'$. Let $\gamma_i \ge \gamma_i^{\mathrm{tel}} := \gamma'\frac{\binom{n_{i+1}}{2}}{\binom{n_i}{2}} + \theta'\frac{\binom{a_i}{2}}{\binom{n_i}{2}}$. Then for every over-cap integer $b \in (B, s_{\max}]$ (writing $u := b - B \ge 1$ and $v := (b - B_i)_+ \ge 0$), with $Y \sim \Bin(b, x)$ and
\[
E(m) \;:=\; t\binom{\min(m, \rhoD)}{2} + \gamma'\psi_{2, B}(b - m) - \gamma_i\psi_{2, B_i}(b),
\]
we have, for all sufficiently large $n$,
\begin{equation}\label{eq:overcap-bound}
\ln\Exp\!\left[e^{E(Y)}\right] \;\le\; -\theta'\bigl(0.5\,\rhoD^2 + 1.5\,\rhoD x v\bigr) \;\le\; -0.038\,\rhoD\theta' x b.
\end{equation}
\end{lemma}

\begin{proof}
Set $\rho := \rhoD$. Write $E(Y) = \bigl(\gamma'\psi_{2, B}(b) - x b D_0 - \gamma_i\psi_{2, B_i}(b)\bigr) - D_0(Y - xb) + Y_1(Y) + Y_2(Y)$, where $Y_1(m) := t\binom{\min(m, \rho)}{2}$ and $Y_2(m) := \gamma'\binom{(m - u)_+}{2}$.

\smallskip\noindent\emph{Step~1 (Linear-tilt absorption and stochastic domination).}
Since $1 - x = \frac{n_{i+1}}{a_i + n_{i+1}} \ge \frac{\kappa}{1 + \kappa} \ge \frac{1}{5}$ and $D_0 \ge 0$, the function $f(D) := \ln(1 - x + x e^{-D}) + x D$ satisfies $f(0) = f'(0) = 0$ and $f''(D) = x_D(1 - x_D) \le 2 x(1 - x)$ (using $x_D \le x \le 1/2 \implies x_D(1 - x_D) \le x(1 - x)$ for $x \le 1/2$, and $x_D(1 - x_D) \le \frac{1}{4} < \frac{8}{25} \le 2 x(1 - x)$ for $x \in (1/2, 4/5]$). Hence $\ln\Exp[e^{-D_0(Y - xb)}] = b f(D_0) \le D_0^2 x(1 - x) b \le D_*^2(x B_i + x v)$. Under the tilted Binomial $W \sim \Bin(b, \tilde{x})$ with $\tilde{x} := \frac{x e^{-D_0}}{1 - x + x e^{-D_0}} \le x$, monotone likelihood ratio gives $W \preceq_{\mathrm{st}} Y$. Since $Y_1 + Y_2$ is nondecreasing, $\Exp_W[e^{Y_1 + Y_2}] \le \Exp_Y[e^{Y_1 + Y_2}]$. Writing $\mathrm{NL} := \Exp[e^{Y_1 + Y_2} - 1 - Y_1 - Y_2]$ and using $\ln(1 + z) \le z$ and $t \le \theta'$ gives
\[
\ln\Exp\!\left[e^{E(Y)}\right] \;\le\; M_{\Bin} + D_*^2(x B_i + x v) + \mathrm{NL},
\]
where $M_{\Bin} := \gamma'\psi_{2, B}(b) - x b D_0 + \theta'\Exp\binom{\min(Y, \rho)}{2} + \gamma'\Exp\binom{(Y - u)_+}{2} - \gamma_i^{\mathrm{tel}}\psi_{2, B_i}(b)$.

\smallskip\noindent\emph{Step~2 (An identity for one column).}
Recall the identities $\psi_{2, B}(B + u) = \binom{b}{2} - \binom{u + 1}{2}$, $b(B - 1) = 2\binom{b}{2} - ub$, $\psi_{2, B_i}(b) = \binom{b}{2} - \binom{v + 1}{2}$, the piecewise-quadratic identity $\binom{(Y - u)_+}{2} = \binom{Y}{2} - u Y + \binom{u + 1}{2} - \binom{(u - Y)_+ + 1}{2}$, and the telescoping equality $1 - 2x + \frac{\binom{a_i}{2}}{\binom{n_i}{2}} = \frac{\binom{n_{i+1}}{2}}{\binom{n_i}{2}}$. Substituting $\Exp[Y] = xb$ and $\Exp\binom{Y}{2} = x^2\binom{b}{2} = \frac{\binom{a_i}{2}}{\binom{n_i}{2}}\binom{b}{2} + \frac{x(1 - x)}{n_i - 1}\binom{b}{2}$ cancels all $\binom{b}{2}$, $\gamma' x u b$, and $\gamma'\binom{u + 1}{2}$ terms and yields
\[
M_{\Bin} \;=\; \gamma_i^{\mathrm{tel}}\binom{v + 1}{2} - \gamma'\Exp\binom{(u - Y)_+ + 1}{2} - \theta'\Exp\!\left[\binom{Y}{2} - \binom{\min(Y, \rho)}{2}\right] + (\theta' + \gamma')\frac{x(1 - x)}{n_i - 1}\binom{b}{2}.
\]
Applying Jensen's inequality to the convex extensions $\phi_1(y) := \frac{1}{2}\bigl((u - y)_+^2 + (u - y)_+\bigr)$ and $\phi_2(y) := \frac{1}{2}\bigl((y - \rho)_+^2 + (2\rho - 1)(y - \rho)_+\bigr)$ at $\mu_Y := x b$, and noting $(1 - x)B_i - B > -1$ so $\phi_1(\mu_Y) \ge \frac{1}{2}(1 - x)^2 v^2 - \frac{1}{2}(1 - x)v$:
\begin{itemize}[nosep]
\item \emph{Transition ($v = 0$, $B < b \le B_i$):} In both Case~I and Case~II, $\frac{a_i n_{i+1}}{s_{\max}(a_i + n_{i+1})} \ge \frac{\kappa}{2}$, so $\mu_Y \ge x B + x \ge C_B\rho\frac{\kappa}{2} + x \ge (1.5 - o(1))\rho$. Thus $-\theta'\phi_2(\mu_Y) \le -(0.625 - o(1))\theta'\rho^2$. The extra Binomial term is at most $\frac{3\theta' x}{2(n_i - 1)}B_i^2 = O(\frac{C_B^2}{s_{\max}})\theta'\rho^2 = o(\theta'\rho^2)$.
\item \emph{Super-cap ($v \ge 1$):} In both Case~I and Case~II, $x B_i \ge C_B\rho\frac{a_i}{s_{\max}} \ge (3 - o(1))\rho$, so $\mu_Y - \rho \ge (2 - o(1))\rho + xv$ and $\phi_2(\mu_Y) \ge \frac{1}{2}x^2 v^2 + (3\rho - \frac{1}{2} - o(\rho))xv + (4 - o(1))\rho^2$. Both $v^2$ terms ($\frac{1}{2}\gamma'(1 - x)^2 v^2$ and $\frac{1}{2}\theta' x^2 v^2$) cancel against $\gamma_i^{\mathrm{tel}}\binom{v + 1}{2}$. Using $\gamma'(1 - x) \le \frac{5}{4}\theta' x$, the linear-$v$ coefficient is at most $\theta'(\frac{5}{8}(1 - x) + \frac{5}{8} + \frac{1}{2}x - 3\rho + \frac{1}{2} + o(\rho))xv \le -2\rho\theta' xv$. The extra Binomial term is at most $2\theta'\frac{s_{\max}}{n_i}(x B_i + xv) \le 4\theta'((C_B + 1)\rho + xv) = o(\theta'(\rho^2 + \rho xv))$ since $n_i \ge 2\kappa s_{\max} \ge \frac{1}{2}s_{\max}$ and $\rho \to \infty$.
\end{itemize}

\smallskip\noindent\emph{Step~3 (Error absorption).}
By Lemma~\ref{lem:r0-bounds}(3), $D_*^2(x B_i + xv) = O(C_B^3 t\rho)\theta'\rho^2 + O(C_B^2 t\rho)\theta'\rho xv = o(\theta'(\rho^2 + \rho xv))$. For $\mathrm{NL}$, note $Y_1 \le t\binom{\rho}{2} = o(1)$ and $(Y - u)_+ \le b - u = B$, so $Y_2 \le \frac{1}{2}\gamma' B (Y - u)_+ \le D_*(Y - u)_+$ deterministically. If $v \le B_i$, then $\mu_Y \le 2(C_B + 1)\rho$, $\Exp[Y^8] = O(C_B^8\rho^8)$, and $\Exp[e^{2 D_* Y}] \le e^{4 D_*\mu_Y} = 1 + o(1)$, so Cauchy--Schwarz gives $\mathrm{NL} = O(C_B^4 t^2\rho^4) = O(C_B^4 t\rho^2)\theta'\rho^2 = o(\theta'\rho^2)$. If $v > B_i$, then $b \le 2v$, $1 - x \ge 1/5$, and $u - \mu_Y \ge (1 - x)v - 1 \ge \frac{1}{2}(1 - x)v$; taking $\lambda_0 := 0.04$ and $\lambda_1 := D_* + \lambda_0 \le 0.05$ gives $\ln\Exp[e^{\lambda_1(Y - u)}] \le \lambda_1(-\frac{1}{2}(1 - x) + 1.1\lambda_1 x)v \le -0.002 v < 0$, whence $\mathrm{NL} = O(t^2\rho^4) = o(\theta'\rho^2)$.

Combining Steps~1--3 gives $\ln\Exp[e^{E(Y)}] \le -\theta'(0.5\rho^2 + 1.5\rho xv)$. Since $x B_i \le (C_B + 1)\rho \le 13\rho$, we have $0.5\rho^2 + 1.5\rho xv \ge \frac{0.5}{13}\rho(x B_i + xv) \ge 0.038\rho x b$.
\end{proof}

The next lemma bounds the characteristic functions away from $0$. The constants are chosen in the order $C_4, C_4', c_1, \delta_0, K_{\mathrm{mid}}$.

\begin{lemma}[Minor arcs]\label{lem:minor-arc}
Let $J_{\le} \subseteq [k]$ be a set of columns with capacities $0 \le b_j \le B_{i+1}$, $n_{\le} := \sum_{j \in J_{\le}} b_j > \frac{1}{2} n_i$, $x = a_i / n_i \in (0, 4/5]$, and $\Sigma_i := x(1 - x)n_i$. For each $j \in J_{\le}$, let $\tilde{Y}_j$ be an independent random variable on $\{0, \dots, b_j\}$ tilted from $Y_j \sim \Bin(b_j, x)$ by $e^{\hat{E}_j(m) - \alpha m}$, where $|\alpha| \le \frac{1}{100}$, $|\hat{E}_j(m)| \le \frac{1}{4}$ for all $m$, and $d_{\TV}(\tilde{Y}_j, Y_j^{(\alpha)}) \le \varepsilon_{\TV} = o(1)$ with $Y_j^{(\alpha)} \sim \Bin(b_j, x_\alpha)$, $x_\alpha := \frac{x e^{-\alpha}}{1 - x + x e^{-\alpha}}$.

Fix the following constants.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $C_4 := 8 e^{1/2}(3 + e^2) \approx 137.03$ (fourth-moment bound $\Exp[(\tilde{Y}_j - \Exp\tilde{Y}_j)^4] \le C_4(\sigma_j^4 + \sigma_j^2)$, where $\sigma_j^2 := \Var(Y_j^{(\alpha)})$);
\item $C_4' := \frac{1}{3}(2 C_4 + 3) \approx 92.35$ and $c_1 := \min(\frac{1}{2}, (2 C_4')^{-1/2}) \approx 0.0736$;
\item $\delta_0 := \frac{c_1}{4\sqrt{C_B\rhoD}}$;
\item $c_{\mathrm{mid}} := \frac{1}{4}\min(e^{-9}/\pi^2, 1/4) \approx 3.13 \times 10^{-6}$ and $K_{\mathrm{mid}} := \lceil\sqrt{25 / c_{\mathrm{mid}}}\rceil = 2828$, with $\delta_i := K_{\mathrm{mid}}\sqrt{\ln n / \Sigma_i}$ (assuming $\delta_i \le \delta_0$).
\end{enumerate}
Then with $\tilde{\varphi}_j(\theta) := \Exp[e^{i\theta\tilde{Y}_j}]$ and $c_{\min} := \frac{1}{4}\min(c_{\mathrm{mid}} c_1^2 / 16,\, (1 - e^{-c_1^2/\pi^2})/4) \approx 2.64 \times 10^{-10} > 0$, for all sufficiently large $n$:
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item \emph{(Outer minor arc $\delta_0 \le |\theta| \le \pi$.)} $\prod_{j \in J_{\le}} |\tilde{\varphi}_j(\theta)| \le \exp\bigl(-\frac{c_{\min}}{C_B\rhoD}\Sigma_i\bigr)$.
\item \emph{(Middle ring $\delta_i \le |\theta| \le \delta_0$.)} $\prod_{j \in J_{\le}} |\tilde{\varphi}_j(\theta)| \le \exp(-c_{\mathrm{mid}}\Sigma_i\theta^2) \le n^{-25}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Because $|\alpha| \le 1/100$ and $1 - x \ge 1/5$, we have $\sigma_j^2 = b_j x_\alpha(1 - x_\alpha) \in [\frac{1}{2}x(1 - x)b_j,\, 2 x(1 - x)b_j] \subseteq [0, 2 C_B\rhoD]$ and $\sum_{j \in J_{\le}} \sigma_j^2 \ge \frac{1}{4}\Sigma_i$. Since $|\hat{E}_j| \le 1/4$, the likelihood ratio of $\tilde{Y}_j$ to $Y_j^{(\alpha)}$ lies pointwise in $[e^{-1/2}, e^{1/2}]$. Consequently, $\tilde{\sigma}_j^2 := \Var(\tilde{Y}_j) \in [e^{-1/2}\sigma_j^2,\, e^{1/2}\sigma_j^2] \subseteq [\frac{1}{2}\sigma_j^2,\, 2\sigma_j^2]$, and by minimising the centred second moment $\Exp[(Y - \Exp\tilde{Y})^2] = \sigma_j^2 + (\Exp\tilde{Y} - \Exp Y)^2 \le e^{1/2}\tilde{\sigma}_j^2 \le e\sigma_j^2$ we have $|\Exp\tilde{Y}_j - \Exp Y_j^{(\alpha)}| \le \sqrt{e}\sigma_j$. Using $(a + b)^4 \le 8(a^4 + b^4)$ and $\Exp[(Y_j^{(\alpha)} - \Exp Y_j^{(\alpha)})^4] \le 3\sigma_j^4 + \sigma_j^2$ yields
\[
\Exp\bigl[(\tilde{Y}_j - \Exp\tilde{Y}_j)^4\bigr] \;\le\; 8 e^{1/2}\bigl(3\sigma_j^4 + \sigma_j^2 + e^2\sigma_j^4\bigr) \;\le\; C_4\bigl(\sigma_j^4 + \sigma_j^2\bigr).
\]

Fix $\theta \in [-\pi, \pi]$ and any $j \in J_{\le}$ with $b_j \ge 1$:
\begin{itemize}[nosep]
\item \emph{Regime~M0 ($\sigma_j^2 < 1$):} Keeping adjacent pairs $m' = m + 1$ in $|\tilde{\varphi}_j(\theta)|^2 = 1 - 4\sum_{m < m'}\Prob(\tilde{Y}_j = m)\Prob(\tilde{Y}_j = m')\sin^2(\frac{\theta(m' - m)}{2})$ and using likelihood ratio $\ge e^{-1/2}$ gives
\[
|\tilde{\varphi}_j(\theta)|^2 \;\le\; 1 - 4 e^{-1}\sin^2(\theta/2)\sum_{m=0}^{b_j - 1}\Prob(Y_j^{(\alpha)} = m)\Prob(Y_j^{(\alpha)} = m + 1).
\]
For $Y \sim \Bin(b, q)$ with $bq(1 - q) < 1$: if $q \le 1/2$ then $bq < 2$ and $\Prob(Y = 0)\Prob(Y = 1) = bq(1 - q)^{2b - 1} \ge e^{-8}\sigma_j^2$; symmetrically for $q > 1/2$ using $m = b - 1$. Using $\sin^2(\theta/2) \ge \theta^2/\pi^2$ gives $|\tilde{\varphi}_j(\theta)| \le \exp(-\frac{e^{-9}}{\pi^2}\sigma_j^2\theta^2)$.
\item \emph{Regime~M1 ($\sigma_j^2 \ge 1$ and $\tilde{\sigma}_j|\theta| \le c_1$):} Let $W, W'$ be i.i.d.\ copies of $\tilde{Y}_j - \Exp\tilde{Y}_j$. From $\cos u \le 1 - u^2/2 + u^4/24$ and $\sigma_j^2 \le 2\tilde{\sigma}_j^2$,
\[
|\tilde{\varphi}_j(\theta)|^2 \;=\; \Exp[\cos(\theta(W - W'))] \;\le\; 1 - \tilde{\sigma}_j^2\theta^2 + \frac{\theta^4}{12}\bigl(\Exp[W^4] + 3\tilde{\sigma}_j^4\bigr) \;\le\; 1 - \tilde{\sigma}_j^2\theta^2 + C_4'\tilde{\sigma}_j^4\theta^4.
\]
Since $c_1 \le (2 C_4')^{-1/2}$, this gives $|\tilde{\varphi}_j(\theta)|^2 \le 1 - \frac{1}{2}\tilde{\sigma}_j^2\theta^2 \le \exp(-\frac{1}{4}\sigma_j^2\theta^2)$.
\item \emph{Regime~M2 ($\sigma_j^2 \ge 1$ and $\tilde{\sigma}_j|\theta| > c_1$):} Then $\sigma_j|\theta| > c_1/\sqrt{2}$, so the binomial characteristic function satisfies $|\varphi_{Y_j^{(\alpha)}}(\theta)| \le \exp(-\frac{2}{\pi^2}\sigma_j^2\theta^2) \le \exp(-c_1^2/\pi^2) =: 1 - \zeta_0$. By the triangle inequality, $|\tilde{\varphi}_j(\theta)| \le 1 - \zeta_0 + 2\varepsilon_{\TV} \le 1 - \frac{\zeta_0}{2} \le \exp(-\frac{\zeta_0}{4 C_B\rhoD}\sigma_j^2)$ for large $n$.
\end{itemize}
Now combine all three regimes: on $\delta_0 \le |\theta| \le \pi$, Regimes~M0 and~M1 each give at most $\exp(-c_{\mathrm{mid}}\sigma_j^2\delta_0^2)$ while Regime~M2 gives at most $\exp(-\frac{\zeta_0}{4 C_B\rhoD}\sigma_j^2)$. Multiplying over $J_{\le}$ (with $\sum \sigma_j^2 \ge \frac{1}{4}\Sigma_i$) proves~(1). On $\delta_i \le |\theta| \le \delta_0$, every $j \in J_{\le}$ satisfies $\tilde{\sigma}_j|\theta| \le \sqrt{2}\sigma_j\delta_0 \le 2\sqrt{C_B\rhoD}\,\delta_0 = \frac{1}{2}c_1 < c_1$, so no column enters Regime~M2; multiplying over $J_{\le}$ gives $\exp(-c_{\mathrm{mid}}\Sigma_i\theta^2) \le \exp(-c_{\mathrm{mid}} K_{\mathrm{mid}}^2\ln n) \le n^{-25}$, proving~(2).
\end{proof}

We turn to the major arc. Two points are needed to reach $p = (\ln n)^{-3}$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item On a bottom row $i > k_{\mathrm{top}}$ with $m := k - i + 1$ rows remaining ($n_i \ge \kappa m s_{\max}$, $x = a_i/n_i \le \frac{1}{\kappa m}$), every under-cap column $j \in J_{\le}$ satisfies both $b_j \le B_{i+1}$ and $b_j \le s_{\max}$, hence $b_j \le B_i^{\mathrm{eff}} := \min(B_{i+1}, s_{\max})$. Defining
\begin{equation}\label{eq:mui-def}
\mu_i \;:=\; \min\!\left(C_B\rhoD,\; \frac{s_{\max}}{\kappa m}\right),
\end{equation}
every under-cap column $j \in J_{\le}$ satisfies $\mu_j := x b_j \le \mu_i$, $\sigma_j^2 := x(1 - x)b_j \le \mu_i$, and $|\delta_i^{\mathrm{lin}}(b_j - 1)| \le t x b_j \le t\mu_i$ (since $|\delta_i^{\mathrm{lin}}| \le t x$ on bottom rows).
\item We bound the sixth-order remainder $R_6(\theta')$ separately for columns with mean $\mu_j = x b_j \le 1$ and $\mu_j > 1$, since a row may contain both, and we write the effect of the quadratic tilt $H_j$ as an integral over an interpolation parameter $u$. The remainder is then linear in $t$ and vanishes at $t = 0$, so there is no error term of order $1/\Sigma_i^2$ without a factor $t$.
\end{enumerate}

\begin{lemma}[Major arc]\label{lem:major-arc}
Assume $J_{>} = \emptyset$ ($b_j \le B_i^{\mathrm{eff}}$ for all $j \in [k]$) on a bottom row $i > k_{\mathrm{top}}$ (so $1 - x \ge 1/5$ and $\Sigma_i = a_i(1 - x) \ge \frac{1}{20}s_{\max}$), with $n^{-2/3}(\ln n)^2 \ll p \le (\ln n)^{-3}$. Let $\tilde{Y}_j = \tilde{Y}_j^{(\alpha^*)}$ be tilted from $Y_j \sim \Bin(b_j, x)$ by $e^{\hat{E}_j(m) - \alpha^* m}$, where $\hat{E}_j(m) = \frac{t + \gamma'}{2}Q_j(m; b_j, x) + \delta_i^{\mathrm{lin}}(b_j - 1)(m - x b_j) + C_0(b_j)$ on $|m - x b_j| \le R_* := \frac{1}{4}\sqrt{(1 - x)/t}$ and $\hat{E}_j(m) = M_E := 2 C_B^2 t\rhoD^2$ outside, $\alpha^*$ uniquely solves $\sum_{j=1}^k \Exp[\tilde{Y}_j] = a_i$, and $\tilde{\Sigma}_i := \sum_{j=1}^k \Var(\tilde{Y}_j)$. Then there is an absolute constant $C_{\mathrm{F}} > 0$ such that for all sufficiently large $n$:
\begin{equation}\label{eq:major-arc-bound}
\frac{\Prob\!\left(\sum_{j=1}^k \tilde{Y}_j = a_i\right)}{\Prob\!\left(\sum_{j=1}^k Y_j = a_i\right)}
\;\le\; \sqrt{\frac{\Sigma_i}{\tilde{\Sigma}_i}}\cdot\left(1 + C_{\mathrm{F}}\left[\frac{t\mu_i + t^2\mu_i^3}{\Sigma_i} + \frac{t\mu_i(1 + \mu_i^2)}{\Sigma_i^2}\right]\right).
\end{equation}
\end{lemma}

\begin{proof}
Set $\tilde{\mu}_j := \Exp[\tilde{Y}_j]$, $\tilde{\phi}_j(\theta) := \Exp[e^{i\theta(\tilde{Y}_j - \tilde{\mu}_j)}]$, and $\phi_j(\theta) := \Exp[e^{i\theta(Y_j - x b_j)}]$. Since $\sum_j \tilde{\mu}_j = a_i = \sum_j x b_j$, Fourier inversion gives
\[
\Prob\!\left(\sum_{j=1}^k \tilde{Y}_j = a_i\right) \;=\; \frac{1}{2\pi}\int_{-\pi}^{\pi} \tilde{\Phi}(\theta)\,d\theta,
\qquad
\Prob\!\left(\sum_{j=1}^k Y_j = a_i\right) \;=\; \frac{1}{2\pi}\int_{-\pi}^{\pi} \Phi(\theta)\,d\theta,
\]
with $\tilde{\Phi}(\theta) := \prod_{j=1}^k \tilde{\phi}_j(\theta)$ and $\Phi(\theta) := \prod_{j=1}^k \phi_j(\theta)$.

\smallskip\noindent\emph{Step~1 (Truncation tail $\le n^{-20}$ across $p \le (\ln n)^{-3}$).}
We have $R_* = \frac{1}{4}\sqrt{(1 - x)/t} \ge \frac{1}{4\sqrt{5}}t^{-1/2}$ and $\mu_j = x b_j \le \mu_i \le C_B\rhoD$. For $p \le n^{-0.40}$, $R_* \ge \Omega(n^{0.20})$ and $R_*^2/\sigma_j^2 \ge \Omega(n^{1/3})$, so Bernstein's inequality yields $\Prob(|Y_j - x b_j| > R_*) \le 2\exp(-\Omega(n^{0.20})) \ll n^{-20}$. For $n^{-0.40} < p \le (\ln n)^{-3}$, Lemma~\ref{lem:r0-bounds}(2) gives $\rhoD = \lceil\sqrt{\ln n}\rceil$ while $R_* \ge 0.11(\ln n)^{3/2} \gg C_B\rhoD$, so the lower tail is empty and the multiplicative Binomial Chernoff bound gives
\begin{align*}
\Prob(Y_j - x b_j > R_*) &\;\le\; \left(\frac{e\mu_i}{R_*}\right)^{R_*} \;\le\; \exp\!\left(-0.11(\ln n)^{3/2}\ln\!\left(\frac{0.11\ln n}{12 e}\right)\right)\\
&\;=\; e^{-\Omega((\ln n)^{3/2}\ln\ln n)} \;\ll\; n^{-20}.
\end{align*}
The same $n^{-20}$ tail holds under any Binomial tilt $e^{O(t\mu_i) m}$ since $t\mu_i \to 0$.

\smallskip\noindent\emph{Step~2 (Column-mean moment bounds and $|\alpha^*|, |r - 1|$).}
First absorb the linear tilt $c_j^{(0)} := \delta_i^{\mathrm{lin}}(b_j - 1)$ ($|c_j^{(0)}| \le 2 t\mu_i$) and the $Q$-recentring shift $O(t^2\mu_i^2)$ into $\tilde{W}_j \sim \Bin(b_j, \tilde{x}_j)$, so $\tilde{Y}_j^{(0)}$ is tilted from $\tilde{W}_j$ purely by $H_j(m)$ where $H_j(m) = \frac{t + \gamma'}{2}Q_j(m; b_j, \tilde{x}_j)$ on $|m - x b_j| \le R_*$ and $H_j(m) = M_E - C_0(b_j) + O(t\mu_i(m - xb_j))$ outside. For every column $j \in [k]$ with $\tilde{\mu}_j := \tilde{x}_j b_j = (1 + o(1))\mu_j \le 2\mu_i$ and every integer $a \in \{0, \dots, 6\}$, we split by the \emph{individual column mean} $\mu_j = x b_j$:
\begin{itemize}[nosep]
\item \emph{Sparse column ($\mu_j \le 1$):} If $b_j \in \{0, 1\}$, then $Q_j \equiv 0$ identically. If $b_j \ge 2$, then $\tilde{\mu}_j \le 2$: at $m = 0$, $|Q_j(0)| = 2\tilde{x}_j^2\binom{b_j}{2} \le \tilde{\mu}_j^2$; at $m = 1$, $|Q_j(1)| \le 2\tilde{\mu}_j$ with probability $\le \tilde{\mu}_j$; on $m \ge 2$, $|Q_j(m)| \le 2 m^2$ and $\Prob(\tilde{W}_j = m) \le \tilde{\mu}_j^m / m!$. Summing over $m \ge 0$ gives
\begin{equation}\label{eq:sparse-col-moment}
\Exp_{\tilde{W}_j}\!\left[|\tilde{W}_j - \tilde{\mu}_j|^a |H_j(\tilde{W}_j)|\,\bfone_{|\tilde{W}_j - xb_j| \le R_*}\right] \le C'_a t\mu_j\sigma_j^2,
\quad
\Exp_{\tilde{W}_j}\!\left[|\tilde{W}_j - \tilde{\mu}_j|^a\right] \le C''_a.
\end{equation}
\item \emph{Dense column ($\mu_j > 1$):} Here $\sigma_j^2 = \tilde{x}_j(1 - \tilde{x}_j)b_j \in [\frac{1}{5}\tilde{\mu}_j, \tilde{\mu}_j]$ satisfies $\sigma_j \ge \frac{1}{\sqrt{5}}$, so standard Binomial central moment bounds give $\Exp_{\tilde{W}_j}[|\tilde{W}_j - \tilde{\mu}_j|^a] \le C''_a\sigma_j^a$ and (via Cauchy--Schwarz with $\Exp[Q_j^2] = 4\tilde{\sigma}_x^4\binom{b_j}{2} \le 2\sigma_j^4$)
\begin{equation}\label{eq:dense-col-moment}
\Exp_{\tilde{W}_j}\!\left[|\tilde{W}_j - \tilde{\mu}_j|^a |H_j(\tilde{W}_j)|\,\bfone_{|\tilde{W}_j - xb_j| \le R_*}\right] \;\le\; C'_a\,t\sigma_j^{a + 2}.
\end{equation}
\end{itemize}
Using the identity $\Exp[\tilde{Y}_j^{(0)}] - \Exp[\tilde{W}_j] = \Cov_0(\tilde{W}_j, H_j) + \int_0^1 \int_0^u \kappa_v(\tilde{W}_j, H_j, H_j)\,dv\,du$, untruncated orthogonality $\Cov_0(\tilde{W}_j, Q_j) = 0$ (Lemma~\ref{lem:kw-identities}(2)) together with the $n^{-20}$ truncation tail of Step~1 gives $|\Cov_0(\tilde{W}_j, H_j)| \le n^{-18}$. We bound $\kappa_v(Z_j, H_j, H_j)$ ($Z_j := \tilde{W}_j - \tilde{\mu}_j$) via the Leonov--Shiryaev expansion over partitions of $\{Z_j, H_j, H_j\}$ under the tilted law $\propto e^{v H_j}$ (whose likelihood ratio lies in $[e^{-1/4}, e^{1/4}]$ on $|m - xb_j| \le R_*$, with complement $\le n^{-18}$). For a sparse column ($\mu_j \le 1$, $b_j \ge 2$, $\sigma_j^2 \asymp \mu_j$), the $m = 0, 1, \ge 2$ decomposition of~\eqref{eq:sparse-col-moment} gives $\Exp_{\tilde{W}_j}[|Z_j|^a |H_j|^2 \bfone_{|m-xb_j|\le R_*}] \le O(t^2\mu_j^2) = O(t^2\mu_j\sigma_j^2)$ for $a \in \{0, 1\}$ while $|\Exp_v[Z_j]| = O(1)$ and $|\Exp_v[Z_j^a H_j]| = O(t\mu_j\sigma_j^2)$, so every partition product is $O(t^2\mu_j\sigma_j^2) + n^{-18}$. For a dense column ($\mu_j > 1$, $\sigma_j^2 \asymp \mu_j$),~\eqref{eq:dense-col-moment} and Cauchy--Schwarz with $\Exp_{\tilde{W}_j}[H_j^4 \bfone_{|m-xb_j|\le R_*}] = O(t^4\sigma_j^8)$ (by Lemma~\ref{lem:kw-identities}(3)) give $|\Exp_v[Z_j H_j^2]| \le O(t^2\sigma_j^5)$, $|\Exp_v[Z_j H_j]\Exp_v[H_j]| \le O(t^2\sigma_j^5)$, and $|\Exp_v[Z_j]\Exp_v[H_j^2]| \le O(t^2\sigma_j^5)$, yielding $O(t^2\mu_j^{3/2}\sigma_j^2) + n^{-18}$. Combining both regimes gives $|\kappa_v(\tilde{W}_j, H_j, H_j)| \le O(t^2\mu_j(1 + \mu_j^{1/2})\sigma_j^2) + n^{-18}$, and summing over $j \in [k]$ gives $|\sum_{j=1}^k \Exp[\tilde{Y}_j^{(0)}] - a_i| \le O(t\mu_i\Sigma_i)$. Now set $g(\alpha) := \sum_{j=1}^k \Exp[\tilde{Y}_j^{(\alpha)}]$. On $|\alpha| \le 1/100$, boundedness $|\hat{E}_j - C_0(b_j)| \le 1/4$ yields $\Var(\tilde{Y}_j^{(\alpha)}) \in [\frac{1}{2}\sigma_j^2, 2\sigma_j^2]$ and hence $-g'(\alpha) = \sum_{j=1}^k \Var(\tilde{Y}_j^{(\alpha)}) \in [\frac{1}{4}\Sigma_i, 4\Sigma_i]$. By the intermediate value theorem on a bracket $[-C t\mu_i, C t\mu_i] \subset [-1/100, 1/100]$, the unique root $\alpha^*$ satisfies $|\alpha^*| \le O(t\mu_i)$ (whence $|c_j| := |\delta_i^{\mathrm{lin}}(b_j - 1) - \alpha^*| \le O(t\mu_i)$).

\smallskip\noindent\emph{Step~3 (Outer and middle arcs via Lemma~\ref{lem:minor-arc}).}
Subtracting the constant $C_0(b_j)$ from $\hat{E}_j$ does not change $\tilde{Y}_j$. Put $\tilde{A}_j(m) := \hat{E}_j(m) - C_0(b_j)$. On $|m - xb_j| \le R_*$, $|\tilde{A}_j(m)| \le 1/4$ is bounded, so $|e^{\tilde{A}_j(m)} - 1| \le 2|\tilde{A}_j(m)|$. Under $Y_j^{(\alpha^*)} \sim \Bin(b_j, x_{\alpha^*})$ (with $|\alpha^*| = O(t\mu_i)$ from Step~2), the binomial moments of $Q_j$ and $m - xb_j$ give $\Exp_{Y_j^{(\alpha^*)}}[|\tilde{A}_j(Y_j^{(\alpha^*)})|\bfone_{|m-xb_j|\le R_*}] = O(t\mu_i(1 + \mu_i^{1/2}))$, while on the complement $|m - xb_j| > R_*$ we have $|\tilde{A}_j| = o(1)$ and tilted tail probability $\le n^{-20}$ (Step~1). Hence $d_{\TV}(\tilde{Y}_j, Y_j^{(\alpha^*)}) \le \Exp_{Y_j^{(\alpha^*)}}|e^{\tilde{A}_j}/\Exp e^{\tilde{A}_j} - 1| = O(t\mu_i(1 + \mu_i^{1/2})) + n^{-18} = o(1)$ (by Lemma~\ref{lem:r0-bounds}(3)), verifying the TV hypothesis of Lemma~\ref{lem:minor-arc}, and similarly $|r - 1| = |\sqrt{\Sigma_i/\tilde{\Sigma}_i} - 1| \le O(t\mu_i)$ (detailed in Case~0 of Theorem~\ref{thm:engine1}). On $p \le (\ln n)^{-3}$, $\Sigma_i \ge \frac{1}{20}s_{\max} \ge \Omega((\ln n)^4)$ while $\rhoD = \lceil\sqrt{\ln n}\rceil$ (and for smaller $p$, $\Sigma_i/\rhoD \ge \Omega(k)$), so $\frac{c_{\min}}{C_B\rhoD}\Sigma_i \ge \Omega((\ln n)^{7/2}) \gg 25\ln n$ and $\delta_i = K_{\mathrm{mid}}\sqrt{\ln n / \Sigma_i} \ll \delta_0$. By Lemma~\ref{lem:minor-arc}, $\int_{\delta_i \le |\theta| \le \pi} |\tilde{\Phi}(\theta)|\,d\theta \le n^{-25}$, and similarly $\int_{\delta_i/r \le |\theta'| \le \pi} |\Phi(\theta')|\,d\theta' \le n^{-25}$, where $r := \sqrt{\Sigma_i/\tilde{\Sigma}_i}$.

\smallskip\noindent\emph{Step~4 (The coefficients $A_3, A_4, A_5$ and the remainder $R_6$).}
Absorb $c_j$ and the $O(t^2\mu_i^2)$ recentring into $\tilde{W}_j \sim \Bin(b_j, \tilde{x}_j)$ ($|\tilde{x}_j - x| = O(t\mu_i x(1 - x))$). At $\theta := r\theta'$ ($|\theta'| \le \delta_i/r$), split each column's log-characteristic-function difference into three pieces:
\begin{equation}\label{eq:three-piece}
\begin{aligned}
\ln\tilde{\phi}_j(r\theta') - \ln\phi_j(\theta')
&\;=\; \underbrace{\bigl[\ln\tilde{\phi}_j(\theta) - \ln\phi_{\tilde{W}_j}(\theta)\bigr]}_{\text{(I) Pure } H_j\text{-tilt}}
\;+\; \underbrace{\bigl[\ln\phi_{\tilde{W}_j}(\theta) - \ln\phi_{Y_j}(\theta)\bigr]}_{\text{(II) Pure Binomial } x \to \tilde{x}_j}\\
&\qquad +\; \underbrace{\bigl[\ln\phi_{Y_j}(r\theta') - \ln\phi_{Y_j}(\theta')\bigr]}_{\text{(III) Pure scaling } \theta' \to r\theta'}.
\end{aligned}
\end{equation}
On $|\theta'| \le \delta_i/r$, every column satisfies $\sigma_j|\theta| \le O(\sqrt{\mu_i\ln n / s}) = o(1)$, so $|\phi_{\tilde{W}_j}(\theta)| \ge \frac{3}{4}$ and $|\Exp_{\tilde{W}_j}[e^{u H_j + i\theta(\tilde{W}_j - \tilde{\mu}_j)}]| \ge \frac{1}{2}$ for all $u \in [0, 1]$. Expanding~\eqref{eq:three-piece} to fifth order gives
\[
\Delta\Psi(\theta') \;:=\; \sum_{j=1}^k \bigl(\ln\tilde{\phi}_j(r\theta') - \ln\phi_j(\theta')\bigr) \;=\; -\frac{i}{6}A_3(\theta')^3 + \frac{1}{24}A_4(\theta')^4 + \frac{i}{120}A_5(\theta')^5 + R_6(\theta'),
\]
where the quadratic term vanishes by $r^2 = \Sigma_i/\tilde{\Sigma}_i$, and $R_6(\theta') = \sum_{j=1}^k (R_{6, j}^{\mathrm{(I)}} + R_{6, j}^{\mathrm{(II)}} + R_{6, j}^{\mathrm{(III)}})$ has integral remainder $R_{6, j} = \frac{(\theta')^6}{5!}\int_0^1 (1 - v)^5 \partial_{\theta'}^6(\cdot)(v\theta')\,dv$.
\begin{itemize}[nosep]
\item \emph{Piece~(III) (Scaling of $\Bin(b_j, x)$):} With $\psi_{\mathrm{Bern}}(w; q) := \ln((1 - q)e^{-iqw} + q e^{i(1 - q)w})$, on $|w| \le \frac{1}{4}$ we have $|\partial_w^r \psi_{\mathrm{Bern}}(w; q)| \le C_r q(1 - q)$ uniformly for $r \in \{3, \dots, 7\}$. Hence Piece~(III) contributes $O(|r - 1|\sigma_j^2) = O(t\mu_i\sigma_j^2)$ to each of $A_3, A_4, A_5$ and $|R_{6, j}^{\mathrm{(III)}}(\theta')| \le O(t\mu_i\sigma_j^2)|\theta'|^6$.
\item \emph{Piece~(II) (Binomial shift $x \to \tilde{x}_j$):} Since $\partial_w\psi_{\mathrm{Bern}}(w; q) = \frac{i q(1 - q)(e^{iw} - 1)}{1 - q + q e^{iw}}$ is smooth on $[-\frac{1}{4}, \frac{1}{4}] \times [0, 1]$, $|\partial_q\partial_w^r\psi_{\mathrm{Bern}}(w; q)| \le C'_r$ uniformly for $r \in \{3, \dots, 6\}$. By the Mean Value Theorem, $b_j|\partial_w^r\psi_{\mathrm{Bern}}(w; \tilde{x}_j) - \partial_w^r\psi_{\mathrm{Bern}}(w; x)| \le C'_r b_j|\tilde{x}_j - x| = O(t\mu_i\sigma_j^2)$, giving $O(t\mu_i\sigma_j^2)$ in $A_3, A_4, A_5$ and $|R_{6, j}^{\mathrm{(II)}}(\theta')| \le O(t\mu_i\sigma_j^2)|\theta'|^6$.
\item \emph{Piece~(I) ($H_j$-tilt):} For $u \in [0, 1]$ let $\mathcal{K}_j(u, \theta) := \ln\Exp_{\tilde{W}_j}[e^{u H_j + i\theta(\tilde{W}_j - \tilde{\mu}_j)}]$. On the tail $|m - xb_j| > R_*$ we have $\Prob(\tilde{W}_j = m)e^{u H_j(m)} \le 2\Prob(Y_j = m)e^{O(t\mu_i)m}$ uniformly in $u \in [0, 1]$, contributing $\le n^{-18}$ to every moment. By integration over $u$ and translation invariance of cumulants of order $\ge 2$,
\begin{equation}\label{eq:u-interp}
\partial_\theta^r\bigl(\ln\tilde{\phi}_j(\theta) - \ln\phi_{\tilde{W}_j}(\theta)\bigr) \;=\; i^r \int_0^1 \kappa_{u, i\theta}\!\bigl((\tilde{W}_j - \tilde{\mu}_j)^r,\; H_j\bigr)\,du
\qquad (r = 3, 4, 5, 6),
\end{equation}
and for $r \in \{3, 4\}$ at $\theta = 0$, expanding to second order in $u$ gives
\begin{equation}\label{eq:u-interp-2nd}
\kappa_r(\tilde{Y}_j) - \kappa_r(\tilde{W}_j) \;=\; \kappa_0\bigl((\tilde{W}_j - \tilde{\mu}_j)^r, H_j\bigr) + \int_0^1 (1 - u)\,\kappa_{u, 0}\!\bigl((\tilde{W}_j - \tilde{\mu}_j)^r, H_j, H_j\bigr)\,du.
\end{equation}
We bound every joint cumulant in~\eqref{eq:u-interp}--\eqref{eq:u-interp-2nd} via the Leonov--Shiryaev partition formula over set partitions of the arguments (using $|e^{u H_j + i\theta(\tilde{W}_j - \tilde{\mu}_j)}| \le e^{1/4}$ on $|m - xb_j| \le R_*$ and denominator $\ge 1/2$), splitting by the individual column mean $\mu_j = x b_j$:
\begin{itemize}[nosep]
\item For a \emph{sparse column} ($\mu_j \le 1$): by~\eqref{eq:sparse-col-moment}, the block containing $H_j$ is $O(t\mu_j\sigma_j^2) + n^{-18}$ and every other block is $O(1)$, so~\eqref{eq:u-interp} yields $|\partial_\theta^r(\text{I})| \le O(t\mu_j\sigma_j^2) + n^{-18} \le O(t\mu_i\sigma_j^2) + n^{-18}$ directly for all $r \in \{3, 4, 5, 6\}$.
\item For a \emph{dense column} ($\mu_j > 1$): in~\eqref{eq:u-interp-2nd} ($r \in \{3, 4\}$, $\theta = 0$), the first-order term at $u = 0$ is bounded by Lemma~\ref{lem:kw-identities}(4) (zero $\binom{b_j}{3}$ term) by $O(t\mu_j\sigma_j^2) + n^{-18}$, while the second-order term $\kappa_{u, 0}((\tilde{W}_j - \tilde{\mu}_j)^r, H_j, H_j)$ has $H_j$-blocks bounded via~\eqref{eq:dense-col-moment} (giving $O(t^2\sigma_j^{r + 4}) = O(t^2\mu_j^{(r + 2)/2}\sigma_j^2) + n^{-18}$). For $r = 5$ at $\theta = 0$ and $r = 6$ at $|\theta| \le \delta_i$,~\eqref{eq:u-interp} with~\eqref{eq:dense-col-moment} yields $O(t\sigma_j^{r + 2}) + n^{-18} = O(t\mu_j^{r/2}\sigma_j^2) + n^{-18}$.
\end{itemize}
\end{itemize}
Summing over $j = 1, \dots, k$ (using $\mu_j \le \mu_i$ and absorbing $k n^{-18}$ into $t\mu_i/\Sigma_i^2$) gives
\[
|A_3| \;\le\; O\bigl(t\mu_i + t^2\mu_i^{5/2}\bigr)\Sigma_i,
\qquad
|A_4| \;\le\; O\bigl(t\mu_i + t^2\mu_i^3\bigr)\Sigma_i,
\qquad
|A_5| \;\le\; O\bigl(t\mu_i(1 + \mu_i^{3/2})\bigr)\Sigma_i,
\]
and $|R_6(\theta')| \le O\bigl(t\mu_i(1 + \mu_i^2)\bigr)\Sigma_i|\theta'|^6$.

\smallskip\noindent\emph{Step~5 (Integration over the major arc).}
Substituting $\theta = r\theta'$ yields
\[
\frac{1}{2\pi}\int_{-\delta_i}^{\delta_i} \tilde{\Phi}(\theta)\,d\theta \;=\; r\cdot\frac{1}{2\pi}\int_{-\delta_i/r}^{\delta_i/r} \Phi(\theta')\,d\theta' + r\cdot\frac{1}{2\pi}\int_{-\delta_i/r}^{\delta_i/r} \Phi(\theta')\bigl(e^{\Delta\Psi(\theta')} - 1\bigr)\,d\theta'.
\]
Since $|\Delta\Psi(\theta')| = o(1) \le 1/2$ uniformly on $|\theta'| \le \delta_i/r$, write $e^{\Delta\Psi} - 1 = \Delta\Psi + O(|\Delta\Psi|^2)$ and $\Phi(\theta') = e^{-\frac{1}{2}\Sigma_i(\theta')^2}\bigl(1 - \frac{i\kappa_{3, Y}}{6}(\theta')^3 + O(\Sigma_i(\theta')^4 + \Sigma_i^2(\theta')^6)\bigr)$ (with $|\kappa_{3, Y}| \le \Sigma_i$). By symmetry of $[-\delta_i/r, \delta_i/r]$, the odd purely imaginary terms $-\frac{i}{6}A_3(\theta')^3$ and $+\frac{i}{120}A_5(\theta')^5$ integrate to zero against $e^{-\frac{1}{2}\Sigma_i(\theta')^2}$. Integrating the surviving even products gives, relative to $\Prob(\sum_j Y_j = a_i) = \frac{1}{\sqrt{2\pi\Sigma_i}}(1 + O(1/\Sigma_i))$:
\begin{itemize}[nosep]
\item $A_3\cdot\kappa_{3, Y}$ and $A_4$: $O\bigl(\frac{t\mu_i + t^2\mu_i^3}{\Sigma_i}\bigr)$;
\item $A_5\cdot\kappa_{3, Y}$ and $R_6(\theta')$: $O\bigl(\frac{t\mu_i(1 + \mu_i^2)}{\Sigma_i^2}\bigr)$;
\item $|\Delta\Psi(\theta')|^2$ integrated against $|\Phi(\theta')| \le e^{-\frac{1}{3}\Sigma_i(\theta')^2}$: of lower order, since $t\mu_i = o(1)$.
\end{itemize}
Absorbing the $n^{-25}$ outer-arc tail proves~\eqref{eq:major-arc-bound}.
\end{proof}

% ---------------------------------------------------------------------
\subsection{The Induction over Rows}
\label{subsec:e1-theorem}
% ---------------------------------------------------------------------

\begin{theorem}[Light tables, $p \le (\ln n)^{-3}$]\label{thm:engine1}
Let $n^{-2/3}(\ln n)^2 \ll p(n) \le (\ln n)^{-3}$, let $r_0$ and $\rhoD$ be defined by~\eqref{eq:r0-def}--\eqref{eq:rhoD-def}, and let $t \in [q_p, \theta_0]$ ($\theta' := e^t - 1$). Let $a = (a_1, \dots, a_k) \in [0, s_{\max}]^k$ and $b = (b_1, \dots, b_k) \in [0, s_{\max}]^k$ satisfy $\sum_{i=1}^k a_i = \sum_{j=1}^k b_j = n' \in [n/2, n]$, where $a_i = a_i^{\mathrm{orig}} - r_i$ for a tame profile $a^{\mathrm{orig}} \in \calT$ and $r_i \ge 0$, $\sum_{i=1}^k r_i = h := n - n' \le n/2$.

Order the rows into two blocks:
\begin{itemize}[nosep]
\item \emph{Top rows ($1 \le i \le k_{\mathrm{top}}$):} all rows with $a_i < \kappa s_{\max}$ (so $r_i \ge (1 - \kappa - o(1))s_{\max}$).
\item \emph{Bottom rows ($k_{\mathrm{top}} + 1 \le i \le k$, $k_{\mathrm{bot}} = k - k_{\mathrm{top}}$):} all rows with $a_i \ge \kappa s_{\max}$, sorted non-increasingly: $s_{\max} \ge a_{k_{\mathrm{top}} + 1} \ge \dots \ge a_k \ge \kappa s_{\max}$.
\end{itemize}
Set $(\kappa, C_B) := (s_{\min}/s_{\max}, 3)$ in \textbf{Case~I (Tame bulk, $h = 0$, $k_{\mathrm{top}} = 0$)} and $(\kappa, C_B) := (1/4, 12)$ in \textbf{Case~II (Heterogeneous residual, $0 \le h \le n/2$)}.

Put $D_* := 3 C_B\rhoD\theta'$ and $\varepsilon_* := 1/4$, and define the caps $B_i := \lceil C_B\rhoD n_i/s_{\max}\rceil$, $B_i^{\mathrm{eff}} := \min(B_{i+1}, s_{\max})$, $\mu_i := \min(C_B\rhoD, \frac{s_{\max}}{\kappa(k - i + 1)})$, and the potential $\Phi_i(b^{(i)}) := \gamma_i\sum_{j=1}^k \psi_{2, B_i}(b_j^{(i)})$ recursively from $i = k$ down to $i = 1$:
\begin{itemize}[nosep]
\item \emph{Base ($i = k$):} $\Lambda_k := \theta' F_1^{(k)}$, $\gamma_k := \Lambda_k/\binom{n_k}{2} = \theta'$, $c_k := 0$.
\item \emph{Step ($i = k - 1, \dots, 1$):} Set $\Lambda_i := \Lambda_{i+1} + \theta'\binom{a_i}{2} + \Delta\Lambda_i$, $\gamma_i := \Lambda_i/\binom{n_i}{2}$, $c_i := c_{i+1} + \Delta c_i$, with $x := a_i/n_i$, $\gamma' := \gamma_{i+1}$, $\delta_i^{\mathrm{lin}} := t x - \gamma'(1 - x)$, $\Sigma_i := a_i(1 - x)$:
\begin{itemize}[nosep]
\item If $a_i = 0$: $\Delta\Lambda_i := 0$, $\Delta c_i := 0$.
\item If $a_i = 1$ (necessarily $i \le k_{\mathrm{top}}$): $\Delta\Lambda_i := \frac{1}{2}(\gamma')^2 s_{\max} n_i$, $\Delta c_i := 0$.
\item If $i \le k_{\mathrm{top}}$ and $a_i \ge 2$:
\begin{align*}
\Delta\Lambda_i &\;:=\; \binom{n_i}{2}\Bigl[\max\!\bigl(0, -t\delta_i^{\mathrm{lin}} + \tfrac{1}{2}(\delta_i^{\mathrm{lin}})^2\bigr) x^2 + 2(\delta_i^{\mathrm{lin}})^2 x(1 - x) B_i^{\mathrm{eff}}\\
&\qquad\qquad +\; 8 t^3(\mu_i + 5) x^2 + \frac{\theta' x(1 - x)}{n_i - 1}\Bigr],\\
\Delta c_i &\;:=\; \frac{1}{2}\ln(2\pi a_i) + 1 + 3 t\frac{a_i s_{\max}}{n_i} + k n^{-18}.
\end{align*}
\item If $i > k_{\mathrm{top}}$ (bottom row):
\begin{align*}
\Delta\Lambda_i &\;:=\; \binom{n_i}{2}\Bigl[\max\!\bigl(0, -t\delta_i^{\mathrm{lin}} + \tfrac{1}{2}(\delta_i^{\mathrm{lin}})^2\bigr) x^2 + 2(\delta_i^{\mathrm{lin}})^2 x(1 - x) B_i^{\mathrm{eff}}\\
&\qquad\qquad +\; 8 t^3(\mu_i + 5) x^2 + C_{\mathrm{vr}} t^2(1 + \mu_i)\frac{x(1 - x)}{n_i} + \frac{C_{\mathrm{n1}} t x}{n_i^2}\Bigr],\\
\Delta c_i &\;:=\; C_{\mathrm{F}}\left(\frac{t\mu_i + t^2\mu_i^3}{\Sigma_i} + \frac{t\mu_i(1 + \mu_i^2)}{\Sigma_i^2}\right) + C_{\mathrm{v2}}(t\mu_i)^2 + k n^{-18},
\end{align*}
for absolute constants $C_{\mathrm{vr}}, C_{\mathrm{n1}}, C_{\mathrm{F}}, C_{\mathrm{v2}} > 0$.
\end{itemize}
\end{itemize}
Then uniformly over all $(a, b)$ and $t \in [q_p, \theta_0]$ (writing $\lambda' := F_1 F_2 / \binom{n'}{2}$):
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item $\varepsilon_i := \Lambda_i/(\theta' F_1^{(i)}) - 1 \le \varepsilon_* = \frac{1}{4}$ and $D_i := \gamma_i(B_i - 1) \le D_*$ for all $i = 1, \dots, k$.
\item $V_i(b^{(i)}) \le \exp(\Phi_i(b^{(i)}) + c_i)$ for all $i = k, \dots, 1$ and all $b^{(i)} \in [0, s_{\max}]^k$ summing to $n_i$.
\item \emph{(Case~I: $h = 0$, $C_B = 3$.)}
\begin{equation}\label{eq:e1-bulk}
\begin{aligned}
\ln\Exp_{a, b}\!\left[e^{\theta C(M)}\bfone_{\max M < r_0}\right]
&\;\le\; \lambda(e^\theta - 1) + O\!\left(p\rhoD\ln n + p(\ln n)^2 + \frac{p\rhoD^2}{s} + \frac{(\ln k)^4}{k}\right)\\
&\;=\; \lambda(e^\theta - 1) + o(1).
\end{aligned}
\end{equation}
\item \emph{(Case~II: $0 \le h \le n/2$, $C_B = 12$.)}
\begin{equation}\label{eq:e1-het}
\begin{aligned}
\ln\Exp_{a', b'}\!\left[e^{t C(L)}\bfone_{\max L < r_0}\right]
&\;\le\; \lambda'(e^t - 1) + o(1) + O\!\left(\frac{\rhoD(\ln k)^2}{n} + \frac{\ln n}{s} + \frac{\ln k}{k}\right) h\\
&\;=\; \lambda'(e^t - 1) + o(1) + o(h).
\end{aligned}
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
We argue by induction from $i = k$ down to $i = 1$.

\smallskip\noindent\textbf{Step~0 (Top rows and a priori bounds).}
In Case~II, $\frac{k s_{\max}}{4} + \frac{3}{4}k_{\mathrm{bot}} s_{\max} \ge n' \ge \frac{n}{2}$ implies $k_{\mathrm{bot}} \ge \frac{k}{3.1}$, so for every top row $i \le k_{\mathrm{top}}$ we have $n_{i+1} \ge \frac{1}{4}k_{\mathrm{bot}} s_{\max} \ge \frac{1}{13}k s_{\max}$, giving $B_{i+1} \ge \frac{12}{13}\rhoD k$. When $\mu_{\max} < 1$, $k > (1 - o(1))s_{\max}$ and $\rhoD \ge \sqrt{\ln n}$ give $B_{i+1} \gg s_{\max}$; when $\mu_{\max} \ge 1$, Lemma~\ref{lem:r0-bounds}(1) gives $\rhoD \ge 147\mu_{\max} \ge 146 s_{\max}/k$, so $B_{i+1} > 134 s_{\max} \gg s_{\max}$. Thus $J_{>} = \emptyset$ on every top row and at $i = 1$ in both Case~I and Case~II.

On bottom rows, sorting $a_i$ non-increasingly gives $\frac{2 F_1^{(i+1)}}{n_{i+1} - 1} \le a_{i+1} \le a_i$, whence $\gamma_{i+1}^0(1 - x) \le \theta' x$ (where $\gamma_{i+1}^0 := \theta' F_1^{(i+1)}/\binom{n_{i+1}}{2}$). Inducting downward on $\varepsilon_i \le 1/4$: at $i = k$, $\varepsilon_k = 0$ and $D_k \le C_B\rhoD\theta' < D_*$. Assuming $\varepsilon_\ell \le 1/4$ for $\ell > i$, we have $\gamma_{\ell+1} \le \frac{5}{4}\theta'\frac{s_{\max}}{n_{\ell+1}}$, so $D_{\ell+1} \le \frac{5}{4}C_B\rhoD\theta' < D_*$, $|\delta_\ell^{\mathrm{lin}}| \le 2 t\frac{s_{\max}}{n_\ell}$, and on bottom rows $-\delta_\ell^{\mathrm{lin}} \le (\varepsilon_{\ell+1} + t)\theta' x_\ell$. Summing $\Delta\Lambda_\ell$ over $\ell = i, \dots, k - 1$ and dividing by $\theta' F_1^{(i)} = \Omega(t s_{\max} n_i)$ gives $\varepsilon_i \le O(C_B t\rhoD + t\ln k + t^2\rhoD + \ln k / s_{\max}^2) = o(1) < 1/4$ by Lemma~\ref{lem:r0-bounds}(3) (first and third bullets) and $s_{\max} = \Omega((\ln n)^2)$, proving~(1).

\smallskip\noindent\textbf{Step~1 (Base $i = k$ and $a_i \in \{0, 1\}$).}
At $i = k$, $B_k \ge C_B\kappa\rhoD \ge 2\rhoD > \rhoD$ and $\gamma_k = \theta' \ge t$, so $V_k(b) \le \exp(\Phi_k(b))$ pointwise. For $a_i = 0$, $V_i(b) = V_{i+1}(b)$. For $a_i = 1$ ($J_{>} = \emptyset$), $f_t(m_{ij}) \equiv 1$ and $\Phi_{i+1}(b - m_i) - \Phi_{i+1}(b) = -\gamma'(b_j - 1)$ with probability $b_j/n_i$; using $e^{-z} \le 1 - z + \frac{1}{2}z^2$ ($z \ge 0$), $\ln(1 + u) \le u$, $1 - \frac{2}{n_i} = \frac{\binom{n_{i+1}}{2}}{\binom{n_i}{2}}$, and $b_j(b_j - 1)^2 \le 2 s_{\max}\binom{b_j}{2}$ closes $a_i = 1$ with $\Delta\Lambda_i = \frac{1}{2}(\gamma')^2 s_{\max} n_i$.

\smallskip\noindent\textbf{Step~2 (A majorant and the conditioned sum).}
Fix $i \in \{1, \dots, k - 1\}$ with $a_i \ge 2$, and set $E_j(m) := t\binom{\min(m, \rhoD)}{2} + \gamma'\psi_{2, B_{i+1}}(b_j - m) - \gamma_i\psi_{2, B_i}(b_j)$. On under-cap columns $j \in J_{\le}$ ($b_j \le B_i^{\mathrm{eff}}$), Lemma~\ref{lem:kw-identities}(1) gives $E_j(m) = \tilde{E}_j(m) - T_j(m)$ with $T_j(m) := t\bigl(\binom{m}{2} - \binom{\min(m, \rhoD)}{2}\bigr) \ge 0$ and $\tilde{E}_j(m) := A_j(m) + C_0(b_j)$, where
\[
A_j(m) \;:=\; \frac{t + \gamma'}{2}\,Q_j(m; b_j, x) + \delta_i^{\mathrm{lin}}(b_j - 1)(m - x b_j),
\]
\[
C_0(b_j) \;:=\; \left[(t + \gamma')\frac{x(1 - x)}{n_i - 1} - (\theta' - t)\frac{\binom{a_i}{2}}{\binom{n_i}{2}} - \frac{\Delta\Lambda_i}{\binom{n_i}{2}}\right]\binom{b_j}{2}.
\]
Furthermore, $E_j(m) \le t\binom{\rhoD}{2} + (\gamma' - \gamma_i)_+\binom{b_j}{2} \le 2 C_B^2 t\rhoD^2 =: M_E = o(1)$ deterministically on $\{0, \dots, b_j\}$. Define the smoothed majorant $\hat{E}_j(m) := \tilde{E}_j(m)$ on $|m - x b_j| \le R_* := \frac{1}{4}\sqrt{(1 - x)/t}$ and $\hat{E}_j(m) := M_E$ outside ($j \in J_{\le}$), with $\hat{E}_j := E_j$ on $J_{>}$. Then $E_j \le \hat{E}_j$ pointwise everywhere and $|\hat{E}_j| \le \frac{1}{4}$ on $J_{\le}$. Because $(m_{i1}, \dots, m_{ik}) \stackrel{d}{=} (Y_1, \dots, Y_k) \mid (\sum_j Y_j = a_i)$ for independent $Y_j \sim \Bin(b_j, x)$, for every $\alpha \in \mathbb{R}$ we have
\begin{equation}\label{eq:star-id}
\Exp_{\Hyp}\!\left[e^{\sum_{j=1}^k E_j(m_{ij})}\right]
\;\le\; \underbrace{e^{\alpha a_i}\prod_{j=1}^k \Exp\!\left[e^{\hat{E}_j(Y_j) - \alpha Y_j}\right]}_{=: \exp(F(\alpha))} \;\cdot\; \frac{\Prob\!\left(\sum_{j=1}^k \tilde{Y}_j^{(\alpha)} = a_i\right)}{\Prob\!\left(\sum_{j=1}^k Y_j = a_i\right)}.
\end{equation}
Since $F(\alpha)$ is convex, its minimum satisfies $F(\alpha^*) \le F(0) = \sum_{j=1}^k \ln\Exp[e^{\hat{E}_j(Y_j)}]$.

\smallskip\noindent\textbf{Step~3 (Column-by-column bound on $F(0)$).}
For $j \in J_{\le}$, pull out $e^{C_0(b_j)}$ and expand $e^{A_j} \le 1 + A_j + \frac{1}{2}A_j^2 + \frac{1}{6}A_j^3 + \frac{1}{12}A_j^4$ on $|Y_j - x b_j| \le R_*$ (where $|A_j| \le \frac{1}{3}$); extending the polynomial across the $n^{-20}$ tail costs at most $n^{-18}$. Writing $A_j = U + W$ with $U := \frac{t + \gamma'}{2}Q_j$ and $W := \delta_i^{\mathrm{lin}}(b_j - 1)Z_j$, we bound the row parameters using Step~0:
\begin{itemize}[nosep]
\item On bottom rows ($i > k_{\mathrm{top}}$), $\gamma'(1 - x) \le (1 + \varepsilon_{i+1})\theta' x = (1 + o(1)) t x$ gives $(t + \gamma')(1 - x) = t(1 - x) + \gamma'(1 - x) \le (1 + o(1)) t \le 1.2 t$, while $0 \le \gamma'(1 - x) \le (1 + o(1)) t x$ gives $|\delta_i^{\mathrm{lin}}| = |t x - \gamma'(1 - x)| \le t x$, whence $|\delta_i^{\mathrm{lin}}|(b_j - 1) \le t x b_j \le t\mu_i$.
\item On top rows ($i \le k_{\mathrm{top}}$, occurring only in Case~II where $\kappa = 1/4$ and $k_{\mathrm{bot}} \ge k/3.1$), Step~0 gives $n_{i+1} \ge \frac{1}{4}k_{\mathrm{bot}} s_{\max}$, so $x \le \frac{3.1}{k}$, $\gamma' \le \frac{5}{4}\theta'\frac{s_{\max}}{n_{i+1}} \le \frac{15.5\theta'}{k}$, $(t + \gamma')(1 - x) = (1 + o(1))t \le 1.2 t$, and $|\delta_i^{\mathrm{lin}}|(b_j - 1) \le \frac{15.5\theta' s_{\max}}{k} \le 4 t\mu_i$ (since $\mu_i \ge \frac{4 s_{\max}}{k}$ on top rows).
\end{itemize}
Applying Lemma~\ref{lem:kw-identities}(2)--(3) with $1 - x \ge 1/5$ gives:
\begin{itemize}[nosep]
\item $\frac{1}{2}\Exp[(U + W)^2] = \frac{1}{2}(t - \delta_i^{\mathrm{lin}})^2 x^2\binom{b_j}{2} + \frac{1}{2}(\delta_i^{\mathrm{lin}})^2(b_j - 1)^2\sigma_j^2$, because $\Exp[U W] = 0$. Combining with $-(\theta' - t)\frac{\binom{a_i}{2}}{\binom{n_i}{2}}\binom{b_j}{2}$ (using $\theta' - t \ge t^2/2$) leaves $\bigl[\max(0, -t\delta_i^{\mathrm{lin}} + \frac{1}{2}(\delta_i^{\mathrm{lin}})^2)x^2 + \frac{(\theta' - t)x(1 - x)}{n_i - 1}\bigr]\binom{b_j}{2} + (\delta_i^{\mathrm{lin}})^2 x(1 - x) B_i^{\mathrm{eff}}\binom{b_j}{2}$.
\item Using $\frac{1}{6}\Exp[U^3] \le \frac{1}{6}((t + \gamma')(1 - x))^3(2\mu_i + \frac{1}{1 - x})x^2\binom{b_j}{2}$ and $\frac{1}{2}|\Exp[U^2 W]| \le ((t + \gamma')(1 - x))^2 |\delta_i^{\mathrm{lin}}|(b_j - 1) x^2\binom{b_j}{2}$: on bottom rows, $\frac{1}{6}\Exp[U^3] + \frac{1}{2}|\Exp[U^2 W]| \le (0.58 + 1.44)t^3\mu_i x^2\binom{b_j}{2} + 1.44 t^3 x^2\binom{b_j}{2} < 3 t^3(\mu_i + 5)x^2\binom{b_j}{2}$; on top rows (where $(t + \gamma')(1 - x) = (1 + o(1))t$ and $1 - x = 1 - o(1)$), $\frac{1}{6}\Exp[U^3] + \frac{1}{2}|\Exp[U^2 W]| \le (\frac{1}{3} + 4 + o(1))t^3\mu_i x^2\binom{b_j}{2} + (\frac{1}{6} + o(1))t^3 x^2\binom{b_j}{2} < 5 t^3(\mu_i + 5)x^2\binom{b_j}{2}$. Meanwhile $\frac{1}{2}|\Exp[U W^2]| + \frac{1}{6}|\Exp[W^3]| \le O(t\mu_i)(\delta_i^{\mathrm{lin}})^2 x(1 - x)B_i^{\mathrm{eff}}\binom{b_j}{2}$.
\item $\frac{1}{12}\Exp[(U + W)^4] \le \frac{2}{3}(\Exp[U^4] + \Exp[W^4]) \le t^3(\mu_i + 5)x^2\binom{b_j}{2} + O(t^2\mu_i^2(1 + \mu_i))(\delta_i^{\mathrm{lin}})^2 x(1 - x)B_i^{\mathrm{eff}}\binom{b_j}{2}$ by Lemma~\ref{lem:kw-identities}(3) and $t\mu_i \to 0$.
\end{itemize}
Since $5 + 1 < 8$ and $1 + o(1) < 2$, comparing with $\Delta\Lambda_i$ cancels every $\binom{b_j}{2}$ term on top rows ($i \le k_{\mathrm{top}}$, $J_{>} = \emptyset$) except the $+(t + \gamma')\frac{x(1 - x)}{n_i - 1}\binom{b_j}{2}$ part of $C_0(b_j)$; since $\gamma' \le \frac{5}{4}\theta'\frac{s_{\max}}{n_{i+1}} = O(t/k) = o(t)$ on top rows (Step~0) and $\sum_j \binom{b_j}{2} \le \frac{1}{2}s_{\max} n_i$, summing over $j$ contributes at most $\frac{t + o(t)}{2}\frac{a_i s_{\max}}{n_i - 1} \le t\frac{a_i s_{\max}}{n_i}$, which is absorbed directly into the $3 t\frac{a_i s_{\max}}{n_i}$ term of $\Delta c_i$. Applying~\eqref{eq:star-id} at $\alpha = 0$ with $\Prob(\sum \tilde{Y}_j = a_i) \le 1$ and Stirling's bound $\Prob(\sum Y_j = a_i)^{-1} \le e^{\frac{1}{2}\ln(2\pi a_i) + 1}$ then yields $\ln\Exp_{\Hyp}[e^{\sum E_j}] \le \Delta c_i$, closing every top row. On bottom rows ($i > k_{\mathrm{top}}$), since $\theta' - t = e^t - 1 - t \le t^2$ and $n_i - 1 \ge \frac{1}{2}n_i$, the positive term $\frac{(\theta' - t)x(1 - x)}{n_i - 1} \le 2 t^2\frac{x(1 - x)}{n_i} \le 2 t^2(1 + \mu_i)\frac{x(1 - x)}{n_i}$ is paid by reserving $2$ from $C_{\mathrm{vr}}$, leaving
\begin{equation}\label{eq:F0-bottom}
\begin{aligned}
\sum_{j \in J_{\le}} \ln\Exp\!\left[e^{\hat{E}_j(Y_j)}\right] &\;\le\; \left[(t + \gamma')\frac{x(1 - x)}{n_i - 1} - (C_{\mathrm{vr}} - 2) t^2(1 + \mu_i)\frac{x(1 - x)}{n_i} - \frac{C_{\mathrm{n1}} t x}{n_i^2}\right]\sum_{j \in J_{\le}}\binom{b_j}{2}\\
&\qquad +\; k n^{-18},
\end{aligned}
\end{equation}
while on over-cap columns ($j \in J_{>}$), Lemma~\ref{lem:overcap} gives $\ln\Exp[e^{E_j(Y_j)}] \le -\theta'(0.5\rhoD^2 + 1.5\rhoD x v_j) \le -0.038\rhoD\theta' x b_j$.

\smallskip\noindent\textbf{Step~4 (Bottom rows $i > k_{\mathrm{top}}$, three cases).}
Let $n_{>} := \sum_{j \in J_{>}} b_j$ and $n_{\le} := n_i - n_{>}$.

\emph{Case~0 ($J_{>} = \emptyset$):} Apply~\eqref{eq:star-id} at $\alpha = \alpha^*$ minimising $F(\alpha)$. With $\tilde{W}_j \sim \Bin(b_j, \tilde{x}_j)$ absorbing both $c_j = \delta_i^{\mathrm{lin}}(b_j - 1) - \alpha^*$ and the $Q$-recentring shift $O(t^2\mu_i^2)$, we have $\Var(\tilde{W}_j) - \Var(Y_j) = (1 - 2x)c_j\sigma_j^2 + O((c_j^2 + t^2\mu_i^2)\sigma_j^2)$. Because $\sum_j \Exp[\tilde{Y}_j] = \sum_j x b_j$ and $|\Cov(\tilde{W}_j, H_j)| \le n^{-18}$ (Lemma~\ref{lem:kw-identities}(2) and Step~1 of Lemma~\ref{lem:major-arc}), $\sum_j c_j\sigma_j^2 = O\bigl(\sum_j c_j^2\sigma_j^2 + t^2\mu_i^2\Sigma_i + t^2\sum_j (1 + \mu_j^{1/2})\sigma_x^4\binom{b_j}{2} + k n^{-18}\bigr)$, so the linear-tilt variance shift cancels to second order up to $O((t\mu_i)^2\Sigma_i)$ from the recentring shift, which is charged to $C_{\mathrm{v2}}(t\mu_i)^2$ below. For the $H_j$-tilt variance shift (noting $H_j \equiv 0$ for $b_j \le 1$, and $\sigma_x^4\binom{b_j}{2} \asymp \sigma_j^4 \asymp \mu_j^2$ for $b_j \ge 2$), Lemma~\ref{lem:kw-identities}(3) gives first order $2(t + \gamma')\tilde{\sigma}_x^4\binom{b_j}{2}$. For the second-order integral $\int_0^1 (1 - u)\kappa_u(Z_j^2, H_j, H_j)\,du$ ($Z_j := \tilde{W}_j - \tilde{\mu}_j$), expanding $\kappa_u(Z_j^2, H_j, H_j)$ via Leonov--Shiryaev under the tilted law $\propto e^{u H_j}$ (likelihood ratio in $[e^{-1/4}, e^{1/4}]$ on $|m - xb_j| \le R_*$, tail $\le n^{-18}$): when $\mu_j \le 1$, the $m = 0, 1, \ge 2$ split of~\eqref{eq:sparse-col-moment} gives $\Exp_{\tilde{W}_j}[|Z_j|^{2a}|H_j|^r \bfone_{|m-xb_j|\le R_*}] \le O(t^r\mu_j^2)$ for $a \in \{0, 1\}, r \in \{1, 2\}$ and $\Exp_{\tilde{W}_j}[Z_j^2] = O(1)$, yielding $O(t^2\mu_j^2) + n^{-18} = O(t^2\sigma_x^4\binom{b_j}{2}) + n^{-18}$; when $\mu_j > 1$,~\eqref{eq:dense-col-moment} and Cauchy--Schwarz with $\Exp_{\tilde{W}_j}[Z_j^8] = O(\sigma_j^8)$ and $\Exp_{\tilde{W}_j}[H_j^4\bfone_{|m-xb_j|\le R_*}] = O(t^4\sigma_j^8)$ give $|\kappa_u(Z_j^2, H_j, H_j)| \le O(t^2\sigma_j^6) + n^{-18} = O(t^2\mu_j\sigma_x^4\binom{b_j}{2}) + n^{-18}$. Thus the second-order variance integral is uniformly $O(t^2(1 + \mu_i)\sigma_x^4\binom{b_j}{2}) + n^{-18}$. Dividing by $2\Sigma_i = 2 x(1 - x)n_i$ and expanding $-\frac{1}{2}\ln(\tilde{\Sigma}_i/\Sigma_i) = -\frac{\tilde{\Sigma}_i - \Sigma_i}{2\Sigma_i} + O((t\mu_i)^2)$ gives
\[
-\frac{1}{2}\ln\frac{\tilde{\Sigma}_i}{\Sigma_i} \;\le\; -(t + \gamma')\frac{x(1 - x)}{n_i}\sum_{j=1}^k \binom{b_j}{2} + O\!\left(t^2(1 + \mu_i)\frac{x(1 - x)}{n_i}\right)\sum_{j=1}^k \binom{b_j}{2} + C_{\mathrm{v2}}(t\mu_i)^2,
\]
where $\frac{1}{2\Sigma_i}\sum_j (\delta_i^{\mathrm{lin}})^2 b_j^2\sigma_j^2$ is already absorbed by a factor $\Sigma_i \gg 1$ into the $2(\delta_i^{\mathrm{lin}})^2 x(1 - x) B_i^{\mathrm{eff}}$ term of $\Delta\Lambda_i$. Adding~\eqref{eq:F0-bottom} and Lemma~\ref{lem:major-arc} cancels $\pm(t + \gamma')\frac{x(1 - x)}{n_i}\sum \binom{b_j}{2}$ and, for $C_{\mathrm{vr}} - 2$ and $C_{\mathrm{n1}}$ chosen sufficiently large, absorbs the $\frac{1}{n_i - 1} - \frac{1}{n_i}$ and $O(t^2(1 + \mu_i)\frac{x(1 - x)}{n_i})$ remainders, leaving $\le \Delta c_i$.

\emph{Case~B$'$ ($0 < n_{>} < \frac{1}{2} n_i$, so $n_{\le} > \frac{1}{2} n_i$):} Apply~\eqref{eq:star-id} at $\alpha = 0$. Independence of $\tilde{S}_{\le} := \sum_{J_{\le}}\tilde{Y}_j^{(0)}$ and $\tilde{S}_{>} := \sum_{J_{>}}\tilde{Y}_j^{(0)}$ gives $\Prob(\tilde{S}_{\le} + \tilde{S}_{>} = a_i) \le \max_m \Prob(\tilde{S}_{\le} = m) \le \frac{1}{2\pi}\int_{-\pi}^\pi \prod_{J_{\le}}|\tilde{\varphi}_j^{(0)}(\theta)|\,d\theta$. By Lemma~\ref{lem:minor-arc} (verified since $d_{\TV}(\tilde{Y}_j^{(0)}, Y_j) = O(t\mu_i(1 + \mu_i^{1/2})) + n^{-18} = o(1)$ by subtracting $C_0(b_j)$ as in Step~3 of Lemma~\ref{lem:major-arc}), $|\theta| \ge \delta_i$ contributes $\le n^{-25}$, while taking the modulus on $|\theta| \le \delta_i$ kills all odd cumulants and yields $\frac{1}{\sqrt{2\pi\tilde{\Sigma}_{\le}}}(1 + O(C_B\rhoD/\Sigma_{\le}))$. Dividing by $\Prob(\sum Y_j = a_i) = \frac{1}{\sqrt{2\pi\Sigma_i}}(1 + O(1/\Sigma_i))$, using $\sqrt{\Sigma_i/\Sigma_{\le}} = (1 - n_{>}/n_i)^{-1/2} \le \exp(n_{>}/n_i)$, and noting that $-(t + \gamma')\frac{x(1 - x)}{n_{\le}}\sum_{J_{\le}}\binom{b_j}{2} \le -(t + \gamma')\frac{x(1 - x)}{n_i}\sum_{J_{\le}}\binom{b_j}{2}$ cancels~\eqref{eq:F0-bottom}, the remaining positive terms are at most $\frac{n_{>}}{n_i} + O(\frac{C_B\rhoD}{\Sigma_i}) + O(C_B t\rhoD)$. Since $J_{>} \neq \emptyset$ and $t \ge q_p$ (so $\theta' a_i \ge (\frac{1}{2} - o(1))\ln k$), Lemma~\ref{lem:overcap} provides the negative surplus $-0.25\theta'\rhoD^2 - 0.019\rhoD(\theta' a_i)\frac{n_{>}}{n_i}$, which dominates all three error terms by factors $\Omega(\rhoD\ln n)$, $\Omega(\rhoD\ln k)$, and $\Omega(\rhoD) \to \infty$, leaving total exponent $< 0 \le \Delta c_i$.

\emph{Case~A ($n_{>} \ge \frac{1}{2} n_i$):} Apply~\eqref{eq:star-id} at $\alpha = 0$ with $\Prob(\sum \tilde{Y}_j = a_i) \le 1$ and $\Prob(\sum Y_j = a_i)^{-1} \le e^{\frac{1}{2}\ln(2\pi n) + 1}$. From~\eqref{eq:F0-bottom}, the $J_{\le}$ term is $\le 2 C_B t\rhoD = o(1)$. Since $x n_{>} \ge \frac{1}{2}a_i \ge \frac{1}{8}s_{\max}$ and $t \ge q_p$ implies $\theta' s_{\max} \ge (2 - o(1))\ln k \ge (\frac{2}{3} - o(1))\ln n$, Lemma~\ref{lem:overcap} supplies the negative surplus $-0.038\rhoD\theta'\cdot\frac{1}{8}s_{\max} \le -0.003\rhoD\ln n$, which dominates $\frac{1}{2}\ln(2\pi n) + 2$ since $\rhoD \ge \sqrt{\ln n} \to \infty$. This proves~(2).

\smallskip\noindent\textbf{Step~5 (Summation at $i = 1$).}
Since $B_1 > s_{\max}$ (Step~0), evaluating at $i = 1$ gives $\ln\Exp[e^{t C}\bfone_{\max M < r_0}] \le \lambda'(e^t - 1) + \frac{2 s_{\max}}{n}\sum_{i=1}^{k-1}\Delta\Lambda_i + \sum_{i=1}^{k-1}\Delta c_i$. Writing $m := k - i + 1 \ge 2$ (the base row $i = k$, $m = 1$ has $c_k = 0$ and does not enter the sum, so $\Sigma_i \ge \frac{1}{20}s_{\max} > 0$ on every summed bottom row) and $m_* := \lfloor s_{\max}/(\kappa C_B\rhoD)\rfloor$, we bound the sums as follows.
\begin{enumerate}[label=\textup{\arabic*.},nosep]
\item \emph{Additive constant $c_1 = \sum_{i=1}^{k-1}\Delta c_i$:}
On bottom rows ($2 \le m \le k_{\mathrm{bot}}$, $\Sigma_i \ge \frac{1}{20}s_{\max}$):
\begin{align*}
\sum_{m=2}^k \frac{t\mu_i}{\Sigma_i} &\;\le\; \frac{20 t}{s_{\max}}\left(m_* C_B\rhoD + \sum_{m > m_*}^k \frac{s_{\max}}{\kappa m}\right) \;=\; O\!\left(\frac{t\ln k}{\kappa}\right) \;=\; O(p\ln n),\\
\sum_{m=2}^k (t\mu_i)^2 &\;\le\; t^2\left(m_*(C_B\rhoD)^2 + \sum_{m > m_*}^k \frac{s_{\max}^2}{\kappa^2 m^2}\right)\\
&\;\le\; \frac{2 C_B}{\kappa} t^2 s_{\max}\rhoD \;=\; O(C_B p\rhoD\ln n),\\
\sum_{m=2}^k \frac{t^2\mu_i^3}{\Sigma_i} &\;=\; O\bigl(C_B^2 p^2\rhoD^2 + p^2\ln n\bigr),\\
\sum_{m=2}^k \frac{t\mu_i(1 + \mu_i^2)}{\Sigma_i^2} &\;=\; O\!\left(\frac{p\ln n}{s} + \frac{C_B^2 p\rhoD^2}{s}\right).
\end{align*}
On top rows ($k_{\mathrm{top}} \le 2 h/s_{\max}$, $n_i \ge n/13$), $\sum_{i=1}^{k_{\mathrm{top}}}(\frac{1}{2}\ln(2\pi a_i) + 1 + 3t\frac{a_i s_{\max}}{n_i}) = O(\frac{\ln n}{s} + \frac{\ln k}{k}) h$.
\item \emph{Linear-drift integral bound:} Setting $\bar{a}_{i+1} := 2 F_1^{(i+1)}/n_{i+1}$, we have $|\delta_i^{\mathrm{lin}}| \le t\frac{|a_i - \bar{a}_{i+1}| + 1}{n_i} + (\theta' - t)\frac{\bar{a}_{i+1}}{n_i} + \varepsilon_{i+1}\gamma_{i+1}^0(1 - x)$. The $(\theta' - t)$ term contributes $O(t^2\rhoD(\ln k)^2) = o(1)$, and the $\varepsilon_{i+1}$ term contributes $O(C_B\rhoD t^2\varepsilon_{\max}^2 s_{\max}^2) = o(1)$. For the main part, since $|a_i - \bar{a}_{i+1}| \le 2 t_{\mathrm{cap}} + r_i + \min(s_{\max}, \frac{s_{\max} h}{n_{i+1}}) + 1$ and $n_i/n_{i+1} \le 5$, the integral bound $a_i/n_{i+1}^2 \le 5\int_{n_{i+1}}^{n_i} u^{-2}\,du$ gives $\sum_{i=1}^{k-1} a_i(a_i - \bar{a}_{i+1})^2 \le O(n t_{\mathrm{cap}}^2) + 84 s_{\max}^2 h$. Multiplying by $\frac{C_B\rhoD t^2}{n}$ yields $O(C_B p\rhoD\ln n) + O(\frac{C_B\rhoD(\ln k)^2}{n}) h$.
\item \emph{Remaining $\Delta\Lambda_i$ terms multiplied by $\frac{2 s_{\max}}{n}$:}
The cubic term $8 t^3(\mu_i + 5)x^2\binom{n_i}{2}$ satisfies $x^2\binom{n_i}{2} \le \frac{1}{2}a_i^2 \le \frac{1}{2}s_{\max}^2$ and $\sum_{m=1}^k \mu_i \le O(s_{\max}\ln k/\kappa)$, so multiplying by $\frac{2 s_{\max}}{n}$ contributes $O(t^3 s_{\max}^2 + \frac{t^3 s_{\max}^4\ln k}{n}) = O(p(\ln n)^2 + \frac{(\ln k)^4}{k}) = o(1)$; the cross term and $a_i = 1$ terms contribute $O(\frac{(\ln k)^3}{k}) + O(\frac{s_{\max}(\ln k)^2}{n^2})h$; the $C_{\mathrm{vr}}$ and $C_{\mathrm{n1}}$ terms contribute $O(p\ln n + (\ln k)^3/k) = o(1)$.
\end{enumerate}
Combining these bounds proves~\eqref{eq:e1-bulk} and~\eqref{eq:e1-het}.
\end{proof}

% =====================================================================
\section{Light Tables for \texorpdfstring{$p \ge n^{-0.15}$}{p >= n\textasciicircum(-0.15)}}
\label{sec:engine2}
% =====================================================================

We now treat light tables in the upper range
\begin{equation}\label{eq:engine2-range}
n^{-0.15} \;\le\; p(n) \;\le\; \frac{2 - \varepsilon}{\ln n}.
\end{equation}
Throughout~\eqref{eq:engine2-range}, we have $s_{\max} = (1 + o(1))\frac{2\ln k}{q_p} \le O(n^{0.15}\ln n)$ and $k \ge \Omega(n^{0.85}/\ln n)$, so
\[
k^2\,\frac{(e^4 s_{\max}^2 / n)^3}{3!} \;=\; O\!\left(\frac{s_{\max}^4}{n}\right) \;=\; O\!\left(n^{-0.40}(\ln n)^4\right) \;\ll\; n^{-1/4},
\]
so that $r_0 = 3$. Every light table $L$ ($\max L < 3$) therefore has entries in $\{0, 1, 2\}$, and its overlap count is the scalar $C(L) = N_2(L) := |\{(i, j) : \ell_{ij} = 2\}|$.

\begin{theorem}[Light tables, $p \ge n^{-0.15}$]\label{thm:engine2}
Let $n^{-0.15} \le p(n) \le \frac{2 - \varepsilon}{\ln n}$. Let $a' = (a'_1, \dots, a'_k) \in [0, s_{\max}]^k$ and $b' = (b'_1, \dots, b'_k) \in [0, s_{\max}]^k$ be integer vectors summing to $n' \in [n/2, n]$. Set $F'_1 := \sum_i \binom{a'_i}{2}$, $F'_2 := \sum_j \binom{b'_j}{2}$, and $\lambda' := \frac{F'_1 F'_2}{\binom{n'}{2}}$. Then uniformly over all such $(a', b')$ and every tilt $t \in (0, \theta_0]$,
\begin{equation}\label{eq:engine2-bound}
\Exp_{a', b'}\!\left[e^{t N_2(L)}\bfone_{\max L < 3}\right] \;\le\; \bigl(1 + o(1)\bigr)\exp\!\bigl(\lambda'(e^t - 1)\bigr).
\end{equation}
\end{theorem}

\begin{proof}
Set $\lambda_{\max} := \frac{s_{\max}^2}{2}$ (so $\lambda' \le \lambda_{\max}$), $C_{\max} := \lfloor 10\lambda_{\max}\rfloor$, $\Delta_Q := s_{\max}^2$, and $Q_{\max} := \frac{n' s_{\max}}{(\ln n)^2}$.

\smallskip\noindent\emph{Step~1 (Centring).}
Set $x_i := a'_i - 1$, $y_j := b'_j - 1$, $\bar{x} := \frac{2 F'_1}{n'}$, $\bar{y} := \frac{2 F'_2}{n'}$, and define $Q_0(\tau') := \sum_{i, j} \ell'_{ij}(x_i - \bar{x})(y_j - \bar{y})$. Direct expansion using $\sum_j \ell'_{ij} = a'_i$, $\sum_i \ell'_{ij} = b'_j$, and $\sum_i a'_i(x_i - \bar{x}) = \sum_j b'_j(y_j - \bar{y}) = 0$ gives
\begin{equation}\label{eq:centered-bilinear}
\sum_{i, j} \ell'_{ij}(a'_i - 1)(b'_j - 1) \;=\; \frac{4 F'_1 F'_2}{n'} + Q_0(\tau') \;=\; 2\lambda'(n' - 1) + Q_0(\tau'),
\qquad
\Exp[Q_0(\tau')] \;=\; 0.
\end{equation}
Swapping two vertices in rows $(i_1, i_2)$ and columns $(j_1, j_2)$ changes $Q_0$ by $(x_{i_1} - x_{i_2})(y_{j_2} - y_{j_1})$, whose magnitude is at most $(\max a'_i - \min a'_i)(\max b'_j - \min b'_j) \le s_{\max}^2 = \Delta_Q$.

\smallskip\noindent\emph{Step~2 (The events $E_0(m)$).}
For each integer $0 \le m \le C_{\max}$, define
\[
E_0(m) \;:=\; \Bigl\{\tau' :\; \max L(\tau') \le 2,\;\; N_2(\tau') = m,\;\; |Q_0(\tau')| \le Q_{\max} - m\Delta_Q\Bigr\}.
\]
Since $C_{\max}\Delta_Q / Q_{\max} = O(s_{\max}^3(\ln n)^2 / n') = O(n^{-0.55}(\ln n)^5) \to 0$, every light table $\tau'$ (with $\max L(\tau') \le 2$) satisfying $N_2(\tau') \le C_{\max}$ outside $E_0 := \bigcup_{m=0}^{C_{\max}} E_0(m)$ has $|Q_0(\tau')| \ge \frac{1}{2}Q_{\max}$. By McDiarmid's inequality for random permutations~\cite[\S3.2]{McDiarmid1998} (see also~\cite{McDiarmid2002}, giving tail $2\exp(-2 t^2/(n' c^2))$ for transposition-Lipschitz constant $c = \Delta_Q$, so at $t = Q_{\max}/2$ the exponent $Q_{\max}^2/(8 n'\Delta_Q^2)$ below is conservative by a factor of~$4$),
\begin{align*}
\Prob\bigl(\max L \le 2,\, N_2 \le C_{\max},\, \tau' \notin E_0\bigr) &\;\le\; 2\exp\!\left(-\frac{Q_{\max}^2}{8 n'\Delta_Q^2}\right) \;=\; 2\exp\!\left(-\frac{n'}{8 s_{\max}^2(\ln n)^4}\right)\\
&\;=\; 2\exp\!\left(-\Omega\!\left(\frac{n^{0.70}}{(\ln n)^6}\right)\right).
\end{align*}
Because $t C_{\max} = O(p s_{\max}^2) = O(n^{0.15}(\ln n)^2) \ll n^{0.70}/(\ln n)^6$, the light-table tail outside $E_0$ satisfies $\Exp[e^{t N_2}\bfone_{\max L \le 2,\, N_2 \le C_{\max},\, \tau' \notin E_0}] = o(1)$.

\smallskip\noindent\emph{Step~3 (Switching).}
For $1 \le m \le C_{\max}$, a forward switching from $\tau \in E_0(m)$ selects a $2$-cell $(i, j)$ and one of its two vertices $v \in A'_i \cap B'_j$ ($2m$ choices), selects a vertex $w$ in a $1$-cell $(i', j')$ with $i' \neq i$, $j' \neq j$, $\ell_{i, j'} = \ell_{i', j} = 0$, and swaps $\tau(v) \leftrightarrow \tau(w)$, producing $\tau'$ with $N_2(\tau') = m - 1$ and $\max L' \le 2$. Because a single transposition changes $|Q_0|$ by at most $\Delta_Q$ while the cutoff threshold $Q_{\max} - m\Delta_Q$ rises by $+\Delta_Q$, every forward switching maps $E_0(m)$ into $E_0(m - 1)$. A backward switching from $\tau' \in E_0(m - 1)$ chooses a $1$-cell $(i, j)$ (vertex $u$), a $1$-cell $(i, j')$ ($j' \neq j$, vertex $v$), and a $1$-cell $(i', j)$ ($i' \neq i$, vertex $w$) with $\ell'_{i', j'} = 0$ and swaps $\tau'(v) \leftrightarrow \tau'(w)$. Double counting yields $\sum_{\tau \in E_0(m)} F_2(\tau) \le \sum_{\tau' \in E_0(m - 1)} B_2(\tau')$. Here $F_2(\tau) \ge 2 m(n' - 2m - 2 s_{\max}^2) = 2 m n'(1 - O(s_{\max}^2/n'))$, while~\eqref{eq:centered-bilinear} gives $B_2(\tau') \le \sum_{i, j}\ell'_{ij}(a'_i - 1)(b'_j - 1) \le 2\lambda'(n' - 1) + Q_{\max}$ on $E_0(m - 1)$. Setting $P(m) := \Prob(E_0(m))$, we obtain
\[
\frac{P(m)}{P(m - 1)} \;\le\; \frac{\alpha'_2}{m},
\qquad
\alpha'_2 \;:=\; \frac{2\lambda'(n' - 1) + Q_{\max}}{2 n'(1 - O(s_{\max}^2/n'))} \;=\; \lambda'\left(1 + O\!\left(\frac{s_{\max}^2}{n'}\right)\right) + O\!\left(\frac{s_{\max}}{(\ln n)^2}\right).
\]

\smallskip\noindent\emph{Step~4 (Chebyshev's inequality).}
Let $Q(m) := e^{-\alpha'_2}(\alpha'_2)^m / m!$. Then $\Phi(m) := P(m)/Q(m)$ is non-increasing on $\{0, \dots, C_{\max}\}$ while $e^{t m}$ is increasing. By Chebyshev's sum inequality,
\[
\Exp\!\left[e^{t N_2}\bfone_{E_0}\right] \;=\; \sum_{m=0}^{C_{\max}} Q(m)\Phi(m) e^{t m} \;\le\; \frac{\Prob(E_0)}{\Prob_{\Pois(\alpha'_2)}(X \le C_{\max})}\,\Exp_{\Pois(\alpha'_2)}\!\left[e^{t X}\bfone_{X \le C_{\max}}\right].
\]
Since $\alpha'_2 \le 1.01\lambda_{\max}$ and $C_{\max} = \lfloor 10\lambda_{\max}\rfloor$, Poisson Chernoff gives $\Prob_{\Pois(\alpha'_2)}(X > C_{\max}) \le e^{-12\lambda_{\max}} = o(1)$, while
\[
(\alpha'_2 - \lambda')(e^t - 1) \;=\; O\!\left(\frac{p s_{\max}^4}{n'} + \frac{p s_{\max}}{(\ln n)^2}\right) \;=\; O\!\left(n^{-0.55}(\ln n)^4 + \frac{1}{\ln n}\right) \;=\; o(1),
\]
giving $\Exp[e^{t N_2}\bfone_{E_0}] \le (1 + o(1))\exp(\lambda'(e^t - 1))$.

\smallskip\noindent\emph{Step~5 (Upper tail $\max L \le 2$, $N_2 > C_{\max}$).}
For $C_{\max} < N_2 \le n'/100$ with $\max L \le 2$, repeating the switching without the $Q_0$-cutoff (using $B_2(\tau') \le n' s_{\max}^2 = 2\lambda_{\max} n'$ and $F_2(\tau) \ge \frac{4}{3} m n'$) yields $\Prob(\max L \le 2,\, N_2 = m) \le (3\lambda_{\max})^m / m!$. Since $\frac{3 e^{1 + t}}{10} < 0.85$, summing over $m > C_{\max}$ gives $\sum_{m = C_{\max} + 1}^{\lfloor n'/100\rfloor} (3\lambda_{\max} e^t)^m / m! = e^{-\Omega(\lambda_{\max})} = o(1)$. For $\max L \le 2$ and $N_2 > n'/100$, setting $q := \lceil n'/100\rceil$, choosing $q$ cells of size $2$ and $2$ vertices per cell gives $\Prob(\max L \le 2,\, N_2 \ge q) \le \Exp[\binom{N_2}{q}] \le \frac{k^{2q}}{q!}\frac{s_{\max}^{4q}}{2^q(n' - 2q)^{2q}} \le (O(s_{\max}^2/n'))^q = e^{-\Omega(n\ln n)}$, whereas $e^{t N_2} \le e^{t n'/2} = e^{O(p n)}$, contributing $o(1)$. Summing Steps~2, 4, and~5 completes the proof.
\end{proof}

\begin{remark}[Range of Theorem~\ref{thm:engine2}]\label{rem:overlap}
The proof of Theorem~\ref{thm:engine2} works for $p(n) \ge n^{-\beta}$ with any fixed $\beta < 3/16$. Here $r_0 = 3$ requires $s_{\max}^4/n = n^{4\beta - 1 + o(1)} \ll n^{-1/4}$ ($\beta < 3/16$), Step~2 requires $s_{\max}^3/n = n^{3\beta - 1 + o(1)} \to 0$ ($\beta < 1/3$), and the exponent $n^{1 - 2\beta - o(1)}$ in McDiarmid's inequality dominates $t C_{\max} = n^{\beta + o(1)}$ whenever $\beta < 1/3$.
\end{remark}

\begin{corollary}[Region~I]\label{cor:region1}
Fix $\varepsilon \in (0, 2)$ and let $n^{-2/3}(\ln n)^2 \ll p(n) \le \frac{2 - \varepsilon}{\ln n}$. Uniformly over all $(a, b) \in \calT^2$,
\[
\Exp\!\left[R(C)\bfone_{\max M < r_0} \;\middle|\; a, b\right] \;\le\; 1 + o(1).
\]
\end{corollary}

\begin{proof}
Combine Proposition~\ref{prop:envelope} with Theorem~\ref{thm:engine1}(3) for $p \le (\ln n)^{-3}$ and with Theorem~\ref{thm:engine2} for $p \ge n^{-0.15}$.
\end{proof}

% =====================================================================
\section{Pairs With Large Intersections}
\label{sec:landscape}
% =====================================================================

Let $n^{-2/3}(\ln n)^2 \ll p(n) \le \frac{2 - \varepsilon}{\ln n}$. We divide the pairs $(\sigma, \tau)$ of colourings with profiles in $\calT$ into three regions, which do not depend on the labelling of the classes. The cutoff $r_0$ is defined in~\eqref{eq:r0-def}.
\begin{itemize}[nosep]
\item \textbf{Region~I (light tables):} $\max_{i, j} m_{ij} < r_0$ (bounded by $1 + o(1)$ in Corollary~\ref{cor:region1}).
\item \textbf{Region~II (nearly equal pairs, $\calN_{0.25}$):} there exists $\pi \in S_k$ with $M_{\mathrm{mov}}(\pi) := n - \sum_{i=1}^k m_{i, \pi(i)} \le 0.25 n$.
\item \textbf{Region~III (the rest):} $\max_{i, j} m_{ij} \ge r_0$ and $(\sigma, \tau) \notin \calN_{0.25}$.
\end{itemize}
Because $r_0 / s \to 0$ (Lemma~\ref{lem:r0-bounds}(3) and $r_0 = 3$ for $p \ge n^{-0.15}$), every table in Region~I satisfies $\sum_i m_{i, \pi(i)} \le k(r_0 - 1) = o(n) < 0.75 n$, so Regions~I and~II are disjoint for all sufficiently large $n$.

% ---------------------------------------------------------------------
\subsection{Region~II: Nearly Equal Pairs}
\label{subsec:region2}
% ---------------------------------------------------------------------

For any fixed tame $\sigma$ (profile $a \in \calT$) and each unordered tame $\tau \in \calN_{0.25}(\sigma)$, orient $\tau$ so that $\pi = \mathrm{id}$ maximises $\sum_{i=1}^k m_{ii}$ (summing over all optimal labellings in case of ties only overcounts), whence $M^{\mathrm{tot}} := n - \sum_{i=1}^k m_{ii} \le 0.25 n$.

\begin{theorem}[Entries off an optimal matching]\label{thm:opt-match}
For any nonnegative matrix $M = (m_{ij})_{i, j=1}^k$ with row sums $a_i$ and column sums $b_j$, if $\pi = \mathrm{id}$ maximises $\sum_{i=1}^k m_{i, \pi(i)}$ over $\pi \in S_k$, then $3 m_{ij} \le a_i + b_j$ for every $i \neq j$ (and hence $m_{ij} \le \frac{2}{3}s_{\max}$ for tame profiles).
\end{theorem}

\begin{proof}
Swapping $i$ and $j$ in $\pi = \mathrm{id}$ yields $m_{ii} + m_{jj} \ge m_{ij} + m_{ji} \ge m_{ij}$. Since $m_{ii} \le a_i - m_{ij}$ and $m_{jj} \le b_j - m_{ij}$, adding gives $a_i + b_j - 2 m_{ij} \ge m_{ij}$.
\end{proof}

\begin{theorem}[Region~II]\label{thm:region2}
Fix $\varepsilon \in (0, 2)$ and let $n^{-2/3}(\ln n)^2 \ll p(n) \le \frac{2 - \varepsilon}{\ln n}$. For every integer $k$ satisfying $q_p s = 2\ln k + o(1)$ and uniformly over every colouring $\sigma$ with profile $a \in \calT$,
\begin{equation}\label{eq:region2-bound}
\sum_{\substack{\tau\text{ tame, unordered} \\ \tau \in \calN_{0.25}(\sigma)}} \Prob_{G(n, M)}(\tau\text{ proper} \mid \sigma\text{ proper}) \;\le\; \exp\bigl((1 + o(1))s\bigr).
\end{equation}
Consequently, for any sequence $\delta_n \to 0$ dominating the $o(1)$ error in~\eqref{eq:region2-bound} with $\delta_n s \to \infty$ (and in particular whenever $x_{\mathrm{tame}}(k; M) \ge (1 + \delta)s$ for any fixed $\delta > 0$), whenever $x_{\mathrm{tame}}(k; M) := \ln\Exp_{G(n, M)}[Z_{\mathrm{tame}}(k)] \ge (1 + \delta_n)s$ (resp.\ $\ln\Exp_{G(n, M)}[Z_{\mathrm{eq}}(k)] \ge (1 + \delta_n)s$), Region~II contributes at most $\exp((1 + o(1))s - x_{\mathrm{tame}}(k; M)) = o(1)$ (resp.\ the same with $\ln\Exp_{G(n, M)}[Z_{\mathrm{eq}}(k)]$) to $\Exp[Z^2]/\Exp[Z]^2$.
\end{theorem}

\begin{proof}
In $G(n, m)$, $\Prob(\tau\text{ proper} \mid \sigma\text{ proper}) = \binom{N - F_1 - E_{\mathrm{new}}}{m}/\binom{N - F_1}{m} \le (1 - p)^{E_{\mathrm{new}}}$, where $E_{\mathrm{new}} = F_2 - C = \sum_{j=1}^k E_{\mathrm{new}}^{(j)}$ and $E_{\mathrm{new}}^{(j)} = \frac{1}{2}(b_j^2 - \sum_i m_{ij}^2)$. Define the cutoff
\begin{equation}\label{eq:r1-def}
r_1 \;:=\; \max\bigl(500,\; \lceil s / (\ln k)^2 \rceil\bigr).
\end{equation}
Across $n^{-2/3}(\ln n)^2 \ll p \le \frac{2 - \varepsilon}{\ln n}$, we have $r_1 \ge 500$, $\frac{e s_{\max}}{r_1} \le 3(\ln k)^2$ in both branches of the maximum, and $q_p r_1 / 2 = \max(250 q_p,\, \frac{1 + o(1)}{\ln k}) = O(1/\ln n) \to 0$.

For each column $j$, partition its off-diagonal movers $e_j^{\mathrm{tot}} := b_j - m_{jj}$ into medium off-diagonal cells $H_{\mathrm{off}}$ ($r_1 \le m_{ij} \le \frac{2}{3}s_{\max}$, $i \neq j$, column sum $c_j$, row sum $H_{\mathrm{out}, i}$) and light off-diagonal movers ($1 \le m_{ij} < r_1$, $i \neq j$, column sum $e_j := e_j^{\mathrm{tot}} - c_j$, row sum $d_i := a_i - m_{ii} - H_{\mathrm{out}, i}$, total $M := \sum_j e_j = \sum_i d_i \le 0.25 n$). From $b_j = m_{jj} + c_j + e_j$, $\sum_{\mathrm{light}} m_{ij}^2 \le r_1 e_j$, and Theorem~\ref{thm:opt-match} ($m_{ij} \le \frac{2}{3}s_{\max}$ on $H_{\mathrm{off}}$), we have
\begin{equation}\label{eq:col-e-unif}
E_{\mathrm{new}}^{(j)} \;\ge\; \left(b_j - \frac{e_j^{\mathrm{tot}}}{2} - \frac{r_1}{2}\right) e_j + \frac{1}{6}s\bigl(1 - o(1)\bigr) c_j.
\end{equation}
Since $q_p s = 2\ln k + o(1)$, each cell $(i, j) \in H_{\mathrm{off}}$ receives energy $(1 - p)^{\frac{1}{6}s(1 - o(1)) m_{ij}} \le k^{-\frac{1}{3}(1 - o(1))m_{ij}}$, which we split into three parts (as $0.03 + 0.15 + 0.15 = 0.33 < 1/3$):
\[
k^{-\frac{1}{3}(1 - o(1)) m_{ij}} \;\le\; k^{-0.03 m_{ij}} \cdot k^{-0.15 m_{ij}} \cdot k^{-0.15 m_{ij}} \cdot k^{o(m_{ij})}.
\]
Because $\frac{e s_{\max}}{r_1} \le 3(\ln k)^2$, for all sufficiently large $n$ we have $\frac{e s_{\max}}{r_1} k^{-0.03 + o(1)} \le k^{-0.02}$, and since $r_1 \ge 500$ gives $(k^{-0.02})^{r_1} \le k^{-10}$, summing over all $H_{\mathrm{off}}$ with only the $k^{-0.03}$ share yields
\[
\sum_{H_{\mathrm{off}}}\prod_{(i, j) \in H_{\mathrm{off}}}\binom{a_i}{m_{ij}} k^{-(0.03 - o(1))m_{ij}}
\;\le\; \exp\!\left(k^2 \sum_{m = r_1}^{\lfloor \frac{2}{3}s_{\max}\rfloor} k^{-0.02 m}\right) \;=\; 1 + O(k^{-8}) \;=\; 1 + o(1).
\]
Fix $H_{\mathrm{off}}$ and set $a''_i := a_i - H_{\mathrm{out}, i}$. The light movers satisfy $d_j = e_j + c_j - H_{\mathrm{out}, j} + (a_j - b_j)$ and combinatorial count at most $\bigl(\prod_j \binom{a''_j}{d_j}\bigr)\frac{M!}{\prod_j e_j!}$. We split $M$ at $M_0 := s k^{0.14}$.

\medskip\noindent\textbf{Subregion~II-A ($0 \le M \le s k^{0.14}$).}
The $M = 0$ term contributes at most $1$ (for each fixed $H_{\mathrm{off}}$). For $1 \le M \le s k^{0.14}$, set $u := M/n \le k^{-0.86}$, $v := M k \le s k^{1.14}$, and define the $a$-dependent column parameter
\[
y_j \;:=\; v\,(1 - p)^{a_j - r_1/2} \;=\; v k^{-2}\bigl(1 + o(1)\bigr) e^{q_p(s - a_j)}
\qquad (j \in [k]).
\]
Note that $y_j$ depends only on the \emph{fixed} profile $a \in \calT$ (and not on $d_j$, $e_j$, or $b_j$). Because $|q_p(s - a_j)| \le q_p t_{\mathrm{cap}} \le 2$ for every $j \in [k]$, applying the elementary inequality $e^z \le 1 + z + 2 z^2$ ($z \in [-2, 2]$) together with $\sum_j (s - a_j) = 0$ and the $L^2$ budget $\sum_j (s - a_j)^2 \le \frac{2 k}{q_p}$ for $a \in \calT$ yields
\begin{equation}\label{eq:l2-cluster-avg}
\frac{1}{k}\sum_{j=1}^k e^{q_p(s - a_j)} \;\le\; 1 + \frac{2 q_p^2}{k}\sum_{j=1}^k (s - a_j)^2 \;\le\; 1 + 4 q_p \;=\; 1 + o(1),
\end{equation}
so $\sum_{j=1}^k y_j = M(1 + o(1))$ and uniformly $q_p y_j \le (1 + o(1)) e^2 q_p s k^{-0.86} = O(k^{-0.86}\ln k) = o(1)$. With $a \in \calT$ and $H_{\mathrm{off}}$ fixed, we sum freely over pairs $(d_j, e_j)$ compatible with $b_j = a_j + e_j - d_j + c_j - H_{\mathrm{out}, j} \in [s_{\min}, s_{\max}]$ in each column $j \in [k]$ (carrying $k^{-0.15(c_j + H_{\mathrm{out}, j})}$):
\begin{itemize}[nosep]
\item \emph{$e_j^{\mathrm{tot}} \le s/6$, $0 \le e_j \le r_1$:}
If $c_j = H_{\mathrm{out}, j} = 0$, then $a''_j = a_j$ and $b_j = a_j + e_j - d_j \in [s_{\min}, s_{\max}]$, so $d_j = e_j + (a_j - b_j) \le r_1 + 2 t_{\mathrm{cap}}$ and hence $q_p d_j \le q_p r_1 + 2 q_p t_{\mathrm{cap}} \le o(1) + 4(1 - \eta_0) < 4$ for all sufficiently large $n$. Moreover, $b_j - \frac{e_j}{2} - \frac{r_1}{2} = a_j - d_j + \frac{e_j - r_1}{2} \ge a_j - d_j - \frac{r_1}{2}$, so~\eqref{eq:col-e-unif} yields
\[
v^{e_j}(1 - p)^{E_{\mathrm{new}}^{(j)}} \;\le\; \bigl(v(1 - p)^{a_j - r_1/2} e^{q_p d_j}\bigr)^{e_j} \;=\; \bigl(y_j e^{q_p d_j}\bigr)^{e_j}.
\]
Summing over $e_j \in [0, r_1]$ first gives $\sum_{e_j = 0}^{r_1} \frac{(y_j e^{q_p d_j})^{e_j}}{e_j!} \le \exp(y_j e^{q_p d_j})$. By convexity of $z \mapsto e^z$ on $[0, 4]$, $e^{q_p d_j} \le 1 + \frac{e^4 - 1}{4} q_p d_j \le 1 + 14 q_p d_j$, whence $\exp(y_j e^{q_p d_j}) \le e^{y_j}(e^{14 q_p y_j})^{d_j}$. Summing next over $d_j$ yields at most
\[
e^{y_j}\bigl(1 + u e^{14 q_p y_j}\bigr)^{a_j} \;\le\; \exp\!\bigl(y_j + a_j u(1 + o(1))\bigr),
\]
since $14 q_p y_j = O(k^{-0.86}\ln k) = o(1)$.
If instead $c_j + H_{\mathrm{out}, j} > 0$ (hence $c_j + H_{\mathrm{out}, j} \ge r_1$), then $b_j \ge s_{\min}$ and $e_j^{\mathrm{tot}} \le s/6$ give $b_j - \frac{e_j^{\mathrm{tot}}}{2} - \frac{r_1}{2} \ge (\frac{11}{12} - o(1))s$ independently of $d_j$, so summing over $d_j$ and $e_j$ gives at most $(1 + u)^{a''_j} k^{-0.15(c_j + H_{\mathrm{out}, j})} \exp(v k^{-11/6 + o(1)})$; since $v k^{-11/6 + o(1)} \le s k^{-0.69}$ is negligible compared with the exponent of $k^{-0.15(c_j + H_{\mathrm{out}, j})} \le \exp(-0.15\max(500\ln k, s/\ln k))$, this is at most $k^{-10}(1 + u)^{a_j}$.
\item \emph{$e_j^{\mathrm{tot}} \le s/6$, $r_1 < e_j \le s/6$:} Again $b_j - \frac{e_j^{\mathrm{tot}}}{2} - \frac{r_1}{2} \ge (\frac{11}{12} - o(1))s$ independently of $d_j$, so summing over $d_j$ gives $(1 + u)^{a''_j} \le (1 + u)^{a_j}$, and using $e_j! \ge (r_1/e)^{e_j}$ bounds each ratio by $\frac{e s k^{-0.693 + o(1)}}{r_1} \le 3(\ln k)^2 k^{-0.693 + o(1)} \le k^{-0.68}$, summing to at most $2 k^{-340}(1 + u)^{a_j} \ll k^{-10}(1 + u)^{a_j}$.
\item \emph{$e_j^{\mathrm{tot}} > s/6$:} For each of the at most $(s_{\max} + 1)^2$ pairs $(d_j, e_j)$, write $e_j = \gamma s$, $c_j = \zeta s$, $H_{\mathrm{out}, j} = \eta s$ ($\gamma + \zeta \in (1/6, 1 + o(1)]$). Since $d_j \ge (\gamma + \zeta - \eta)_+ s - 2 t_{\mathrm{cap}}$, $|q_p(b_j - s)| \le 2$, $s^{e_j}/e_j! \le e^s$, and $k^{1.72 t_{\mathrm{cap}}} = \exp(O(s)) = \exp(O(1/\ln k)\cdot s\ln k)$, the $k$-exponent per $s$ is $F(\gamma, \zeta, \eta) + o(1)$ (absorbing the $o(1)$ slack in $\gamma + \zeta \le 1 + o(1)$ into the $o(1)$ term), where
\begin{align*}
F(\gamma, \zeta, \eta) &\;:=\; \gamma(\gamma + \zeta) - 0.86\gamma - 0.86(\gamma + \zeta - \eta)_+ - 0.15\zeta - 0.15\eta\\
&\;\le\; -0.01(\gamma + \zeta) + o(1) \;\le\; -\frac{1}{600} + o(1).
\end{align*}
Summing over $(d_j, e_j)$ contributes at most $\exp(-\frac{1}{700}s\ln k) \ll k^{-10}$ per column.
\end{itemize}
Combining all cases in column $j$ gives at most $(1 + 3 k^{-10})\exp(y_j + a_j u(1 + o(1)))$. Multiplying over all $k$ columns yields $(1 + o(1))\exp(\sum_j y_j + n u(1 + o(1))) = (1 + o(1))\exp(2 M(1 + o(1)))$. Multiplying by $M!(uv)^{-M} \le \sqrt{3\pi M}(s/(eM))^M$ and summing over $1 \le M \le \lfloor s k^{0.14}\rfloor$ (plus the $M = 0$ term) yields
\[
1 + \sum_{M = 1}^{\lfloor s k^{0.14}\rfloor}\sqrt{3\pi M}\left(\frac{s}{M}e^{1 + o(1)}\right)^M \;\le\; \exp\bigl((1 + o(1))s\bigr).
\]

\medskip\noindent\textbf{Subregion~II-B ($s k^{0.14} < M \le 0.25 n$).}
Set $\alpha := M/n \in (k^{-0.86}, 0.25]$ and $L_\alpha := \ln(1/\alpha) \in [\ln 4,\, 0.86\ln k]$. Partition $[k] = I_1 \cup I_2 \cup I_3^*$ via the thresholds
\[
I_1 := \{j : e_j^{\mathrm{tot}} \le 0.1 s\},
\quad
I_3^* := \{j : e_j^{\mathrm{tot}} > 0.96 s,\; c_j < 0.02 s,\; H_{\mathrm{out}, j} < 0.02 s\},
\]
and $I_2 := [k] \setminus (I_1 \cup I_3^*)$.
Apply the global multiplier $u = \alpha$ to $I_1 \cup I_2$ as in~\cite{HeckelPanagiotou2023}:
\[
\sum_{\sum_{I_1 \cup I_2} d_j = D_{12}}\prod_{I_1 \cup I_2}\binom{a''_j}{d_j}
\;\le\; \Bigl(\frac{e}{\alpha}\Bigr)^{M_1 + M_2} e^{M_3}\,\alpha^{-\Delta_3},
\qquad \Delta_3 := \sum_{I_3^*}(e_j - d_j).
\]
\begin{enumerate}[label=\textup{\arabic*.},nosep]
\item \emph{On $I_1$:} Writing $(\frac{e}{\alpha})^{M_1}(\frac{M}{e})^{M_1} = (\frac{s k^{0.12}}{M})^{M_1}(M k^{0.88})^{M_1}$ with $(\frac{s k^{0.12}}{M})^{M_1} \le k^{-0.02 M_1}$ gives total contribution at most $k^{-0.02 M_1}\exp(M k^{-0.02 + o(1)})$.
\item \emph{On $I_2$:} Writing $e_j = \gamma_L s$, $c_j = \zeta s$, $H_{\mathrm{out}, j} = \eta s$, $e_j^{\mathrm{tot}} = \gamma s$, the $k$-exponent per $s$ is $-\gamma_L(1 - \gamma) - 0.15(\zeta + \eta)$: if $0.1 < \gamma \le 0.96$, this is $\le -0.04\gamma_L - 0.15\zeta \le -0.04\gamma \le -0.0040$; if $\gamma > 0.96$, then $\max(\zeta, \eta) \ge 0.02$ gives $\le -0.15(0.02) = -0.0030$. Hence every $j \in I_2$ contributes at most $\exp(-0.0029\,s\ln k)$ for all sufficiently large $n$.
\item \emph{On $I_3^*$:} From $a''_j = a_j - H_{\mathrm{out}, j}$ and $a_j = m_{jj} + d_j + H_{\mathrm{out}, j}$, we have $a''_j - d_j = m_{jj} = b_j - e_j^{\mathrm{tot}} < (0.04 + o(1))s$, giving $\binom{a''_j}{d_j} = \binom{a''_j}{m_{jj}} \le \exp(s\Hbin(0.04 + o(1)))$ (where $\Hbin(0.04) = 0.167944$). Also $e_j = \gamma_L s \in [0.94 s, s_{\max}]$ and $e_j - d_j = H_{\mathrm{out}, j} - c_j + (b_j - a_j) \le 0.02 s + (b_j - a_j)_+$. Thus the log-contribution of $j \in I_3^*$ is at most
\begin{equation}\label{eq:I3-exact}
s\Bigl[\underbrace{\gamma_L\ln\!\left(\frac{\alpha}{\gamma_L}\right) + \gamma_L + \Hbin(0.04) - 0.02\ln\alpha}_{=: B(\gamma_L, \alpha)} + o(1)\Bigr] + \frac{q_p(s - b_j)_+}{2} e_j + (b_j - a_j)_+ L_\alpha.
\end{equation}
We split Subregion~II-B at $\alpha = e^{-2.4} \approx 0.090718$ ($L_\alpha = 2.4$):
\begin{itemize}[nosep]
\item \emph{Case~II-B(i) ($\alpha \le e^{-2.4}$, $L_\alpha \ge 2.4$):} Because $(b_j - a_j)_+ \le 2 t_{\mathrm{cap}}$, the term $(b_j - a_j)_+ L_\alpha \le \frac{2 t_{\mathrm{cap}}}{s}\cdot s L_\alpha$ shifts the coefficient of $s L_\alpha$ from $-(\gamma_L - 0.02)$ to $-(\gamma_L - 0.02 - \frac{2 t_{\mathrm{cap}}}{s})$, with $\frac{2 t_{\mathrm{cap}}}{s} = O(1/\ln n) = o(1)$. Meanwhile $\frac{q_p(s - b_j)_+}{2} e_j \le (1 - \eta_0 + o(1))\gamma_L s < \gamma_L s$. Across $\gamma_L \in [0.94, 1]$,
\[
-(\gamma_L - 0.02)(2.4) + 2\gamma_L - \gamma_L\ln\gamma_L + \Hbin(0.04) \;\le\; -0.101893 \;<\; -0.10,
\]
so every $j \in I_3^*$ contributes at most $\exp(-0.095 s)$. Summing over $r = |I_2 \cup I_3^*| \ge 0$ (splitting $M k^{-0.02 + o(1)} = o(M_1) + o(rs)$) yields $o(1)$ since $k e^{-0.09 s} \to 0$.
\item \emph{Case~II-B(ii) ($\alpha \in (e^{-2.4}, 0.25]$, $L_\alpha < 2.4$):} On $[0.94, 1 + o(1)] \times (0, 0.25]$, $\partial B/\partial\gamma_L = \ln(\alpha/\gamma_L) < 0$ and $\partial B/\partial\alpha = (\gamma_L - 0.02)/\alpha > 0$, so $B$ attains its maximum at $(\gamma_L, \alpha) = (0.94, 0.25)$ equal to $-0.109284 < -0.108$ (with the $o(1)$ slack in $\gamma_L \le 1 + o(1)$ only decreasing $B$). Setting $r_3 := |I_3^*|/k$ and splitting $-0.108 r_3 n \le -0.054 r_3 n - 0.054 M_3$, Cauchy--Schwarz with the $L^2$ budget $\sum_j (b_j - s)^2, \sum_j (a_j - s)^2 \le \frac{2k}{q_p}$ and AM--GM ($A = 0.054$, $B = (1 + o(1))\sqrt{q_p/2}$) yield
\[
-0.054 r_3 n + (1 + o(1))n\sqrt{\frac{q_p}{2}\,r_3} \;\le\; \frac{1 + o(1)}{0.432}\,q_p n \;=\; O\!\left(\frac{n}{\ln n}\right),
\]
and $\sum_{I_3^*}(b_j - a_j)_+ L_\alpha \le 4.8\sqrt{2}\,\frac{n}{s\sqrt{q_p}} = o(n)$. Meanwhile $I_1$, $I_2$, and the remaining half of $I_3^*$ pay at most $\exp(-0.054\alpha n + o(n)) \le \exp(-0.004899 n + o(n))$. Summing over $n\cdot 3^k = e^{o(n)}$ choices gives $e^{-\Omega(n)} = o(1)$.
\end{itemize}
\end{enumerate}
Combining Subregions~II-A and~II-B proves~\eqref{eq:region2-bound}.
\end{proof}

% ---------------------------------------------------------------------
\subsection{Region~III: The Remaining Pairs}
\label{subsec:region3}
% ---------------------------------------------------------------------

For any Region~III table $M$ ($\max M \ge r_0$ and $M \notin \calN_{0.25}$), classify every cell with $m_{ij} \ge r_0$ as a \emph{giant cell} if $m_{ij} \ge 0.85 s$ (collection $G$, size $r := |G|$, vertex total $h_G = \alpha_G n$) or a \emph{medium cell} if $r_0 \le m_{ij} < 0.85 s$ (collection $H_{\mathrm{med}}$, vertex total $h_{\mathrm{med}} = \alpha_{\mathrm{med}} n$). Since $0.85 s + 0.85 s > s_{\max}$, $G$ is a partial matching, and $M \notin \calN_{0.25}$ forces $h_G < 0.75 n$. Set $H := G \cup H_{\mathrm{med}}$ ($h := h_G + h_{\mathrm{med}} = \alpha n$, row sums $r_i$, column sums $c_j$) and $L := M - H$ ($\max L < r_0$, $L|_{\mathrm{supp}(H)} = 0$, margins $a'_i = a_i - r_i$, $b'_j = b_j - c_j$, sum $n' = n - h$).

\begin{lemma}[Separating the large entries]\label{lem:g-ineq}
For every such $H$ (a \emph{skeleton}) and $(a, b) \in \calT^2$,
\[
\Exp\!\left[R(C(M))\bfone_{M_{\ge r_0} = H} \;\middle|\; a, b\right] \;=\; P_{\mathrm{exact}}(H)\cdot \Exp_{a', b'}\!\left[R(C(H) + C(L))\bfone_{\max L < r_0,\, L|_{\mathrm{supp}(H)} = 0}\right],
\]
where $P_{\mathrm{exact}}(H) := \frac{(n - h)!}{n!}\bigl(\prod_i \frac{a_i!}{(a_i - r_i)!}\bigr)\bigl(\prod_j \frac{b_j!}{(b_j - c_j)!}\bigr)\bigl(\prod_{(i, j)\in H}\frac{1}{h_{ij}!}\bigr)$. With the strictly convex function $g(x) := x + (1 - x)\ln(1 - x)$ on $[0, 1]$,
\[
\ln P_{\mathrm{exact}}(H) \;\le\; \sum_{(i, j) \in H}\ln\frac{(a_i b_j / n)^{h_{ij}}}{h_{ij}!} + n g(\alpha) - \sum_{i=1}^k a_i g\!\left(\frac{r_i}{a_i}\right) - \sum_{j=1}^k b_j g\!\left(\frac{c_j}{b_j}\right) + \frac{8\ln(e s_{\max})}{s_{\min}}\,h.
\]
\end{lemma}

\begin{proof}
The identity follows by dividing $P(H + L)$ by $P'(L)$. For the $g$-inequality, $\ln\frac{(n)_h}{n^h} = \sum_{t=0}^{h-1}\ln(1 - t/n) \ge \int_0^h \ln(1 - x/n)\,dx = -n g(\alpha)$, while for each row $1 \le r_i \le a_i$, $\ln\frac{(a_i)_{r_i}}{a_i^{r_i}} + a_i g(r_i/a_i) = \sum_{t=0}^{r_i - 1}\int_t^{t+1}\ln(1 + \frac{x - t}{a_i - x})\,dx \le \frac{4\ln(e a_i)}{a_i}r_i$. Summing over rows and columns yields the bound.
\end{proof}

\begin{lemma}[Medium cells and the residual table]\label{lem:secant-residual}
For every skeleton $H = G \cup H_{\mathrm{med}}$ in Region~III ($h_G < 0.75 n$):
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item \emph{(Medium cells.)} Because $\alpha_G < 0.75$, the secant slope $(1 - g(\alpha_G))/(1 - \alpha_G) = 1 - \ln(1 - \alpha_G)$ is at most $1 - \ln(0.25) = 1 + 2\ln 2 < 2.3863 < 3$, giving
\begin{align*}
&n g(\alpha_G + \alpha_{\mathrm{med}}) - \sum_{i=1}^k a_i g\!\left(\frac{r_i}{a_i}\right) - \sum_{j=1}^k b_j g\!\left(\frac{c_j}{b_j}\right)\\
&\qquad \le\; \left[n g(\alpha_G) - \sum_{(i, j)\in G}\!\left(a_i g\!\left(\frac{h_{ij}}{a_i}\right) + b_j g\!\left(\frac{h_{ij}}{b_j}\right)\right)\right] + 2.3863\, h_{\mathrm{med}}.
\end{align*}
\item \emph{(Residual table, $h \le n/2$.)} Let $c_0 := \lfloor\lambda\rfloor$ and $\theta := \Delta\ln R(c_0) \in [q_p, \theta_0]$ be as in Proposition~\ref{prop:envelope}. Dropping $L|_{\mathrm{supp}(H)} = 0$ and applying Theorem~\ref{thm:engine1}(4) (for $p \le (\ln n)^{-3}$) or Theorem~\ref{thm:engine2} (for $p \ge n^{-0.15}$) at tilt $t = \theta$, uniformly over all skeletons $H$ with $h \le n/2$,
\begin{equation}\label{eq:res-half}
\ln\Exp_{a', b'}\!\left[R(C(H) + C(L))\bfone_{\max L < r_0,\, L|_{\mathrm{supp}(H)} = 0}\right] \;\le\; C(H) q_p + o(1) + \varepsilon_{\mathrm{res}}\,h,
\end{equation}
where $\varepsilon_{\mathrm{res}} := O\bigl(\frac{\rhoD(\ln k)^2}{n} + \frac{\ln n}{s} + \frac{\ln k}{k}\bigr)$ for $p \le (\ln n)^{-3}$ and $\varepsilon_{\mathrm{res}} := O(\frac{\ln k}{k})$ for $p \ge n^{-0.15}$.
\item \emph{(Residual table, $h > n/2$.)} Deterministically $C(L) \le \frac{r_0 - 2}{2}n' < \frac{r_0}{4}n$, and
\[
\ln R(C(H) + C(L)) \;\le\; C(H) q_p + \frac{q_p r_0}{4} n + O(s\ln k).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(1) follows from convexity of $g$ on $[\alpha_G, 1]$ and $g \ge 0$ on rows/columns not in $G$. Part~(3) follows from $C(L) < \frac{r_0}{4}n$ and the expansion $\ln R(C) - C q_p = (-1 + 2y - y^2/2 + o(1))p\lambda = O(s\ln k)$ (with $y = C/F \in [0, 1]$).

For~(2), Proposition~\ref{prop:envelope}(1) at $c_0 = \lfloor\lambda\rfloor$ and $\theta = \Delta\ln R(c_0) \in [q_p, \theta_0]$ gives $R(C(H) + C(L)) \le R(c_0)\,e^{\theta(C(H) + C(L) - c_0)}$ pointwise on $C(H) + C(L) \in [0, \min(F_1, F_2)]$. Pulling out the deterministic factor $R(c_0)\,e^{\theta(C(H) - c_0)}$ and applying Theorem~\ref{thm:engine1}(4) (for $p \le (\ln n)^{-3}$) or Theorem~\ref{thm:engine2} (for $p \ge n^{-0.15}$) at tilt $t = \theta$ yields
\begin{align*}
\ln\Exp_{a', b'}\!\left[R(C(H) + C(L))\bfone_{\max L < r_0,\, L|_{\mathrm{supp}(H)} = 0}\right]
&\;\le\; \ln R(c_0) - \theta c_0 + \theta C(H)\\
&\qquad +\; \lambda'(e^\theta - 1) + o(1) + \varepsilon'_{\mathrm{res}} h.
\end{align*}
Adding and subtracting $\lambda(e^\theta - 1)$ and $q_p C(H)$, and applying Proposition~\ref{prop:envelope}(2) ($\ln R(c_0) + \lambda(e^\theta - 1) - \theta c_0 = o(1)$), bounds the right-hand side by
\[
q_p C(H) + (\theta - q_p) C(H) + (\lambda' - \lambda)(e^\theta - 1) + o(1) + \varepsilon'_{\mathrm{res}} h.
\]
Since $\theta - q_p = O(p(F_1 + F_2)/N) = O(p/k)$ and $C(H) \le \frac{s_{\max}}{2} h$, the second term is $O(p s_{\max} h / k) = O(h\ln k / k)$. For the third term, each row satisfies $\binom{a_i}{2} - \binom{a_i - r_i}{2} = \frac{1}{2} r_i(2a_i - r_i - 1) \ge \frac{s_{\min} - 1}{2} r_i$, so $F'_1 \le F_1 - \frac{s_{\min} - 1}{2} h \le F_1\bigl(1 - \frac{h}{n} + O(\frac{h}{n}\frac{t_{\mathrm{cap}}}{s})\bigr)$ (as $F_1 = \frac{n(s - 1)}{2}(1 + O(\frac{1}{s\ln k}))$), and likewise for $F'_2$. Dividing by $\binom{n'}{2}/\binom{n}{2} = (1 - \frac{h}{n})^2(1 - O(\frac{h}{n^2}))$ (for $h \le n/2$) gives $\lambda'/\lambda \le 1 + O(\frac{h}{n}\frac{t_{\mathrm{cap}}}{s})$. Since $e^\theta - 1 = O(p) > 0$, the positive part satisfies $(\lambda' - \lambda)(e^\theta - 1) \le (\lambda' - \lambda)_+(e^\theta - 1) = O(p\lambda\frac{h}{n}\frac{t_{\mathrm{cap}}}{s}) = O(\frac{h\ln k}{k})$. Combining these bounds proves~\eqref{eq:res-half}.
\end{proof}

\begin{theorem}[Region~III]\label{thm:region3}
Fix $\varepsilon \in (0, 2)$ and let $n^{-2/3}(\ln n)^2 \ll p(n) \le \frac{2 - \varepsilon}{\ln n}$. Uniformly over all $(a, b) \in \calT^2$,
\[
\Exp\!\left[R(C(M))\bfone_{M \in \text{Region III}} \;\middle|\; a, b\right] \;=\; o(1).
\]
\end{theorem}

\begin{proof}
Define the tilted cell weight $w_{ij}(m) := \frac{(a_i b_j / n \cdot e^{\varepsilon_{\mathrm{tot}}})^m}{m!} e^{q_p\binom{m}{2}}$ with $\varepsilon_{\mathrm{tot}} := \varepsilon_{\mathrm{res}} + \frac{8\ln(e s_{\max})}{s_{\min}}$, and $L(m) := \ln\bigl(k^2 e^{4m}\max_{i, j} w_{ij}(m)\bigr)$. To keep the factor $n^{-1/4}$ in~\eqref{eq:r0-def} at $m = r_0$ we need $\varepsilon_{\mathrm{tot}}\cdot r_0 \to 0$, and not only $\varepsilon_{\mathrm{tot}} \to 0$. We have
\[
\varepsilon_{\mathrm{tot}}\cdot r_0 \;=\; O\!\left(\frac{\rhoD r_0(\ln k)^2}{n} + \frac{r_0\ln n}{s} + \frac{r_0\ln k}{k} + \frac{r_0\ln(e s_{\max})}{s_{\min}}\right) \;\to\; 0.
\]
Indeed, using Lemma~\ref{lem:r0-bounds}(2) and $k \gg n^{1/3}\ln n$: in the $r_0 = O(\mu)$ branch ($\rhoD = O(\mu)$), this is $O\bigl(\frac{n(\ln k)^2}{k^4} + \frac{\ln n}{k} + \frac{n\ln k}{k^3}\bigr) \to 0$; in the $r_0 = O(\ln n)$ branch with $p < n^{-0.40}$ ($\rhoD = O(\ln n)$, $s \ge \Omega(n^{0.40}\ln n)$), this is $O\bigl(\frac{(\ln n)^4}{n} + \frac{(\ln n)^2}{s} + \frac{(\ln n)^2}{k}\bigr) \to 0$; and for $p \ge n^{-0.40}$, Lemma~\ref{lem:r0-bounds}(2) gives $r_0 \le 12$ ($r_0 = 3$ for $p \ge n^{-0.15}$, where $\varepsilon_{\mathrm{res}} = O(\frac{\ln k}{k})$ and $\frac{\ln(e s_{\max})}{s_{\min}} = O(\frac{\ln\ln n}{(\ln n)^2})$), so $\varepsilon_{\mathrm{tot}}\cdot r_0 \to 0$ in all cases. Thus $e^{\varepsilon_{\mathrm{tot}} r_0} = 1 + o(1)$, and $L(r_0) \le -\frac{1}{4}\ln n + o(1)$.

\smallskip\noindent\textbf{Medium cells.}
The second difference $\Delta^2 L(m) = q_p - \ln(1 + \frac{1}{m + 1})$ is negative for $m + 1 < (e^{q_p} - 1)^{-1}$ and nonnegative for $m + 1 \ge (e^{q_p} - 1)^{-1}$; setting $m_1 := \lfloor (e^{q_p} - 1)^{-1} - 1\rfloor = (1 + O(p))/q_p$ splits $[r_0, \lfloor 0.85 s\rfloor]$ into $[r_0, m_1]$ and $[m_1, \lfloor 0.85 s\rfloor]$.
\begin{itemize}[nosep]
\item \emph{Concave range $[r_0, m_1]$:} The inequality $r_0 > e^5\mu_{\max}$ holds uniformly for \emph{every} $\mu_{\max} > 0$: if $\mu_{\max} < 3 e^{-5}$, then $r_0 \ge 3 > e^5\mu_{\max}$ immediately, while if $\mu_{\max} \ge 3 e^{-5}$, the Stirling upper bound of Lemma~\ref{lem:r0-bounds}(1) gives $k^2(e^4\mu_{\max})^r/r! > k^2/(e\sqrt{r}) \gg n^{-1/4}$ for every $1 \le r \le e^5\mu_{\max}$. Hence in all cases $\Delta L(r_0) = 4 + \ln\frac{\mu_{\max}}{r_0 + 1} + q_p r_0 + o(1) < -1 + q_p r_0 + o(1) \le -0.9$ (since $q_p r_0 \to 0$). By concavity, $\Delta L(m) \le -0.9$ throughout $[r_0, m_1]$, so terms decay geometrically with ratio $\le e^{-0.9} < 0.41$, summing to $\le 1.8 n^{-1/4}$ with $L(m_1) \le -\frac{1}{4}\ln n - \Omega(1/p)$ (whence $s e^{L(m_1)} = o(n^{-1/4})$, since $\ln s = o(1/p)$ across $p \le \frac{2 - \varepsilon}{\ln n}$).
\item \emph{Convex range $[m_1, \lfloor 0.85 s\rfloor]$:} At $m_2 := \lfloor 0.85 s\rfloor$, $\mu_{\max}$ cancels and $q_p s = 2\ln k + o(1)$ gives $L(m_2) = 2\ln k + 0.85 s(5 - \ln 0.85 - 0.15\ln k + o(1)) < -0.05 s\ln k \ll -\ln n$.
\end{itemize}
Therefore $\sum_{i, j}\sum_{m = r_0}^{\lfloor 0.85 s\rfloor} e^{4 m} w_{ij}(m) \le 2 n^{-1/4}$.

\smallskip\noindent\textbf{Case~1 ($r = 0$, $H_{\mathrm{med}} \neq \emptyset$).}
For $h \le n/2$, convexity of $g$ gives $n g(\alpha) - \sum a_i g(r_i/a_i) - \sum b_j g(c_j/b_j) \le 0$; multiplying by $e^{o(1)}$ from Lemma~\ref{lem:secant-residual}(2) yields $(1 + o(1))(\exp(2 n^{-1/4}) - 1) = O(n^{-1/4}) = o(1)$. For $h > n/2$, since $2.3863 + 1 + o(1) < 4$, the extra $e^{+m}$ tilt inside $e^{4m} w_{ij}(m)$ provides $e^{-h} < e^{-n/2}$, which outweighs $\exp(\frac{q_p r_0}{4}n + O(s\ln k)) = e^{o(n)}$, so the contribution is $e^{-\Omega(n)} = o(1)$.

\smallskip\noindent\textbf{Case~2 ($r \ge 1$ giants, $h_G < 0.75 n$, arbitrary $H_{\mathrm{med}}$).}
Write $G = \{(i_1, j_1), \dots, (i_r, j_r)\}$ with $h_q := h_{i_q, j_q} = s + t_q \in [0.85 s, s_{\max}]$, $\xi_q := a_{i_q} - h_q \ge 0$, and $\zeta_q := b_{j_q} - h_q \ge 0$. Let $r_+ := |\{q \in [r] : t_q > 0\}|$ be the number of oversized giants ($h_q > s$), $r_- := r - r_+$ the number of undersized giants, and $\theta := r_+/r \in [0, 1]$. Whenever $t_q > 0$, we have $t_q \le \min(a_{i_q} - s, b_{j_q} - s)$, so the Cauchy--Schwarz inequality on the $r_+$ oversized giants alone and the $L^2$ condition $\sum_q (t_q)_+^2 \le \frac{2k}{q_p}$ gives
\begin{equation}\label{eq:giant-cs}
\sum_{q=1}^r (t_q)_+ \;\le\; \min\!\left(r_+ t_{\mathrm{cap}},\; \sqrt{\frac{2 k r_+}{q_p}}\right).
\end{equation}
Using $h\ln(a/h) - \xi\ln(\xi/a) = a\Hbin(\xi/a)$, Lemma~\ref{lem:g-ineq} + $q_p\binom{h}{2}$ + $n g(\alpha_G)$ cancels all linear $h_G$ terms and leaves
\begin{align*}
\ln W(G) &\;\le\; (1 - \alpha_G) n\ln(1 - \alpha_G)\\
&\qquad +\; \sum_{q=1}^r \left[\frac{q_p t_q}{2} h_q + h_q\ln\!\left(1 + \frac{t_q}{s}\right) + a_{i_q}\Hbin\!\left(\frac{\xi_q}{a_{i_q}}\right) + b_{j_q}\Hbin\!\left(\frac{\zeta_q}{b_{j_q}}\right) + o(s)\right].
\end{align*}
For oversized giants ($t_q \ge 0$), $\xi_q, \zeta_q \le t_{\mathrm{cap}}$, so $a_{i_q}\Hbin(\xi_q/a_{i_q}) = O(t_{\mathrm{cap}}\ln(e s / t_{\mathrm{cap}})) = o(s)$, $h_q\ln(1 + t_q/s) \le t_q + t_q^2/s = o(s)$, and $\frac{q_p t_q}{2}h_q = \frac{q_p s}{2}t_q + o(s)$. For undersized giants ($t_q = -\delta_q s$, $\delta_q \in (0, 0.15]$), $\sup_{\delta \in (0, 0.15]}[-(1 - \delta)\delta\ln k + 2\Hbin(\delta + t_{\mathrm{cap}}/s)] = O(\frac{t_{\mathrm{cap}}}{s}\ln(e s / t_{\mathrm{cap}})) = o(1)$, so every undersized giant has bracket $\le o(s)$. Hence uniformly over all $G$,
\[
\ln W(G) \;\le\; (1 - \alpha_G)n\ln(1 - \alpha_G) + \frac{q_p s}{2}\sum_{q=1}^r (t_q)_+ + o(rs).
\]
Split on $r/k$ at $9/\ln k$:
\begin{itemize}[nosep]
\item \emph{Regime~G1 ($1 \le r \le 9k/\ln k$):} Here $\alpha_G = o(1)$, so $(1 - \alpha_G)n\ln(1 - \alpha_G) = -(1 - o(1))h_G$. Each oversized giant pays at most $-(1 - o(1))s + \frac{q_p t_{\mathrm{cap}}}{2}s \le -(\eta_0 - o(1))s$, and each undersized giant pays at most $-(0.85 - o(1))s$, giving $\ln W(G) \le -\frac{\eta_0}{2}rs$.
\item \emph{Regime~G2 ($r > 9k/\ln k$, $\alpha_G < 0.75$):} Convexity of $(1 - \alpha_G)\ln(1 - \alpha_G)$ gives $(1 - \alpha_G)n\ln(1 - \alpha_G) \le \frac{0.25\ln 0.25}{0.75}h_G = -\frac{2\ln 2}{3}h_G \approx -0.462098\,h_G$. Since $h_G \ge (0.85 + 0.15\theta)rs$ and~\eqref{eq:giant-cs} gives $\frac{q_p s}{2}\sum_q (t_q)_+ \le rs\sqrt{\theta\frac{q_p}{2(r/k)}} \le \frac{1}{3}\sqrt{\theta}\,rs$ (using $q_p\ln k < 2$), the function $f(\theta) := -\frac{2\ln 2}{3}(0.85 + 0.15\theta) + \frac{1}{3}\sqrt{\theta}$ satisfies $f'(\theta) = \frac{1}{6\sqrt{\theta}} - \frac{\ln 2}{10} > 0$ on $(0, 1]$, so its maximum is at $\theta = 1$:
\[
\ln W(G) \;\le\; \left(\frac{1 - 2\ln 2}{3} + o(1)\right)rs \;\le\; -0.12\,rs
\]
(since $(1 - 2\ln 2)/3 = -0.128764\ldots < -0.12$).
\item \emph{Branch $h > n/2$:} If $h_{\mathrm{med}} \ge 0.01 n$, the extra $e^{+m}$ tilt in $e^{4m} w_{ij}(m)$ (since $2.3863 + 1 < 4$) provides $e^{-0.01 n}$, which outweighs $\exp(\frac{q_p r_0}{4}n + O(s\ln k))$. If $h_{\mathrm{med}} < 0.01 n$, then $h_G \in (0.49 n, 0.75 n)$, so $r/k \le h_G/(0.85 n) < 0.75/0.85 < 0.8824$; thus $\frac{q_p s}{2}\sum_q (t_q)_+ \le n\sqrt{0.4412\,q_p}$ and $\ln W(G) \le -0.462098(0.49 n) + n\sqrt{0.4412\,q_p} + o(n) \le -0.22 n$, which again outweighs $\exp(\frac{q_p r_0}{4}n + O(s\ln k))$.
\end{itemize}
The medium cells contribute a factor $\le \exp(2 n^{-1/4}) = 1 + o(1)$, and summing over all partial matchings $G$ of size $1 \le r \le k$ gives $\sum_{r=1}^k k^{2r}(0.16 s)^r \exp(-\min(\frac{\eta_0}{2}, 0.12)rs) \le \sum_{r=1}^k e^{-\frac{\eta_0}{3}rs} = o(1)$.
\end{proof}

% =====================================================================
\section{Concentration on Two Values and on One Value}
\label{sec:assembly-ae1pt}
% =====================================================================

% ---------------------------------------------------------------------
\subsection{Proofs of Theorem~\ref{thm:main1}\textup{(a)} and Corollary~\ref{cor:zero-gap}}
\label{subsec:assembly}
% ---------------------------------------------------------------------

\begin{proof}[Proof of Theorem~\ref{thm:main1}\textup{(a)}]
Fix any $M \in \calM$ and any integer $k$ satisfying $q_{p_M} s = 2\ln k + o(1)$ and $x_{\mathrm{all}}(k; M) := \ln\Exp_{G(n, M)}[Z_{\mathrm{all}}(k)] \ge (1 + \delta_n)s$ (with $\delta_n \to 0$ as in Theorem~\ref{thm:region2}). Since $\Prob_{G(n, M)}(\sigma\text{ proper})$ depends only on the profile $a$, writing $w(a) := N_a\Prob(\sigma_a\text{ proper})/\Exp[Y_{\mathrm{tame}}(k)]$ (summing to $1$) yields
\[
\frac{\Exp_{G(n, M)}[Z_{\mathrm{tame}}(k)^2]}{\Exp_{G(n, M)}[Z_{\mathrm{tame}}(k)]^2} \;=\; \sum_{a, b \in \calT} w(a) w(b)\,\Exp\bigl[R(C) \mid a, b\bigr].
\]
Combining Corollary~\ref{cor:region1} (Region~I, $\le 1 + o(1)$), Theorem~\ref{thm:region2} (Region~II, $o(1)$ via Lemma~\ref{lem:A}(2)), and Theorem~\ref{thm:region3} (Region~III, $o(1)$) yields
\[
\frac{\Exp_{G(n, M)}[Z_{\mathrm{tame}}(k)^2]}{\Exp_{G(n, M)}[Z_{\mathrm{tame}}(k)]^2} \;\le\; 1 + o(1)
\]
over all $M \in \calM$. By Paley--Zygmund, $\Prob_{G(n, M)}(\chi(G) \le k) \ge \Prob_{G(n, M)}(Z_{\mathrm{tame}}(k) \ge 1) = 1 - o(1)$.

Next, recall $K := K(n, M_-)$ from~\eqref{eq:K-defs}. Incrementing $M$ by~$1$ multiplies $\Prob_{G(n, M)}(\sigma_a\text{ proper})$ by $1 - F(a)/(N - M) < 1$, so $x_{\mathrm{all}}(k; M)$ decreases strictly in $M$. Across the window $M \in [M_-, M_+]$ of width $M_+ - M_- \le 2\omega\sqrt{p(1 - p)N}$,
\begin{equation}\label{eq:edge-window-shift}
0 \;\le\; x_{\mathrm{all}}(k; M_-) - x_{\mathrm{all}}(k; M_+) \;\le\; \bigl(1 + o(1)\bigr)\sqrt{2}\,\omega\sqrt{p}\,s \;=\; o(s) \;\ll\; \STEP(k; M_-).
\end{equation}
Thus for every $M \in \calM$:
\begin{itemize}[nosep]
\item \emph{Lower bound:} $K(n, M) \ge K(n, M_-) = K$, so $\Exp_{G(n, M)}[Z_{\mathrm{all}}(K - 1)] \le \Exp_{G(n, M_-)}[Z_{\mathrm{all}}(K - 1)] < \omega^{-1}$. Whenever $\chi(G) \le K - 1 \le n$, repeatedly splitting colour classes of size $\ge 2$ yields a surjective proper $(K - 1)$-colouring and hence $(K - 1)!$ ordered colourings, so $Z_{\mathrm{all}}(K - 1) \ge 1$. Markov's inequality gives $\Prob_{G(n, M)}(\chi(G) \le K - 1) \le \Exp_{G(n, M)}[Z_{\mathrm{all}}(K - 1)] < \omega^{-1} = o(1)$.
\item \emph{Upper bound:} By Lemma~\ref{lem:A}(4) and~\eqref{eq:edge-window-shift}, $x_{\mathrm{all}}(K + 1; M) \ge x_{\mathrm{all}}(K + 1; M_+) \ge \STEP(K; M_-) - \ln\omega - o(s) = (1 - o(1))s\ln k \gg 2s$, so Paley--Zygmund at $k = K + 1$ gives $\Prob_{G(n, M)}(\chi(G) \le K + 1) = 1 - o(1)$.
\end{itemize}
Setting $M = m = \lfloor pN\rfloor \in \calM$ proves the $G(n, m)$ claim; integrating over $M = e(G) \in \calM$ (using $\Prob(e(G) \in \calM) = 1 - o(1)$) proves the $G(n, p)$ claim.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:zero-gap}]
Partition $\mathbb{N}$ into $I_1 := \{n : p(n) \le n^{-0.55}\}$ and $I_2 := \{n : n^{-0.55} < p(n) \le \frac{2 - \varepsilon}{\ln n}\}$. Along $I_2$, Theorem~\ref{thm:main1}\textup{(a)} establishes two-point concentration on $\{K, K + 1\}$ for both $G(n, p(n))$ and $G(n, m(n))$ with the common explicit value $k(n) = k'(n) := K(n, p(n))$.

On $I_1$, define
\begin{align*}
k_1(n) &\;:=\; \arg\min_{k \ge 1}\Prob\bigl(\chi(G(n, p(n))) \notin \{k, k + 1\}\bigr),\\
k'_1(n) &\;:=\; \arg\min_{k \ge 1}\Prob\bigl(\chi(G(n, m(n))) \notin \{k, k + 1\}\bigr).
\end{align*}
To show that both failure probabilities vanish along $I_1$, pass to any subsequence $(n_j)$ of $I_1$ along which $n_j p(n_j) \to L \in [0, \infty]$:
\begin{itemize}[nosep]
\item If $L = \infty$, then $1/n_j \ll p(n_j) \le n_j^{-0.55}$ (equivalently $n_j \ll m(n_j) \le n_j^{1.45} \ll n_j^{3/2}$), so Coja-Oghlan, Isaev, Kang, and Zakharov~\cite[Theorem~1.1 and \S2.7]{COIKZ2026} supply explicit two-point concentration for both $G(n_j, m(n_j))$ and $G(n_j, p(n_j))$.
\item If $L \in [0, \infty)$, then $p(n_j) = O(1/n_j)$ (equivalently $m(n_j) = O(n_j)$): Alon and Krivelevich~\cite{AlonKrivelevich1997} establish two-point concentration across $p \le n^{-1/2 - \delta}$ in $G(n, p)$, and as noted in~\cite[Footnote~1]{COIKZ2026} this two-point concentration carries over to $G(n, m)$ as well (with explicit two-point values $k_d, k_d + 1$ for $p = d/n$ with fixed $d > 0$ by Achlioptas and Naor~\cite{AchlioptasNaor2005}).
\end{itemize}
Since every subsequence of $I_1$ admits a further subsequence with vanishing failure probability, both failure probabilities tend to $0$ along $I_1$. Setting $(k(n), k'(n)) := (k_1(n), k'_1(n))$ on $I_1$ and $k(n) = k'(n) := K(n, p(n))$ on $I_2$ proves the corollary (with explicit values on every subsequence with $p(n) = d/n$, $1/n \ll p(n) \ll n^{-1/2}$, or $p(n) \gg n^{-2/3}(\ln n)^2$).
\end{proof}

% ---------------------------------------------------------------------
\subsection[Equitable colourings]{Equitable Colourings: Proof of Theorem~\ref{thm:equitable}\textup{(a),(c)}}
\label{subsec:equitable-proof}
% ---------------------------------------------------------------------

Equitable colourability is not monotone in the number of colours $k$ (for instance, $K_{3, 3}$ satisfies $Z_{\mathrm{eq}}(2) = 1$, $Z_{\mathrm{eq}}(3) = 0$, $Z_{\mathrm{eq}}(4) = 9$), and the unit step $\STEP_{\mathrm{eq}}(k'; M) := \ln\Exp_{G(n, M)}[Z_{\mathrm{eq}}(k' + 1)] - \ln\Exp_{G(n, M)}[Z_{\mathrm{eq}}(k')]$ oscillates periodically as $r = n \bmod k'$ crosses $s_{\mathrm{eq}} = \lfloor n/k' \rfloor$. We first locate $K_{\mathrm{eq}}(n, M)$ relative to $K(n, M)$ using only Lemma~\ref{lem:A}, and then bound $\STEP_{\mathrm{eq}}$ from below for every $k'$. Both lemmas hold for arbitrary fixed $C > 0$, as needed in Section~\ref{sec:v3-equitable}.

\begin{lemma}[The difference $K_{\mathrm{eq}} - K$]\label{lem:keq-gap}
Fix any constant $C > 0$. Whenever $n^{-1/2}\ln n \ll p(n) \le C/\ln n$, uniformly over $M \in \calM$,
\[
K_{\mathrm{eq}}(n, M) - K(n, M) \;=\; \bigl(1 + o(1)\bigr)\,\Delta(M),
\qquad
\Delta(M) \;:=\; \frac{\ln(2\pi/p)}{2\ln(np)}\cdot\frac{K(n, M)^2}{n} \;\to\; \infty,
\]
with relative error $O\bigl(\frac{1}{\ln(1/p)} + \frac{\ln\ln(np)}{\ln(np)} + \frac{1}{\Delta(M)}\bigr)$. For $n^{-2/3}(\ln n)^2 \ll p(n) \lesssim n^{-1/2}\ln n$, uniformly over $M \in \calM$, we have $0 \le K_{\mathrm{eq}}(n, M) - K(n, M) = O(\Delta(M) + 1) = o(K/\ln K)$; hence $q_{p_M} n / K_{\mathrm{eq}}(n, M) = 2\ln K_{\mathrm{eq}}(n, M) + o(1)$ across the whole range $n^{-2/3}(\ln n)^2 \ll p(n) \le C/\ln n$.
\end{lemma}

\begin{proof}
Since $Z_{\mathrm{eq}}(k') \le Z_{\mathrm{all}}(k')$ pointwise, $\Exp_{G(n, M)}[Z_{\mathrm{eq}}(k')] < \omega^{-1}$ for every $1 \le k' < K(n, M)$, so $K_{\mathrm{eq}}(n, M) \ge K(n, M)$. Note $\Delta(M) = o(K(n, M)/\ln K(n, M))$, so every integer $k' \in [K(n, M),\, K(n, M) + C_1(\Delta(M) + 1)]$ (for any fixed $C_1 > 0$) satisfies $q_{p_M}(n/k') = 2\ln k' + o(1)$, where Lemma~\ref{lem:A}(4)--(5) give
\begin{align*}
\STEP(k'; M) &\;=\; \left(1 + O\!\left(\frac{\ln\ln(np)}{\ln(np)}\right)\right)\frac{n}{k'}\ln(np),\\
\ln\frac{\Exp[Z_{\mathrm{all}}(k')]}{\Exp[Z_{\mathrm{eq}}(k')]} &\;=\; \left(1 + O\!\left(\frac{1}{\ln(1/p)}\right)\right)\frac{k'}{2}\ln\!\left(\frac{2\pi}{p}\right).
\end{align*}
Moreover, by definition of $K(n, M)$, $-\ln\omega \le \ln\Exp[Z_{\mathrm{all}}(K(n, M))] \le -\ln\omega + \STEP(K(n, M) - 1; M) = O(\frac{n}{K}\ln(np))$.

When $n^{-1/2}\ln n \ll p(n) \le C/\ln n$, we have $\Delta(M) \to \infty$; set $\delta_n := C_0\bigl(\frac{1}{\ln(1/p)} + \frac{\ln\ln(np)}{\ln(np)} + \frac{1}{\Delta(M)}\bigr) = o(1)$ with a sufficiently large absolute constant $C_0 > 0$.
\begin{itemize}[nosep]
\item \emph{Lower half:} For every $k' \in [K(n, M),\, K(n, M) + (1 - \delta_n)\Delta(M)]$, iterating Lemma~\ref{lem:A}(4) from $\ln\Exp[Z_{\mathrm{all}}(K(n, M))] = O(\frac{n}{K}\ln(np)) = O(\Delta(M)^{-1} k'\ln(2\pi/p))$ gives
\[
\ln\Exp_{G(n, M)}[Z_{\mathrm{all}}(k')] \;\le\; \left(1 - \delta_n + O\!\left(\frac{\ln\ln(np)}{\ln(np)} + \frac{1}{\Delta(M)}\right)\right)\frac{k'}{2}\ln\!\left(\frac{2\pi}{p}\right),
\]
and Lemma~\ref{lem:A}(5) yields $\ln\Exp_{G(n, M)}[Z_{\mathrm{eq}}(k')] \le -\frac{\delta_n}{4}k'\ln(2\pi/p)$, which is strictly below $-\ln\omega$ because $\delta_n k'\ln(2\pi/p) \ge C_0(n/K)\ln(np) \gg \ln\omega$; hence $K_{\mathrm{eq}}(n, M) > K(n, M) + (1 - \delta_n)\Delta(M)$.
\item \emph{Upper half:} Set $k := K(n, M) + \lceil(1 + \delta_n)\Delta(M)\rceil$. Iterating Lemma~\ref{lem:A}(4) from $\ln\Exp[Z_{\mathrm{all}}(K(n, M))] \ge -\ln\omega$ gives
\[
\ln\Exp_{G(n, M)}[Z_{\mathrm{all}}(k)] \;\ge\; -\ln\omega + \left(1 + \delta_n - O\!\left(\frac{\ln\ln(np)}{\ln(np)}\right)\right)\frac{k}{2}\ln\!\left(\frac{2\pi}{p}\right),
\]
and Lemma~\ref{lem:A}(5) yields $\ln\Exp_{G(n, M)}[Z_{\mathrm{eq}}(k)] \ge \frac{\delta_n}{4}k\ln(2\pi/p) - \ln\omega \ge -\ln\omega$. Hence $K_{\mathrm{eq}}(n, M) \le k$.
\end{itemize}
For $n^{-2/3}(\ln n)^2 \ll p \lesssim n^{-1/2}\ln n$, the same upper iteration at $k := K(n, M) + \lceil C_0(\Delta(M) + 1)\rceil$ (with $C_0$ sufficiently large) gives $\ln\Exp_{G(n, M)}[Z_{\mathrm{all}}(k)] \ge -\ln\omega + 2\cdot\frac{k}{2}\ln(2\pi/p)$, so Lemma~\ref{lem:A}(5) yields $\ln\Exp_{G(n, M)}[Z_{\mathrm{eq}}(k)] \ge \frac{k}{2}\ln(2\pi/p) - \ln\omega > 0$ and thus $K_{\mathrm{eq}}(n, M) \le k = K(n, M) + O(\Delta(M) + 1)$.
\end{proof}

\begin{lemma}[Lower bound on $\STEP_{\mathrm{eq}}$]\label{lem:step-eq}
Fix any constant $C > 0$, let $n^{-2/3}(\ln n)^2 \ll p(n) \le C/\ln n$, and let $M \in \calM$. For any integer $1 \le k' < n$ with $n = k' s_{\mathrm{eq}} + r$ ($s_{\mathrm{eq}} = \lfloor n/k' \rfloor \ge 1$, $0 \le r < k'$), let $U_{k'} := \frac{n!}{r!(k' - r)!(s_{\mathrm{eq}}!)^{k' - r}((s_{\mathrm{eq}} + 1)!)^r}$ and $F_{k'} := (k' - r)\binom{s_{\mathrm{eq}}}{2} + r\binom{s_{\mathrm{eq}} + 1}{2}$.
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item \emph{(Combinatorial bounds.)} Whenever $\lceil\sqrt{n}\rceil \le k' < n$ (which implies $s_{\mathrm{eq}} \le k'$):
\begin{itemize}[nosep]
\item If $r \ge s_{\mathrm{eq}}$: $F_{k'} - F_{k' + 1} = \binom{s_{\mathrm{eq}} + 1}{2}$ and $\frac{U_{k' + 1}}{U_{k'}} \ge \frac{(s_{\mathrm{eq}} + 1)^{s_{\mathrm{eq}}}}{(k' + 1)^{s_{\mathrm{eq}} + 1}}$.
\item If $0 \le r < s_{\mathrm{eq}}$: $F_{k'} - F_{k' + 1} = \binom{s_{\mathrm{eq}}}{2} + r \ge \binom{s_{\mathrm{eq}}}{2}$ and $\frac{U_{k' + 1}}{U_{k'}} \ge \frac{1}{s_{\mathrm{eq}}}\bigl(\frac{s_{\mathrm{eq}}}{k'}\bigr)^{s_{\mathrm{eq}} - 1}$.
\end{itemize}
\item \emph{(Increments for $\lceil\sqrt{n}\rceil \le k' < n$.)} Setting $\varepsilon(k') := (2\ln k' - q_{p_M}\frac{n}{k'})_+$, for every $\lceil\sqrt{n}\rceil \le k' < n$ with $\Exp_{G(n, M)}[Z_{\mathrm{eq}}(k')] > 0$ (independently of $p$),
\begin{equation}\label{eq:step-eq-general}
\STEP_{\mathrm{eq}}(k'; M) \;\ge\; s_{\mathrm{eq}}\ln s_{\mathrm{eq}} - \frac{1}{2}s_{\mathrm{eq}}\,\varepsilon(k') - 3\ln n.
\end{equation}
\item \emph{(Smaller $k'$.)} For every $1 \le k' < \lceil\frac{1}{4}K_{\mathrm{eq}}(n, M)\rceil$, $\ln\Exp_{G(n, M)}[Z_{\mathrm{eq}}(k')] \le -n\ln n$. For every integer $k'$ with $\lceil\frac{1}{4}K_{\mathrm{eq}}(n, M)\rceil \le k' < \lceil\sqrt{n}\rceil$ (so $s_{\mathrm{eq}} \ge k'$) and $k' \le K_{\mathrm{eq}}(n, M)$, we have $\STEP_{\mathrm{eq}}(k'; M) \ge (1 - o(1))s_{\mathrm{eq}}\ln k'$. The same bound holds for $K_{\mathrm{eq}}(n, M) < k' < \lceil\sqrt{n}\rceil$ as long as $q_{p_M}\frac{n}{k'} \ge 2\ln k' - o(1)$.
\end{enumerate}
Consequently, uniformly over $M \in \calM$ and all $\lceil\frac{1}{4}K_{\mathrm{eq}}(n, M)\rceil \le k' \le K_{\mathrm{eq}}(n, M)$, we have $\STEP_{\mathrm{eq}}(k'; M) \ge (1 - o(1))s_{\mathrm{eq}}\min(\ln s_{\mathrm{eq}}, \ln k') \gg 2 s_{\mathrm{eq}}$.
\end{lemma}

\begin{proof}
(1)~When $k' \ge \lceil\sqrt{n}\rceil$, we have $s_{\mathrm{eq}} \le k'$. If $r \ge s_{\mathrm{eq}}$, then $(s'_{\mathrm{eq}}, r') = (s_{\mathrm{eq}}, r - s_{\mathrm{eq}})$, giving $F_{k'} - F_{k' + 1} = \binom{s_{\mathrm{eq}} + 1}{2}$ and, since $((s_{\mathrm{eq}} + 1)!)^{s_{\mathrm{eq}}}/(s_{\mathrm{eq}}!)^{s_{\mathrm{eq}} + 1} = (s_{\mathrm{eq}} + 1)^{s_{\mathrm{eq}}}/s_{\mathrm{eq}}!$,
\begin{align*}
\frac{U_{k' + 1}}{U_{k'}} &\;=\; \frac{r!}{(r - s_{\mathrm{eq}})!}\cdot\frac{(k' - r)!}{(k' - r + s_{\mathrm{eq}} + 1)!}\cdot\frac{(s_{\mathrm{eq}} + 1)^{s_{\mathrm{eq}}}}{s_{\mathrm{eq}}!}\\
&\;=\; \binom{r}{s_{\mathrm{eq}}}\frac{(k' - r)!}{(k' - r + s_{\mathrm{eq}} + 1)!}(s_{\mathrm{eq}} + 1)^{s_{\mathrm{eq}}} \;\ge\; \frac{(s_{\mathrm{eq}} + 1)^{s_{\mathrm{eq}}}}{(k' + 1)^{s_{\mathrm{eq}} + 1}}.
\end{align*}
If $0 \le r < s_{\mathrm{eq}}$, set $t := s_{\mathrm{eq}} - 1 - r \in \{0, \dots, s_{\mathrm{eq}} - 1\}$; then $(s'_{\mathrm{eq}}, r') = (s_{\mathrm{eq}} - 1, k' - t)$, $F_{k'} - F_{k' + 1} = \binom{s_{\mathrm{eq}}}{2} + r$, and using $\frac{k'!}{(k' - t)!} \ge t!$, $\frac{(k' - r)!}{k'!} \ge (k')^{-r}$, $\frac{r!}{s_{\mathrm{eq}}!} \ge s_{\mathrm{eq}}^{-(s_{\mathrm{eq}} - r)}$, and $(s_{\mathrm{eq}} + 1)^r s_{\mathrm{eq}}^{t + 1} \ge s_{\mathrm{eq}}^{s_{\mathrm{eq}}}$ yields $\frac{U_{k' + 1}}{U_{k'}} \ge \frac{1}{t + 1}(\frac{s_{\mathrm{eq}}}{k'})^r \ge \frac{1}{s_{\mathrm{eq}}}(\frac{s_{\mathrm{eq}}}{k'})^{s_{\mathrm{eq}} - 1}$.

(2)~Since $-\Delta h(x) \ge q_{p_M} =: q$ for all $x \ge 0$, we have $h(F_{k' + 1}) - h(F_{k'}) \ge q(F_{k'} - F_{k' + 1})$, and by definition $q n / k' \ge 2\ln k' - \varepsilon(k')$. Combining this with~(1) in both subcases ($r \ge s_{\mathrm{eq}}$ and $r < s_{\mathrm{eq}}$) yields $\STEP_{\mathrm{eq}}(k'; M) \ge s_{\mathrm{eq}}\ln s_{\mathrm{eq}} - \frac{1}{2}s_{\mathrm{eq}}\varepsilon(k') - 2\ln s_{\mathrm{eq}} - \ln(k' + 1) - 2 \ge s_{\mathrm{eq}}\ln s_{\mathrm{eq}} - \frac{1}{2}s_{\mathrm{eq}}\varepsilon(k') - 3\ln n$. No condition on $p$ was used.

(3)~Write $q := q_{p_M}$ and $K_{\mathrm{eq}} := K_{\mathrm{eq}}(n, M)$. By Lemma~\ref{lem:keq-gap}, $qn/K_{\mathrm{eq}} = 2\ln K_{\mathrm{eq}} + o(1)$. The lower bound on $p$ gives $K_{\mathrm{eq}} \gg n^{1/3}\ln n$, that is, $\ln K_{\mathrm{eq}} \ge \frac{1}{3}\ln n + \ln\ln n - O(1)$.

Let $k' < \frac{1}{4}K_{\mathrm{eq}}$. There are at most $(k')^n \le K_{\mathrm{eq}}^n$ equitable partitions, and convexity gives $F_{k'} \ge \frac{n}{2}(\frac{n}{k'} - 1) \ge \frac{n}{2}(\frac{4n}{K_{\mathrm{eq}}} - 1)$. Hence
\[
\ln\Exp[Z_{\mathrm{eq}}(k')] \;\le\; n\ln K_{\mathrm{eq}} - \frac{n}{2}\Bigl(\frac{4qn}{K_{\mathrm{eq}}} - q\Bigr) \;=\; -3n\ln K_{\mathrm{eq}} + o(n) \;\le\; -n\ln n .
\]

Now let $\lceil\frac{1}{4}K_{\mathrm{eq}}\rceil \le k' < \lceil\sqrt{n}\rceil$, so $s_{\mathrm{eq}} \ge k'$, and put $s := n/k'$. Suppose that $qs \ge 2\ln k' - o(1)$. This holds for all $k' \le K_{\mathrm{eq}}$, because $2\ln k' - qn/k'$ is increasing in $k'$ and is $o(1)$ at $K_{\mathrm{eq}}$. Write $\ln U_{k'} = \ln n! - \ln k'! - D(k') + \ln\binom{k'}{r}$ with $D(k') := (k' - r)\ln(s_{\mathrm{eq}}!) + r\ln((s_{\mathrm{eq}} + 1)!)$. Then $D(t) = t\,\mathrm{g}(n/t)$, where $\mathrm{g}$ is the piecewise linear interpolation of $j \mapsto \ln j!$. For real $t$ with $j := \lfloor n/t\rfloor$ we have, away from the breakpoints,
\[
D'(t) \;=\; \ln(j!) - j\ln(j + 1) \;=\; -\frac{n}{t} + O\Bigl(1 + \ln\frac{n}{t}\Bigr) .
\]
Integrating over $[k', k' + 1]$, across all pieces, we get
\[
D(k') - D(k' + 1) \;=\; n\ln\Bigl(1 + \frac{1}{k'}\Bigr) + O(1 + \ln s) \;=\; s + O\Bigl(\frac{s}{k'} + 1 + \ln s\Bigr) \;=\; (1 + o(1))s .
\]
Since $0 \le \ln\binom{k'}{r} \le k'\ln 2 < 0.70\,s_{\mathrm{eq}}$ and $\ln(k' + 1) = o(s)$, it follows that $\ln(U_{k' + 1}/U_{k'}) > 0$. In the same way $F_{k'} = \frac{n^2}{2k'} - \frac{n}{2} + O(k')$ and $k' \le s$ give $F_{k'} - F_{k' + 1} = (\frac{1}{2} - o(1))s^2$. With $qs \ge 2\ln k' - o(1)$ this yields $\STEP_{\mathrm{eq}}(k'; M) \ge (1 - o(1))s_{\mathrm{eq}}\ln k'$.

The condition on $qs$ cannot be dropped. For $n = k'(k' + 1)$ and $p = n^{-3/5}$ the partitions into $k'$ and into $k' + 1$ classes are both rectangular, $F_{k'} - F_{k' + 1} = n/2$, and $\STEP_{\mathrm{eq}}(k'; M) = O(k')$, although $s_{\mathrm{eq}} = k' + 1$. Here $k' \gg K_{\mathrm{eq}} = \Theta(n^{2/5}/\ln n)$.

Finally, for all $k' \le K_{\mathrm{eq}}$ we have $\varepsilon(k') = o(1)$ by the monotonicity just used, so the last assertion follows from~(2) and~(3).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:equitable}\textup{(a)} and~\textup{(c)}]
Set $K_{\mathrm{eq}} := K_{\mathrm{eq}}(n, M_-)$. For any $M \in \calM$, monotonicity in $M$ gives $\Exp_{G(n, M)}[Z_{\mathrm{eq}}(k')] \le \Exp_{G(n, M_-)}[Z_{\mathrm{eq}}(k')]$, so Lemma~\ref{lem:step-eq} gives a geometric sum over all $1 \le k' < K_{\mathrm{eq}}$:
\begin{align*}
\Prob_{G(n, M)}\bigl(\chi_{\mathrm{eq}}(G) < K_{\mathrm{eq}}\bigr) &\;\le\; \sum_{k'=1}^{K_{\mathrm{eq}} - 1}\Exp_{G(n, M_-)}\bigl[Z_{\mathrm{eq}}(k')\bigr]\\
&\;\le\; K_{\mathrm{eq}} e^{-n\ln n} + \frac{1}{1 - e^{-10}}\Exp_{G(n, M_-)}\bigl[Z_{\mathrm{eq}}(K_{\mathrm{eq}} - 1)\bigr] \;<\; 2\omega^{-1} \;=\; o(1).
\end{align*}
For the upper bound at $k^* := K_{\mathrm{eq}} + 1$, Lemma~\ref{lem:step-eq} and the edge-window drop bound~\eqref{eq:edge-window-shift} give $\ln\Exp_{G(n, M)}[Z_{\mathrm{eq}}(k^*)] \ge (1 - o(1))s^*\min(\ln s^*, \ln k^*) - \ln\omega - o(s^*) \gg 2 s^*$ uniformly over $M \in \calM$. Since $a_{\mathrm{eq}} \in \calT$ and $q_{p_M} s^* = 2\ln k^* + o(1)$, Corollary~\ref{cor:region1} and Theorems~\ref{thm:region2}--\ref{thm:region3} apply to the single profile $a_{\mathrm{eq}}$ and give $\Exp_{G(n, M)}[Z_{\mathrm{eq}}(k^*)^2]/\Exp_{G(n, M)}[Z_{\mathrm{eq}}(k^*)]^2 = 1 + o(1)$ uniformly over $M \in \calM$. Paley--Zygmund yields $\Prob_{G(n, M)}(\chi_{\mathrm{eq}}(G) \le K_{\mathrm{eq}} + 1) \ge \Prob_{G(n, M)}(Z_{\mathrm{eq}}(K_{\mathrm{eq}} + 1) \ge 1) = 1 - o(1)$ uniformly over $M \in \calM$. Setting $M = m$ and integrating over $M \in \calM$ prove~(a). Combining~(a) with Theorem~\ref{thm:main1}\textup{(a)} and Lemma~\ref{lem:keq-gap} yields~(c).
\end{proof}

% ---------------------------------------------------------------------
\subsection{One Value for Almost All \texorpdfstring{$m$ or $n$}{m or n}}
\label{subsec:ae1pt}
% ---------------------------------------------------------------------

\begin{proof}[Proof of Theorem~\ref{thm:main1}\textup{(b)} and Theorem~\ref{thm:equitable}\textup{(b)} in $G(n, m)$]
Set $f(k, m') := \ln\Exp_{G(n, m')}[Z_{\mathrm{all}}(k)]$ and $f_{\mathrm{eq}}(k, m') := \ln\Exp_{G(n, m')}[Z_{\mathrm{eq}}(k)]$. By Markov's inequality (and the geometric sum from Lemma~\ref{lem:step-eq} for $\chi_{\mathrm{eq}}$), $\chi(G(n, m')) \ge K(n, m')$ and $\chi_{\mathrm{eq}}(G(n, m')) \ge K_{\mathrm{eq}}(n, m')$ hold whp uniformly over $m' \in \calI_n$. For $m' \in \calI_n$ and $k \in \{K(n, m'), K(n, m') + 1, K_{\mathrm{eq}}(n, m'), K_{\mathrm{eq}}(n, m') + 1\}$ let $\Sigma(k, m')$ be the maximum over all $\sigma$ with profile in $\calT$ of the left side of~\eqref{eq:region2-bound} in $G(n, m')$, and put
\[
\eta(n) := \max_{m', k}\Bigl(\frac{k}{n}\ln\Sigma(k, m') - 1\Bigr)_+, \qquad \delta_n := 2\eta(n) + (\ln n)^{-1/2} .
\]
Theorem~\ref{thm:region2}, applied along a sequence of maximising pairs $(m', k)$, gives $\eta(n) \to 0$. So $\delta_n \to 0$, $\delta_n$ dominates the $o(1)$ error in~\eqref{eq:region2-bound} for all these tests, and $\delta_ns \to \infty$ since $s = \Omega((\ln n)^2)$. By Theorem~\ref{thm:region2} and the second-moment bounds above, $\Prob(\chi(G(n, m')) = K(n, m')) = 1 - o(1)$ outside the set
\[
\calB_n \;:=\; \left\{m' \in \calI_n :\; -\ln\omega \;\le\; f\bigl(K(n, m'), m'\bigr) \;<\; (1 + \delta_n)\frac{n}{K(n, m')}\right\},
\]
and similarly $\Prob(\chi_{\mathrm{eq}}(G(n, m')) = K_{\mathrm{eq}}(n, m')) = 1 - o(1)$ outside $\calB_n^{\mathrm{eq}} := \{m' \in \calI_n : -\ln\omega \le f_{\mathrm{eq}}(K_{\mathrm{eq}}(n, m'), m') < (1 + \delta_n)\frac{n}{K_{\mathrm{eq}}(n, m')}\}$.

For any fixed $k$ arising in $\calI_n$, incrementing $m' \to m' + 1$ multiplies $\Prob_{G(n, m')}(\sigma\text{ proper})$ by $1 - \frac{F(\sigma)}{N - m'} \le 1 - \frac{F_{\mathrm{bal}}(k)}{N}$, so
\[
f(k, m') - f(k, m' + 1) \;\ge\; \frac{1 - o(1)}{k}
\qquad\text{and}\qquad
f_{\mathrm{eq}}(k, m') - f_{\mathrm{eq}}(k, m' + 1) \;=\; \frac{1 + o(1)}{k}.
\]
Consequently, on every block $I_k := \{m' \in \calI_n : K(n, m') = k\}$ (resp.\ $I_k^{\mathrm{eq}} := \{m' \in \calI_n : K_{\mathrm{eq}}(n, m') = k\}$), the bad subset $B_k := I_k \cap \calB_n$ (resp.\ $B_k^{\mathrm{eq}} := I_k^{\mathrm{eq}} \cap \calB_n^{\mathrm{eq}}$) crosses a window of height $(1 + \delta_n)n/k + \ln\omega$, hence contains at most
\[
|B_k| \;\le\; \bigl(1 + o(1)\bigr) n,
\qquad
|B_k^{\mathrm{eq}}| \;\le\; \bigl(1 + o(1)\bigr) n
\]
integers. This bound does not involve $\STEP_{\mathrm{eq}}$.

For $\chi$ on any interior block $I_k$, $f(k, m')$ drops by $\STEP(k - 1; \min I_k) = (1 + o(1))(n/k)\ln k$, so $|I_k| = (1 + o(1))n\ln k$ and $|B_k|/|I_k| \le \frac{1 + o(1)}{\ln k}$; summing over $[m_1, m_2]$ (with at most $O(n)$ boundary integers) gives the local upper bound $\frac{1 + o(1)}{\ln K(n, m_1)}$ and global upper bound $\frac{1 + o(1)}{\ln n}$ on $\calI_n$. For $\chi_{\mathrm{eq}}$ globally on $\calI_n$, note that $K_{\mathrm{eq}}(n, m')$ is nondecreasing in $m'$ (since $f_{\mathrm{eq}}(k, m')$ decreases in $m'$), so the total number of blocks intersecting $\calI_n$ is $K_{\mathrm{eq}}(n, m_{\max}) - K_{\mathrm{eq}}(n, m_{\min}) + 1 \le (1 + o(1))K(n, m_{\max})$ by Lemma~\ref{lem:keq-gap}, where $m_{\max} := \max\calI_n = \lfloor\frac{2 - \varepsilon}{\ln n}N\rfloor$. Summing $|B_k^{\mathrm{eq}}| \le (1 + o(1))n$ over all blocks yields
\[
\frac{|\calB_n^{\mathrm{eq}}|}{|\calI_n|} \;\le\; \frac{(1 + o(1))n\cdot K(n, m_{\max})}{m_{\max}} \;=\; \frac{(1 + o(1))n\cdot \frac{n p_{\max}}{2\ln n}}{\frac{1}{2}n^2 p_{\max}} \;=\; \frac{1 + o(1)}{\ln n} .
\]
(A single block $I_k^{\mathrm{eq}}$ may be as short as $(1 + o(1))n\ln s_{\mathrm{eq}}$, when $r$ is close to $s_{\mathrm{eq}}$, so within one block the bound is only $\frac{1 + o(1)}{\ln s_{\mathrm{eq}}}$. For ordinary colourings with $n \ll m \ll n^{3/2}$, a smaller exceptional proportion, asymptotically $(\ln 2 + \varepsilon/2)/\ln K$ for each fixed $\varepsilon > 0$, follows from~\cite[Corollary~1.2]{COIKZ2026}; see Remark~\ref{rem:credit-coikz}.)
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main1}\textup{(c)} and Theorem~\ref{thm:equitable}\textup{(b)} in $G(n, p)$]
Set $m_0(n) := \lfloor p(n)\binom{n}{2}\rfloor$, $g_0(k, n) := \ln\Exp_{G(n, m_0(n))}[Z_{\mathrm{all}}(k)]$, and $f_{\mathrm{eq}}(k, n) := \ln\Exp_{G(n, m_0(n))}[Z_{\mathrm{eq}}(k)]$. Because the edge-window shift across $\calM_n$ is $o(s)$ by~\eqref{eq:edge-window-shift}, an integer $n$ can fail one-point concentration for $\chi(G(n, p))$ only if $g_0(k, n) \in (-s, 3s)$ for some $k \in \{K, K + 1\}$ (and analogously $f_{\mathrm{eq}}(k, n) \in (-s_{\mathrm{eq}}, 3 s_{\mathrm{eq}})$ for some $k \in \{K_{\mathrm{eq}}, K_{\mathrm{eq}} + 1\}$ for $\chi_{\mathrm{eq}}$). Write $\beta \in [0, 2/3)$ with $\beta := 0$ when $p(n) = c/(\ln n)^\alpha$.

We call the \emph{pair} $(k, n)$ \emph{active} if $k \in \{K(n, p(n)), K(n, p(n)) + 1\}$ (with $K_{\mathrm{eq}}$ in place of $K$ in Steps~2 and~3), and \emph{bad} if in addition the logarithm above lies in the stated interval. An integer $k$ is \emph{block-active} on $[N_0/2, N_0]$ if $(k, n)$ is active for at least one $n$ in this block. Active pairs satisfy $q(n)\frac{n}{k} = 2\ln k + o(1)$, where $q(n) := -\ln(1 - p(n))$; for a block-active $k$ this need not hold for all $n$ in the block. But the function $n \mapsto n\,q(n)$ is eventually increasing. So if $(k, n_1)$ and $(k, n_2)$ are active and $n_1 \le n_2$, then
\begin{equation}\label{eq:active-squeeze}
q(n)\frac{n}{k} = 2\ln k + o(1) \qquad\text{for all } n_1 \le n \le n_2 .
\end{equation}
In particular $n_2 = (1 + o(1))n_1$, so $n/k$ varies by a factor $1 + o(1)$ on $[n_1, n_2]$. For a given $k$ we apply the step estimates below only between the first and the last $n$ in the block for which $(k, n)$ is bad.

\medskip\noindent\emph{Step~1 (From $n$ to $n + 1$, for $\chi$).}
Let $q_p s = 2\ln k + o(1)$. Adding vertex $n + 1$ at fixed edge count $m_0(n)$ changes $N \mapsto N + n$ and $F(\sigma) \mapsto F(\sigma) + a_j$ when vertex $n + 1$ receives colour $j \in [k]$. Using the global concavity bound~\eqref{eq:h-global-upper} and the tilted i.i.d.\ representation~\eqref{eq:tilted-identity} (with $\tilde{p} = q_p + O(p/k)$ and $\nu$ chosen so $\Exp_\nu[X_1] = s$),
\begin{align*}
\frac{\Exp_{G(n + 1, m_0(n))}[Y_{\mathrm{all}}(k)]}{\Exp_{G(n, m_0(n))}[Y_{\mathrm{all}}(k)]}
&\;=\; \bigl(1 + o(1)\bigr) e^{\frac{p}{1 - p}s}\cdot k\,\Exp_\nu\!\left[e^{-\tilde{p} X_1}\;\middle|\; S_k = n\right] \\
&\;=\; \bigl(1 + o(1)\bigr) e^{\frac{p}{1 - p}s}\cdot k\cdot\frac{Z_{\nu e^{-\tilde{p}}}}{Z_\nu}
\;=\; \bigl(1 + o(1)\bigr) k\,e^{\frac{p}{1 - p}s - q_p s}.
\end{align*}
Here the unconditional tilted expectation $k\,\Exp_\nu[e^{\tilde{p}(s - X_1)}] = k e^{\tilde{p} s} Z_{\nu e^{-\tilde{p}}}/Z_\nu = k(1 + O(q_p))$ covers all profiles. To pass from the conditional to the unconditional expectation, note that only one coordinate changes its law:
\[
\Exp_\nu\bigl[e^{-\tilde{p}X_1} \,\big|\, S_k = n\bigr] = \sum_a\Prob(X_1 = a)\,e^{-\tilde{p}a}\,\frac{\Prob(S_{k - 1} = n - a)}{\Prob(S_k = n)} .
\]
For $|a - s| \le t_{\mathrm{cap}} = o(\sqrt{k}\sigma_a)$ the quotient is $1 + o(1)$ by the local limit theorem for $S_{k - 1}$, and it is at most $2$ for all $a$ by~\eqref{eq:unif-lclt-ratio}. The law with weights proportional to $\Prob(X_1 = a)e^{-\tilde{p}a}$ has mean $s - 1 + o(1)$ and satisfies the tail bound~\eqref{eq:exact-tail} up to a shift of the mode by $O(1)$, so the values $|a - s| > t_{\mathrm{cap}}$ contribute a proportion $o(1)$.

Next, incrementing edges on $n + 1$ vertices from $m_0(n)$ to $m_0(n + 1)$ adds $\Delta m := m_0(n + 1) - m_0(n) = (1 - \frac{\beta}{2} + o(1)) n p(n)$ edges, each dropping the log-expectation by $\frac{1 + o(1)}{(1 - p)k}$, for a total edge drop of $-\frac{p}{1 - p}(1 - \frac{\beta}{2} + o(1))s$. Adding the vertex-addition step and the edge-increment step leaves the partial cancellation
\[
\frac{p}{1 - p}s - \frac{p}{1 - p}\left(1 - \frac{\beta}{2} + o(1)\right)s \;=\; \frac{\beta}{2}\frac{p}{1 - p}s + o(p s) \;=\; \bigl(\beta + o(1)\bigr)\ln k.
\]
Combining with $\ln k - q_p s = (-1 + o(1))\ln k$ yields
\[
g_0(k, n + 1) - g_0(k, n) \;=\; -\bigl(1 - \beta + o(1)\bigr)\ln k \;<\; 0.
\]
On each dyadic block $n \in [N_0/2, N_0]$, at most $K_{\max} - K_{\min} + O(1) \le (1 + o(1))\frac{N_0}{s(N_0)}$ integers $k$ are block-active. By~\eqref{eq:active-squeeze} the last display holds between the first and the last bad $n$ for $k$, so each $k$ has at most $1 + \frac{(4 + o(1))s}{(1 - \beta - o(1))\ln k} = O(\frac{s}{\ln N_0})$ bad integers. Summing over $k$ and over dyadic blocks yields natural bad density $O(1/\ln N_0)$ for $\chi(G(n, p))$.

\medskip\noindent\emph{Step~2 (From $n$ to $n + 1$, for $\chi_{\mathrm{eq}}$).}
Write $n = k s_{\mathrm{eq}} + r$ ($0 \le r < k$) and $s = n/k$, and suppose that $q(n)s = 2\ln k + o(1)$. Incrementing $n \to n + 1$ increases $F_{\mathrm{eq}}$ by exactly $s_{\mathrm{eq}}$ and multiplies $U_k(n)$ by $\frac{n + 1}{s_{\mathrm{eq}} + 1}\cdot\frac{k - r}{r + 1}$ (for $r < k - 1$) or $\frac{n + 1}{s_{\mathrm{eq}} + 1}\cdot\frac{1}{k}$ (for $r = k - 1$). Here an error $o(\ln k)$ as in Step~1 is not enough, and we need the constant-order terms. For the equitable profile
\[
F_{\mathrm{eq}} = \frac{n^2}{2k} - \frac{n}{2} + O(k) .
\]
At fixed $F_{\mathrm{eq}}$ and fixed edge count, enlarging $N$ by $n$ (dilution) therefore changes the logarithm of the probability by $\frac{ps}{1 - p} + O(p + \frac{ps}{k} + \frac{1}{k})$. By the same expansion the $\Delta m$ additional edges change it by $-\frac{\Delta m}{(1 - p)k} + o(1)$. Moreover
\[
\Delta m = \begin{cases}
\bigl(1 - \frac{\beta}{2}\bigr)np + O(1) & \text{if } p(n) = n^{-\beta},\\[2pt]
\bigl(1 - \frac{\alpha}{2\ln n}\bigr)np + O(1) & \text{if } p(n) = c/(\ln n)^\alpha .
\end{cases}
\]
So the two contributions add up to $\frac{\beta}{2}\cdot\frac{ps}{1 - p} + o(1) = \beta\ln k + o(1)$ in the first case, because $\frac{p}{1 - p} = q(n) + O(p^2)$ and $p\ln k = o(1)$, and to $\frac{\alpha}{2\ln n}\cdot\frac{ps}{1 - p} + o(1) = \alpha + o(1)$ in the second. The $s_{\mathrm{eq}}$ new pairs inside a class contribute $-q(n)s_{\mathrm{eq}} + o(1) = -2\ln k + o(1)$, and $\ln\frac{n + 1}{s_{\mathrm{eq}} + 1} = \ln k + o(1)$. Together this gives
\begin{equation}\label{eq:feq-step-n}
f_{\mathrm{eq}}(k, n + 1) - f_{\mathrm{eq}}(k, n) \;=\; \begin{cases}
\beta\ln k - \ln(r + 1) + \ln(1 - r/k) + \alpha\bfone_{\beta = 0} + o(1) & (0 \le r < k - 1),\\
-(2 - \beta)\ln k + \alpha\bfone_{\beta = 0} + o(1) & (r = k - 1).
\end{cases}
\end{equation}
Note that $f_{\mathrm{eq}}(k, n)$ temporarily \emph{increases} with $n$ while $r + 1 \le \frac{1}{2}k^\beta$, if $\beta > 0$. On each dyadic block $[N_0/2, N_0]$ there are at most $(1 + o(1))\frac{N_0}{s_{\mathrm{eq}}(N_0)}$ block-active values of $k$. For such a $k$ let $n_1 \le n_2$ be the first and the last $n$ in the block for which $(k, n)$ is bad. By~\eqref{eq:active-squeeze}, \eqref{eq:feq-step-n} holds for all $n \in [n_1, n_2]$, and $f_{\mathrm{eq}}(k, n_1) - f_{\mathrm{eq}}(k, n_2) \le (4 + o(1))s_{\mathrm{eq}}$. We distinguish three cases.
\begin{itemize}[nosep]
\item \emph{Regime~A ($\frac{1}{2} \le \beta < \frac{2}{3}$, so $k \ll s_{\mathrm{eq}}$):} Define $h_{\mathrm{eq}}(k, n) := f_{\mathrm{eq}}(k, n) - \ln\binom{k}{n\bmod k}$. By the identity $\Delta_n[\ln U_k(n) - \ln\binom{k}{n\bmod k}] \equiv \ln\frac{n + 1}{s_{\mathrm{eq}} + 1}$ (valid including the wrap-around $r = k - 1$), $h_{\mathrm{eq}}(k, n + 1) - h_{\mathrm{eq}}(k, n) = -(1 - \beta + o(1))\ln k < 0$ at every $n$, while $0 \le \ln\binom{k}{r} \le k\ln 2 = o(s_{\mathrm{eq}})$. Hence $f_{\mathrm{eq}} \in (-s_{\mathrm{eq}}, 3 s_{\mathrm{eq}}) \implies h_{\mathrm{eq}} \in (-2 s_{\mathrm{eq}}, 3 s_{\mathrm{eq}})$, so $[n_1, n_2]$ contains at most $O(\frac{s_{\mathrm{eq}}}{\ln N_0})$ integers, and the total bad density is $O(1/\ln N_0)$.
\item \emph{Regime~B ($0 < \beta < \frac{1}{2}$, so $k^\beta / s_{\mathrm{eq}} \asymp n^{-\beta^2}/(\ln n)^{1 + \beta} \to 0$):} Set $r_1 := \lceil k^\beta n^{\beta^2/2}\rceil = o(s_{\mathrm{eq}}/\ln n)$. In any period of length $k$, a step can be positive only for $r + 1 \le C_\beta k^\beta$ with a constant $C_\beta$, and the total positive variation is at most $\sum_{r + 1 \le C_\beta k^\beta}\ln\frac{C_\beta k^\beta}{r + 1} = O(k^\beta) = o(s_{\mathrm{eq}})$. For every $r \ge r_1$ the function drops by at least $\frac{\beta^2}{2}\ln n - o(1) \ge \frac{\beta^2}{3}\ln n$. A complete period would therefore lower $f_{\mathrm{eq}}$ by $\Omega(k\ln n) \gg s_{\mathrm{eq}}$, so $[n_1, n_2]$ meets at most two periods. It contains at most $2r_1$ integers with $r < r_1$ and at most $\frac{5s_{\mathrm{eq}}}{(\beta^2/3)\ln n}$ with $r \ge r_1$. Summing over $k$ yields bad density $O_\beta(1/\ln N_0)$.
\item \emph{Regime~C ($\beta = 0$, $p(n) = c/(\ln n)^\alpha$):} Set $r_1 := \lceil\sqrt{s_{\mathrm{eq}}}\rceil = o(s_{\mathrm{eq}}/\ln s_{\mathrm{eq}})$. A step can be positive only for $r + 1 \le e^{\alpha + 1}$, so the total rise in any period is $O(1)$, while every step with $r \ge r_1$ lowers $f_{\mathrm{eq}}$ by at least $\frac{1}{2}\ln s_{\mathrm{eq}} - O(1)$. As before, $[n_1, n_2]$ meets at most two periods. So each block-active $k$ contributes at most $2r_1 + O(\frac{s_{\mathrm{eq}}}{\ln s_{\mathrm{eq}}}) = O(s_{\mathrm{eq}})$ bad integers; the intermediate $n$ need not be active. This alone gives bad density $O(1/\ln s_{\mathrm{eq}}(N_0))$. Step~3 improves it to $O(1/\ln N_0)$.
\end{itemize}

\medskip\noindent\emph{Step~3 (Regime~C, sharp bound).}
The bound in Step~2 is attained only by those $k$ for which the bad integers have small residues modulo $k$. We show that such $k$ are rare. Put $q(x) := -\ln(1 - p(x))$ for real $x$ and, for real $k$ and $s \ge 1$,
\[
\Phi_k(s) := (s - 1)\ln k - \tfrac{1}{2}\ln s - \tfrac{1}{2}s(s - 1)\,q(ks) .
\]
Let $n = ks_{\mathrm{eq}} + r$ as in Step~2. The number of equitable partitions is $n!/\bigl((s_{\mathrm{eq}}!)^{k - r}((s_{\mathrm{eq}} + 1)!)^rr!(k - r)!\bigr)$, and passing from $G(n, p)$ to $G(n, m_0(n))$ changes the logarithm of the expectation by $(\ln n)^{O(1)} = o(k)$. Stirling's formula gives
\begin{equation}\label{eq:regC-approx}
f_{\mathrm{eq}}(k, n) = k\,\Phi_k(n/k) + \ln\binom{k}{r} + O(k) .
\end{equation}
Since $0 \le \ln\binom{k}{r} \le k\ln 2$ and $s_{\mathrm{eq}} = o(k)$, every bad pair $(k, n)$ satisfies $\Phi_k(n/k) = O(1)$ and, being active, $q(n)\,n/k = 2\ln k + o(1)$, with $n/k = (\ln k)^{O(1)}$.

\emph{The root $s^*(k)$.} Note that $\Phi_k(1) = 0$; we need the large zero. For every sufficiently large real $k$, bracket it in
\[
J_k := [1.9,\ 2.2]\,\frac{\ln k}{q(k)} .
\]
Uniformly for $s \in J_k$ we have $\ln s = O(\ln\ln k)$, $q(ks)/q(k) = 1 + o(1)$, and $k\,q'(ks) = -(\alpha + o(1))\frac{q(ks)}{s\ln(ks)}$. Hence
\begin{align*}
\frac{\Phi_k(s)}{s\ln k} &= 1 - \frac{s\,q(ks)}{2\ln k} + o(1),\\
\frac{\partial_s\Phi_k(s)}{\ln k} &= \frac{1}{\ln k}\Bigl[\ln k - \frac{1}{2s} - \Bigl(s - \frac{1}{2}\Bigr)q(ks) - \frac{s(s - 1)}{2}\,k\,q'(ks)\Bigr] = 1 - \frac{s\,q(ks)}{\ln k} + o(1) \le -0.8 .
\end{align*}
At the two ends of $J_k$ the first quantity is $0.05 + o(1)$ and $-0.1 + o(1)$, so $\Phi_k$ has exactly one zero $s^*(k)$ in $J_k$. If $(k, n)$ is bad, then $n/k = (\ln k)^{O(1)}$ implies $q(n) = (1 + o(1))q(k)$, and therefore $n/k = (2 + o(1))\frac{\ln k}{q(k)} \in J_k$. By the mean value theorem there is a constant $C'$ with $|n/k - s^*(k)| \le C'/\ln k$ for all bad pairs. At the root $s\,q(ks) = (2 + o(1))\ln k$, so $\partial_s\Phi_k(s^*(k)) = -(1 + o(1))\ln k$, and
\[
\partial_k\Phi_k(s) = \frac{s - 1}{k} - \frac{s^2(s - 1)}{2}\,q'(ks) = \frac{s - 1}{k}\Bigl(1 + (\alpha + o(1))\frac{s\,q(ks)}{2\ln(ks)}\Bigr) .
\]
Implicit differentiation gives, uniformly for all large real $k$ and in particular throughout every dyadic block,
\begin{equation}\label{eq:regC-root}
\frac{ds^*}{dk} = (1 + \alpha + o(1))\frac{s^*(k)}{k\ln k}, \qquad s^*(k) = \Bigl(\frac{2}{c} + o(1)\Bigr)(\ln k)^{\alpha + 1} .
\end{equation}

\emph{Ordinary $k$.} Suppose first that $s^*(k)$ has distance at least $2C'/\ln k$ from the integers. Then every integer $n$ with $|n/k - s^*(k)| \le C'/\ln k$ has a residue $r$ with $C'k/\ln k \le r \le k - C'k/\ln k$. Let $n_1 \le n_2$ be the first and the last bad integer for $k$. Both lie in this interval, and by~\eqref{eq:active-squeeze} the step formula~\eqref{eq:feq-step-n} holds on $[n_1, n_2]$, also at integers $n$ for which $(k, n)$ is not active. So each step there lowers $f_{\mathrm{eq}}(k, \cdot)$ by at least $\ln(k/\ln k) - O(1) \ge \frac{1}{2}\ln k$, and $k$ has at most $1 + 9s_{\mathrm{eq}}/\ln k$ bad integers.

\emph{Exceptional $k$.} The other $k$ are rare.
By~\eqref{eq:regC-root}, for $k$ in a dyadic block $[K_1, 2K_1]$ the increments of $s^*$ are of order $(\ln K_1)^\alpha/K_1$, and its total increase is of order $(\ln K_1)^\alpha$. The number of $k$ in the block with $s^*(k)$ within $2C'/\ln k$ of an integer is therefore
\[
O\bigl((\ln K_1)^\alpha + 1\bigr) \cdot O\Bigl(1 + \frac{K_1}{(\ln K_1)^{\alpha + 1}}\Bigr) = O\Bigl(\frac{K_1}{\ln K_1}\Bigr) .
\]
Each of these $k$ has $O(s_{\mathrm{eq}})$ bad integers by Step~2. The $O(N_0/s_{\mathrm{eq}}(N_0))$ values of $k$ that are block-active on $[N_0/2, N_0]$ lie in a bounded number of dyadic blocks, so the number of bad $n$ in $[N_0/2, N_0]$ is
\[
O\Bigl(\frac{N_0}{s_{\mathrm{eq}}(N_0)}\Bigr) \cdot O\Bigl(\frac{s_{\mathrm{eq}}(N_0)}{\ln N_0}\Bigr) + O\Bigl(\frac{N_0}{s_{\mathrm{eq}}(N_0)\ln N_0}\Bigr) \cdot O(s_{\mathrm{eq}}(N_0)) = O\Bigl(\frac{N_0}{\ln N_0}\Bigr) .
\]
Summing over dyadic blocks gives the claim.
\end{proof}

\begin{remark}[Regime~C]\label{rem:equidist-eq}
The sharp bound in Step~3 is also proved in Lean, in the file \texttt{Theorem14RegimeCEquidist.lean}, with explicit bounds for the increments of $s^*(k)$ (Section~\ref{subsec:lean}).
\end{remark}

% =====================================================================
\section{The Number of Colourings and Quiet Planting}
\label{sec:harvest}
% =====================================================================

In this section we prove Theorem~\ref{thm:harvest}. We first extend the second-moment bound $\Exp[Z^2]/\Exp[Z]^2 = 1 + o(1)$ from the threshold $K(n, M) + 1$ to the range $[K(n, M) + 1,\, c_n K(n, M)]$ when $p \ll (\ln n)^{-1}$ (and to $[K(n, M) + 1,\, K(n, M) + o(K/\ln K)]$ for $n^{-2/3}(\ln n)^2 \ll p \le \frac{2 - \varepsilon}{\ln n}$).

\begin{proposition}[Second moment above the threshold]\label{prop:extended-sm}
Fix $\varepsilon \in (0, 2)$ and let $n^{-2/3}(\ln n)^2 \ll p(n) \le \frac{2 - \varepsilon}{\ln n}$. Fix a sequence $\epsilon_n \to 0$. Call a pair $(M, k)$ of integers with $M \in \calM$ \emph{admissible} if, with $K = K(n, M)$, either
\begin{itemize}[nosep]
\item $k \in [K + 1,\, K + \epsilon_nK/\ln K]$ (for any $p$ in the full range), or
\item $p \ll (\ln n)^{-1}$, $1 \le c_n = o(\min((p\ln n)^{-1/2}, \ln n))$ is a fixed sequence, and $k \in [K + 1,\, c_nK]$.
\end{itemize}
Then uniformly over all admissible pairs $(M, k)$,
\[
\Exp_{G(n, M)}\bigl[Z_{\mathrm{all}}(k) - Z_{\mathrm{tame}}(k)\bigr] \;=\; o\bigl(\Exp_{G(n, M)}[Z_{\mathrm{tame}}(k)]\bigr),
\qquad
\frac{\Exp_{G(n, M)}[Z_{\mathrm{tame}}(k)^2]}{\Exp_{G(n, M)}[Z_{\mathrm{tame}}(k)]^2} \;=\; 1 + o(1);
\]
the same holds at the common test $k = K(n, M_-) + 1$ uniformly over all $M \in \calM$.

For equitable colourings, impose in each of the two displayed ranges \emph{both} endpoints with $K(n, M)$ replaced throughout by $K_{\mathrm{eq}}(n, M)$. Then
\[
\frac{\Exp_{G(n, M)}[Z_{\mathrm{eq}}(k)^2]}{\Exp_{G(n, M)}[Z_{\mathrm{eq}}(k)]^2} \;=\; 1 + o(1)
\]
uniformly over all pairs $(M, k)$ that are admissible in this sense. The conclusion also holds at the separate common test $k = K_{\mathrm{eq}}(n, M_-) + 1$, uniformly over all $M \in \calM$.
\end{proposition}

The lower endpoints are needed. For an integer-valued count $\Exp[Z^2]/\Exp[Z]^2 \ge 1/\Exp[Z]$, and at $k = K_{\mathrm{eq}}(n, M) - 1$, when equitable colourings with $k$ classes are possible at all, this exceeds $\omega \to \infty$.

\begin{proof}
Write $q_p s = (2 - \delta)\ln k = 2\ln k - \delta\ln k$ with $\delta \ge -o(1/\ln k)$. For every $k$ in the near-threshold range $\delta\ln k = o(1)$, we have $q_p s = 2\ln k + o(1)$, so Lemma~\ref{lem:A}, Corollary~\ref{cor:region1}, Theorem~\ref{thm:region2}, and Theorem~\ref{thm:region3} apply directly once $\ln\Exp[Z(k)] \ge 2s$ (which follows from Lemma~\ref{lem:A}(4) for $Z_{\mathrm{tame}}$ and from Lemma~\ref{lem:step-eq}(2)--(3), summed over $K_{\mathrm{eq}}(n, M) \le k' < k$, for $Z_{\mathrm{eq}}$; here $q_pn/k' \ge 2\ln k' - o(1)$ for all these $k'$). At the common tests $k = K(n, M_-) + 1$ and $k = K_{\mathrm{eq}}(n, M_-) + 1$ the same bounds at $M_-$ and the shift bound~\eqref{eq:edge-window-shift} give $\ln\Exp_{G(n, M)}[Z(k)] \ge 2s$ for every $M \in \calM$. All error terms depend only on $n$, $p$, $\varepsilon$, and the sequences $\epsilon_n$, $c_n$, and not on the admissible pair.

Suppose now that $p \ll (\ln n)^{-1}$ and $k \in [K(n, M) + 1,\, c_n K(n, M)]$, where $1 \le c_n = o(\min((p\ln n)^{-1/2}, \ln n))$. Then $q_p s = (2 - \delta)\ln k = \frac{2 - o(1)}{C}\ln k \ge \frac{2 - o(1)}{c_n}\ln k \to \infty$ (with $C := k/K(n, M) \le c_n$), $\sigma_a^2 = (1 + o(1))/q_p \gg \ln n$, $t_{\mathrm{cap}}/s = O(c_n\sqrt{q_p/\ln k}) \to 0$, and $p t_{\mathrm{cap}} = O(\sqrt{p\ln n}) \to 0$. Since $k \ge K(n, M)$, the parameters $\mu = n/k^2$ and $\lambda = (1 + o(1))s^2/2$ are non-increasing in $C$, so Lemma~\ref{lem:A}(2) (tame + $L^2$ equivalence), Proposition~\ref{prop:envelope} (with global tilt $\theta \in [q_p, \theta_0]$), Theorem~\ref{thm:engine2} (for $p \ge n^{-0.15}$), and Region~III (Lemma~\ref{lem:secant-residual}, where $p s_{\max} = O(\ln k)$ and $t_{\mathrm{cap}}/s = o(1)$, and Theorem~\ref{thm:region3}, where $q_p s / 2 - \ln k = -\frac{\delta}{2}\ln k \le o(1)$ only improves both medium-cell and giant-cell bounds) apply directly.

For Theorem~\ref{thm:engine1} ($p \le (\ln n)^{-3}$) in this extended range, we raise the backward-induction truncation level to
\[
\rhoD \;:=\; \max\bigl(r_0 - 1,\; \lceil c_n\sqrt{\ln n}\rceil\bigr).
\]
Every limit in Lemma~\ref{lem:r0-bounds}(3) survives: $p\rhoD^2 = O(p r_0^2 + p c_n^2\ln n) \to 0$ by the hypothesis $c_n = o((p\ln n)^{-1/2})$; $p\rhoD\ln n \le O(p r_0\ln n) + \sqrt{p c_n^2\ln n}\cdot\sqrt{p(\ln n)^2} \to 0$ because $p(\ln n)^2 \to 0$; $\rhoD(\ln k)^2/n \to 0$; and $\rhoD/s = O(r_0/s + c_n^2 q_p/\sqrt{\ln n}) \to 0$ since $c_n^2 q_p/\sqrt{\ln n} = O((p c_n^2\ln n)/(\ln n)^{3/2}) \to 0$. Checking the two over-cap cases of Theorem~\ref{thm:engine1} Step~4 at $q_p s = (2 - \delta)\ln k \ge \frac{2 - o(1)}{c_n}\ln k$:
\begin{itemize}[nosep]
\item \emph{Case~A ($n_> \ge \frac{1}{2}n_i$):} Lemma~\ref{lem:overcap} supplies negative surplus $-0.038\rhoD\theta' x n_> \le -0.00475\rhoD\theta' s_{\max} \le -(0.0095 - o(1))\rhoD\frac{\ln k}{c_n} \le -0.003(\ln n)^{3/2}$, which strictly dominates the cost $\frac{1}{2}\ln(2\pi n) + 2$.
\item \emph{Case~B$'$ ($0 < n_> < \frac{1}{2}n_i$):} With $\theta' a_i \ge (\frac{1}{2} - o(1))\frac{\ln k}{c_n}$, Lemma~\ref{lem:overcap} supplies negative surplus $-0.25\theta'\rhoD^2 - 0.019\rhoD(\theta' a_i)\frac{n_>}{n_i}$, whose terms dominate $\frac{n_>}{n_i} + O(\frac{C_B\rhoD}{\Sigma_i}) + O(C_B t\rhoD)$ by factors $\Omega(\sqrt{\ln n}\,\ln k)$, $\Omega(\sqrt{\ln n}\,\ln k)$, and $\Omega(\rhoD) \to \infty$ respectively.
\end{itemize}
All remaining steps of Theorem~\ref{thm:engine1} (Steps~0--3, Case~0, and Step~5, where $s \ge \Omega((\ln n)^4/c_n) \gg \ln n$), together with Lemmas~\ref{lem:overcap}--\ref{lem:major-arc} (which use only the Lemma~\ref{lem:r0-bounds}(3) limits along with $\Sigma_i/\rhoD \gg \ln n$ and $R_*/\rhoD \to \infty$), hold with this $\rhoD$.

For Region~II ($\calN_{0.25}$), split at $\varsigma_n := p^{1/4} \to 0$:
\begin{itemize}[nosep]
\item \emph{Subcase~(i): $\delta\ln k \le \varsigma_n$.} Here $q_p s = 2\ln k + o(1)$, so Theorem~\ref{thm:region2} yields cluster sum $\le \exp((1 + o(1))s)$. For $Z_{\mathrm{tame}}$, Lemma~\ref{lem:A}(4) gives $\ln\Exp[Z_{\mathrm{tame}}(k)] \gg 2s$; for $Z_{\mathrm{eq}}$, Lemma~\ref{lem:step-eq}(2)--(3) (using $\varepsilon(k') \le \varsigma_n = o(1)$ at every $k' \in [K_{\mathrm{eq}}(n, M), k - 1]$) gives $\ln\Exp[Z_{\mathrm{eq}}(k)] \ge (1 - o(1))s\min(\ln s, \ln k) - \ln\omega \gg 2s$. Dividing gives Region~II $= o(1)$.
\item \emph{Subcase~(ii): $\delta\ln k > \varsigma_n$.} Set $q_p^* := \frac{2\ln k}{s}$ and $\Delta q := q_p^* - q_p = \frac{\delta\ln k}{s} > 0$. For every $\tau \in \calN_{0.25}(\sigma)$ with optimal matching $\pi = \mathrm{id}$ and $M^{\mathrm{tot}} = n - \sum_j m_{jj} \le 0.25 n$, each column satisfies $E_{\mathrm{new}}^{(j)} \le \frac{1}{2}(b_j^2 - m_{jj}^2) \le s_{\max}(b_j - m_{jj})$, so $E_{\mathrm{new}} \le 0.25 s_{\max} n$ and
\begin{align*}
\Prob(\tau\text{ proper} \mid \sigma\text{ proper}) &\;\le\; e^{-q_p E_{\mathrm{new}}} \;=\; e^{\Delta q\cdot E_{\mathrm{new}}} e^{-q_p^* E_{\mathrm{new}}}\\
&\;\le\; \exp\bigl((0.25 + o(1))\delta n\ln k\bigr) e^{-q_p^* E_{\mathrm{new}}}.
\end{align*}
At the lifted rate $q_p^* = \frac{2}{2 - \delta}q_p$, we have $q_p^* s = 2\ln k$ and $q_p^* \ln n = O(c_n p\ln n) = o(\sqrt{p\ln n}) \to 0$. On the original tame margins $a, b \in \calT$, we have $q_p^* t_{\mathrm{cap}} = O(c_n\sqrt{p\ln n}) = o(1)$ and $(q_p^*)^2 k^{-1}\sum_{j=1}^k(a_j - s)^2 \le (q_p^*)^2(2/q_p) = O(c_n^2 q_p) = o(1)$, so every step in the proof of Theorem~\ref{thm:region2} (in particular~\eqref{eq:l2-cluster-avg} and the bounds on $q_p^* d_j$ and $q_p^*(s - b_j)_+$) applies on $\calT$ with $q_p^*$ in place of $q_p$, yielding $\sum_{\tau \in \calN_{0.25}(\sigma)} e^{-q_p^* E_{\mathrm{new}}} \le \exp((1 + o(1))s)$. Meanwhile, direct Stirling evaluation gives $\ln\Exp_{G(n, M)}[Z_{\mathrm{tame}}(k)] \ge \ln\Exp_{G(n, M)}[Z_{\mathrm{eq}}(k)] = (\frac{1}{2} - o(1))\delta n\ln k$ (since $\delta n\ln k > p^{1/4} n \gg k\ln k + k\ln s + s\ln k + np$). Dividing yields Region~II $\le \exp(-(0.25 - o(1))\delta n\ln k) = o(1)$. \qedhere
\end{itemize}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:harvest}]
\textbf{Part~(1).}
In statements about $Z_{\mathrm{tame}}(k)$ in $G(n, p)$ we freeze the class $\calT$ at the reference edge count: it is the class of Definition~\ref{def:tame-class} with $q_p$ computed at $m$, and the same class is used for every value $M \in \calM$ of $e(G)$. By Lemma~\ref{lem:A}(2) with $\varepsilon'$ shifted by $o(1)$, this changes no first moment by more than a factor $1 + o(1)$.

Fix $M \in \calM$ and $k$ in the stated range (or the equitable range for $Z_{\mathrm{eq}}(k)$). By Chebyshev's inequality and Proposition~\ref{prop:extended-sm}, $Z_{\mathrm{tame}}(k)/\Exp_{G(n, M)}[Z_{\mathrm{tame}}(k)] \xrightarrow{\Prob} 1$ (and likewise for $Z_{\mathrm{eq}}(k)$ in the equitable range). Set $R(k) := Z_{\mathrm{all}}(k) - Z_{\mathrm{tame}}(k) \ge 0$; by Proposition~\ref{prop:extended-sm}, $\Exp[R(k)] = o(\Exp[Z_{\mathrm{tame}}(k)])$, so Markov's inequality gives $R(k)/\Exp[Z_{\mathrm{tame}}(k)] \xrightarrow{\Prob} 0$. Since every tame profile has $a_i \ge s_{\min} \ge 1$, $S_k$ acts freely on ordered tame colourings, yielding the pointwise sandwich $Z_{\mathrm{tame}}(k) \le Z_{\mathrm{surj}}(k) \le Z_{\mathrm{all}}(k) = Z_{\mathrm{tame}}(k) + R(k)$ and hence $Z(k)/\Exp_{G(n, M)}[Z(k)] \xrightarrow{\Prob} 1$ uniformly over $M \in \calM$ for all $Z \in \{Z_{\mathrm{tame}}, Z_{\mathrm{surj}}, Z_{\mathrm{all}}, Y_{\mathrm{all}}\}$.

In $G \sim G(n, p)$, taking a deterministic $k$ eligible for every $M \in \calM$ and integrating over $M = e(G) \in \calM$ gives the conditional law of large numbers $Z(k)/\Exp[Z(k) \mid e(G)] \xrightarrow{\Prob} 1$, hence $\ln Z(k) - \ln\Exp[Z(k) \mid e(G)] \xrightarrow{\Prob} 0$. For any tame profile $a \in \calT$ ($\Delta F(a) \le k/q_p$) and any $j$ between $m$ and $M \in \calM$,
\[
\ln\frac{\Prob_{G(n, j + 1)}(\sigma_a\text{ proper})}{\Prob_{G(n, j)}(\sigma_a\text{ proper})} \;=\; \ln\!\left(1 - \frac{F(a)}{N - j}\right) \;=\; -\frac{F_{\mathrm{bal}}}{(1 - p)N} + O\!\left(\frac{k}{q_p N} + \frac{F_{\mathrm{bal}}^2}{N^2} + \frac{F_{\mathrm{bal}}\omega\sqrt{p}}{N^{3/2}}\right).
\]
Summing over the $|M - m| \le \omega\sqrt{p(1 - p)N} + 1$ unit steps yields uniformly over $M \in \calM$:
\[
\ln\Exp[Z(k) \mid M] - \ln\Exp[Z(k) \mid m] \;=\; -\frac{F_{\mathrm{bal}}}{(1 - p)N}(M - m) + O\!\left(\frac{\omega}{\sqrt{p} s} + \omega\sqrt{p}\,\mu + \frac{\omega^2 p}{k}\right),
\]
where the error is $o(1)$ in our range of $p$ (recall $\omega = \min(\ln\ln n,\, p^{-1/4})$: $\frac{\omega}{\sqrt{p}s} = O(\frac{\omega c_n\sqrt{p}}{\ln k}) \to 0$ with $c_n := 1$ in the near-threshold range, $\frac{\omega^2 p}{k} \to 0$, and $n p^{3/2} = (n^{2/3} p)^{3/2} \gg (\ln n)^3$ gives $\omega\sqrt{p}\mu = O(\frac{\omega(\ln d)^2}{n p^{3/2}}) = o(\frac{\ln\ln n}{\ln n}) = o(1)$). By de Moivre--Laplace, $(e(G) - m)/\sqrt{p(1 - p)N} \xrightarrow{d} \mathcal{N}(0, 1)$, so Slutsky's theorem proves the log-normal limit with $\sigma_{\mathrm{edge}}(k) = (1 + o(1))\frac{s\sqrt{p}}{\sqrt{2}} \to \infty$.

For the failure of the unconditional law of large numbers in $G(n, p)$, write $m = \lfloor pN\rfloor = pN - \theta_m$ with $\theta_m \in [0, 1)$. For every tame profile $a \in \calT$, each summand of $h(F(a)) + q_p F(a) = \sum_{t = 0}^{F(a) - 1}\ln\bigl(1 - \frac{pt - \theta_m}{(1 - p)(N - t)}\bigr)$ is at most $-\frac{pt}{(1 - p)N} + \frac{\theta_m}{(1 - p)(N - F(a))}$, whether or not $pt \ge \theta_m$, so summing over $t = 0, \dots, F(a) - 1$ gives
\[
-q_p F(a) - h(F(a)) \;\ge\; \frac{p}{(1 - p)N}\binom{F(a)}{2} - \frac{F(a)}{(1 - p)(N - F(a))} \;=\; \left(\frac{1}{2} - o(1)\right)\sigma_{\mathrm{edge}}(k)^2
\]
(since $F(a)/N = O(1/k) = o(1) \ll \sigma_{\mathrm{edge}}(k)^2$), whence $\Exp_{G(n, p)}[Z(k)]$ is at least $\exp\bigl((\frac{1}{2} - o(1))\sigma_{\mathrm{edge}}(k)^2\bigr)\Exp_{G(n, m)}[Z(k)]$. On the whp event $\{e(G) \in \calM,\, Z(k) \le 2\Exp[Z(k) \mid e(G)]\}$, we have $Z(k) \le 2\exp(\omega\sigma_{\mathrm{edge}}(k) + o(1))\Exp_{G(n, m)}[Z(k)]$; since $\omega \ll \sigma_{\mathrm{edge}}(k)$, dividing yields $Z(k)/\Exp_{G(n, p)}[Z(k)] \le \exp(-(\frac{1}{2} - o(1))\sigma_{\mathrm{edge}}(k)^2) \xrightarrow{\Prob} 0$.

\medskip\noindent\textbf{Part~(2).}
For any $M$-edge graph $G$, Bayes' rule gives
\[
\frac{\Prob(G^*_{\mathrm{tame}}(n, M, k) = G)}{\Prob(G(n, M) = G)} \;=\; \frac{Z_{\mathrm{tame}}(G)}{\Exp_{G(n, M)}[Z_{\mathrm{tame}}]},
\]
and likewise for $G^*_{\mathrm{all}}$ and $G^*_{\mathrm{eq}}$. By Cauchy--Schwarz (the planting lemma of~\cite{AchlioptasCojaOghlan2008}) and Proposition~\ref{prop:extended-sm},
\[
\TV\bigl(G^*_{\mathrm{tame}}(n, M, k),\, G(n, M)\bigr) \;=\; \frac{1}{2}\Exp_{G(n, M)}\!\left|\frac{Z_{\mathrm{tame}}}{\Exp[Z_{\mathrm{tame}}]} - 1\right| \;\le\; \frac{1}{2}\sqrt{\frac{\Exp[Z_{\mathrm{tame}}^2]}{\Exp[Z_{\mathrm{tame}}]^2} - 1} \;=\; o(1).
\]
By the data-processing inequality and Proposition~\ref{prop:extended-sm}, $\TV(G^*_{\mathrm{all}}, G^*_{\mathrm{tame}}) \le \TV(\pi^{\mathrm{all}}, \pi^{\mathrm{tame}}) = \Exp[Z_{\mathrm{all}} - Z_{\mathrm{tame}}]/\Exp[Z_{\mathrm{all}}] = o(1)$, giving $\TV(G^*_{\mathrm{all}}, G(n, M)) \to 0$. Moreover, for any $G$ with $Y_{\mathrm{all}}(G) \ge 1$ and any $\sigma \in [k]^n$, the $\binom{N - F(\sigma)}{M}$ factors cancel in Bayes' rule, yielding $\Prob(\sigma^* = \sigma \mid G^*_{\mathrm{all}} = G) = \frac{\bfone_{\sigma\text{ proper for }G}}{Y_{\mathrm{all}}(G)} = \Prob(\sigma_{\mathrm{null}} = \sigma \mid G_{\mathrm{null}} = G)$, whence $\TV((G^*_{\mathrm{all}}, \sigma^*), (G_{\mathrm{null}}, \sigma_{\mathrm{null}})) \le \TV(G^*_{\mathrm{all}}, G(n, M)) + \Prob(Z_{\mathrm{all}} = 0) = o(1)$. Conversely, for every $2 \le k' \le K(n, m) - 1$, $G^*_{\mathrm{all}}(n, m, k')$ is deterministically $k'$-colourable while by the definition~\eqref{eq:K-defs} of $K(n, m)$ and Markov's inequality (using class splitting $Z_{\mathrm{all}}(k') \ge \bfone_{\chi(G) \le k'}$) we have $\Prob_{G(n, m)}(\chi(G) \le k') \le \Exp_{G(n, m)}[Z_{\mathrm{all}}(k')] < \omega^{-1} = o(1)$, giving $\TV = 1 - o(1)$.

For $Z_{\mathrm{eq}}$, the same argument via Proposition~\ref{prop:extended-sm} gives $\TV\bigl(G^*_{\mathrm{eq}}(n, M, k),\, G(n, M)\bigr) \to 0$ for all $k$ in the equitable range of Proposition~\ref{prop:extended-sm}. Conversely, for every $2 \le k' \le K_{\mathrm{eq}}(n, M) - 1$, the geometric sum from Lemma~\ref{lem:step-eq} at $M$ gives
\[
\Prob_{G(n, M)}\bigl(\chi_{\mathrm{eq}}(G) \le k'\bigr) \;\le\; \sum_{j=1}^{K_{\mathrm{eq}}(n, M) - 1}\Exp_{G(n, M)}\bigl[Z_{\mathrm{eq}}(j)\bigr] \;<\; 2\omega^{-1} \;=\; o(1),
\]
whence $\TV = 1 - o(1)$.

For uniform planting at $k = K(n, m) + 1$ when $p \gg n^{-1/2}\ln n$ (so $s \ll k$), let $\mathfrak{E}$ be the event that $G$ admits a proper $k$-colouring with $\Delta F_k(\sigma) \ge \frac{1}{4}n$. Under $G^*_{\mathrm{unif}}$, pairwise independence of monochromatic pair indicators under $\Unif([k]^n)$ gives $\Exp[\Delta F_k(\sigma^*)] = \frac{n - s}{2}$ and $\Var(\Delta F_k(\sigma^*)) \le \frac{ns}{2}$, so Chebyshev yields $\Prob(G^*_{\mathrm{unif}} \in \mathfrak{E}) = 1 - O(1/k) = 1 - o(1)$. Under $G(n, m)$, applying~\eqref{eq:h-global-upper} and summing over all unordered partitions into $\le k$ non-empty blocks ($\sum_{j=0}^{k-1}\frac{(k - j)^n}{(k - j)!} = (1 + o(1))\frac{k^n}{k!}$) yields, via Stirling and Lemma~\ref{lem:A}(5),
\[
\ln\Prob_{G(n, m)}(\mathfrak{E}) \;\le\; \ln\Exp_{G(n, m)}[Z_{\mathrm{all}}(k)] + \frac{k}{2}\ln(2\ln k) + O(k) - \frac{1}{4}\tilde{p} n \;=\; -\left(\frac{1}{2} - o(1)\right)k\ln k \;\to\; -\infty,
\]
because $\frac{1}{4}\tilde{p} n = (\frac{1}{2} + o(1))k\ln k$ while $\ln\Exp[Z_{\mathrm{all}}(K(n, m) + 1)] = O(s\ln k) = o(k\ln k)$ for $s \ll k$. Hence $\TV(G^*_{\mathrm{unif}}, G(n, m)) = 1 - o(1)$.

Finally, in $G(n, p)$, naive planting $G^*_{\mathrm{naive}}$ (for any profile prior supported on $\calT$) shifts the expected edge count downward by $p F(\sigma^*) = (1 + o(1))\sigma_{\mathrm{edge}}(k)\sqrt{p(1 - p)N} \gg \sqrt{p(1 - p)N}$, so thresholding $e(G)$ gives $\TV(G^*_{\mathrm{naive}}, G(n, p)) = 1 - o(1)$. For edge-density-matched planting $G^*_{\mathrm{match}}$ (with $N' := N - F(\sigma^*)$ and $p' := pN/N'$, so $N' p' = Np$ and $p'(1 - p')N' = p(1 - p)N(1 - O(p/k))$), the local limit theorem for the binomial distribution around $N' p' = N p$ gives $\frac{\Prob(M^* = M \mid \sigma^*)}{\Prob(M_G = M)} = 1 + o(1)$ uniformly over $\sigma^* \in \calT$ and $M \in \calM$, whence $\TV(M^*, M_G) = o(1)$ and $\TV(\mathcal{L}(\sigma^* \mid M^* = M), \pi^{\mathrm{tame}}_{n, m, k}) = o(1)$ uniformly over $M \in \calM$. To compare $\pi^{\mathrm{tame}}_{n, m, k}$ with $\pi^{\mathrm{tame}}_{n, M, k}$, sum the unit edge-step identity above after subtracting the common balanced term $F_{\mathrm{bal}}$: on tame margins ($\Delta F(\sigma^*) \le k/q_p$), the log-likelihood ratio between $M$ and $m$ varies by at most $O(|M - m|\,\Delta F(\sigma^*)/N) = O(|M - m|k/(N q_p)) = O(\omega/(\sqrt{p}s)) = o(1)$ uniformly over $M \in \calM$, while the $O(\omega/\sqrt{pN})$ relative shift in the cutoff of $\calT$ between $m$ and $M$ is sandwiched by shifting $\varepsilon'$ by $o(1)$ and costs $o(1)$ mass by Lemma~\ref{lem:A}(2). Thus $\TV(\pi^{\mathrm{tame}}_{n, m, k}, \pi^{\mathrm{tame}}_{n, M, k}) = o(1)$ and hence $\TV(\mathcal{L}(\sigma^* \mid M^* = M), \pi^{\mathrm{tame}}_{n, M, k}) = o(1)$ uniformly over $M \in \calM$. Since $G^*_{\mathrm{match}} \mid (\sigma^*, M^* = M)$ has the same uniform $M$-edge kernel as $G^*_{\mathrm{tame}}(n, M, k)$, the triangle and data-processing inequalities yield $\TV(G^*_{\mathrm{match}}(n, p, k), G(n, p)) \to 0$ (and likewise for $G^*_{\mathrm{eq, match}}$, where the equitable prior does not depend on $M$).
\end{proof}

% =====================================================================
\section{Breakdown of Moment Methods Above \texorpdfstring{$2/\ln n$}{2/ln n}}
\label{sec:breakdown}
% =====================================================================

We prove Theorem~\ref{thm:breakdown}. Fix $c > 2$ and set $p = c/\ln n$, $q_p = -\ln(1 - p) = \frac{c}{\ln n} + O((\ln n)^{-2})$, and $\omega = \min(\ln\ln n,\, p^{-1/4})$ ($= \ln\ln n$ for large $n$). Since Lemma~\ref{lem:A} holds for every $p \le C/\ln n$, Parts~(1)--(4) apply at $p = c/\ln n$. Let $k = K_{\mathrm{all}} + O(1)$ (so $s = n/k = (1 + o(1))\frac{2}{c}(\ln n)^2$), let $\alpha_0$ solve $\binom{n}{\alpha_0}(1 - p)^{\binom{\alpha_0}{2}} = 1$, and recall $\alpha_+ := \max\{a \in \mathbb{N} : \Exp_{G(n, p)}[I_a] \ge \omega^{-1}\}$ from~\eqref{eq:alpha-plus-def}.

By definition, $\Exp_{G(n, p)}[I_{\alpha_+ + 1}] < \omega^{-1} \to 0$ holds for \emph{every} $n$ (regardless of $\operatorname{frac}(\alpha_0)$), so $\alpha(G) \le \alpha_+$ whp in both $G(n, p)$ and $G(n, m)$ (since $m = \lfloor pN\rfloor$ gives $\Prob_{G(n, m)}(I\text{ indep.}) \le (1 + o(1))(1 - p)^{\binom{a}{2}}$). Near $\alpha_0$, the unit-step ratio is $\Exp[I_{a + 1}]/\Exp[I_a] = \frac{n - a}{a + 1}(1 - p)^a = (1 + o(1))(e^2 k)^{-1} \ll \omega^{-1}$, so $\alpha_+ \in \{\lfloor\alpha_0\rfloor,\, \lfloor\alpha_0\rfloor + 1\}$. By Lemma~\ref{lem:A}(3), $\alpha_+ - s = \frac{2}{q_p} + O(1) = \frac{2}{q_p}(1 + O(1/\ln n))$, and $\Exp_{G(n, p)}[I_{\alpha_+}] \in [\omega^{-1},\, (1 + o(1))e^2 k/\omega] \subset [\omega^{-1}, O(k)]$.

\begin{proof}[Proof of Theorem~\ref{thm:breakdown}\textup{(1)}]
Let $X_1, \dots, X_{k'}$ be the tilted i.i.d.\ variables of Lemma~\ref{lem:A} with $\Exp[X_1] = s' := n/k'$ and $\tilde{p} = q_p$ (in $G(n, p)$) or $\tilde{p} = q_p + O(p/k')$ (in $G(n, m)$), and let $\tilde{X}_1, \dots, \tilde{X}_{k'}$ be i.i.d.\ copies of $X_1 \mid \{X_1 \le \alpha_+\}$ with partition function $Z_{\nu, \le \alpha_+} = Z_\nu(1 - \Prob(X_1 > \alpha_+))$. For any $k' \in [K_{\mathrm{all}},\, K_{\mathrm{all}} + n^{1 - 2/c - \delta}]$ (so $s' = s - O(n^{-2/c})$), using the same $\nu$ and retaining the common factor $E_{\mathrm{bal}} := \exp(h(F_{\mathrm{bal}}(k')) + \tilde{p} F_{\mathrm{bal}}(k'))$ (equal to $1$ in $G(n, p)$ and given by~\eqref{eq:tilted-llt} in $G(n, m)$) gives
\[
\Exp[Y_{\le \alpha_+}(k')] \;\le\; e^{O(p)} E_{\mathrm{bal}}\frac{n!}{\nu^n} Z_\nu^{k'}\bigl(1 - \Prob(X_1 > \alpha_+)\bigr)^{k'},
\qquad
\Exp[Y_{\mathrm{all}}(k')] \;\ge\; \frac{1 - o(1)}{\sqrt{2\pi k'\sigma_a^2}} E_{\mathrm{bal}}\frac{n!}{\nu^n} Z_\nu^{k'},
\]
whence $E_{\mathrm{bal}}$ cancels and $\Exp[Z_{\le \alpha_+}(k')]/\Exp[Z_{\mathrm{all}}(k')] \le n\exp(-k'\Prob(X_1 > \alpha_+))$. Since $\alpha_+ - s' = \frac{2}{q_p}(1 + O(1/\ln n))$, the cubic skewness correction is $(\alpha_+ - s')^3/(6 s^2) = O(1/\ln n) = o(1)$, and the Gaussian normaliser $1/\sqrt{2\pi\sigma_a^2}$ costs $O(\ln\ln n)$ in log scale,
\begin{align*}
\Prob(X_1 > \alpha_+) &\;=\; \exp\!\left(-\frac{q_p}{2}\left(\frac{2}{q_p}\right)^2\bigl(1 + O(1/\ln n)\bigr) + O(\ln\ln n)\right)\\
&\;=\; \exp\!\left(-\frac{2}{q_p}\bigl(1 + O(\ln\ln n/\ln n)\bigr)\right) \;=\; n^{-\frac{2}{c} + o(1)},
\end{align*}
so $k'\Prob(X_1 > \alpha_+) = n^{1 - \frac{2}{c} + o(1)}$. Put $d := 1 - \frac{2}{c}$ and fix $0 < \delta < d$. By Lemma~\ref{lem:A}(4), at $k' := K_{\mathrm{all}} + \lfloor n^{d - \delta}\rfloor$ we have $\ln\Exp[Z_{\mathrm{all}}(k')] = O(n^{d - \delta}(\ln n)^3)$, whence $\Exp[Z_{\le \alpha_+}(k')] \le \exp(-n^{d + o(1)}) = o(1)$. Suppose that $\alpha(G) \le \alpha_+$ and $\chi(G) \le k'$. Splitting classes with at least two vertices, we obtain a proper partition into exactly $k' \le n$ nonempty classes, all of size at most $\alpha_+$. Its $k'!$ labellings give $Z_{\le \alpha_+}(k') \ge 1$. So Markov's inequality gives $\Prob(\chi(G) \le k') \le \Prob(\alpha(G) > \alpha_+) + \Exp[Z_{\le \alpha_+}(k')] = o(1)$ in both $G(n, p)$ and $G(n, m)$. As this holds for every fixed $\delta \in (0, d)$, it holds for some $\delta = \delta(n) \to 0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:breakdown}\textup{(2)}]
Fix $c_0 \in (0, 1]$ and any deterministic $\calA \subseteq [k]^n$ with $\Exp[Z_{\calA}(k)] \ge c_0\,\Exp[Z_{\mathrm{all}}(k)]$ at $k = K_{\mathrm{all}} + O(1)$. Let $p_a := \Prob(X_1 = a)$ under the tilted law ($\Exp[X_1] = s$). Near $t_{\max} := \sqrt{2\ln k / q_p}$, $p_{a + 1}/p_a = e^{-\sqrt{2 c} + o(1)}$, so there exists an integer $a_* = s + t_{\max} - O(\ln\ln n)$ with $\mu_* := k p_{a_*} \in [\ln(8/c_0),\, e^{\sqrt{2 c} + 1}\ln(8/c_0)]$. Set $M_0 := \lceil\frac{8}{c_0}\mu_*\rceil = O(1)$ and let $m_{a_*}(\sigma)$ be the number of classes of size $a_*$ in $\sigma$. Under the tilted profile law conditioned on $S_k = n$, for every fixed $j \ge 1$ the uniform local limit theorem for $S_{k - j}$ (proved identically to~\eqref{eq:unif-lclt-ratio}) gives conditional factorial moments $\Exp[(m_{a_*})_j \mid S_k = n] = (k)_j p_{a_*}^j\,\Prob(S_{k - j} = n - j a_*)/\Prob(S_k = n) = (1 + o(1))\mu_*^j$. Applying Bonferroni's inclusion--exclusion inequalities up to a sufficiently large fixed order (uniformly over the bounded parameter $\mu_*$) yields $\Prob(m_{a_*} = 0 \mid S_k = n) = (1 + o(1))e^{-\mu_*} \le \frac{c_0}{8} + o(1)$, and Markov's inequality gives $\Prob(m_{a_*} > M_0 \mid S_k = n) \le \frac{(1 + o(1))\mu_*}{M_0} \le \frac{c_0}{8} + o(1)$.

These are bounds under the conditioned product law. In $G(n, p)$ with $\tilde{p} = q_p$ this is the law of the profile under the first-moment law of $Z_{\mathrm{all}}(k)$, by~\eqref{eq:tilted-identity}. In $G(n, m)$ the bound~\eqref{eq:h-global-upper} holds for \emph{all} profiles, and by the matching estimate on $\calT$ and Lemma~\ref{lem:A}(2) the normaliser is at least $1 - o(1)$ times the corresponding sum. So the mass of any set of profiles under the first-moment law is at most $1 + o(1)$ times its mass under the conditioned product law. In both models the two discarded events therefore have mass at most $\frac{c_0}{8} + o(1) \le \frac{c_0}{4}$ each. Thus $\calA' := \calA \cap \{1 \le m_{a_*}(\sigma) \le M_0\}$ retains $\Exp[Z_{\calA'}] \ge \frac{c_0}{2}\Exp[Z_{\mathrm{all}}]$.

Let $E_I := \{I\text{ is independent}\}$, and let $Z_{\calA'}(I)$ be $\frac{1}{k!}$ times the number of $\sigma \in \calA'$ that contain $I$ as a colour class and whose other classes are all independent; the edges inside $I$ are not tested. Define
\[
S := \sum_{|I| = a_*}\bfone_{E_I}Z_{\calA'}(I) = \frac{1}{k!}\sum_{\sigma \in \calA'}m_{a_*}(\sigma)\bfone_{\{\sigma\text{ proper}\}} .
\] Since $1 \le m_{a_*}(\sigma) \le M_0$ on $\calA'$, pointwise we have $Z_{\calA'} \le S \le M_0 Z_{\calA'}$ and $S^2 \ge \sum_{|I| = a_*}\bfone_{E_I} Z_{\calA'}(I)^2$. Applying conditional Cauchy--Schwarz to each $I$ and then Cauchy--Schwarz over all $\binom{n}{a_*}$ sets $I$ (in either model) yields
\[
\Exp[Z_{\calA}^2] \;\ge\; \frac{1}{M_0^2}\sum_{|I| = a_*}\frac{\bigl(\Exp[\bfone_{E_I} Z_{\calA'}(I)]\bigr)^2}{\Prob(E_I)} \;\ge\; \frac{\Exp[S]^2}{M_0^2\,\Exp[I_{a_*}]} \;\ge\; \frac{c_0^2}{4 M_0^2}\cdot\frac{\Exp[Z_{\mathrm{all}}]^2}{\Exp[I_{a_*}]}.
\]
Since $\Exp[Z_{\calA}] \le \Exp[Z_{\mathrm{all}}]$ and $\ln\Exp[I_{a_*}] = s - (a_* - s)\ln k - \frac{q_p(a_* - s)^2}{2} + O(\ln n) = -(\sqrt{c/2} - 1 + o(1))s$, dividing by $\Exp[Z_{\calA}]^2$ gives $\Exp[Z_{\calA}^2]/\Exp[Z_{\calA}]^2 \ge \exp((\sqrt{c/2} - 1 - o(1))s) \to \infty$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:breakdown}\textup{(3)} and~\textup{(4)}]
For~(3), when $c < 2$, Lemma~\ref{lem:A}(2) gives $N_{\alpha_+} = (1 + o(1))k\,\Prob(X_1 = \alpha_+) = n^{-(2/c - 1) + o(1)} \to 0$. When $c > 2$, write $d := 1 - 2/c > 0$. We first bound $K_{\le \alpha_+}$ from above: fix any $0 < \delta < 1 - d$ and set $k'' := K_{\mathrm{all}} + \lceil n^{d + \delta}\rceil$ (so $s'' := n/k''$ satisfies $s - s'' = O((\ln n)^4n^{d + \delta - 1}) = o(1)$, since $k \asymp n/(\ln n)^2$). At the untruncated saddle $\nu_0$ for $(n, k'')$, the removed tail mass is $P := \Prob(X_1 > \alpha_+) = n^{-2/c + o(1)}$ and the truncated mean shifts by $O(P/q_p)$, while the variance remains $\Theta(1/q_p)$ for tilt changes $O(P)$. Readjusting $\nu_0$ to the truncated saddle $\nu_{\mathrm{trunc}}$ (mean $s''$) changes $\ln\nu$ by $O(P)$ and decreases $k''\ln Z_{\nu, \le \alpha_+} - n\ln\nu$ by at most $O(k'' P + k'' P^2/q_p) = n^{d + o(1)}$. Restricting to a rounded histogram for $(n, k'')$ with cap $\alpha_+$ (losing at most $O((\ln n)^2)$ in log-mass; see Lemma~\ref{lem:v3-rounding}) yields $\ln\Exp_{G(n, p)}[Z_{\le \alpha_+}(k'')] \ge \ln\Exp_{G(n, p)}[Z_{\mathrm{all}}(k'')] - n^{d + o(1)} - O((\ln n)^2) \ge \Omega(n^{d + \delta}(\ln n)^3) - n^{d + o(1)} > 0$ by Lemma~\ref{lem:A}(4). Hence $K_{\le \alpha_+} \le K_{\mathrm{all}} + \lceil n^{d + \delta}\rceil$ for every $\delta > 0$, and together with Part~(1) we obtain $K_{\le \alpha_+} = K_{\mathrm{all}} + n^{d + o(1)}$. At $k = K_{\le \alpha_+} + O(1)$, the same capped saddle gives $|\Delta\ln\nu| = O(n^{-2/c + o(1)})$ and $\alpha_+|\Delta\ln\nu| = O((\ln n)^2 n^{-2/c + o(1)}) = o(1)$; fixing one class at size $\alpha_+$ and applying the uniform local limit theorem to the remaining $k - 1$ truncated variables yields $N_{\alpha_+} = (1 + o(1))k\,\Prob(X_1 = \alpha_+) = n^{1 - \frac{2}{c} + o(1)} \to \infty$.

For~(4), in $G(n, p)$, Cauchy--Schwarz gives
\[
\frac{\Var(Z_{\le \alpha_+})}{\Exp[Z_{\le \alpha_+}]^2} \;\ge\; \frac{\Cov(Z_{\le \alpha_+}, I_{\alpha_+})^2}{\Exp[Z_{\le \alpha_+}]^2\,\Var(I_{\alpha_+})}.
\]
For each $\alpha_+$-set $I$, write $Z_{\le \alpha_+} = \bfone_{E_I} Z_{\le \alpha_+}(I) + Z_{\le \alpha_+}^{\not\ni I}$. Here $Z_{\le \alpha_+}(I)$ is defined as in the proof of Part~(2), with the edges inside $I$ left untested. So it depends only on pairs not contained in $I$ and is independent of $\bfone_{E_I}$, while both $Z_{\le \alpha_+}^{\not\ni I}$ and $\bfone_{E_I}$ are decreasing functions of the edges of $G(n, p)$, so Harris's (FKG) inequality gives $\Cov(Z_{\le \alpha_+}^{\not\ni I}, \bfone_{E_I}) \ge 0$. Summing over all $\binom{n}{\alpha_+}$ sets $I$ yields
\[
\Cov(Z_{\le \alpha_+}, I_{\alpha_+}) \;\ge\; \bigl(1 - (1 - p)^{\binom{\alpha_+}{2}}\bigr)\sum_{|I| = \alpha_+}\Exp[\bfone_{E_I} Z_{\le \alpha_+}(I)] \;=\; (1 - o(1))N_{\alpha_+}\Exp[Z_{\le \alpha_+}].
\]
Next we check $\Var(I_{\alpha_+}) = (1 + o(1))\Exp[I_{\alpha_+}]$. Pairs with overlap $\ell \in \{0, 1\}$ are independent, and $\ell = \alpha_+$ gives $(1 - o(1))\Exp[I_{\alpha_+}]$, leaving $\Var(I_{\alpha_+})/\Exp[I_{\alpha_+}] = 1 - o(1) + \sum_{\ell = 2}^{\alpha_+ - 1} T_\ell$, where $T_\ell := \binom{\alpha_+}{\ell}\binom{n - \alpha_+}{\alpha_+ - \ell}(1 - p)^{\binom{\alpha_+}{2} - \binom{\ell}{2}}(1 - (1 - p)^{\binom{\ell}{2}})$. We have $T_2 = O(\alpha_+^4 p\,\Exp[I_{\alpha_+}]/n^2) = o(1)$ and $T_{\alpha_+ - 1} = O(\alpha_+^3/n) = o(1)$. Dominating $T_\ell \le \widetilde{T}_\ell := \binom{\alpha_+}{\ell}\binom{n - \alpha_+}{\alpha_+ - \ell}(1 - p)^{\binom{\alpha_+}{2} - \binom{\ell}{2}}$ with ratio $r(\ell) := \widetilde{T}_{\ell + 1}/\widetilde{T}_\ell = \frac{(\alpha_+ - \ell)^2}{(\ell + 1)(n - 2\alpha_+ + \ell + 1)} e^{q_p\ell}$: on $3 \le \ell \le \frac{1}{3}\alpha_+$, $r(\ell) \ll 1/2$ gives $\le 2\widetilde{T}_3 = o(1)$; on $\frac{1}{3}\alpha_+ < \ell < \frac{2}{3}\alpha_+$, $\widetilde{T}_\ell \le \exp(-\frac{2}{9}\alpha_+\ln n + O(\alpha_+\ln\ln n)) = o(n^{-10})$; on $\frac{2}{3}\alpha_+ \le \ell \le \alpha_+ - 2$, $r(\ell) \gg 2$ gives $\le \widetilde{T}_{\alpha_+ - 1} = o(1)$. Hence $\Var(I_{\alpha_+}) = (1 + o(1))\Exp[I_{\alpha_+}]$, which proves the lower bound on the variance.

Finally, for $c \in (2, 4]$ and any fixed $0 < \delta < 2 - 4/c$, as shown in the cycle-speed proof of Lemma~\ref{lem:v3-phases}(1) below (which treats $n$ as a real variable and uses $d\alpha_0/d(\ln n) = (4 + o(1))(\ln n)/c$ without assuming monotonicity of finite differences), the set of integers $n$ with $\Exp[I_{\alpha_+}] \le n^{2 - 4/c - \delta}$ has natural density $2 - 4/c - \delta$, which gives the claim for $S_\delta$. For $c > 4$, $\Exp[I_{\alpha_+}] \le O(k/\omega) = n^{1 - o(1)}$ gives polynomial divergence $\ge n^{1 - 4/c - o(1)}$ for every $n$.
\end{proof}

% =====================================================================
\section{Saddle Point, Conditional Counting, and Exposure of the Top Layer}
\label{sec:v3-tools}
% =====================================================================

In Sections~\ref{sec:v3-tools}--\ref{sec:v3-onelayer} we prove Theorem~\ref{thm:v3-transition}. Parts of these sections are used again in Section~\ref{sec:v3-twolayer}.
When the supply $\mu$ is not too large, we reveal the complete family $\mathcal{F}$ of independent $\alpha_+$-sets, which is close to a Poisson family of random sets. Given $\mathcal{F}$, the colourings that use some of these sets and otherwise only smaller classes have a well-behaved second moment, so $\chi$ is determined up to one unit by a deterministic function of $\mathcal{F}$. That function is linear in $|\mathcal{F}|$ to first order, and the Poisson fluctuation of $|\mathcal{F}|$ is passed on to $\chi$.

\medskip\noindent\textbf{Conventions.}
We write
\[
L := \ln n, \quad q := q_p, \quad H := 1/q, \quad B_j := \tbinom{j}{2}, \quad a := \alpha_+, \quad b := a - 1, \quad K_0 := \lceil L/\ln L\rceil,
\]
and keep $\mu_j, \mu, s_0, D, T_j, \rho$ from~\eqref{eq:v3-defs}. Put $R_j := T_j^2/\mu_j$ (distinct from the overlap weight $R(\cdot)$ of Sections~\ref{sec:setup-lemmaA} and~\ref{sec:v3-pairs} and the normaliser $\mathfrak{R}_k$ of Section~\ref{sec:v3-twolayer}). (In Sections~\ref{sec:v3-tools}--\ref{sec:v3-twolayer} these symbols replace their meanings in Sections~\ref{sec:setup-lemmaA}--\ref{sec:breakdown}; in particular $p$ denotes the binomial reference density rather than $p_M$, $s_0$ is the real root in~\eqref{eq:v3-defs}, $\mu = \mu_a$ is the expected number of independent $a$-sets, and $a = \alpha_+$ uses the cutoff $1/\ln L$.) The symbol $C$ denotes a constant that may change from line to line. We always assume
\begin{equation}\label{eq:v3-range}
p \ge 1/L, \qquad H/\ln L \to \infty\quad\text{(equivalently, $p\ln\ln n \to 0$)},
\end{equation}
so that $p \to 0$ and $H \le L$. All estimates are uniform over fixed edge counts $M \in \calM$; note that $|M - pN| \le \ln L\sqrt{pN}$. Along a given density sequence $p = p(n)$ satisfying~\eqref{eq:v3-range}, we say that a statement holds uniformly if its error terms depend only on $n$ and the sequence $p$, not on $M \in \calM$ or the remaining choices. A \emph{partition} is an unordered partition into nonempty classes, and it is \emph{proper} if every class is independent. If $\chi(G) \le k \le n$, splitting classes produces a proper partition into exactly $k$ classes with no larger class than before.

\begin{lemma}[Location]\label{lem:v3-location}
Let $a_0$ be the real root near $s_0 + 2H$ \textup{(}unique, as $x \mapsto \ln\mu_x$ is strictly decreasing for $x \ge s_0$\textup{)} of $\ln\mu_{a_0} = 0$ \textup{(}with Gamma functions\textup{)}. Then
\begin{equation}\label{eq:v3-a0}
a_0 = s_0 + 2H + 1 - 2H/L + o(1),
\qquad s_0 = (2 + o(1))HL,
\qquad D = (2 + o(1))HL^2,
\end{equation}
$a \in \{\lfloor a_0\rfloor, \lfloor a_0\rfloor + 1\}$, and for every integer $j$ with $j - a_0 = O(1)$,
\begin{equation}\label{eq:v3-ratio}
e^{qj} = (1 + o(1))\Bigl(\frac{en}{s_0}\Bigr)^2, \qquad
\frac{\mu_{j - 1}}{\mu_j} = (1 + o(1))\frac{e^2 n}{s_0}, \qquad
T_j = \Theta\!\left(\frac{n e^{-2H}}{L H^{3/2}}\right).
\end{equation}
In particular $a \le 3L^2$, $\mu = O(n/(s_0\ln L))$, and $\ln(1 + \rho) = O(L)$.
\end{lemma}

\begin{proof}
Stirling's formula gives $\frac{q}{2}(a_0 - 1) = \ln(n/a_0) + 1 + O(\frac{\ln a_0}{a_0} + \frac{a_0}{n})$. Subtracting $\frac{q}{2}s_0 = \ln(n/s_0)$ yields $a_0 - s_0 = 2H + 1 - 2H\ln(a_0/s_0) + o(1)$, the error being $O(H\ln L/(HL)) = o(1)$. Since $s_0 = 2H\ln(n/s_0) = (2 + o(1))HL$, we get $2H\ln(a_0/s_0) = 2H/L + o(1)$, which is~\eqref{eq:v3-a0}. The first part of~\eqref{eq:v3-ratio} is the same equation exponentiated, as $q \to 0$. The second follows from $\mu_{j-1}/\mu_j = \frac{j}{n - j + 1}e^{q(j - 1)}$. Since $n/s_0 \gg \ln L$, the cutoff $1/\ln L$ in the definition of $a$ moves $a$ by at most one from $\lfloor a_0\rfloor$, and $\mu_{a + 1} < 1/\ln L$ gives the bound on $\mu$. Finally, with $j - s_0 = 2H + O(1)$ the exponent in $T_j$ is $-2H - 2H^2/s_0 + O(1) = -2H + O(1)$, because $H \le L$ and $s_0 \sim 2HL$.
\end{proof}

\subsection{The Saddle and a Rounded Histogram}

Let $A_0 \in \{a, b, a - 2\}$ be a cap on class sizes. (The cap $a - 2$ is used only in Section~\ref{sec:v3-twolayer}.) For real $v, \ell > 0$ write $s = v/\ell$ and define $\tau$ (the tilt) and $\pi$ by
\begin{equation}\label{eq:v3-saddle}
Z(\tau) := \sum_{i = 0}^{A_0}\frac{e^{\tau i - qB_i}}{i!}, \qquad
\pi_i := \frac{e^{\tau i - qB_i}}{i!\,Z(\tau)}, \qquad \sum_i i\pi_i = s .
\end{equation}
When $A_0 < a$ we use the same formula to define the extrapolated weights $\pi_i$ for $A_0 < i \le a$. Put
\begin{equation}\label{eq:v3-S}
S(v, \ell) := \ln\Gamma(v + 1) - \ln\Gamma(\ell + 1) + \ell\ln Z(\tau) - v\tau, \qquad
J_0 := \frac{p}{1 - p}\cdot\frac{(ns_0/2)^2}{2N} = \bigl(\tfrac{1}{2} + o(1)\bigr)D .
\end{equation}
The \emph{band} is the set of $(v, \ell)$ with $0 \le n - v \le n/L^{46}$ and $|s - s_0| \le L^{-1/3}$.

\begin{lemma}[Saddle estimates]\label{lem:v3-saddle}
Uniformly on the band,
\begin{equation}\label{eq:v3-tilt}
\tau = q\bigl(s - \tfrac{1}{2}\bigr) + \psi(s + 1) + o(1/H), \quad
\Var_\pi(i) = (1 + o(1))H, \quad
\ell\pi_{a - j} = (1 + o(1))T_{a - j}\ \ (j = 0, 1, 2),
\end{equation}
where $\psi$ is the digamma function, and
\begin{equation}\label{eq:v3-Sder}
\begin{gathered}
\frac{S}{v} = \Bigl(1 - \frac{1}{s}\Bigr)\Bigl(\ln\ell - \frac{qs}{2}\Bigr) + O\Bigl(\frac{\ln L}{s}\Bigr),\\
\partial_\ell S = \ln Z(\tau) - \psi(\ell + 1) = (1 + o(1))D, \qquad
\partial_v S = \psi(v + 1) - \tau .
\end{gathered}
\end{equation}
Moreover $\pi_{i - 1} \le e^4\pi_i$ for $s \le i \le A_0$; for fixed $\epsilon > 0$ the mass above $s + \epsilon H$ is $L^{-\omega(1)}$; for fixed $C$ one has $\sum_i\pi_i e^{Cq|i - s|} = 1 + o(1)$; and for $A_0 = b$,
\begin{equation}\label{eq:v3-removal}
-a\,\partial_v S - \partial_\ell S = \ln\frac{\ell\pi_a}{\mu} + o(1) = \ln\rho + o(1) .
\end{equation}
\end{lemma}

\begin{proof}
First take $\tau$ equal to $q(s - \frac{1}{2}) + \psi(s + 1)$. The continuous log-weight $i \mapsto \tau i - qi(i - 1)/2 - \ln\Gamma(i + 1)$ is then stationary at $i = s$, and its value at $s + w$ relative to $s$ is $-\frac{1}{2}(q + \frac{1}{s})w^2 + O((w^2 + |w|^3)/s^2)$ for $|w| \le s/2$, while its second derivative is at most $-q$ everywhere. Let $V := (q + 1/s)^{-1} = H(1 + O(1/L))$. We compare the normaliser and the first two moments with those of the discrete Gaussian of variance $V$ on $\mathbb{Z} - s$. Since $V \to \infty$, Poisson summation gives $\sqrt{2\pi V}(1 + O(e^{-2\pi^2V}))$ for the uncut Gaussian sum, and similarly for its first two derivatives. The cap lies $2H + O(1)$ above $s$ and removes $L^{O(1)}e^{-\Omega(H)} = o(1)$ from every moment, because $H \gg \ln L$. The Taylor remainder changes the mean by $O(H^2/s^2) = o(1)$. So the mean is $s + o(1)$ and the variance is $(1 + o(1))H$, and the latter persists for changes of tilt of order $1/H$. As the derivative of the mean in $\tau$ is the variance, the exact tilt differs by $o(1/H)$. At $|w| = 2H + O(1)$ the Taylor remainder is $O(H/L^2) = o(1)$, which gives the last part of~\eqref{eq:v3-tilt}; replacing $s$ by $s_0$ and $v$ by $n$ costs a factor $1 + O(L^{-1/3})$.

The ratio bound follows from $\pi_{i - 1}/\pi_i = i\,e^{-\tau + q(i - 1)} \le e^{q(i - s) + o(1)}$ and $q(a - s) = 2 + o(1)$. The two tail statements follow from the Gaussian bound, $H \gg \ln L$, and $q\sqrt{H} \to 0$. The derivatives in~\eqref{eq:v3-Sder} follow from the envelope theorem. Since $\ln Z(\tau) = \tau s - \frac{q}{2}s(s - 1) - \ln\Gamma(s + 1) + O(\ln L)$, Stirling's formula gives the first formula, and also $\partial_\ell S = \frac{q}{2}s^2 + s - \ln\ell + O(\ln L) = (1 + o(1))D$, since $D = \frac{q}{2}s_0^2$. For~\eqref{eq:v3-removal}, the left side equals $\ln\bigl(\ell e^{\tau a}/(v^aZ(\tau))\bigr) + o(1)$, and
\[
\frac{\ell\pi_a}{\mu} = \frac{\ell e^{\tau a}}{Z(\tau)\,a!\binom{n}{a}} = \frac{\ell e^{\tau a}}{Z(\tau)n^a}\Bigl(1 + O\Bigl(\frac{a^2}{n}\Bigr)\Bigr), \qquad \Bigl(\frac{v}{n}\Bigr)^a = 1 + o(1). \qedhere
\]
\end{proof}

A \emph{histogram} $\mathbf{m} = (m_i)$ records the number of classes of each size. For integers $v, \ell$ the product-measure expected number of partitions of a $v$-set with histogram $\mathbf{m}$ is $e^{S(v, \ell)}\,\ell!\prod_i\pi_i^{m_i}/m_i!$, as one sees by inserting~\eqref{eq:v3-saddle}. Dropping the constraint $\sum_i im_i = v$, the expected number of all partitions into $\ell$ classes of size at most $A_0$ is at most $e^{S(v, \ell)}$.

\begin{lemma}[Rounding]\label{lem:v3-rounding}
For integers $(v, \ell)$ in the band there is a histogram $\mathbf{m}$ with $\sum m_i = \ell$, $\sum im_i = v$, all sizes in $[s - 10\sqrt{HL}, A_0]$, $m_i \le 2\ell\pi_i + 1$, $m_{A_0} = \lfloor\ell\pi_{A_0}\rfloor$, and product-measure expected count at least $\exp(S(v, \ell) - O(L^2))$. For every fixed $C$ and $\epsilon > 0$,
\begin{equation}\label{eq:v3-histmom}
\frac{1}{\ell}\sum_i m_ie^{Cq|i - s|} = 1 + o(1), \qquad \sum_{i \ge s + \epsilon H}m_i \le \ell L^{-\omega(1)} .
\end{equation}
\end{lemma}

\begin{proof}
Take $m_i = \lfloor\ell\pi_i\rfloor$ for $s - 10\sqrt{HL} \le i \le A_0$ and $m_i = 0$ otherwise. This covers all sizes from the lower end up to the cap, as $10\sqrt{HL} \ge 10H$. The expected number and first moment of the omitted classes are $o(1)$, since they have weight at most $e^{-(50 - o(1))L}$. There are $O(L)$ sizes, so the class count is short by $O(L)$ and the vertex count, measured relative to $\lfloor s\rfloor$ per class, by $O(L\sqrt{HL}) = O(L^2)$. Correct both by changing the multiplicities of the two sizes $\lfloor s\rfloor, \lfloor s\rfloor + 1$ by $O(L^2)$; their expected multiplicities are $\Theta(n/(s_0\sqrt{H})) \gg n/L^3$. By Stirling, the factor $\ell!\prod_i\pi_i^{m_i}/m_i!$ is at least
\[
\exp\Bigl(-O(L^2) - \sum_i\Bigl[m_i\ln\frac{m_i}{\ell\pi_i} - m_i + \ell\pi_i\Bigr]\Bigr).
\]
Each bracket is at most $1$ for a floored size, $o(1)$ for the two central sizes, and the omitted sizes contribute $o(1)$. The remaining assertions follow from Lemma~\ref{lem:v3-saddle}. Here the $O(L^2)$ corrected classes contribute $O(L^2)e^{O(\sqrt{L/H})}/\ell = o(1)$ to the first sum in~\eqref{eq:v3-histmom}.
\end{proof}

Note that $L^2 = o(D)$. Finally we record the passage from $G(n, p)$ to a fixed number of edges. Suppose that $M \in \calM$ edges are placed uniformly on a set of $U = N - O(n/L^{40})$ pairs, and put $p_U := M/U$, $q_U := -\ln(1 - p_U)$. For $F = O(nL^2)$ given pairs, summing $\ln(1 - \frac{M}{U - i})$ over $0 \le i < F$ gives
\begin{equation}\label{eq:v3-missing}
\ln\Prob(\text{all $F$ pairs are absent}) = -q_UF - \frac{p_U}{1 - p_U}\cdot\frac{F^2}{2U} + o(1) .
\end{equation}
A partition of a $v$-set into $\ell$ classes in the band has $F \ge v(s - 1)/2$ pairs inside classes by convexity, and $F = (1 + o(1))ns_0/2$ if its classes have size at most $a$. Since $|q_U - q|F = O(s_0\sqrt{p}\ln L) + o(1) = o(D)$, the right side of~\eqref{eq:v3-missing} is $-qF - J_0 + o(D)$ in all these cases.

\subsection{Counting Independent Sets Given Forced Non-Edges}

\begin{lemma}[Overlap sums]\label{lem:v3-overlap}
Let $t, t'$ be integers with $t - a_0, t' - a_0 = O(1)$, $t \ge t'$, and $\mu_t, \mu_{t'} \le n^2$. The sum of $\Prob_{G(n, p)}(W, W'\text{ independent})$ over $t$-sets $W$ and $t'$-sets $W' \ne W$ with $|W \cap W'| \ge 2$ is at most
\[
C\Bigl(\mu_t\mu_{t'}\frac{L^8}{n^2} + \mu_t\frac{L^6}{n}\Bigr) + n^{-10}\ \ \text{if } t = t', \qquad
C\Bigl(\mu_t\mu_{t'}\frac{L^8}{n^2} + \mu_tL^2\Bigr) + n^{-10}\ \ \text{if } t = t' + 1 .
\]
\end{lemma}

\begin{proof}
Let $\Sigma_r$ be the contribution of $|W \cap W'| = r$. Then
\[
\frac{\Sigma_{r + 1}}{\Sigma_r} = \frac{(t - r)(t' - r)e^{qr}}{(r + 1)(n - t - t' + r + 1)} .
\]
By~\eqref{eq:v3-ratio}, $e^{qr} = n^{2r/a + o(1)}$, so this ratio is at most $n^{-1/3 + o(1)}$ for $r \le a/3$ and at least $n^{1/3 - o(1)}$ for $2a/3 \le r < t'$. In between, $\ln(\Sigma_r/(\mu_t\mu_{t'})) \le -r(1 - r/a)L + O(a\ln L) \le -\frac{1}{5}aL$, which is negligible as $a \gg L$. Hence the sum is dominated by $r = 2$, which gives $O(\mu_t\mu_{t'}a^4/n^2)$, and by the last term. The last term is $\mu_tt(n - t)e^{-q(t - 1)} = O(\mu_tL^6/n)$ if $t = t'$, and $\mu_t\binom{t}{t'} \le \mu_tt$ if $t = t' + 1$.
\end{proof}

\begin{lemma}[Marked counting lemma]\label{lem:v3-counting}
Let $\mathcal{P}$ be a set of at most $nL^3$ pairs, let $\mathcal{W}$ be a collection of vertex sets with sizes in $\{a, b\}$, and mark each $W \in \mathcal{W}$ independently with probability $\eta_{|W|} \in [0, 1]$. Let $\mathcal{Q}$ be the event that no marked $W \in \mathcal{W}$ is independent, and put $\Lambda := \sum_{W \in \mathcal{W}}\eta_{|W|}e^{-qB_{|W|}}$. Suppose that $\Lambda \le n/L^{20}$ and
\begin{equation}\label{eq:v3-C2}
\sum_{W \ne W',\, |W \cap W'| \ge 2}\eta_{|W|}\eta_{|W'|}\Prob_{G(n, p)}(W, W'\text{ independent}) = o(1) .
\end{equation}
Then, uniformly over $M \in \calM$,
\begin{equation}\label{eq:v3-upper}
\Prob_{G(n, M)}\bigl(\mathcal{Q} \mid \mathcal{P}\text{ absent}\bigr) \le (1 + o(1))e^{-\Lambda} .
\end{equation}
Suppose in addition that for all $p' = p + O(L^3/n)$, with $q' := -\ln(1 - p')$ and $\varpi_W := \eta_{|W|}\exp(-q'(B_{|W|} - e(\mathcal{P}[W])))$,
\begin{equation}\label{eq:v3-C3}
\sum_{W \in \mathcal{W}}\varpi_W \le \Lambda + o(1), \qquad \sum_{W \in \mathcal{W}}\varpi_W^2 = o(1) .
\end{equation}
Then equality holds in~\eqref{eq:v3-upper} up to a factor $1 + o(1)$.
\end{lemma}

\begin{proof}
Let $U' := N - |\mathcal{P}|$ and $w := \sqrt{pN}$. Given that $\mathcal{P}$ is absent and that there are $j$ edges, the edge set is uniform among $j$-subsets of the $U'$ free pairs. Let $f(j)$ be the conditional probability of $\mathcal{Q}$. Adding edges destroys independent sets, so $f$ is increasing. Put $p_\pm := (M \pm Lw)/U' = p + O(L^3/n)$.

\emph{Upper bound.} Put the free pairs in independently with probability $p' = (j + Lw)/U'$. At least $j$ of them are present whp, so $f(j) \le (1 + o(1))\Prob_{p'}(\mathcal{Q} \mid \mathcal{P}\text{ absent})$. Restoring the pairs of $\mathcal{P}$ independently with probability $p'$ can only increase the probability of the increasing event $\mathcal{Q}$. In the resulting product space Janson's inequality~\cite[Theorem~2.18(i)]{JansonLuczakRucinski2000}, with the marks as extra independent coordinates, bounds it by $\exp(-\Lambda(p') + \frac{1}{2}\Delta(p'))$. For $j = M$ we have $\Lambda(p') = \Lambda(1 + O(L^4 \cdot L^3/n)) = \Lambda + o(1)$ and $\Delta(p') = o(1)$ by~\eqref{eq:v3-C2}. This is~\eqref{eq:v3-upper}. For $j = M + uw$ with $0 \le u \le u_{\max} := 4\sqrt{\Lambda + L^2}$ the same argument, using $w/N = O(\sqrt{p}/n)$, gives
\begin{equation}\label{eq:v3-fj}
f(j) \le 2\exp\bigl(-\Lambda + o(1) + C\Lambda L^4u/n\bigr) \le 2\exp(-\Lambda + o(1)(1 + u)) .
\end{equation}

\emph{Lower bound.} Put in the free pairs with probability $p_-$. The events ``$W$ is not both marked and independent'' are increasing, so Harris's inequality and~\eqref{eq:v3-C3} give
\[
\Prob_{p_-}(\mathcal{Q} \mid \mathcal{P}\text{ absent}) \ge \prod_{W \in \mathcal{W}}(1 - \varpi_W) \ge \exp(-\Lambda - o(1)) .
\]
On the other hand this probability is at most $f(M) + \sum_{j > M}\Prob(\Bin(U', p_-) = j)f(j)$. The binomial has mean $M - Lw$, and $u_{\max}w = o(pN)$, so Chernoff's inequality gives $\Prob(\Bin(U', p_-) \ge M + iw) \le e^{-(L + i)^2/3}$ for $0 \le i \le u_{\max}$. With~\eqref{eq:v3-fj} the terms with $j \le M + u_{\max}w$ contribute at most
\[
2e^{-\Lambda + o(1)}\sum_{i \ge 0}e^{-(L + i)^2/3 + o(1)(i + 2)} = o(e^{-\Lambda}),
\]
and the remaining terms at most $e^{-u_{\max}^2/3} \le e^{-4(\Lambda + L^2)}$. Hence $f(M) \ge (1 - o(1))e^{-\Lambda}$.
\end{proof}

We next verify~\eqref{eq:v3-C3} for the graphs $\mathcal{P}$ that will occur. A \emph{label} is an $a$-set that has been declared independent. A family $\mathcal{F}$ of $I$ distinct labels is \emph{good} if
\begin{enumerate}[label=\textup{(G\arabic*)},nosep]
\item $I \le L(\mu + 1)$ and two labels meet in at most one vertex;
\item the bipartite incidence graph between labels and vertices is acyclic, and each of its components contains at most $K_0$ labels.
\end{enumerate}
Let $V_0 := \bigcup\mathcal{F}$ and $E_0 := IB_a$, the number of pairs inside labels. A \emph{matching} is a set $\mathcal{S} \subseteq \mathcal{F}$ of pairwise disjoint labels. For $\mu \le n/L^{50}$ we have
\begin{equation}\label{eq:v3-sizes}
I \le 2n/L^{49} + 2L, \qquad |V_0| \le n/L^{46}, \qquad E_0 \le n/L^{44} .
\end{equation}
A partition $\Pi$ of $[n] \setminus \bigcup\mathcal{S}$ is \emph{admissible} (for $\mathcal{F}, \mathcal{S}$) if every class $K$ meets every label in at most one vertex, $d_K := |K \cap V_0| \le K_0$, the average of $e^{100qd_K}$ over all classes is $1 + o(1)$, and the average of $e^{2qd_K}$ over the classes of size $b$ is at most $2$ if there are any.

\begin{lemma}\label{lem:v3-admissible}
Let $\mu \le n/L^{50}$, let $\mathcal{F}$ be good and $\mathcal{S}$ a matching in $\mathcal{F}$. For any histogram with class sizes at most $b$, all but a proportion $o(1)$ of the partitions of $[n] \setminus \bigcup\mathcal{S}$ with this histogram are admissible.
\end{lemma}

\begin{proof}
The expected number of pairs of vertices lying in a common label and a common class is $O(Ia^2b/n) = o(1)$. The probability that some class has $d_K \ge K_0$ is at most $n(2a|V_0|/n)^{K_0} \le nL^{-43K_0} = o(1)$. Comparing factorial moments with a binomial variable, $\Exp[e^{100qd_K}] - 1 \le (1 + (e^{100q} - 1)2|V_0|/n)^{b} - 1 = O(qbL^{-46}) = O(L^{-45})$. The averages are at least $1$, so Markov's inequality applied to their excess over $1$ finishes the proof.
\end{proof}

\begin{lemma}[Forced pairs]\label{lem:v3-forced}
Let $p' = p + O(L^3/n)$, $q' := -\ln(1 - p')$, and let $\mathcal{P}$ be the union of the cliques on a collection of vertex sets, called blocks, of one of the following kinds.
\begin{enumerate}[label=\textup{(K\arabic*)},nosep]
\item $\mu \le n/L^{50}$. The blocks are the labels of a good family and, possibly, the classes of one admissible partition with class sizes at most $b$ and at most $m_b \le 2\ell\pi_b + 1 = O(T_b + 1)$ classes of size $b$ \textup{(}for instance, with the rounded histogram of Lemma~\ref{lem:v3-rounding} at cap $b$ for a pair $(v, \ell)$ in the band\textup{)}.
\item The blocks are pairwise disjoint labels, at most $n/L^{46}$ in number, and, possibly, the classes of at most two partitions of the remaining vertices with class sizes at most $a$; classes of different partitions are equal \textup{(}and then counted once\textup{)} or meet in at most two vertices.
\end{enumerate}
For $t \in \{a, b\}$ let $\mathrm{Exc}_t$ be the sum of $e^{-q'(B_t - e(\mathcal{P}[W]))} - e^{-q'B_t}$ over all $t$-sets $W$ not contained in a block. Then each term is at most $n^{-2 + o(1)}$, and
\[
\mathrm{Exc}_a = o(1) \text{ in case \textup{(K1)}}, \qquad
\mathrm{Exc}_t \le C\Bigl(\mu_t\frac{L^{10}}{n} + \mathcal{K}_t\frac{L^8}{n} + n^{-1/2}\Bigr) \text{ in case \textup{(K2)}},
\]
where $\mathcal{K}_t$ is the number of blocks of size at least $t - 1$.
\end{lemma}

\begin{proof}
There are at most $3n$ blocks, and $\mathcal{P}$ has maximum degree $O(L^3)$. Two distinct blocks meet in at most two vertices. A vertex outside a block $K$ has at most $K_0 + 1$ neighbours in $K$ in case (K1), one through each label containing it and one through its class, and at most $3$ in case (K2).

Let $|W| = t$ and call $|W \cap K|$ the \emph{hit} of $K$. For any set $X$ of vertices the sum of $|X \cap K|$ over blocks with $|X \cap K| \ge 2$ is at most $3|X|$. In case (K2) the blocks form at most three families of pairwise disjoint sets. In case (K1) the classes contribute at most $|X|$; the incidence graph between $X$ and the labels hit at least twice is a forest, so $\sum(|X \cap K| - 1) \le |X|$ over these labels, hence $\sum|X \cap K| \le 2|X|$.

\smallskip\noindent\emph{No hit above $0.9a$.} Let $X$ be the vertex set of a component of $\mathcal{P}[W]$ and $r = |X|$. We claim $e(\mathcal{P}[X]) \le \min(B_r, 0.94ar/2)$. This is clear if $r \le 0.94a$. Otherwise at most $600$ blocks are hit in at least $0.005a$ vertices of $X$, and as blocks meet in at most two vertices, these hits sum to at most $r + 2\binom{600}{2}$. So these blocks contribute at most $\frac{0.9a}{2}(r + O(1))$ edges, and the others at most $\frac{0.005a}{2}\cdot 3r$, which proves the claim for large $n$. Enumerating connected sets by depth-first walks, there are at most $n(CL^3)^{2(r - 1)}$ connected $r$-sets in $\mathcal{P}$. A uniform $t$-set contains a given $r$-set with probability at most $(2a/n)^r$, or $(a/n)^r(1 + o(1))^r$ precisely. Therefore the expectation of $e^{q'e(\mathcal{P}[W])} - 1$ over uniform $W$ with no hit above $0.9a$ is at most $\exp(\sum_{2 \le r \le a}u_r) - 1$, where
\[
u_r := n(CL^3)^{2(r - 1)}\Bigl(\frac{(1 + o(1))a}{n}\Bigr)^r\exp\bigl(q'\min(B_r, 0.94ar/2)\bigr).
\]
We have $u_2 = O(L^{10}/n)$ and $\sum_{3 \le r \le 100}u_r = O(n^{-3/2})$. Since $q'a \le 2L + O(1)$, for $r > 100$ we get $\ln u_r \le L - 0.06rL + O(r\ln L) \le L - 0.05rL$, so these terms sum to $O(n^{-3})$. Multiplying by $\binom{n}{t}e^{-q'B_t} = (1 + o(1))\mu_t$ gives a contribution $O(\mu_tL^{10}/n)$. In case (K1) with $t = a$ this is $o(1)$.

\smallskip\noindent\emph{A hit $t - j > 0.9a$ with $j \ge 1$.} Given the block $K$, choose the $t - j$ vertices in $K$ in at most $a^{j + 1}$ ways and the other $j$ vertices in at most $n^j$ ways. At least $j(t - j - K_0 - 1)$ cross pairs are not in $\mathcal{P}$. By~\eqref{eq:v3-ratio}, and since $qK_0 = O(L/(H\ln L)) = o(L)$, the resulting sum is at most $a^{j + 1}n^je^{-q'j(t - j - K_0 - 1)} \le n^{-0.79j}$ for large $n$. Summing over $j \ge 2$ and at most $3n$ blocks gives $O(n^{1 - 1.58}) = O(n^{-1/2})$. This computation also shows that every single term is at most $n^{-2 + o(1)}$; terms with no hit above $0.9a$ are at most $e^{-\Omega(qa^2)}$.

Let $j = 1$, so $K$ has size at least $t - 1$. In case (K2) there are at most $\binom{a}{2}$ choices inside $K$ and $n$ choices for the outside vertex, which has at most $3$ neighbours in $K$. By~\eqref{eq:v3-ratio} each block contributes $O(L^4\cdot n\cdot s_0^2/n^2) = O(L^8/n)$. In case (K1) with $t = a$, first let $K$ be a label. By acyclicity an outside vertex has at most one neighbour in $K$ through other labels, and at most one through its class. So all labels together contribute $O(IL^8/n) = o(1)$. Now let $K$ be a class; it must have size $b$ and be contained in $W$. The outside vertex has at most $d_K$ neighbours in $K$ through labels, so the contribution is at most
\[
\sum_{K : |K| = b}n\,e^{-q'(b - d_K)} = O\Bigl(\frac{L^4}{n}\Bigr)\sum_{K : |K| = b}e^{2qd_K} = O\Bigl(\frac{L^4}{n}(T_b + 1)\Bigr) = o(1),
\]
by admissibility, $m_b \le 2\ell\pi_b + 1$, and $T_b = O(ne^{-2H})$ with $H \gg \ln L$.
\end{proof}

\begin{remark}
The cap-multiplicity bound $m_b = O(T_b + 1)$ in~(K1) is necessary: without it, partitioning $[n]$ into $\lfloor n/b\rfloor$ classes of size $b$ yields $\mathrm{Exc}_a = \Omega(s_0) \to \infty$. Every application of~(K1) below uses the rounded histogram of Lemma~\ref{lem:v3-rounding} at cap $b$ in the band, which satisfies $m_b \le 2\ell\pi_b + 1 = O(T_b + 1)$.
\end{remark}

\subsection{Exposing the Family of \texorpdfstring{$\alpha_+$}{alpha\_+}-Sets}

\begin{lemma}[Exposure]\label{lem:v3-exposure}
Suppose $\mu \le n/L^{50}$ and let $\mathcal{F}$ be the family of all independent $a$-sets of $G$.
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item Uniformly over $M \in \calM$, the law of $\mathcal{F}$ in $G(n, M)$ has total variation distance $o(1)$ from the law of a list of $\Pois(\mu)$ independent uniform $a$-sets, and $\mathcal{F}$ is good whp. The same holds in $G(n, p)$.
\item Let $\mathcal{F}$ be good and let $\mathcal{A}$ be the event that no $a$-set outside $\mathcal{F}$ is independent. Given that all labels are independent, $\Prob_{G(n, M)}(\mathcal{A}) = (1 + o(1))e^{-\mu}$. This remains true if one also conditions on an admissible partition of $[n] \setminus \bigcup\mathcal{S}$ \textup{(}for a matching $\mathcal{S} \subseteq \mathcal{F}$ with $(n - a|\mathcal{S}|, k - |\mathcal{S}|)$ in the band\textup{)} with the histogram of Lemma~\ref{lem:v3-rounding} at cap $A_0 = b$ being proper. If one conditions on any further $O(nL^2)$ pairs being absent, then $\Prob_{G(n, M)}(\mathcal{A}) \le (1 + o(1))e^{-\mu}$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(2) apply Lemma~\ref{lem:v3-counting} with $\eta_a = 1$, $\eta_b = 0$, and $\mathcal{W}$ the set of all $a$-sets outside $\mathcal{F}$. Removing the labels changes $\Lambda$ by $Ie^{-qB_a} = o(1)$, so $\Lambda = \mu + o(1)$. Condition~\eqref{eq:v3-C2} is Lemma~\ref{lem:v3-overlap}, as $\mu^2L^8/n^2 + \mu L^6/n = o(1)$. Condition~\eqref{eq:v3-C3} is case (K1) of Lemma~\ref{lem:v3-forced}; the sum of squares is at most $n^{-2 + o(1)}(\mu + 1)$.

For~(1), consider first a list of $\Pois(\mu)$ independent uniform $a$-sets. By Markov's inequality its length is at most $L(\mu + 1)$ whp. Given this, two members share two or more vertices with probability $O(I^2a^4/n^2) = o(1)$. The expected number of cycles in the incidence graph is at most $\sum_{r \ge 2}(2Ia^2/n)^r = o(1)$. If some component contains more than $K_0$ labels, then there is a connected set of exactly $K_0$ labels, and by a spanning tree count the expected number of these is at most
\[
\binom{I}{K_0}K_0^{K_0 - 2}\Bigl(\frac{a^2}{n}\Bigr)^{K_0 - 1} \le n\Bigl(\frac{eIa^2}{n}\Bigr)^{K_0} \le n\,L^{-44K_0} = o(1) .
\]
So the list is good whp. Now fix a good family $\mathcal{F}$. The $E_0$ pairs inside its labels are distinct, so by~\eqref{eq:v3-missing} the probability in $G(n, M)$ that they are all absent is $e^{-qE_0 + o(1)}$, because $pE_0^2/N + E_0\sqrt{p}\ln L/n = o(1)$. With~(2), the probability that the family of independent $a$-sets is exactly $\mathcal{F}$ equals $(1 + o(1))e^{-\mu}e^{-qIB_a}$. For the Poisson list the probability of seeing the labels of $\mathcal{F}$, in any order, is $e^{-\mu}(\mu/\binom{n}{a})^I = e^{-\mu}e^{-qIB_a}$. The two laws agree up to $1 + o(1)$ on good families, which have probability $1 - o(1)$ under the second law, so their distance is $o(1)$. Averaging over $M \in \calM$ gives the claim for $G(n, p)$.
\end{proof}

If the family $\mathcal{F}$ of all independent $a$-sets is good, then $\alpha(G) \le a$, since an independent $(a + 1)$-set would contain two $a$-sets with $a - 1$ common vertices. In general $\alpha(G) \le a$ whp because $\mu_{a + 1} = o(1)$.

\begin{lemma}[Residual first moment]\label{lem:v3-residual}
Let either $\mathcal{F} = \emptyset$ and $A_0 \in \{a, b\}$, or let $\mathcal{F}$ be good with $\mu \le n/L^{50}$ and $A_0 = b$. Let $\mathcal{S} \subseteq \mathcal{F}$ be a matching of size $r$, and suppose that $(v, \ell) = (n - ar, k - r)$ lies in the band. For $0 \le u \le 1$ let $\Sigma_u$ be the sum of $e^{-um_{A_0}(\Pi)}\Prob_{G(n, M)}(\Pi\text{ proper} \mid \mathcal{F}\text{ independent})$ over all partitions $\Pi$ of $[n] \setminus \bigcup\mathcal{S}$ into $\ell$ classes of size at most $A_0$, where $m_{A_0}(\Pi)$ counts classes of size $A_0$. Then
\[
\ln\Sigma_u \le S(v, \ell) - J_0 + \ell\ln\bigl(1 - \pi_{A_0}(1 - e^{-u})\bigr) + o(D) .
\]
\end{lemma}

\begin{proof}
Let $F_\Pi$ be the number of pairs inside classes of $\Pi$ and $e_\Pi \le E_0$ the number of these inside labels. By~\eqref{eq:v3-missing} the conditional probability is at most $\exp(-qF_\Pi + q'e_\Pi - J_0 + o(D))$ for some $q' = q + O(L^3/n)$. If $\mathcal{F} = \emptyset$ we have $e_\Pi = 0$, and summing over $\Pi$ as before Lemma~\ref{lem:v3-rounding}, with the weight of size $A_0$ multiplied by $e^{-u}$, gives the claim.

Suppose $\mathcal{F} \ne \emptyset$, and let $\mathcal{P}$ consist of the pairs inside labels. For a uniform $t$-subset $W$ of $[n] \setminus \bigcup\mathcal{S}$ put $\mathrm{ex}_t := \Exp[e^{q'e(\mathcal{P}[W])}\bfone_{e(\mathcal{P}[W]) > 0}]$. We claim that
\begin{equation}\label{eq:v3-Et}
\sum_{t \le b}\ell\pi_t\mathrm{ex}_t = o(1) .
\end{equation}
For hits at most $0.9a$ use the proof of Lemma~\ref{lem:v3-forced}. A connected set with at least two vertices now contains a vertex of $V_0$, so the initial factor $n$ in $u_r$ becomes $Ia$. This gives a contribution $\ell\cdot O(IaL^{10}/n^2) = O(IL^{11}/n) = o(1)$. For a hit $h = a - j > 0.9a$ in a label, an outside vertex has at most one neighbour in this label, so a union bound gives
\[
\mathrm{ex}_{t, h} \le \frac{I\binom{a}{h}\binom{t}{h}}{\binom{v}{h}e^{-q'B_h}}\exp\bigl(q'[B_{t - h} + 2(t - h)]\bigr) .
\]
The denominator is $(1 + o(1))\mu_h$. For $j = 1$ only $t = h = b$ is possible, and the contribution is $O(T_bIa/\mu_b) = O((I/\mu)T_bL^4/n) = o(1)$, as $I/\mu = O(L\ln L)$ and $T_b = O(ne^{-2H})$. For $j \ge 2$ the ratios of consecutive $\mu_i$ give $\mu_h \ge \mu n^{0.79j}$, the exponential is at most $n^{0.11j}$ because $t - h < j \le 0.1a$, and the binomials are at most $a^{2j}$. So the contribution is at most $\sum_{j \ge 2}n^{1 - 0.68j + o(j)}L^{O(1)} = o(1)$. This proves~\eqref{eq:v3-Et}.

Call a class \emph{marked} if it contains a pair of $\mathcal{P}$. There are at most $Ia$ marked classes. The joint law of $r'$ disjoint classes of given sizes has density at most $\exp(O((r'a)^2/v)) = e^{o(r')}$ with respect to independent uniform sets, for $r' \le Ia$. Expanding over the set of marked classes and dropping the constraint on the total size, we see that $\Sigma_u$ exceeds the bound obtained for $e_\Pi \equiv 0$ by a factor of at most
\[
\sum_{r' \ge 0}\binom{\ell}{r'}\Bigl(2e^{o(1)}\sum_t\pi_t\mathrm{ex}_t\Bigr)^{r'} \le \exp\Bigl(3\sum_t\ell\pi_t\mathrm{ex}_t\Bigr) = 1 + o(1) .
\]
The factor $2$ accounts for renormalising $\pi$ after the weight of size $A_0$ is multiplied by $e^{-u}$.
\end{proof}

% =====================================================================
\section{Pairs of Colourings}
\label{sec:v3-pairs}
% =====================================================================

\subsection{Set-Up for the Second Moment}

Let either \textup{(i)} $\mathcal{F} = \emptyset$ and $A_0 = a$ \textup{(}the unexposed case, with no upper bound on $\mu$\textup{)}, or \textup{(ii)} $\mu \le n/L^{50}$, $\mathcal{F}$ a good family \textup{(}possibly empty\textup{)}, and $A_0 = b$ \textup{(}the exposed case\textup{)}. Let $\mathcal{S}_1, \mathcal{S}_2 \subseteq \mathcal{F}$ be matchings of the same size $r$, and put $v = n - ar$, $\ell = k - r$ with $(v, \ell)$ in the band. Let $\mathbf{m}$ be a histogram for $(v, \ell)$ with sizes in $[s - 10\sqrt{HL}, A_0]$ that satisfies~\eqref{eq:v3-histmom} and $m_i \le 2\ell\pi_i + 1$. Inside Section~\ref{sec:v3-pairs} we abbreviate
\[
m := m_{A_0}, \qquad \nu := \mu_{A_0}, \qquad T := \ell\pi_{A_0}, \qquad \Theta := \frac{(1 + T)^2}{\nu},
\]
and assume $m \le T$, $\nu \ge 1/\ln L$, and
\begin{equation}\label{eq:v3-theta}
\Theta \le n^{\theta_0 + o(1)} \text{ for a fixed } \theta_0 < \tfrac{1}{2}; \qquad \text{fix } \kappa \in (\theta_0, \tfrac{1}{2}) .
\end{equation}

Let $\Pi_i$ be a partition of $V_i := [n] \setminus \bigcup\mathcal{S}_i$ with histogram $\mathbf{m}$, admissible for $\mathcal{F}, \mathcal{S}_i$ (automatically so in case~(i), where $E_0 = 0$ and $V_1 = V_2 = [n]$). No pair inside a class of $\Pi_i$ lies in a label. So, given that $\mathcal{F}$ is independent, the $M$ edges are uniform on $U := N - E_0$ pairs (where $E_0 \le n/L^{44}$ by~\eqref{eq:v3-sizes} in case~(ii), and $E_0 = 0$ in case~(i)) which contain all pairs inside classes of $\Pi_1$ and $\Pi_2$. Let $F := \sum_im_iB_i$ and let $\mathcal{C}$ be the number of pairs that lie in a class of both. By~\eqref{eq:v3-missing} the probability that both partitions are proper, divided by the product of the two probabilities, is a function $R(\mathcal{C})$ with
\begin{equation}\label{eq:v3-kernel}
\ln R(\mathcal{C}) \le -\frac{p_U}{1 - p_U}\cdot\frac{F^2}{U} + \theta\mathcal{C} + o(1), \qquad
\theta := q_U + \frac{2p_UF}{(1 - p_U)U} = q + O(L^3/n) .
\end{equation}
Indeed the linear terms of~\eqref{eq:v3-missing} give $q_U\mathcal{C}$, and $-\frac{1}{2}(2F - \mathcal{C})^2 + F^2 \le -F^2 + 2F\mathcal{C}$.

The \emph{core} is $V_1 \cap V_2$; let $w_0$ be its size. The vertices of $V_i$ outside the core lie in labels, so they belong to $V_0$ and each class of $\Pi_i$ contains at most $K_0$ of them. Let $u_1, \dots, u_\ell$ and $v_1, \dots, v_\ell$ be the sizes of the classes of $\Pi_1$ and $\Pi_2$ inside the core, let $m_{ij}$ be the sizes of the pairwise intersections (\emph{cells}), and put $s' := w_0/\ell$. As $n - w_0 = O(n/L^{46})$ (zero in case~(i), and by~\eqref{eq:v3-sizes} in case~(ii)), we have $s' = s_0 + o(1)$ and $qs' = 2\ln\ell + o(1)$, all $u_i, v_j$ are $(1 + o(1))s'$ and at most $A_0$, and $q|u_i - s'|, q|v_j - s'| = o(L)$, uniformly. By~\eqref{eq:v3-histmom}, admissibility, and Cauchy--Schwarz,
\begin{equation}\label{eq:v3-core}
\frac{1}{\ell}\sum_ie^{20q|u_i - s'|} \le 2, \quad \frac{1}{\ell}\sum_je^{20q|v_j - s'|} \le 2, \quad
|\{i : u_i \ge s' + \epsilon H\}| \le \ell L^{-\omega(1)}\ \text{ for fixed } \epsilon > 0,
\end{equation}
and the last bound also holds for the $v_j$.

To upper-bound an average over admissible pairs $(\Pi_1, \Pi_2)$ in case~(ii), note that the number $N_{\mathbf{m}}^{\mathrm{adm}}$ of admissible partitions of $V_i$ with histogram $\mathbf{m}$ satisfies $N_{\mathbf{m}}^{\mathrm{adm}} = (1 - o(1))N_{\mathbf{m}}$ by Lemma~\ref{lem:v3-admissible}, where $N_{\mathbf{m}}$ is the total number of partitions of $V_i$ with histogram $\mathbf{m}$. We replace the denominator $(N_{\mathbf{m}}^{\mathrm{adm}})^2$ by $(1 - o(1))N_{\mathbf{m}}^2$ and bound the numerator by summing over all pairs $(\Pi_1, \Pi_2)$ whose induced core margins $(u_i), (v_j)$ satisfy the deterministic tests~\eqref{eq:v3-core} (retaining, in Proposition~\ref{prop:v3-near}, the indicator that no pair inside a class of $\Pi_i$ lies in a label). Thus we take $\Pi_1, \Pi_2$ to be independent uniform partitions of $V_1, V_2$ with histogram $\mathbf{m}$, define $R(\mathcal{C})$ by the same formula, and write $\Exp^*$ for the expectation restricted to pairs satisfying~\eqref{eq:v3-core} (this loses at most a factor $1 + o(1)$, and nothing in case~(i)). Conditionally on the exterior allocations of $V_i \setminus (V_1 \cap V_2)$ (which determine the core margins $u_i, v_j$ and whether~\eqref{eq:v3-core} holds), the two core partitions are independent and uniform with class sizes $(u_i)$ and $(v_j)$.

Fix $\delta := e^{-100}$. A cell is \emph{light} if $m_{ij} \le 2$, \emph{medium} if $3 \le m_{ij} < 0.85s'$, and \emph{large} if $m_{ij} \ge 0.85s'$. Large cells form a partial matching between rows and columns. A \emph{top cell} is a cell of size $A_0$; it is an entire common class. Let $\mathcal{J}$ be the number of top cells, $r_*$ the number of large cells, and $g$ their total size. A pair is \emph{nearly equal} if $g > (1 - \delta)w_0$.

\subsection{Pairs That Are Not Nearly Equal}

\begin{proposition}\label{prop:v3-cells}
Under the assumptions above there is $\xi_n = O(L^2(n - w_0)/n)$ such that the following holds uniformly over $M \in \calM$, $\mathcal{S}_1, \mathcal{S}_2$, and $0 \le j \le n^\kappa$. Put $\mathcal{L}_j := \frac{(m)_j^2}{j!\,\nu^j}(1 + \xi_n)^j$.
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item $\Exp^*\bigl[R(\mathcal{C});\ \mathcal{J} = j,\text{ all other cells are light}\bigr] \le (1 + o(1))\mathcal{L}_j$.
\item $\Exp^*\bigl[R(\mathcal{C});\ \mathcal{J} = j,\ r_* \le n^\kappa,\ g \le n/L^{10},\text{ some other cell is not light}\bigr] = o(1)\cdot\mathcal{L}_j$, with $o(1)$ uniform in $j$.
\item For every $0 \le y \le 1$, $\Exp^*\bigl[R(\mathcal{C})e^{y\mathcal{J}};\ g \le (1 - \delta)w_0,\text{ and } r_* > n^\kappa\text{ or }g > n/L^{10}\bigr] \le e^{-n^\kappa}$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Reduction to lists.} Specify a list of cells of sizes at least $3$, of total size $h_*$. Allocating slots in a uniform random bijection, the probability that exactly these cells occur with these sizes is
\begin{equation}\label{eq:v3-list}
\frac{\prod_i(u_i)_{r_i}\prod_j(v_j)_{c_j}}{(w_0)_{h_*}\prod h!}
\end{equation}
times the probability that a uniform table with the remaining margins has only light cells and vanishes on the listed positions. Here $r_i, c_j$ are the row and column totals of the list.

\emph{Light cells.} Let $w' = w_0 - h_*$, let $F'_1, F'_2 \le F$ be the pair sums of the remaining margins, and let $N_2$ be the number of cells of size $2$ in the remaining table. Suppose $h_* \le w_0/2$. With $z := e^\theta - 1$ we have $e^{\theta N_2} = \sum_jz^j\binom{N_2}{j}$. Counting $j$ disjoint pairs on each side and the two ways of matching each, the expectation of the $j$-th term is at most $\frac{(2zF'_1F'_2)^j}{j!(w')_{2j}}$. For $j \le L^{10}$ replace $(w')_{2j}$ by $(1 + o(1))(w')^{2j}$. For larger $j$ use $(w')_{2j} \ge (w'/e)^{2j}$ and $F'_i = O(w'L^2)$; these terms sum to $\sum_{j > L^{10}}O(L^4)^j/j! = o(1)$. So the expectation is at most $(1 + o(1))\exp(2zF^2/w'^2)$. Since $z = \frac{p_U}{1 - p_U} + O(L^3/n)$, $n - w_0 = O(n/L^{46})$, and $F = O(nL^2)$, the exponent exceeds $\frac{p_U}{1 - p_U}\frac{F^2}{U}$ by at most $o(1) + O(L^5h_*/n)$. Together with~\eqref{eq:v3-kernel}, the light part contributes a factor of at most
\begin{equation}\label{eq:v3-light}
(1 + o(1))\exp\bigl(CL^5h_*/n\bigr) \quad\text{if } h_* \le w_0/2, \qquad e^{o(n)} \quad\text{if } h_* > w_0/2,
\end{equation}
where the second bound uses $\theta N_2 \le \theta w_0/2 = o(n)$. In particular the empty list contributes at most $1 + o(1)$.

\emph{Medium cells.} Place the large cells first in~\eqref{eq:v3-list}. If $g \le (1 - \delta)w_0$ and the medium cells have total size $m_*$, then $(w_0 - g)_{m_*} \ge (\delta w_0/e)^{m_*}$. Hence, for any constant $C_1$, the sum over nonempty medium lists of their weights including $e^{\theta\mathcal{C}}$ and an extra factor $e^{C_1m_*}$ is at most
\[
\exp\Bigl(\sum_{3 \le h < 0.85s'}\ell^2\Bigl(\frac{C_2a^2}{w_0}\Bigr)^h\frac{e^{qB_h}}{h!}\Bigr) - 1 = o(1),
\]
with $C_2 = C_2(\delta, C_1)$. Indeed, for $h \le 30$ the terms are $n^{2 - h + o(1)}$. For $h > 30$ we use $qh/2 \le 0.85\ln\ell + o(1)$, so the logarithm of the term is at most $2L - (0.15 - o(1))hL \le -2L$. The factor $e^{C_1m_*}$ absorbs $\exp(CL^5m_*/n)$ in~\eqref{eq:v3-light}, and $e^{o(n)}$ whenever $m_* \ge 0.01w_0$.

\emph{Large cells, exact weight.} For a list $\{(i, j, h)\}$ of large cells the factor in~\eqref{eq:v3-list} times $e^{q\sum B_h}$ equals
\begin{equation}\label{eq:v3-large}
\frac{\prod(w_0)_h}{(w_0)_g}\prod_{(i, j, h)}\frac{\binom{u_i}{h}\binom{v_j}{h}}{\binom{w_0}{h}e^{-qB_h}}, \qquad
\binom{w_0}{h}e^{-qB_h} = \mu_h\bigl(1 + O(L^2(n - w_0)/n)\bigr) .
\end{equation}
The first factor is at most $\exp(g^2/(w_0 - g))$. A top cell has $u_i = v_j = h = A_0$ and contributes $(1 + \xi_n)/\nu$. At most $m$ rows and $m$ columns have size $A_0$, so there are at most $(m)_j^2/j!$ sets of $j$ top cells.

We bound the sum $\mathcal{W}_0$ of the single factors in~\eqref{eq:v3-large} over all large cells that are not top cells. First let $h = s' + t \le s' + H$. By Stirling's formula and $qs' = 2\ln\ell + o(1)$, the logarithm of the factor is at most
\begin{equation}\label{eq:v3-single}
-h + h\ln\frac{h}{s'} + \frac{qth}{2} + \ln\binom{u_i}{h} + \ln\binom{v_j}{h} + o(s') .
\end{equation}
If $t \ge 0$, then $u_i - h, v_j - h \le 2H + O(1)$, the binomial terms are $O(H\ln L) = o(s')$, $h\ln(h/s') = o(s')$, and $qth/2 \le h/2$. If $-s'/\sqrt{L} \le t < 0$, the binomial terms are $O(s'\ln L/\sqrt{L}) = o(s')$. If $t < -s'/\sqrt{L}$, then $qth/2 \le -\Omega(s'\sqrt{L})$ dominates the $O(s')$ bound for the binomial terms. So~\eqref{eq:v3-single} is at most $-\Omega(s')$ in all cases. There are $e^{O(L)}$ triples $(i, j, h)$ and $s' \gg L$, so these cells contribute $e^{-\Omega(s')}$ to $\mathcal{W}_0$. Now let $h = A_0 - j' > s' + H$ with $j' \ge 1$. By Lemma~\ref{lem:v3-saddle}, $m_i \le 2\ell\pi_i + 1$, and since core sizes do not exceed the original class sizes, using $\pi_{A_0 - r} \le e^{4r}\pi_{A_0}$ from Lemma~\ref{lem:v3-saddle} we have $\sum_i\binom{u_i}{h} \le \sum_{r = 0}^{j'} m_{A_0 - r}\binom{A_0 - r}{j' - r} \le (1 + 2T)\sum_{r = 0}^{j'} e^{4r} a^{j' - r} \le (1 + 2T)(Ca)^{j'}$, and likewise for the columns. The ratio $\mu_{i - 1}/\mu_i$ is at least $n^{0.9}$ for $s' \le i \le A_0$. Hence these cells contribute at most $\sum_{j' \ge 1}5\Theta(Ca)^{2j'}n^{-0.9j'}$, and
\begin{equation}\label{eq:v3-W0}
\mathcal{W}_0 \le n^{\theta_0 - 0.9 + o(1)} = o(1) .
\end{equation}

\emph{Proof of (1) and (2).} If $r_* \le n^\kappa$, then $g \le an^\kappa$ and $g^2/(w_0 - g) + L^5g/n = o(1)$, as $\kappa < 1/2$. So the top cells contribute at most $(1 + o(1))\mathcal{L}_j$. The non-top large cells can be chosen freely, and all nonempty choices sum to at most $e^{(1 + o(1))\mathcal{W}_0} - 1 = o(1)$. The nonempty medium lists sum to $o(1)$; if $h_* > w_0/2$ then $m_* \ge 0.01w_0$ and the reserve $e^{C_1m_*}$ applies. This proves~(1) and~(2).

\emph{Proof of (3), $g \le n/L^{10}$.} Now $r_* > n^\kappa$. The factor $\exp(g^2/(w_0 - g) + CL^5g/n)$ is at most $\exp(o(r_*))$, since $g \le ar_*$ and $a/L^{10} = o(1)$. The total weight of one large cell, including $e^y \le e$, is at most $e(1 + \xi_n)\Theta + \mathcal{W}_0 \le n^{\theta_0 + o(1)}$. As the cells form a set, the sum is at most $(1 + o(1))\sum_{r' > n^\kappa}n^{(\theta_0 + o(1))r'}e^{o(r')}/r'! \le e^{-2n^\kappa}$, because $\kappa > \theta_0$.

\emph{Proof of (3), $n/L^{10} < g \le (1 - \delta)w_0$.} Apply Stirling's formula to $(w_0)_g$ in~\eqref{eq:v3-list} as a whole. Compared with the product of the bounds~\eqref{eq:v3-single}, this adds $g + (w_0 - g)\ln(1 - g/w_0) + O(L)$. The terms $-h$ sum to $-g$ and cancel. In the three cases above the remaining terms are at most $\frac{qa}{2}(h - s')_+ + o(s')$, so the logarithm of the weight of the list is at most
\[
(w_0 - g)\ln\Bigl(1 - \frac{g}{w_0}\Bigr) + \frac{qa}{2}\sum(h - s')_+ + o(g) .
\]
The first term is at most $-\delta g$. For the second, $qa/2 \le (1 + o(1))L$ and $r_* \ge g/a \ge \ell/L^{12}$ for large $n$. Hence, by~\eqref{eq:v3-core}, for every fixed $\epsilon > 0$,
\[
\frac{qa}{2}\sum(h - s')_+ \le 2L\bigl(\epsilon Hr_* + 3H\ell L^{-\omega(1)}\bigr) \le 3\epsilon HLr_* \le 3\epsilon g,
\]
where we used $g \ge 0.85s'r_* \ge HLr_*$. As $\epsilon$ is arbitrary, this term is $o(g)$. The number of lists with $r_*$ large cells is at most $(\ell^2a)^{r_*} = e^{O(Lr_*)} = e^{o(g)}$, and $e^{yr_*} = e^{o(g)}$. The light part costs $O(L^5) = o(g)$ if $h_* \le w_0/2$. If $h_* > w_0/2$, it costs $e^{o(n)}$, which is absorbed either by the reserve for $m_* \ge 0.01w_0$ or by $g \ge 0.49w_0$. So this range contributes at most $e^{-\delta n/(2L^{10})}$.
\end{proof}

\subsection{Nearly Equal Pairs}

\begin{proposition}\label{prop:v3-near}
Fix $\mathcal{S}_1$ and an admissible $\Pi_1$. The sum of $\Prob_{G(n, M)}(\Pi_2\text{ proper} \mid \Pi_1\text{ proper}, \mathcal{F}\text{ independent})$ over all $\mathcal{S}_2$ with $|\mathcal{S}_2| = |\mathcal{S}_1|$ and all admissible $\Pi_2$ with histogram $\mathbf{m}$ such that $(\Pi_1, \Pi_2)$ is nearly equal is at most $e^{O(s_0)}$.
\end{proposition}

\begin{proof}
\emph{Step 1: the core.} We first fix $\mathcal{S}_2$ and sum $e^{-q_UE_{\mathrm{new}}}$ over the core partitions induced by $\Pi_2$, where $E_{\mathrm{new}}$ is the number of core pairs lying in a class of $\Pi_2$ but not of $\Pi_1$. Label the core classes of $\Pi_2$ so that $\sum_jm_{jj}$ is maximal; ties only lead to overcounting. The large cells can be completed to a perfect matching, so $\sum_{i \ne j}m_{ij} \le \delta w_0$. By Theorem~\ref{thm:opt-match}, $m_{ij} \le (u_i + v_j)/3 \le 2a/3$ for $i \ne j$. Call an off-diagonal cell \emph{marked} if $m_{ij} \ge 300$. Let $h_j$ and $c_j$ be the total sizes of the marked cells in row $j$ and column $j$, and $d_j$ and $e_j$ those of the unmarked off-diagonal cells. Put $M_0 := \sum e_j = \sum d_j \le \delta w_0$ and $B_* := \sum c_j = \sum h_j$. Then $d_j = e_j + c_j - h_j + u_j - v_j$, and since $\frac{1}{2}(v_j^2 - \sum_im_{ij}^2)$ is the contribution of column $j$ to $E_{\mathrm{new}}$, with $m_{jj} = v_j - e_j - c_j$,
\begin{equation}\label{eq:v3-Enew}
E_{\mathrm{new}} \ge \sum_j\Bigl[\Bigl(v_j - \frac{e_j + c_j}{2} - 150\Bigr)e_j + \Bigl(\frac{1}{6} - o(1)\Bigr)s'c_j\Bigr] .
\end{equation}
As $e^{-q_Us'} = \ell^{-2 + o(1)}$, the last term yields a factor $\ell^{-(1/3 - o(1))B_*}$. We split it into $\ell^{-0.03B_*}$, $\prod_j\ell^{-0.14(c_j + h_j)}$, and a reserve $\ell^{-0.01B_*}$. The first part pays for the choice of the marked cells and their vertices, since
\[
\exp\Bigl(\ell^2\sum_{i \ge 300}(a\ell^{-0.03})^i\Bigr) = 1 + o(1) .
\]
From now on the marked cells are fixed. If $M_0 = 0$ nothing else is to be chosen.

Let $M_0 \ge 1$. For given $(d_j), (e_j)$ the number of ways to choose the unmarked off-diagonal vertices and their new classes is at most $M_0!\prod_j\binom{u_j - h_j}{d_j}/e_j!$. Put $z := M_0/w_0 \le \delta$ and $y := 10w_0$, and insert $z^{\sum d_j}y^{\sum e_j}(zy)^{-M_0} = 1$. The sum is then at most $M_0!(10M_0)^{-M_0}$ times a sum of products of the local factors
\begin{equation}\label{eq:v3-local}
\binom{u_j - h_j}{d_j}z^{d_j}\,\ell^{-0.14(c_j + h_j)}\,\frac{1}{e_j!}\Bigl[y\,e^{-q_U(v_j - (e_j + c_j)/2 - 150)}\Bigr]^{e_j} .
\end{equation}

\emph{Small columns, $e_j + c_j \le 0.1s'$.} Since $q|v_j - s'| = o(L)$ and $w_0 = \ell s'$, the bracket in~\eqref{eq:v3-local} is at most $\ell^{-0.89}$. If $d_j = h_j = 0$, then $v_j = u_j + e_j + c_j$ and the bracket is at most $C\frac{s'}{\ell}e^{q(s' - u_j)}$. So for fixed $d_j$ the sum over $e_j$ of the last factor in~\eqref{eq:v3-local} is at most $\exp(C\frac{s'}{\ell}e^{q(s' - u_j)})$ if $d_j = h_j = 0$, and $1 + O(\ell^{-0.89})$ otherwise. At most $M_0 + B_*$ columns are of the second kind. By~\eqref{eq:v3-core} the product over all small columns is at most $\exp(O(s') + o(M_0 + B_*))$. Summing over the $d_j$ then costs at most $(1 + z)^{\sum u_j} \le e^{M_0}$.

\emph{Large columns.} Write $e_j = \xi s'$, $c_j = \zeta s'$, $h_j = \eta s'$, $\gamma = \xi + \zeta > 0.1$; note $\gamma \le 1 + o(1)$. Using $e_j! \ge (e_j/e)^{e_j}$ and $\binom{u_j - h_j}{d_j} \le 2^a$, the logarithm of~\eqref{eq:v3-local} divided by $s'\ln\ell$ is at most
\[
-\xi(1 - \gamma) - 0.14(\zeta + \eta) + o(1) .
\]
This is less than $-0.0005$ if $\gamma \le 0.95$, and also if $\gamma > 0.95$ and $\max(\zeta, \eta) \ge 0.01$. Since $s'\ln\ell \gg s' + L$, summing over the set of all such columns and over $(d_j, e_j)$ costs a factor $1 + o(1)$, even with an additional factor $e^{10s'}$ per column.

\emph{Exceptional columns.} Let $\mathcal{X}$ be the set of columns with $\gamma > 0.95$ and $\zeta, \eta < 0.01$, and $r_* := |\mathcal{X}| \ge 1$. Then $d_j, e_j \ge 0.9s'$ for $j \in \mathcal{X}$. As $v_j - (e_j + c_j)/2 \ge v_j/2$, the logarithm of~\eqref{eq:v3-local} is at most
\[
5s' - 0.9s'\ln(1/z) + s'q|s' - v_j|,
\]
because $\binom{u_j - h_j}{d_j} \le 2^a$ and $e_j\ln(10es'/e_j) \le (\ln(10e) + o(1))s'$. By~\eqref{eq:v3-core} and Jensen's inequality, $\sum_{j \in \mathcal{X}}q|s' - v_j| \le \frac{1}{20}r_*\ln(2\ell/r_*)$. Now $2\ell/r_* = \frac{1}{z}\cdot\frac{2M_0}{r_*s'}$, and $x\ln(y'/x) \le y'/e$, so
\[
r_*s'\ln\frac{2\ell}{r_*} \le r_*s'\ln\frac{1}{z} + \frac{2M_0}{e} .
\]
Since $\ln(1/z) \ge 100$, the exceptional columns contribute at most $\exp(-20r_*s' + 0.04M_0)$ in total, including the choice of $\mathcal{X}$ and of the $(d_j, e_j)$. Summing over $r_* \ge 1$ gives at most $e^{0.04M_0}$.

Collecting the three types of columns, and using the reserve $\ell^{-0.01B_*}$ to absorb $e^{o(B_*)}$, the sum over all core partitions is at most
\[
e^{O(s')}\Bigl(1 + \sum_{M_0 \ge 1}M_0!\,(10M_0)^{-M_0}e^{(1.04 + o(1))M_0}\Bigr) = e^{O(s')},
\]
as $M_0!\,M_0^{-M_0} \le 3\sqrt{M_0}\,e^{-M_0}$ and $e^{0.04} < 10$.

\emph{Step 2: vertices outside the core.} Let $j = |\mathcal{S}_2 \setminus \mathcal{S}_1| = |\mathcal{S}_1 \setminus \mathcal{S}_2|$. There are at most $n^{2j}$ choices of $\mathcal{S}_2$. The set $V_2 \setminus V_1$ has $f \ge j(a - K_0)$ elements, since each label meets fewer than $K_0$ others, in one vertex each. A vertex of $V_2 \setminus V_1$ that is put into the $i$-th class of $\Pi_2$ creates at least $v_i$ new pairs, which are not inside labels by admissibility. All core classes are nonempty, so $\Pi_2$ is determined by its core part and by the assignment of these vertices. The sum over the assignments is at most
\[
\Bigl(\sum_ie^{-q_Uv_i}\Bigr)^f \le \Bigl(\frac{3}{\ell}\Bigr)^f,
\]
by~\eqref{eq:v3-core} and $e^{-qs'} = (1 + o(1))\ell^{-2}$. Finally $\sum_{j \ge 0}n^{2j}(3/\ell)^{j(a - K_0)} = 1 + o(1)$. Given that $\Pi_1$ is proper, the probability that all new pairs are absent is at most $e^{-q_UE}$, where $E$ is their number, so the proposition follows.
\end{proof}

\begin{corollary}[Conditional second moment]\label{cor:v3-secondmoment}
Assume the set-up of this section \textup{(}case~\textup{(i)} with $\mathcal{F} = \emptyset, A_0 = a$, or case~\textup{(ii)} with $\mu \le n/L^{50}$, $\mathcal{F}$ good, and $A_0 = b$\textup{)} with $\mathbf{m}$ as in Lemma~\ref{lem:v3-rounding}, and suppose that $T^2/\nu = o(1)$. Let $Z$ be the number of pairs $(\mathcal{S}, \Pi)$, where $\mathcal{S} \subseteq \mathcal{F}$ is a matching of size $r$ and $\Pi$ is an admissible proper partition of $[n] \setminus \bigcup\mathcal{S}$ with histogram $\mathbf{m}$. In case~\textup{(ii)}, condition on $\mathcal{F}$ being independent and on the event $\mathcal{A}$ that no other $a$-set is independent \textup{(}in case~\textup{(i)} there is no conditioning on $\mathcal{F}$ or $\mathcal{A}$\textup{)}. If the conditional expectation of $Z$ in $G(n, M)$ is $e^{\omega(s_0)}$, then $Z > 0$ whp, uniformly over $\mathcal{F}$ and $M \in \calM$.
\end{corollary}

\begin{proof}
In case~(ii), Lemma~\ref{lem:v3-exposure}(2) shows that conditioning on $\mathcal{A}$ changes the first moment by a factor $1 + o(1)$ and increases the second moment by a factor of at most $1 + o(1)$, so we may drop $\mathcal{A}$. All pairs $(\mathcal{S}, \Pi)$ have the same probability of being proper. By Proposition~\ref{prop:v3-near} the nearly equal pairs contribute at most $e^{O(s_0)}\Exp[Z] = o(\Exp[Z]^2)$. For fixed $\mathcal{S}_1, \mathcal{S}_2$ the other pairs contribute, relative to the product of the first moments, at most
\[
(1 + o(1))\sum_{j \ge 0}\mathcal{L}_j + e^{-n^\kappa} \le (1 + o(1))\exp\bigl((1 + \xi_n)m^2/\nu\bigr) + o(1) = 1 + o(1)
\]
by Proposition~\ref{prop:v3-cells}. Here $m = \lfloor T\rfloor \le T$ (including $m = 0$), and $\Theta \le 4\ln L + 4T^2/\nu$ satisfies~\eqref{eq:v3-theta} for every $\theta_0 > 0$. Hence $\Exp[Z^2] \le (1 + o(1))\Exp[Z]^2$, and Chebyshev's inequality gives the claim.
\end{proof}

% =====================================================================
\section{The One-Layer Law and the Critical Window}
\label{sec:v3-onelayer}
% =====================================================================

\subsection{The General Criterion}

\begin{theorem}[One-layer law]\label{thm:v3-onelayer}
Let $p = p(n)$ satisfy~\eqref{eq:v3-range}. The following holds for $G = G(n, p)$ and $G = G(n, \lfloor pN\rfloor)$.
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item If $R_a = o(1)$, there are deterministic reals $z_n$ and $\epsilon_n \to 0$ with $z_n - \epsilon_n \le \chi(G) \le z_n + 1 + \epsilon_n$ whp. In particular $\chi(G)$ is concentrated on two consecutive integers, and $\sigma_n = o(1)$.
\item If $\mu \le n/L^{50}$ and $R_b = o(1)$, there are deterministic reals $z_n$, the same for both models, a deterministic sequence $\epsilon_n \to 0$, and a random variable $Y$ determined by the family $\mathcal{F}$ of all independent $a$-sets, such that whp
\begin{equation}\label{eq:v3-main}
Y - \epsilon_n \le \chi(G) \le Y + 1 + \epsilon_n, \qquad
Y = z_n - \frac{\ln(1 + \rho)}{D}(|\mathcal{F}| - \mu) + o_{\Prob}(\sigma_n) .
\end{equation}
Consequently the three alternatives of Theorem~\ref{thm:v3-transition}\textup{(a)} hold along every subsequence.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{The first-moment function.} Let $\mathcal{F}$ be the family of all independent $a$-sets in case~(2), and set $\mathcal{F} := \emptyset$ in case~(1). Use the cap $A_0 = b$ in case~(2) and $A_0 = a$ in case~(1). Condition on $M \in \calM$, and in case~(2) also on $\mathcal{F}$, which is good whp by Lemma~\ref{lem:v3-exposure}. For real $k$ put
\begin{equation}\label{eq:v3-P}
P_{\mathcal{F}}(k) := \ln\sum_{\mathcal{S}}\exp\bigl(S(n - a|\mathcal{S}|, k - |\mathcal{S}|) - J_0\bigr),
\end{equation}
where $\mathcal{S}$ runs over the matchings in $\mathcal{F}$, including $\mathcal{S} = \emptyset$. We consider $k$ with $|n/k - s_0| \le \frac{1}{2}L^{-1/3}$. All arguments of $S$ are then in the band, since $a|\mathcal{S}| \le |V_0| \le n/L^{46}$. By~\eqref{eq:v3-Sder} we have $P'_{\mathcal{F}}(k) = (1 + o(1))D$. At the two ends of the range of $k$, the first formula in~\eqref{eq:v3-Sder} gives values of opposite sign and of order $nL^{-1/3}/H$ for each $S$, which dominates $J_0$ and the entropy $O(I)$ of the choice of $\mathcal{S}$. So $P_{\mathcal{F}}$ has a unique zero $Y$ in this range. In case~(1) it is deterministic.

\emph{Lower test.} Let $k$ be an integer in the range with $k \le Y - \epsilon_n$. If $\chi(G) \le k$, there is a proper partition into exactly $k$ classes of size at most $a$ (recall $\alpha(G) \le a$ whp). Its classes of size $a$ form a matching $\mathcal{S} \subseteq \mathcal{F}$ in case~(2). By Lemma~\ref{lem:v3-residual} with $u = 0$ and Lemma~\ref{lem:v3-exposure}(2), the conditional expected number of such partitions is at most $\exp(P_{\mathcal{F}}(k) + o(D))$. For $\epsilon_n \to 0$ sufficiently slowly and $k$ the largest integer below $Y - \epsilon_n$, this is at most $\exp(-(1 - o(1))\epsilon_nD) = o(1)$. Hence $\chi(G) \ge Y - \epsilon_n$ whp.

\emph{Upper test.} Let $k$ be the smallest integer with $k \ge Y + \epsilon_n$. Group the sum in~\eqref{eq:v3-P} by $r = |\mathcal{S}|$ and choose the $r$ with the largest contribution. This loses at most $\ln(I + 1) = O(L) = o(D)$ in the logarithm. By Lemma~\ref{lem:v3-rounding}, \eqref{eq:v3-missing}, and Lemma~\ref{lem:v3-admissible}, the variable $Z$ of Corollary~\ref{cor:v3-secondmoment} for this $r$ has conditional expectation at least $\exp(P_{\mathcal{F}}(k) - o(D)) \ge \exp((1 - o(1))\epsilon_nD)$. Since $D/s_0 = \ln(n/s_0) \to \infty$, we may choose $\epsilon_n \to 0$ with $\epsilon_nD \gg s_0$. The hypothesis $T^2/\nu = o(1)$ of the corollary is $R_{A_0} = o(1)$, by~\eqref{eq:v3-tilt}. So $Z > 0$ whp and $\chi(G) \le k < Y + 1 + \epsilon_n$.

All errors are uniform over good $\mathcal{F}$ and $M \in \calM$, so this proves the first part of~\eqref{eq:v3-main}, and~(1) with $z_n = Y$. In case~(1), $\sigma_n \le \sqrt{\mu}\rho/D = \sqrt{R_a}/D = o(1)$, and an interval of length $1 + 2\epsilon_n < 2$ contains at most two integers.

\emph{Linearisation in case (2).} By Lemma~\ref{lem:v3-exposure} we may replace $\mathcal{F}$ by a list of $I \sim \Pois(\mu)$ independent uniform $a$-sets, where repeated sets are treated as intersecting. Write $B_0 := \ln(1 + \rho)$ and let $\mathrm{w}_r := \exp(S(n - ar, k - r) - J_0)$. By~\eqref{eq:v3-removal}, $\mathrm{w}_{r + 1}/\mathrm{w}_r = (1 + o(1))\rho$ uniformly for $r \le L(\mu + 1)$. For larger $r$ we redefine $\mathrm{w}_r$ as a geometric progression with ratio $\rho$. This changes $P_{\mathcal{F}}$ only on an event of probability $o(1)$, and defines it for all lists.

Add one set $W$ to the list. The matchings that use $W$ arise by adding $W$ to a matching of the old list, so the sum in~\eqref{eq:v3-P} grows by a factor between $1$ and $1 + (1 + o(1))\rho$. If $W$ is disjoint from all sets of the old list, the factor is $1 + (1 + o(1))\rho$. Therefore $P_{\mathcal{F}}(k)$ grows by an amount in $[0, (1 + o(1))B_0]$, and by $(1 + o(1))B_0$ unless $W$ meets an earlier set, which has probability at most $\mu a^2/n = o(1)$. A functional $\Psi$ of a Poisson list satisfies $\Var(\Psi) \le \mu\,\Exp[(\Psi(\cdot + W) - \Psi)^2]$. This follows from the Efron--Stein inequality for $m'$ independent slots, each filled with probability $\mu/m'$, by letting $m' \to \infty$. Applied to $\Psi = P_{\mathcal{F}}(k) - IB_0$ it gives, for every deterministic $k$ in the range,
\begin{equation}\label{eq:v3-addone}
\Var\bigl(P_{\mathcal{F}}(k) - IB_0\bigr) = o(\mu B_0^2) .
\end{equation}
The function $k \mapsto \Exp[P_{\mathcal{F}}(k)]$ again has derivative $(1 + o(1))D$. It differs from the term of $\mathcal{S} = \emptyset$ by at most $(1 + o(1))\mu B_0 = O(\mu L)$, which is small compared with $nL^{-1/3}/H$. So it has a zero $z_n$, which depends on $p$ but not on the model (both $P_{\mathcal{F}}$ and $\mu$ use the deterministic $p$, while the $M$-dependent shift $|q_U - q|F = o(D)$ from~\eqref{eq:v3-missing} is already absorbed in $\epsilon_n$). At $k = z_n$ we obtain $P_{\mathcal{F}}(z_n) = (I - \mu)B_0 + o_{\Prob}(\sqrt{\mu}B_0)$ from~\eqref{eq:v3-addone}, and the mean value theorem gives
\[
Y - z_n = -(1 + o(1))\frac{P_{\mathcal{F}}(z_n)}{D} = -\frac{B_0}{D}(I - \mu) + o_{\Prob}(\sigma_n) .
\]

\emph{The three alternatives.} If $\sigma_n \to 0$, then $Y - z_n \to 0$ in probability, and $\chi(G)$ lies in a deterministic interval of length $1 + o(1)$ whp. Now let $\sigma_n$ be bounded away from $0$. As $B_0 = O(L)$ and $D \gg L^2$, we have $\mu \to \infty$, so $(I - \mu)/\sqrt{\mu} \xrightarrow{d} \mathcal{N}(0, 1)$. If $\sigma_n \to \infty$, then $(\chi(G) - z_n)/\sigma_n \xrightarrow{d} \mathcal{N}(0, 1)$. Suppose $\sigma_n \to t \in (0, \infty)$ and $z_n - \lfloor z_n\rfloor \to u$. Then $Y - \lfloor z_n\rfloor \xrightarrow{d} u + t\mathcal{Z}$. Since the limiting distribution is continuous (non-lattice), for any fixed $\delta > 0$ the portmanteau theorem gives $\limsup_{n \to \infty}\Prob(\operatorname{dist}(Y, \mathbb{Z}) \le \delta) \le \Prob(\operatorname{dist}(u + t\mathcal{Z}, \mathbb{Z}) \le \delta)$, which vanishes as $\delta \to 0$; hence $\Prob(\operatorname{dist}(Y, \mathbb{Z}) < 2\epsilon_n) \to 0$ for every $\epsilon_n \to 0$. On the complementary whp event,~\eqref{eq:v3-main} forces $\chi(G) = \lceil Y\rceil$, and therefore $\chi(G) - \lfloor z_n\rfloor \xrightarrow{d} \lceil u + t\mathcal{Z}\rceil$. The conclusions for $G(n, p)$ follow by averaging over $M \in \calM$.
\end{proof}

\subsection{An Explicit Centre When the Supply Is Small}

If $\mu a/\sqrt{n} \to 0$ (in particular $\mu \le \sqrt{n}/L^4$), the sets in $\mathcal{F}$ are pairwise disjoint whp, and $P_{\mathcal{F}}$ depends on $\mathcal{F}$ only through $|\mathcal{F}|$. This gives an explicit equation for the centre $z_n$ and avoids the variance inequality used above. It covers the whole critical window.

\begin{proposition}[Small supply]\label{prop:v3-smallsupply}
Suppose that~\eqref{eq:v3-range} holds, $R_b = o(1)$, and $\mu \le \sqrt{n}/L^4$. For real $k$ with $|n/k - s_0| \le \frac{1}{2}L^{-1/3}$ let $\pi$ be the saddle weights~\eqref{eq:v3-saddle} for $(v, \ell) = (n, k)$ with cap $b$, and put
\[
\tilde\rho(k) := \frac{k\pi_a}{\mu} .
\]
Then $\mathcal{F}$ is whp pairwise disjoint, and~\eqref{eq:v3-main} holds with $z_n$ equal to the unique solution $k$ of
\begin{equation}\label{eq:v3-centre}
S(n, k) - J_0 + \mu\ln\bigl(1 + \tilde\rho(k)\bigr) = 0 .
\end{equation}
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:v3-exposure}(1) we may treat $\mathcal{F}$ as a list of $\Pois(\mu)$ independent uniform $a$-sets. Whp there are $I \le L(\mu + 1)$ of them, and the probability that two of them meet is $O(I^2a^2/n) = O(L^{-2}) = o(1)$. So assume that $\mathcal{F}$ consists of $I$ pairwise disjoint sets.

Every subfamily of $\mathcal{F}$ is a matching, so with $\mathrm{f}(r) := S(n - ar, k - r)$
\[
P_{\mathcal{F}}(k) = -J_0 + \ln\sum_{r = 0}^I\binom{I}{r}e^{\mathrm{f}(r)} .
\]
We expand $\mathrm{f}$ at $r = 0$. By~\eqref{eq:v3-Sder}, $\mathrm{f}'(r) = a\tau - a\psi(n - ar + 1) - \ln Z(\tau) + \psi(k - r + 1)$ with the tilt $\tau$ belonging to $r$. On the other hand, $\ln\tilde\rho(k) = \ln k + a\tau - \ln Z(\tau) - \ln(n)_a$ with the tilt at $r = 0$, because the factors $a!$ and $e^{-qB_a}$ of $\pi_a$ and $\mu$ cancel. Therefore
\[
\mathrm{f}'(0) - \ln\tilde\rho(k) = \bigl(\psi(k + 1) - \ln k\bigr) + \bigl(\ln(n)_a - a\psi(n + 1)\bigr) = O\Bigl(\frac{1}{k} + \frac{a^2}{n}\Bigr) = O\Bigl(\frac{L^4}{n}\Bigr) .
\]
Let $\mathrm{s}(r) = (n - ar)/(k - r)$ be the mean class size. Since $\mathrm{s}' = -(a - \mathrm{s})/(k - r)$ and $\tau' = \mathrm{s}'/\Var_\pi(i)$, we have, for $0 \le r \le I$,
\[
\mathrm{f}''(r) = a^2\psi'(n - ar + 1) - \psi'(k - r + 1) - \frac{(a - \mathrm{s}(r))^2}{(k - r)\Var_\pi(i)} = O\Bigl(\frac{L^4}{n}\Bigr) .
\]
Hence $\mathrm{f}(r) = S(n, k) + r\ln\tilde\rho(k) + e_r$, where $|e_r| \le C(r + r^2)L^4/n = O(L^{-2}) = o(1)$ uniformly for $0 \le r \le I$ and $k$ in the range. Put $B(k) := \ln(1 + \tilde\rho(k))$ and $\theta(k) := \tilde\rho(k)/(1 + \tilde\rho(k))$, and let $R \sim \Bin(I, \theta(k))$ conditional on $I$. Then, uniformly in $k$,
\begin{equation}\label{eq:v3-binomial}
P_{\mathcal{F}}(k) = S(n, k) - J_0 + I B(k) + \ln\Exp_R\bigl[e^{e_R}\bigr] .
\end{equation}
Since $|e_r| = o(1)$ uniformly, we have $|\ln\Exp_R[e^{e_R}]| = O(\Exp_R[|e_R|]) = O\bigl((L^4/n)(I\theta(k) + I^2\theta(k)^2)\bigr)$.

Differentiating with respect to $k$ we get $(\ln\tilde\rho)'(k) = \frac{1}{k} - \frac{(a - s)s}{k\Var_\pi(i)} = O(L^4/n)$ with $s = n/k$. So the left side of~\eqref{eq:v3-centre} has derivative $(1 + o(1))D$, and as in the proof of Theorem~\ref{thm:v3-onelayer} it has a unique zero $z_n$. It depends on $p$ but not on the model. Evaluating~\eqref{eq:v3-binomial} at $k = z_n$ yields
\[
P_{\mathcal{F}}(z_n) = (I - \mu)B(z_n) + O\Bigl(\frac{L^4}{n}\bigl(I\theta(z_n) + I^2\theta(z_n)^2\bigr)\Bigr), \qquad
Y - z_n = -(1 + o(1))\frac{P_{\mathcal{F}}(z_n)}{D} .
\]
Since $\theta(z_n) \le \min(1, B(z_n))$ and $I = O_{\Prob}(\mu + 1)$, dividing the remainder by $\sqrt{\mu}\,B(z_n)$ gives at most $O_{\Prob}\bigl(L^4(\mu + 1)^2/(n\sqrt{\mu})\bigr) = o_{\Prob}(1)$ throughout $1/\ln L \le \mu \le \sqrt{n}/L^4$. Thus $P_{\mathcal{F}}(z_n) = (I - \mu)B(z_n) + o_{\Prob}(\sqrt{\mu}\,B(z_n))$, even when $D\sigma_n \to 0$. It remains to replace $\tilde\rho(z_n)$ by $\rho$ in the first term. By~\eqref{eq:v3-tilt}, $\tilde\rho(z_n) = (1 + o(1))\rho$, and
\[
\Bigl|\ln\frac{1 + \tilde\rho}{1 + \rho}\Bigr| \le (1 + o(1))\Bigl|\frac{\tilde\rho}{\rho} - 1\Bigr|\frac{\rho}{1 + \rho} = o\bigl(\ln(1 + \rho)\bigr),
\]
since $\frac{\rho}{1 + \rho} \le \ln(1 + \rho)$. As $I - \mu = O_{\Prob}(\sqrt{\mu})$, this changes $Y$ by $o_{\Prob}(\sigma_n)$. The first half of~\eqref{eq:v3-main} was proved in Theorem~\ref{thm:v3-onelayer}.
\end{proof}

\begin{remark}
In~\eqref{eq:v3-centre} one cannot replace $\tilde\rho(k)$ by its approximation $\rho = T_a/\mu$. Lemma~\ref{lem:v3-saddle} gives $\tilde\rho = (1 + o(1))\rho$, but the resulting error $o(\mu)$ in~\eqref{eq:v3-centre} may be much larger than $D$. At $A = 17$ and $\rho = 1$, for instance, $\mu$ has order $L^6$ and $D$ has order $L^3$. The replacement is harmless only in the centred term $(I - \mu)\ln(1 + \tilde\rho)$.
\end{remark}

\subsection{Large Supply}

Theorem~\ref{thm:v3-onelayer} leaves out the case that $\mu > n/L^{50}$ while $R_a$ is not small. For $p\ln n \le 4$ this happens only in a very narrow range near $4/\ln n$, and there $R_a$ is polylogarithmic. We treat it by an exponentially weighted count, without exposing $\mathcal{F}$.

\begin{theorem}[Large supply]\label{thm:v3-largesupply}
Suppose $1 \le p\ln n \le 4$ and $\mu > n/L^{50}$. Then there are deterministic $z_n$, the same for both models, for which the three alternatives of Theorem~\ref{thm:v3-transition}\textup{(a)} hold along every subsequence. In this range $\sigma_n = (1 + o(1))T_a/(D\sqrt{\mu})$.
\end{theorem}

\begin{proof}
By~\eqref{eq:v3-ratio}, $T_a = O(\sqrt{n})$, so $\rho \to 0$ and $\sigma_n = (1 + o(1))T_a/(D\sqrt{\mu}) = (1 + o(1))\sqrt{R_a}/D$, with $R_a = O(L^{46})$. Along subsequences with $R_a \to 0$ we have $\sigma_n \to 0$ and Theorem~\ref{thm:v3-onelayer}(1) applies. So assume that $R_a$ is bounded below; then $T_a \to \infty$. Use the cap $A_0 = a$ and no labels. For $k$ in the range of the previous proof put
\[
T(k) := k\pi_a, \qquad P_0(k) := S(n, k) - J_0 - \frac{T(k)^2}{2\mu} .
\]
Changing $k$ by one changes the tilt by $O(s/(kH))$, so $(\ln T)'(k) = O(L^5/n)$, and $P_0$ has derivative $(1 + o(1))D$ and a unique zero $z_n$. Fix $k$ within distance $L^{O(1)}$ of $z_n$. Let $\mathbf{m}$ be the histogram of Lemma~\ref{lem:v3-rounding} for $(n, k)$, and let $m = \lfloor T(k)\rfloor$ be its top multiplicity. Put
\[
t := \frac{m}{\mu} \le n^{-1/2}L^{O(1)}, \qquad \mathcal{R} := \frac{m^2}{\mu} = \frac{T(k)^2}{\mu} + o(1), \qquad V := \frac{I_a - \mu}{\sqrt{\mu}} .
\]

\smallskip\noindent\textbf{Step 1: Laplace transforms.} Condition on the event that one or two given partitions with classes of size at most $a$ are proper, and let $h_0$ be the number of distinct classes of size $a$ among them. We claim that uniformly for $0 \le u \le n^{-1/2}L^{60}$ and $M \in \calM$,
\begin{equation}\label{eq:v3-laplace}
\Exp_{G(n, M)}\bigl[e^{-uI_a} \mid \cdot\bigr] \le (1 + o(1))\exp\bigl(-uh_0 - \mu(1 - e^{-u})\bigr),
\end{equation}
with equality up to a factor $1 + o(1)$ if there is no partition, if there is one, or if there are two whose cells are light or top cells. Indeed, $e^{uh_0}\Exp[e^{-uI_a} \mid \cdot]$ is the probability that no marked $a$-set other than the $h_0$ classes is independent, if each is marked with probability $\eta := 1 - e^{-u}$. Here $\Lambda = \eta\mu + o(1) \le n^{1/2 + o(1)}$, and~\eqref{eq:v3-C2} holds since $\eta^2(\mu^2L^8/n^2 + \mu L^6/n) = o(1)$. This gives~\eqref{eq:v3-laplace} by Lemma~\ref{lem:v3-counting}. In the equality cases the blocks satisfy (K2) of Lemma~\ref{lem:v3-forced}, so $\mathrm{Exc}_a = L^{O(1)}$ and $\eta\,\mathrm{Exc}_a = o(1)$, which verifies~\eqref{eq:v3-C3}.

In the equality cases, consider the law weighted by $e^{-uI_a}$. For fixed $y \ge 0$, applying~\eqref{eq:v3-laplace} at $u$ and at $u + y/\sqrt{\mu}$ gives
\begin{equation}\label{eq:v3-tiltlaw}
\Exp_{\mathrm{weighted}}[e^{-yV}] = (1 + o(1))\exp\Bigl(y\,\frac{\mu - h_0 - \mu e^{-u}}{\sqrt{\mu}} + \frac{y^2}{2}\Bigr) .
\end{equation}
The linear term vanishes in the limit in three cases: no partition and $u = 0$; one partition with histogram $\mathbf{m}$ and $u = t$, where $h_0 = m$; and two such partitions with $j \le L^{110}$ common top cells and $u = 2t$, where $h_0 = 2m - j$. In these cases $V$ converges to $\mathcal{N}(0, 1)$ under the weighted law, uniformly. To deduce this from transforms at $y \ge 0$ only, weight once more by $e^{-V}$ (normalised by $\Exp_{\mathrm{weighted}}[e^{-V}] \to e^{1/2}$). The resulting Laplace transforms converge on $(-1, 1)$ (an open neighbourhood of $0$) to those of the correspondingly tilted normal law $\mathcal{N}(-1, 1)$, so by Curtiss's theorem the tilted distributions converge weakly to $\mathcal{N}(-1, 1)$. For any continuous $\varphi : \mathbb{R} \to \mathbb{R}$ with compact support, $x \mapsto \varphi(x)e^x$ is bounded and continuous, so $\Exp_{\mathrm{weighted}}[\varphi(V)]$ converges to the expectation of $\varphi$ under $\mathcal{N}(0, 1)$. This is vague convergence to a probability measure, and hence weak convergence.

\smallskip\noindent\textbf{Step 2: lower test.} Let $\tilde{Z}_k$ be the number of proper partitions into $k$ nonempty classes of size at most $a$. By~\eqref{eq:v3-laplace} and Lemma~\ref{lem:v3-residual} with $\mathcal{F} = \emptyset$, $A_0 = a$, $u = t$,
\[
\ln\Exp\bigl[\tilde{Z}_ke^{-t(I_a - \mu)}\bigr] \le S(n, k) - J_0 + k\ln\bigl(1 - \pi_a(1 - e^{-t})\bigr) + \mu(t - 1 + e^{-t}) + o(D) = P_0(k) + o(D),
\]
because $-tT(k) + \frac{1}{2}\mu t^2 = -\frac{1}{2}T(k)^2/\mu + o(1)$ and the higher-order terms vanish. On $\{V \le z\}$ the weight is at least $e^{-z\sqrt{\mathcal{R}}}$, since $t\sqrt{\mu} = \sqrt{\mathcal{R}}$. By Markov's inequality, for each fixed real $z$ and suitable $\epsilon_n \to 0$,
\begin{equation}\label{eq:v3-lowertest}
P_0(k) + z\sqrt{\mathcal{R}} \le -\epsilon_nD \quad\Longrightarrow\quad \Prob(\chi(G) \le k,\ V \le z) = o(1) .
\end{equation}

\smallskip\noindent\textbf{Step 3: upper test.} Let $Z$ be the number of proper partitions with histogram $\mathbf{m}$, let $W := Ze^{-t(I_a - \mu)}$, $W_z := W\bfone_{V \ge z}$, and $Q(z) := \Prob(\mathcal{Z} \ge z)$. By Step~1, $\ln\Exp[W] = P_0(k) + o(D)$ and $\Exp[W_z] = (Q(z) + o(1))\Exp[W]$. We claim that
\begin{equation}\label{eq:v3-uppersm}
P_0(k) + z\sqrt{\mathcal{R}} \ge \epsilon_nD \quad\Longrightarrow\quad \Exp[W_z^2] \le (Q(z) + o(1))\Exp[W]^2 .
\end{equation}
By the Cauchy--Schwarz inequality this yields $\Prob(\chi(G) \le k, V \ge z) \ge \Prob(W_z > 0) \ge Q(z) - o(1)$, that is,
\begin{equation}\label{eq:v3-uppertest}
P_0(k) + z\sqrt{\mathcal{R}} \ge \epsilon_nD \quad\Longrightarrow\quad \Prob(\chi(G) > k,\ V \ge z) = o(1) .
\end{equation}

\emph{Nearly equal pairs.} On $\{V \ge z\}$ one of the two weights is at most $e^{-z\sqrt{\mathcal{R}}}$. We compare the other weight under two conditionings:
\begin{equation}\label{eq:v3-increasing}
\Exp\bigl[e^{-tI_a} \mid \Pi_1, \Pi_2\text{ proper}\bigr] \le (1 + o(1))\Exp\bigl[e^{-tI_a} \mid \Pi_1\text{ proper}\bigr] .
\end{equation}
The function $e^{-tI_a}$ is increasing in the edge set. As in the proof of Lemma~\ref{lem:v3-counting}, the left side is at most $1 + o(1)$ times the corresponding expectation when the free pairs are present independently with probability $p' = p + O(L^3/n)$. Restoring the pairs that are only inside classes of $\Pi_2$, independently with probability $p'$, does not decrease this expectation. The result is a product measure with only $\Pi_1$ forced, where Janson's inequality gives the bound~\eqref{eq:v3-laplace} for one partition, and for one partition equality holds there. This proves~\eqref{eq:v3-increasing}. By Proposition~\ref{prop:v3-near} the nearly equal pairs contribute to $\Exp[W_z^2]/\Exp[W]^2$ at most $\exp(O(s_0) - z\sqrt{\mathcal{R}})/\Exp[W] = o(1)$, if $\epsilon_nD \gg s_0$.

\emph{Other pairs.} Let $\mathcal{J} = j$. Dividing~\eqref{eq:v3-laplace} at $u = 2t$ and $h_0 = 2m - j$ by the square of the case $u = t$, $h_0 = m$, the weights change the kernel $R(\mathcal{C})$ by a factor of at most
\begin{equation}\label{eq:v3-pairweight}
(1 + o(1))\exp\bigl(\mu(1 - e^{-t})^2 - 2tm + 2tj\bigr) = (1 + o(1))\exp(-\mathcal{R} + 2tj) .
\end{equation}
Apply Proposition~\ref{prop:v3-cells} with $\nu = \mu$, $\Theta = L^{O(1)}$, and $\xi_n = 0$ (the core is $[n]$). Since $\frac{(m)_j^2}{j!\mu^j} \le \mathcal{R}^j/j!$ and $\mathcal{R}e^{2t} = \mathcal{R} + o(1)$, we have $e^{-\mathcal{R}}\sum_j\mathcal{L}_je^{2tj} \le 1 + o(1)$. So part~(2) of the proposition contributes $o(1)$. Part~(3) contributes at most $e^{-n^\kappa}$, because $e^{-\mathcal{R}} \le 1$. The terms of part~(1) with $j > L^{110}$ sum to $o(1)$, since $\mathcal{R} = L^{O(1)}$ with exponent below $50$. For $j \le L^{110}$, Step~1 supplies the additional factor $Q(z) + o(1)$ for the indicator of $V \ge z$. This proves~\eqref{eq:v3-uppersm}.

\smallskip\noindent\textbf{Step 4: conclusion.} We have $\sqrt{\mathcal{R}}/D = (1 + o(1))\sigma_n$ for $k$ near $z_n$. If $\sigma_n \to 0$, let $\epsilon'_n \to 0$ slowly compared with $\epsilon_n + \sigma_n$. For fixed $z$, \eqref{eq:v3-lowertest} applies to the largest integer $k \le z_n - \epsilon'_n$, and \eqref{eq:v3-uppertest}, with $-z$ in place of $z$, to the smallest integer $k \ge z_n + \epsilon'_n$. Letting $z \to \infty$ after $n \to \infty$ gives $z_n - \epsilon'_n \le \chi(G) \le z_n + 1 + \epsilon'_n$ whp. Now let $\sigma_n$ be bounded below, and let $k$ be integers with $(k - z_n)/\sigma_n \to h \in \mathbb{R}$. As $\sigma_n = L^{O(1)}$, the derivative of $P_0$ gives $P_0(k)/\sqrt{\mathcal{R}} \to h$. Applying~\eqref{eq:v3-lowertest} with $z = -h - \eta$ and~\eqref{eq:v3-uppertest} with $z = -h + \eta$, and using $V \xrightarrow{d} \mathcal{N}(0, 1)$, we get
\[
\Phi(h - \eta) - o(1) \le \Prob(\chi(G) \le k) \le \Phi(h + \eta) + o(1) .
\]
Hence $\Prob(\chi(G) \le k) \to \Phi(h)$. If $\sigma_n \to \infty$ this is the Gaussian law. If $\sigma_n \to t'$ and $z_n - \lfloor z_n\rfloor \to u'$, taking $k = \lfloor z_n\rfloor + i$ gives the limit $\Phi((i - u')/t') = \Prob(\lceil u' + t'\mathcal{Z}\rceil \le i)$.
\end{proof}

\subsection{Phases and Proof of Theorem~\ref{thm:v3-transition}}

\begin{lemma}[Phases]\label{lem:v3-phases}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item Let $p = \mathfrak{p}(\ln n)$ with $\mathfrak{p}(L) = (c + o(1))/L$ and $\mathfrak{p}'(L) = -(c + o(1))/L^2$ for any fixed $c > 0$ \textup{(}allowing $0 < c < 1$ as a local extension of~\eqref{eq:v3-range}\textup{)}, and write $\mu = n^{x(n)}$. For $0 \le x_1 < x_2 \le 1$ the set $\{n : x(n) \in [x_1, x_2]\}$ has natural density $x_2 - x_1$. This includes $p = c/\ln n$ and the densities of Theorem~\ref{thm:v3-transition}\textup{(b)}.
\item Let $p = \mathfrak{p}(\ln n)$ with $\mathfrak{p}$ differentiable and $\mathfrak{p}' = O(1)$, and suppose that~\eqref{eq:v3-range} holds, $T_a \to \infty$, and $T_a = o(n/(s_0\ln L))$. For every fixed $\varrho > 0$ there are infinitely many $n$ along which $\rho \to \varrho$. The same is true, without the assumption $T_a \to \infty$, for the condition $\mu = n^{x + o(1)}$ with any fixed $x \in (0, 1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1)~Treat $n$ as a real variable. For $j = O(L^2)$, $\partial_L\ln\mu_j = j - q'(L)B_j + O(j^2/n)$, where $q'(L) = -(c + o(1))/L^2$. At $j = a_0 = (2 + o(1))L^2/c$ this is $(2 + o(1))a_0$, while $\partial_j\ln\mu_j = -(1 + o(1))L$. Hence $da_0/dL = (4 + o(1))L/c$. So $\operatorname{frac}(a_0)$ runs through $[0, 1)$ in cycles. During one cycle $L$ grows by $(\frac{c}{4} + o(1))/L$, so $n$ changes by a factor $1 + O(1/L)$, and the speed $da_0/dn$ is constant up to a factor $1 + o(1)$. In each cycle the proportion of $n$ with $\operatorname{frac}(a_0) \in [x_1, x_2]$ is therefore $x_2 - x_1 + o(1)$, and this gives the natural density. By~\eqref{eq:v3-ratio}, $x(n) = \operatorname{frac}(a_0(n)) + o(1)$ unless the fractional part is within $o(1)$ of $0$ or $1$.

(2)~For fixed $j$, passing from $n$ to $n + 1$ changes $\ln\mu_j$ by $O(L^2/n) + O(B_j/n) = o(1)$ and, since $s_0$ and $H$ are smooth functions of $\ln n$, changes $\ln T_j$ by $o(1)$. In particular $a_0$ tends to infinity in steps of size $o(1)$, and, since $\ln\mu_i$ has slope $-(1 + o(1))L$ in $i$ near $a_0$ and in fact changes by $O(L^4/n)$ per step in $n$, in steps of size $o(1/L)$. For each large integer $j$, let $n_+$ be the first integer at which $a_0(n) \ge j + 1$, and let $n_- < n_+$ be the last integer before $n_+$ at which $a_0(n) \le j$. Then $j < a_0(n) < j + 1$ for $n_- < n < n_+$, while $j - o(1/L) \le a_0(n_-) \le j$ and $j + 1 \le a_0(n_+) \le j + 1 + o(1/L)$. At $n = n_-$ we have $\mu_j = 1 + o(1)$ and $T_j/\mu_j \to \infty$, while at $n = n_+$ we have $\mu_j = \Theta(n/s_0)$ by~\eqref{eq:v3-ratio} and $T_j/\mu_j \to 0$. So $T_j/\mu_j = (1 + o(1))\varrho$ for some $n \in [n_-, n_+]$. For this $n$, $\mu_j = \Theta(T_j) \to \infty$ and $\mu_{j + 1} = \Theta(T_js_0/n) = o(1/\ln L)$, whence $\alpha_+ = j$. The second assertion is proved in the same way.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:v3-transition}]
(a)~Let $1 \le p\ln n \le 4$. Then $H \ge L/4 - 1$, and~\eqref{eq:v3-range} holds. By Lemma~\ref{lem:v3-location} and $\mu \ge 1/\ln L$,
\[
R_b = \Theta\!\left(\frac{n^2e^{-4H}}{L^2H^3}\cdot\frac{s_0}{n\mu}\right) = O\bigl(ne^{-4H}L^{-3}\ln L\bigr) = O(L^{-3}\ln L) = o(1) .
\]
So Theorem~\ref{thm:v3-onelayer}(2) applies to the $n$ with $\mu \le n/L^{50}$ and Theorem~\ref{thm:v3-largesupply} to the others. For the last statement, suppose that $\sigma_n \not\to 0$ and that sets $X_n$ of integers of bounded size satisfy $\Prob(\chi(G) \in X_n) \to 1$. Pass to a subsequence along which $\sigma_n$ converges in $(0, \infty]$ and $z_n - \lfloor z_n\rfloor$ converges. If $\sigma_n \to \infty$, the Gaussian law gives every fixed number of integers probability $o(1)$. Otherwise the limit law has infinite support, and no bounded number of integers has probability tending to $1$. Both contradict the assumption.

(b)~Here $1/p = \frac{L}{2} - \frac{A}{4}\ln L + o(1)$ and $H = 1/p - \frac{1}{2} + o(1)$, so
\begin{equation}\label{eq:v3-critH}
2H = L - \tfrac{A}{2}\ln L - 1 + o(1), \qquad T_a = \Theta(L^{(A - 5)/2}), \qquad D = (1 + o(1))L^3 .
\end{equation}
Let $\mathfrak{f}(\varrho) := \ln(1 + \varrho)/\sqrt{\varrho}$. It is bounded on $(0, \infty)$ and tends to $0$ at both ends, and its unique maximum is at the positive solution $\varrho^* = 3.92155\ldots$ of $\ln(1 + \varrho) = 2\varrho/(1 + \varrho)$. By definition
\begin{equation}\label{eq:v3-sigmaf}
\sigma_n = \frac{\sqrt{T_a}}{D}\,\mathfrak{f}(\rho) = O(L^{(A - 17)/4}) .
\end{equation}
If $A < 17$, then $\sigma_n \to 0$ as $n \to \infty$ through all integers, and (a) gives two-point concentration. (In the critical window the general form of~(a) is not needed. If $\mu > \sqrt{n}/L^4$, then $R_a = L^{O(1)}/\mu = o(1)$ and Theorem~\ref{thm:v3-onelayer}(1) applies. If $\mu \le \sqrt{n}/L^4$, Proposition~\ref{prop:v3-smallsupply} applies, with the centre~\eqref{eq:v3-centre}.) If $A > 17$, Lemma~\ref{lem:v3-phases}(2) with $\varrho = 1$ gives infinitely many $n$ with $\sigma_n = \Theta(L^{(A - 17)/4})$.

Let $A = 17$, and consider $n$ along which $\rho \to \varrho \in (0, \infty)$. Then $\ln\mu = O(\ln L)$, so $a_0 - a = O(\ln L/L)$, and since $2H/L \to 1$, \eqref{eq:v3-a0} gives $a - s_0 = 2H + o(1)$. The exponent in $T_a$ is therefore $-2H - 2H^2/s_0 + o(1) = -2H - \frac{1}{2} + o(1)$. With $s_0 = (1 + o(1))L^2$ and $2\pi H = (1 + o(1))\pi L$,
\[
\frac{T_a}{L^6} = (1 + o(1))\frac{ne^{-2H - 1/2}}{L^{17/2}\sqrt{\pi}} \longrightarrow \frac{e^{1/2}}{\sqrt{\pi}}, \qquad
\sigma_n \longrightarrow \frac{e^{1/4}}{\pi^{1/4}}\,\mathfrak{f}(\varrho) .
\]
If $\rho \to 0$ or $\rho \to \infty$, then $\sigma_n \to 0$ by~\eqref{eq:v3-sigmaf}. Hence $\limsup\sigma_n = e^{1/4}\pi^{-1/4}\mathfrak{f}(\varrho^*) = 0.776145\ldots$, which is attained along the subsequence of Lemma~\ref{lem:v3-phases}(2) for $\varrho = \varrho^*$. Along this subsequence $\sigma_n$ does not tend to $0$, and (a) excludes concentration on a bounded number of integers. (For $\varrho = 1$ the limit of $\sigma_n$ is $e^{1/4}(\ln 2)/\pi^{1/4} = 0.66851\ldots$.)

For the last assertion of~(b), note that $T_a = L^{O(1)}$, so $\sigma_n^2 \le T_a^2/(\mu D^2) \to 0$ along all $n$ with $\mu \ge n^{\epsilon}$, for each fixed $\epsilon > 0$. By Lemma~\ref{lem:v3-phases}(1) these $n$ have natural density $1 - \epsilon$. Let $\epsilon \to 0$ slowly.

(c)~Let $p = c/L$ and $d := 1 - 2/c$, so that $T_a = n^{d + o(1)}$ by~\eqref{eq:v3-ratio}. Since $\ln(1 + \rho)$ is of order $\rho$ for $\rho \le 1$ and lies between $\ln 2$ and $O(L)$ for $\rho \ge 1$, if $\mu = n^{x + o(1)}$ then $\sigma_n = n^{\frac{1}{2}\min(x, 2d - x) + o(1)}$. Here $2d = 2 - 4/c \le 1$. For fixed $\epsilon > 0$, $\sigma_n \to \infty$ uniformly on $\{x \in [\epsilon, 2d - \epsilon]\}$, and $\sigma_n \to 0$ uniformly on $\{x \in [2d + \epsilon, 1]\}$ if $c < 4$. By Lemma~\ref{lem:v3-phases}(1) these sets have natural densities $2d - 2\epsilon$ and $1 - 2d - \epsilon$. Letting $\epsilon = \epsilon(n) \to 0$ sufficiently slowly gives sets of natural densities $2 - 4/c$ and $4/c - 1$, along which~(a) yields the claims.
\end{proof}

\begin{remark}[Fine scale]\label{rem:v3-fine}
The same computation for $p = \frac{1}{L}\bigl(2 + \frac{17\ln L + B}{L}\bigr)$ with $B \in \mathbb{R}$ fixed gives $\limsup\sigma_n = e^{B/4}\cdot 0.776145\ldots > 0$. More generally, for $p\ln n \to 2$ it shows that $\chi(G)$ is concentrated on two consecutive integers for every $n$ as soon as $ne^{-2H} = o(L^{17/2})$.
\end{remark}

\begin{proof}[Proof of Corollary~\ref{cor:v3-zerogap}]
(a)~Split the integers into $\{n : p(n) < 1/\ln n\}$ and its complement. On the first set apply Corollary~\ref{cor:zero-gap} with $\varepsilon = 1$. On the second set $1 \le p\ln n \le 4$. If $\sigma_n \to 0$, Theorem~\ref{thm:v3-transition}\textup{(a)} gives two-point concentration there as well. If $\sigma_n \not\to 0$, there is a subsequence in the second set along which $\sigma_n$ has a limit in $(0, \infty]$, and Theorem~\ref{thm:v3-transition}\textup{(a)} excludes concentration on a bounded number of integers.

(b)~Let $p\ln n \ge 1$. The bound $T_a = \Theta(ne^{-2H}L^{-1}H^{-3/2})$ is, up to constants, increasing in $p$, so~\eqref{eq:v3-critH} and~\eqref{eq:v3-sigmaf} give $\sigma_n = O(L^{(A - 17)/4}) = o(1)$, and (a) applies. The last statement is Theorem~\ref{thm:v3-transition}\textup{(b)} for $A = 17$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:v3-split}]
The statement on $\chi_{\mathrm{eq}}$ is Theorem~\ref{thm:v3-equitable}. For $\chi$ use the Gaussian laws of Theorem~\ref{thm:v3-transition}\textup{(c)} if $2 < c \le 4$ and of Theorem~\ref{thm:v3-dense}\ref{it:v3-gauss} if $c > 4$. In each case the scale tends to infinity.
\end{proof}

\begin{remark}[The difference $\chi_{\mathrm{eq}} - \chi$ above $2/\ln n$]\label{rem:v3-difference}
Theorem~\ref{thm:equitable}\textup{(c)} does not extend beyond the transition. For $1 \le p\ln n \le 4$ we have $\chi_{\mathrm{eq}}(G) \in \{K_{\mathrm{eq}}, K_{\mathrm{eq}} + 1\}$ whp, so $\chi_{\mathrm{eq}}(G) - \chi(G)$ inherits the fluctuations of $\chi(G)$. It is concentrated on a bounded number of integers if and only if $\sigma_n \to 0$, and if $\sigma_n \to \infty$, then $(K_{\mathrm{eq}} - z_n - \chi_{\mathrm{eq}}(G) + \chi(G))/\sigma_n \xrightarrow{d} \mathcal{N}(0, 1)$.
\end{remark}

\subsection{Breakdown of Moments and Loss of Concentration}

Theorem~\ref{thm:breakdown}\textup{(4)} bounds the variance of $Z_{\le \alpha_+}$ from below in $G(n, p)$. There the fluctuation of the number of edges alone makes the variance of colouring counts large, for every density in Theorem~\ref{thm:harvest}. The following version for a fixed number of edges isolates the contribution of the $\alpha_+$-sets.

\begin{proposition}\label{prop:v3-gnmvar}
Let $p = c/\ln n$ with $c > 2$ fixed, $m = \lfloor pN\rfloor$, and $k = K_{\le \alpha_+} + O(1)$. Then the variance bound of Theorem~\ref{thm:breakdown}\textup{(4)} also holds in $G(n, m)$:
\[
\frac{\Var_{G(n, m)}(Z_{\le \alpha_+}(k))}{\Exp_{G(n, m)}[Z_{\le \alpha_+}(k)]^2} \ge (1 - o(1))\frac{N_{\alpha_+}^2}{\Exp_{G(n, p)}[I_{\alpha_+}]} .
\]
\end{proposition}

\begin{proof}
Write $Z = Z_{\le \alpha_+}(k)$, normalised as in~\eqref{eq:ZA-def}, $a := \alpha_+$, $d := 1 - 2/c > 0$, and $\Exp_m, \Var_m, \Cov_m$ for $G(n, m)$. We first verify that the expected number of classes of size $a$ under the $G(n, m)$ first-moment law of $Z$ agrees with $N_{\alpha_+} = (1 + o(1))k\pi_a$ from the $G(n, p)$ law (where $\pi$ is the capped tilted law of Theorem~\ref{thm:breakdown}\textup{(3)} with cap $a$ and mean $s = n/k$). Under the unconditioned i.i.d.\ product law of $k$ class sizes, the count $m_a$ of classes of size $a$ is $\Bin(k, \pi_a)$ with mean $\bar{m}_a := k\pi_a = n^{d + o(1)}$. By Chernoff's inequality, $\Prob(|m_a - \bar{m}_a| > n^{-d/4}\bar{m}_a) \le \exp(-n^{d/2 + o(1)})$. Conditioning on the sum $S_k = n$ multiplies this tail by at most $n^{O(1)}$ (by the capped local limit theorem). On profiles with all classes of size at most $a$ we have $F = O(nL^2)$, so by~\eqref{eq:v3-missing} the relative weight $\Prob_{G(n, m)}(\sigma\text{ proper})/\Prob_{G(n, p)}(\sigma\text{ proper})$ varies across all capped profiles by at most $\exp(O(L^3))$. Multiplying the tail by $k\exp(O(L^3))$ remains $o(1)$, so $\Exp[m_a]$ equals $(1 + o(1))\bar{m}_a = (1 + o(1))N_{\alpha_+}$ in both models. As in Lemma~\ref{lem:v3-overlap}, and since disjoint pairs of sets are negatively correlated, $\Var_m(I_a) \le (1 + o(1))\mu$ and $\Exp_m[I_a] = (1 + o(1))\mu$. By the Cauchy--Schwarz inequality it suffices to show $\Cov_m(Z, I_a) \ge (1 - o(1))N_{\alpha_+}\Exp_m[Z]$.

Fix a colouring with $F_1$ monochromatic pairs, and let $W$ be a uniformly random $a$-set. If $\mathcal{C}$ is the number of monochromatic pairs inside $W$, then $\Exp[\mathcal{C}] = \lambda := F_1B_a/N = L^{O(1)}/n$. Let $R(\mathcal{C})$ be the probability that the colouring is proper and $W$ is independent, divided by the product of the two probabilities. Since $pF_1 = \Omega(nL) \gg 1$ and $m = \lfloor pN\rfloor > pN - 1$, we have $\frac{m}{N - F_1 - B_a + i + 1} \ge \frac{m}{N - F_1} > p$ for $0 \le i < B_a$, so $\ln R(i + 1) - \ln R(i) = -\ln\bigl(1 - \frac{m}{N - F_1 - B_a + i + 1}\bigr) > q_p$, and hence $R(i) \ge R(0)(1 + \frac{p}{1 - p}i)$ by Bernoulli's inequality. All classes have at most $a$ vertices, so $F_1 \le na/2 = O(nL^2)$, and
\[
\ln R(0) = \sum_{t = 0}^{B_a - 1}\Bigl[\ln\Bigl(1 - \frac{m}{N - F_1 - t}\Bigr) - \ln\Bigl(1 - \frac{m}{N - t}\Bigr)\Bigr] \ge -\frac{p}{1 - p}\lambda\Bigl(1 + O\Bigl(\frac{L^2}{n}\Bigr)\Bigr) .
\]
Hence $\Exp[R(0)(1 + \frac{p}{1 - p}\mathcal{C})] - 1 \ge -O(\lambda L^2/n + \lambda^2)$. We have $\mathcal{C} = B_a$ only if $W$ is a colour class. In that case $R(\mathcal{C}) = 1/\Prob_m(W\text{ independent})$, which exceeds the linear lower bound by a factor tending to infinity. Multiplying by $\Exp_m[I_a]$, the covariance of $I_a$ with the indicator that this colouring is proper, divided by the probability of the latter, is at least $(1 - o(1))$ times the number of classes of size $a$, minus $O(\mu(\lambda L^2/n + \lambda^2)) = o(1)$. Summing over all $\sigma \in [k]^n$ with classes of size at most $a$, and dividing by $k!$, gives the claim, since $N_{\alpha_+} \to \infty$.
\end{proof}

\begin{remark}[Three different cutoffs]\label{rem:v3-cutoffs}
On $p = \frac{1}{\ln n}(2 + A\frac{\ln\ln n}{\ln n})$ one has $R_a \le T_a^2\ln\ln n = O((\ln n)^{A - 5}\ln\ln n)$. So for $A < 5$, in particular at $p = 2/\ln n$, two-point concentration follows from Theorem~\ref{thm:v3-onelayer}(1), that is, from the second moment of colourings with classes of size at most $\alpha_+$. For $5 < A < 17$ this ratio is unbounded along suitable $n$, and yet $\chi(G)$ is concentrated on two values for all $n$. For $A \ge 17$ concentration fails for infinitely many $n$, but still holds for almost all $n$. Thus a diverging second moment does not indicate a loss of concentration.
\end{remark}

\begin{remark}[The centre]\label{rem:v3-centre}
The term $J_0 = (\frac{1}{2} + o(1))D$ in~\eqref{eq:v3-P} is the difference between $\ln\Exp$ in $G(n, p)$ and in $G(n, m)$. A centre defined as the root of a binomial first moment would therefore be smaller by $\frac{1}{2} + o(1)$ colours. The correct centre in both models is the one computed with a fixed number of edges. This is irrelevant for the Gaussian law but not for the two values or for the rounded normal law.
\end{remark}

% =====================================================================
\section{The Gaussian Law Above \texorpdfstring{$4/\ln n$}{4/ln n}}
\label{sec:v3-twolayer}
% =====================================================================

When $p\ln n > 4$, the fluctuations of the independent sets of size $b = \alpha_+ - 1$ also affect $\chi$ for some $n$, and $R_b$ need not be small. We prove Theorem~\ref{thm:v3-dense}\ref{it:v3-gauss} and~\ref{it:v3-window2} (part~\ref{it:v3-gauss} applies to all $p\ln n \ge 1$ with $p\ln\ln n \to 0$ and $\sigma_{\mathrm{tot}} \to \infty$, overlapping Theorem~\ref{thm:v3-transition} on $1 \le p\ln n \le 4$). We neither condition on the large independent sets nor tilt their number. Instead we divide the number of colourings by a random partition function, which sums over all matchings of classes of the two largest sizes. Adding edges can only decrease this normaliser, and this monotonicity does the work of the conditioning in Section~\ref{sec:v3-tools}. The two largest sizes then cancel from the second moment identically. What remains is the ratio $R_{a - 2}$, which tends to $0$ at every density considered here. Weighted sums over matchings of large independent sets and insertion arguments for them are also discussed in the dense setting ($p = \frac{1}{2}$) by Howe, Huffman, Kohlmeyer, and Kruer~\cite[\S\S1.1 and~3.2]{HHKK2026} and announced by Chan~\cite{Chan2026}; here we introduce a two-layer monotone normaliser and develop the vanishing-$p$ estimates across $p\ln n \ge 1$, $p\ln\ln n \to 0$.

\medskip\noindent\textbf{Conventions.} The notation of Section~\ref{sec:v3-tools} and the assumption~\eqref{eq:v3-range} remain in force. In particular
\begin{equation}\label{eq:v3-tl-small}
L^Ce^{-H} \to 0 \quad\text{for every fixed } C .
\end{equation}
Up to Section~\ref{subsec:v3-tl-proof} we work in $G = G(n, p)$. We use the saddle~\eqref{eq:v3-saddle} with cap $A_0 = a - 2$ and extrapolate $\pi_b$ and $\pi_a$. In this section we write
\[
T := \frac{ne^{-2H}}{LH^{3/2}}, \qquad
A_n := D\sigma_{\mathrm{tot}} = \bigl(\mu_a\ln^2(1 + T_a/\mu_a) + \mu_b\ln^2(1 + T_b/\mu_b)\bigr)^{1/2} .
\]
By Lemma~\ref{lem:v3-location}, $T_a, T_b, T_{a - 2} = \Theta(T)$, $\mu_b = \Theta(n/s_0)\mu_a$, and
\begin{equation}\label{eq:v3-tl-facts}
\mu_a = O\Bigl(\frac{n}{s_0\ln L}\Bigr), \qquad \mu_b \ge \frac{cn}{s_0\ln L}, \qquad \mu_{a - 2} \ge \frac{n^2}{L^C}, \qquad \frac{T_b}{\mu_b} \le L^Ce^{-2H} .
\end{equation}
Since $\ln^2(1 + x) < x$ for $x > 0$, we have $A_n^2 < T_a + T_b = O(T)$. So if $\sigma_{\mathrm{tot}} \to \infty$, then $D^2 = o(T)$, and as $D \ge L^2$ for large $n$ this forces
\begin{equation}\label{eq:v3-tl-H}
H \le \tfrac{1}{2}L - \tfrac{5}{2}\ln L .
\end{equation}
We therefore assume $H \le L/2$ throughout. Put $\mathfrak{m} := ne^{-H}$, so $\mathfrak{m} \ge \sqrt{n}$ and $T/\mathfrak{m} \le e^{-H}$. A real number $k$ is \emph{central} if $|n/k - s_0| \le \frac{1}{2}L^{-1/3}$ and $|S(n, k)| \le LT$. By the first formula in~\eqref{eq:v3-Sder}, central $k$ satisfy $n/k - s_0 = O(\ln L/L)$, and hence $qn/k = 2\ln k + o(1)$.

\subsection{The Normalised Count}

\begin{lemma}[Insertion]\label{lem:v3-tl-insert}
Let $|n/k - s_0| \le \frac{1}{2}L^{-1/3}$, let $\pi$ be the saddle weights for $(n, k)$, and put $\rho_u := k\pi_u/\mu_u$ for $u \in \{a, b\}$. Then $\rho_u = (1 + o(1))T_u/\mu_u$. For $(v, \ell) = (n - y, k - r)$ with $0 \le r \le \mathfrak{m}$ and $0 \le y \le ar$, the pair $(v, \ell)$ lies in the band, $|v/\ell - n/k| \le L^Ce^{-H}$, and
\begin{equation}\label{eq:v3-tl-insert}
S(v - u, \ell - 1) - S(v, \ell) = \ln\rho_u + O(L^Ce^{-H}) .
\end{equation}
The weights $\pi'$ for $(v, \ell)$ satisfy $\ell\pi'_i \le 2k\pi_i$ for all $0 \le i \le a$. Finally, for $s = n/k$ and $s \le i \le a$,
\begin{equation}\label{eq:v3-tl-eight}
\frac{\pi_{i - 1}}{\pi_i} = i\,e^{q(i - 1) - \tau} \le e^{q(i - s) + o(1)} \le e^{2 + o(1)} < 8 .
\end{equation}
\end{lemma}

\begin{proof}
The first claim is~\eqref{eq:v3-tilt}. As $\ell = \Theta(n/(HL))$, the mean $v/\ell$ differs from $n/k$ by at most $a\mathfrak{m}/\ell \le L^Ce^{-H}$. Put $f_u(v, \ell) := -u\,\partial_vS - \partial_\ell S$. By~\eqref{eq:v3-Sder}, and since the factors $u!$ and $e^{-qB_u}$ cancel,
\[
f_u(v, \ell) = u\tau - u\psi(v + 1) - \ln Z(\tau) + \psi(\ell + 1) = \ln\frac{\ell\pi'_u}{\binom{v}{u}e^{-qB_u}} + O\Bigl(\frac{u^2}{v} + \frac{1}{\ell}\Bigr) .
\]
In a direction $(-u', -1)$ with $0 \le u' \le a$ the mean changes at rate $(s - u')/\ell$ and the tilt at rate $(s - u')/(\ell\Var_\pi(i))$. So $f_u$ changes at rate
\[
\frac{(u - s)(s - u')}{\ell\Var_\pi(i)} + uu'\psi'(v + 1) - \psi'(\ell + 1) = O(L^4/n) .
\]
Integrating over at most $\mathfrak{m} + 1$ removals gives~\eqref{eq:v3-tl-insert}, since $\mathfrak{m}L^4/n = L^4e^{-H}$ and $1/n \le e^{-H}$. Similarly, $\partial_s\ln\pi_i = (i - s)/\Var_\pi(i)$ is $O(L^2)$ for $0 \le i \le a$, so $\ln\pi_i$ changes by $o(1)$. The bound~\eqref{eq:v3-tl-eight} follows from~\eqref{eq:v3-tilt}, $\ln i - \psi(s + 1) = O(1/L)$, and $q(a - s) = 2 + o(1)$.
\end{proof}

In this section a \emph{label} of $G$ is an independent set of size $a$ or $b$, and $\mathcal{F}(G)$ is the family of all labels. A \emph{matching} is a set $\mathcal{S}$ of pairwise disjoint labels; we write $\mathcal{M}_{\mathfrak{m}}$ for the collection of all matchings of $a$- and $b$-subsets of $[n]$ with $|\mathcal{S}| \le \mathfrak{m}$, and $\mathcal{M}_{\mathfrak{m}}(G) := \{\mathcal{S} \in \mathcal{M}_{\mathfrak{m}} : \mathcal{S} \subseteq \mathcal{F}(G)\}$ for those consisting of labels of $G$. For real $k$ with $|n/k - s_0| \le \frac{1}{2}L^{-1/3}$ put
\begin{equation}\label{eq:v3-tl-R}
\begin{gathered}
v_{\mathcal{S}} := n - \Bigl|\bigcup\mathcal{S}\Bigr|, \qquad \ell_{\mathcal{S}} := k - |\mathcal{S}|, \qquad \mathrm{w}_{\mathcal{S}} := e^{S(v_{\mathcal{S}}, \ell_{\mathcal{S}})},\\
\mathfrak{R}_k(G) := \sum_{\mathcal{S} \in \mathcal{M}_{\mathfrak{m}}(G)}\mathrm{w}_{\mathcal{S}} .
\end{gathered}
\end{equation}
The empty matching contributes $e^{S(n, k)} > 0$. Deleting edges enlarges $\mathcal{F}(G)$ and hence $\mathcal{M}_{\mathfrak{m}}(G)$, so $\mathfrak{R}_k$ is non-increasing in the edge set. Adding a disjoint label of size $u \in \{a, b\}$ to a matching $\mathcal{S}$ with $|\mathcal{S}| \le \mathfrak{m} - 1$ (having $r_a$ labels of size $a$ and $r_b$ labels of size $b$, $r_a + r_b \le \mathfrak{m} - 1$) multiplies its weight $\mathrm{w}_{\mathcal{S}}$ by $\exp\bigl(S(v_{\mathcal{S}} - u, \ell_{\mathcal{S}} - 1) - S(v_{\mathcal{S}}, \ell_{\mathcal{S}})\bigr) = \rho_ue^{O(L^Ce^{-H})}$, by~\eqref{eq:v3-tl-insert}. Let $\rho^{\max}_u$ be the deterministic maximum of this ratio over all nonnegative integer pairs $(r_a, r_b)$ with $r_a + r_b \le \mathfrak{m} - 1$ (with $v = n - ar_a - br_b$, $\ell = k - r_a - r_b$). Then $\rho^{\max}_u = (1 + O(L^Ce^{-H}))\rho_u$, adding one label of size $u$ to $\mathcal{F}(G)$ multiplies $\mathfrak{R}_k$ by at most $1 + \rho^{\max}_u$ (every newly formed matching in $\mathcal{M}_{\mathfrak{m}}$ containing that label arises by adding it to a disjoint matching of size at most $\mathfrak{m} - 1$), and
\begin{equation}\label{eq:v3-tl-cost}
\mu_u\ln(1 + \rho^{\max}_u) \le \mu_u\rho^{\max}_u = O(T) .
\end{equation}

\begin{lemma}[Normalised first moment]\label{lem:v3-tl-first}
Let $k$ be a central integer, and let $Z_k$ be the number of proper partitions of $[n]$ into $k$ nonempty classes of size at most $a$, at most $\mathfrak{m}$ of which have size at least $b$. Then $\Exp[Z_k/\mathfrak{R}_k] \le 1$. Consequently, if $S(n, k) \le \mathfrak{m}$, then for every $\eta > 0$
\begin{equation}\label{eq:v3-tl-lower}
\Prob(\chi(G) \le k) \le \Prob(\mathfrak{R}_k \ge \eta) + \eta + o(1) .
\end{equation}
\end{lemma}

\begin{proof}
A partition counted by $Z_k$ is, in exactly one way, a matching $\mathcal{S} \in \mathcal{M}_{\mathfrak{m}}$ together with a proper partition $\Pi$ of $[n] \setminus \bigcup\mathcal{S}$ into $\ell_{\mathcal{S}} \ge 1$ nonempty classes of size at most $a - 2$. Let $E(\mathcal{S})$ and $E(\Pi)$ be the sets of pairs inside labels and inside classes. They are disjoint. So, conditioned on $\Pi$ being proper, $G$ is distributed as $G \setminus E(\Pi)$; the event that $\mathcal{S}$ consists of independent sets is not affected by deleting $E(\Pi)$; and $\mathfrak{R}_k(G \setminus E(\Pi)) \ge \mathfrak{R}_k(G)$. Writing $\bfone_{\mathcal{S}}$ for the indicator that all members of $\mathcal{S}$ are independent, we get
\[
\Exp\Bigl[\frac{\bfone_{\mathcal{S}}\bfone_\Pi}{\mathfrak{R}_k}\Bigr] = \Prob(\Pi\text{ proper})\,\Exp\Bigl[\frac{\bfone_{\mathcal{S}}}{\mathfrak{R}_k(G \setminus E(\Pi))}\Bigr] \le \Prob(\Pi\text{ proper})\,\Exp\Bigl[\frac{\bfone_{\mathcal{S}}}{\mathfrak{R}_k}\Bigr] .
\]
The probabilities $\Prob(\Pi\text{ proper})$ sum over $\Pi$ to at most $\mathrm{w}_{\mathcal{S}}$, as noted before Lemma~\ref{lem:v3-rounding}. Hence $\Exp[Z_k/\mathfrak{R}_k] \le \Exp\bigl[\sum_{\mathcal{S} \in \mathcal{M}_{\mathfrak{m}}}\bfone_{\mathcal{S}}\mathrm{w}_{\mathcal{S}}/\mathfrak{R}_k\bigr] = 1$.

Let $\chi(G) \le k$. Whp there is no independent $(a + 1)$-set, and then there is a proper partition into exactly $k$ nonempty classes of size at most $a$. The expected number of those with more than $\mathfrak{m}$ classes of size at least $b$ is, by the generating function evaluated at the saddle (using $S(n, k) \le \mathfrak{m}$, $k(\pi_a + \pi_b) = O(T)$, and $T/\mathfrak{m} \le e^{-H}$), at most
\[
e^{S(n, k)}\sum_{j > \mathfrak{m}}\binom{k}{j}(\pi_a + \pi_b)^j \le 2e^{S(n, k)}\Bigl(\frac{ek(\pi_a + \pi_b)}{\mathfrak{m}}\Bigr)^{\mathfrak{m}} \le 2\Bigl(\frac{Ce^2T}{\mathfrak{m}}\Bigr)^{\mathfrak{m}} \le 2\bigl(Ce^2e^{-H}\bigr)^{\mathfrak{m}} = o(1) .
\]
So $Z_k \ge 1$ apart from an event of probability $o(1)$, and $\Prob(Z_k \ge 1, \mathfrak{R}_k < \eta) \le \eta\,\Exp[Z_k/\mathfrak{R}_k] \le \eta$.
\end{proof}

Note that every central $k$ automatically satisfies $S(n, k) \le LT = o(\mathfrak{m})$ by~\eqref{eq:v3-tl-small}. The proof uses that the edges are independent. The corresponding inequality is false in $G(n, m)$ in general: for labels of sizes $3$ and $4$ and exact weights, the expectation is $25/24$ at $n = 5$, $k = 3$, $m = 7$. So we transfer the final result instead.

\subsection{Overlap Sums}

For $z > 0$ define $\mathrm{a}_h = \mathrm{a}_h(z)$ by $(1 + z)^{B_j} = \sum_{h}\binom{j}{h}\mathrm{a}_h$ for all $j \ge 0$. Thus $\mathrm{a}_h$ is the sum of $z^{e(\Gamma)}$ over all graphs $\Gamma$ on $h$ labelled vertices without isolated vertices. In particular $\mathrm{a}_0 = 1$, $\mathrm{a}_1 = 0$, $\mathrm{a}_2 = z$, and $\mathrm{a}_h \le (1 + z)^{B_h}$. Fix a central $k$, with saddle weights $\pi$ and $s = n/k$. We call a histogram $(m_i)_{0 \le i \le a - 2}$ \emph{regular} if $m_i \le 2k\pi_i$ for all but at most three sizes $i$, and if these exceptional sizes are within distance $2$ of $s$ and satisfy $m_i \le 2k\pi_i + CL^2$. Put $\Psi_h := \sum_im_i\binom{i}{h}$.

\begin{lemma}\label{lem:v3-tl-overlap}
Let $|q' - q| \le L^C/n$ and $z = e^{q'} - 1$. Let $\Psi_h, \Psi'_h$ belong to regular histograms.
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item If $u \in \{a, b\}$ and $v \ge n(1 - L^{-3})$, then $\displaystyle\sum_{2 \le h \le a - 2}\binom{u}{h}\frac{h!\,\Psi_h\,\mathrm{a}_h}{v^h} \le \frac{L^{C}}{n}$.
\item $\displaystyle\sum_{0.85s \le h \le a - 2}\frac{\Psi_h\Psi'_h}{\mu_h} = O\Bigl(\frac{T^2}{\mu_{a - 2}}\Bigr) + e^{-s/4} = o(1)$.
\item For fixed $C_1$ and $v \ge n/C_1$, $\displaystyle\sum_{3 \le h < 0.85s}\frac{h!\,\Psi_h\Psi'_h\,\mathrm{a}_hC_1^h}{v^h} \le n^{-1 + o(1)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
A regular histogram has at most $3k$ classes, so $\Psi_h \le 3ka^h/h!$.

\emph{Sizes $h < 0.85s$.} The term $h = 2$ in~(1) is $O(a^2 \cdot ka^2 \cdot z/n^2) \le L^C/n$. For $h \ge 3$ the logarithm of a term in~(1) is at most $L + h(-L + 2\ln a + O(1) + \frac{1}{2}q'h)$, where we dropped $-\ln h!$. This is convex in $h$. It is $-2L + O(\ln L)$ at $h = 3$, and at most $L - (0.15 - o(1))Lh$ at $h = 0.85s$, because $\frac{1}{2}qs = L - \ln s + o(1)$. So these terms sum to $n^{-2 + o(1)}$. In~(3) the first term $L$ is replaced by $2L$, and the sum is $n^{-1 + o(1)}$.

\emph{Sizes $0.85s \le h \le s + H$.} Here and below $h = O(L^2)$. Since $v \ge n(1 - L^{-3})$, we have $(n/v)^h \le 1 + o(1)$ in~(1), and
\begin{equation}\label{eq:v3-tl-ahmu}
\frac{h!\,\mathrm{a}_h}{v^h} \le \frac{h!\,e^{q'B_h}}{v^h} \le (1 + o(1))\frac{1}{\mu_h} .
\end{equation}
Write $h = s_0 + w$. Stirling's formula and $\frac{1}{2}qs_0 = \ln(n/s_0)$ give $\ln\mu_h = h(1 - \ln\frac{h}{s_0} - \frac{1}{2}qw) + O(L)$. This is at least $(\frac{1}{2} - o(1))s$ for $w \ge 0$ and at least $0.85s + 0.8|w|L$ for $w < 0$. For $t \le a$ we have $\binom{t}{h} \le a^{(t - h)_+} \le e^{O((|w| + H)\ln L)}$. As $s \sim 2HL$ dominates $L$ and $H\ln L$, every term in~(1) and~(2) is at most $e^{-(1/2 - o(1))s + O(L)}$, and their sum is at most $e^{-s/4}$.

\emph{Sizes $h = a - 2 - j > s + H$.} No exceptional size is involved. By~\eqref{eq:v3-tl-eight}, $k\pi_{a - 2 - i} \le 8^ik\pi_{a - 2} = O(8^iT)$ for $0 \le i \le j$, and therefore
\begin{equation}\label{eq:v3-tl-Psi}
\Psi_h \le \sum_{i = 0}^j2k\pi_{a - 2 - i}\binom{a - 2 - i}{h} \le CT\sum_{i = 0}^j8^ia^{j - i} \le CTa^j\sum_{i \ge 0}\Bigl(\frac{8}{a}\Bigr)^i \le 2CTa^j .
\end{equation}
The ratio $\mu_{i - 1}/\mu_i = ie^{q(i - 1)}/(n - i + 1)$ is at least $n^{0.9}$ for $i \ge s$, so $\mu_h \ge n^{0.9j}\mu_{a - 2}$. Hence the terms in~(2) sum to $O(T^2/\mu_{a - 2}) \le L^C(T/n)^2 = o(1)$, by~\eqref{eq:v3-tl-facts}. In~(1) we use~\eqref{eq:v3-tl-ahmu} and $\binom{u}{h} \le a^{j + 2}$, and obtain at most $\sum_jCTa^{2j + 2}/(n^{0.9j}\mu_{a - 2}) \le L^C/n$.
\end{proof}

\subsection{Existence}

\begin{proposition}\label{prop:v3-tl-exist}
Let $k$ be a central integer and let $K = K_n \to \infty$. For $i = 1, 2$ put $\mathfrak{q}_i := \Exp[\min(1, e^{-KD}\mathfrak{R}_k)^i]$. If $\mathfrak{q}_1$ is bounded away from $0$, then $\Prob(\chi(G) \le k) \ge \mathfrak{q}_1^2/\mathfrak{q}_2 - o(1)$.
\end{proposition}

The proof occupies the rest of this subsection. For a matching $\mathcal{S}$ with $|\mathcal{S}| \le \mathfrak{m}$ let $\mathbf{m}_{\mathcal{S}}$ be the histogram of Lemma~\ref{lem:v3-rounding} for $(v_{\mathcal{S}}, \ell_{\mathcal{S}})$ and cap $a - 2$. By its construction and Lemma~\ref{lem:v3-tl-insert} it is regular. Let $F_{\mathcal{S}}$ be the number of pairs inside classes, $X_{\mathcal{S}}$ the number of proper partitions of $[n] \setminus \bigcup\mathcal{S}$ with this histogram, and
\[
\phi_{\mathcal{S}} := \Exp[X_{\mathcal{S}}], \qquad c_{\mathcal{S}} := \mathrm{w}_{\mathcal{S}}/\phi_{\mathcal{S}} \le e^{O(L^2)} .
\]
Let $F_* := F_\emptyset = (1 + o(1))ns_0/2$ and $\mathfrak{R}^+ := \max(\mathfrak{R}_k, e^{KD})$. Like $\mathfrak{R}_k$, the function $\mathfrak{R}^+$ is non-increasing in the edge set. With $\vartheta := F_*/(N(1 - p)) = O(L^2/n)$ put
\[
Y := e^{\vartheta e(G)}\sum_{\mathcal{S} \in \mathcal{M}_{\mathfrak{m}}(G)}\frac{c_{\mathcal{S}}X_{\mathcal{S}}}{\mathfrak{R}^+} ,
\]
summing over the same collection $\mathcal{M}_{\mathfrak{m}}(G)$ of pairwise disjoint label matchings of size at most $\mathfrak{m}$ as in~\eqref{eq:v3-tl-R}.
If $Y > 0$, then $\chi(G) \le k$. For $i = 1, 2$ let $\lambda_i := 1 - p + pe^{i\vartheta}$, and let $\Exp_i$ denote expectation at edge probability $p_i := pe^{i\vartheta}/\lambda_i$. Then
\begin{equation}\label{eq:v3-tl-tilt}
\Exp[e^{i\vartheta e(G)}f(G)] = \lambda_i^N\Exp_i[f(G)], \qquad 1 - p_i = \frac{1 - p}{\lambda_i}, \qquad p_i - p = O\Bigl(\frac{L^2}{n}\Bigr) .
\end{equation}
Up to an error $L^{O(1)}$ from rounding, $F_{\mathcal{S}}$ is a function of $(v_{\mathcal{S}}, \ell_{\mathcal{S}})$ that changes by $L^{O(1)}$ for each label removed. So $|F_{\mathcal{S}} - F_*| \le L^C\mathfrak{m}$. As $\ln\lambda_i = O(L^C/n)$, there is $\varepsilon_n \to 0$ with
\begin{equation}\label{eq:v3-tl-lambda}
(1 - \varepsilon_n)\lambda_i^{-F_*} \le \lambda_i^{-F_{\mathcal{S}}} \le (1 + \varepsilon_n)\lambda_i^{-F_*} \qquad\text{for all } |\mathcal{S}| \le \mathfrak{m} .
\end{equation}
The change from $p$ to $p_i$ is harmless. In the monotone coupling the expected number of labels of size $u$ that are lost is at most $\mu_uL^C/n$, and each changes $\ln\mathfrak{R}_k$ by at most $\ln(1 + \rho^{\max}_u)$. By~\eqref{eq:v3-tl-cost} the expected change of $\ln\mathfrak{R}_k$ is $O(TL^C/n) = o(1)$. Since $x \mapsto \min(1, e^x)$ is $1$-Lipschitz and its square is $2$-Lipschitz,
\begin{equation}\label{eq:v3-tl-q}
\Exp_i\bigl[(\mathfrak{R}_k/\mathfrak{R}^+)^i\bigr] = \Exp_i\bigl[\min(1, e^{-KD}\mathfrak{R}_k)^i\bigr] = \mathfrak{q}_i + o(1) .
\end{equation}

\medskip\noindent\textbf{First moment of $Y$.} Fix $\mathcal{S}$ and a partition $\Pi$ with histogram $\mathbf{m}_{\mathcal{S}}$. As in Lemma~\ref{lem:v3-tl-first},
\[
\Exp\Bigl[e^{\vartheta e(G)}\frac{\bfone_{\mathcal{S}}\bfone_\Pi}{\mathfrak{R}^+}\Bigr] = \lambda_1^N(1 - p_1)^{F_{\mathcal{S}}}\,\Exp_1\Bigl[\frac{\bfone_{\mathcal{S}}}{\mathfrak{R}^+(G \setminus E(\Pi))}\Bigr] .
\]
Deleting $E(\Pi)$ creates those labels $W$ for which the edge set $E(G[W])$ is nonempty and contained in $E(\Pi)$, and
\[
\mathfrak{R}^+(G \setminus E(\Pi)) \le \mathfrak{R}^+(G)\prod_W(1 + \rho^{\max}_{|W|}),
\]
where the product is over the created labels. Let $\Prob_\Pi$ refer to a uniformly random $\Pi$ with histogram $\mathbf{m}_{\mathcal{S}}$, and put
\[
\mathrm{cost}_{\mathcal{S}}(G) := \sum_{|W| \in \{a, b\}}\ln(1 + \rho^{\max}_{|W|})\,\Prob_\Pi\bigl(\emptyset \ne E(G[W]) \subseteq E(\Pi)\bigr) .
\]
Averaging over $\Pi$, and using $e^{-x} \ge 1 - x$ and $(1 - p_1)^{F_{\mathcal{S}}} = (1 - p)^{F_{\mathcal{S}}}\lambda_1^{-F_{\mathcal{S}}}$, we obtain
\begin{equation}\label{eq:v3-tl-EY1}
\Exp[Y] \ge \lambda_1^N\,\Exp_1\Bigl[\sum_{\mathcal{S} \in \mathcal{M}_{\mathfrak{m}}}\frac{\bfone_{\mathcal{S}}\mathrm{w}_{\mathcal{S}}}{\mathfrak{R}^+}\,\lambda_1^{-F_{\mathcal{S}}}\bigl(1 - \mathrm{cost}_{\mathcal{S}}(G)\bigr)\Bigr] .
\end{equation}

We bound $\mathrm{cost}_{\mathcal{S}}(G)$ by a quantity that does not depend on $\mathcal{S}$. Let $\bar m_i := 2k\pi_i$ for $0 \le i \le a - 2$, increased by $CL^2$ at the at most three sizes that can occur as central sizes of some $\mathbf{m}_{\mathcal{S}}$. By Lemma~\ref{lem:v3-tl-insert} every $\mathbf{m}_{\mathcal{S}}$ is bounded by $\bar{\mathbf{m}}$ size by size, and $\bar{\mathbf{m}}$ is regular. Let $\bar\Psi_j := \sum_i\bar m_i\binom{i}{j}$ and $\underline{v} := n - a\mathfrak{m}$, so $v_{\mathcal{S}} \ge \underline{v} \ge n(1 - L^{-3})$. Suppose that the nontrivial components of $G[W]$ have $j_1, \dots, j_r$ vertices, $|\mathbf{j}| := \sum_ij_i \le a$. Then $E(G[W]) \subseteq E(\Pi)$ if and only if each of these components lies inside a class of $\Pi$. If $t_1, t_2, \dots$ are the class sizes of $\mathbf{m}_{\mathcal{S}}$, this has probability at most
\[
\frac{1}{(v_{\mathcal{S}})_{|\mathbf{j}|}}\prod_{i = 1}^r\sum_c(t_c)_{j_i} \le \frac{1}{(\underline{v})_{|\mathbf{j}|}}\prod_{i = 1}^rj_i!\,\bar\Psi_{j_i} .
\]
Hence $\mathrm{cost}_{\mathcal{S}}(G) \le \mathcal{C}(G)$ for every $G$ and all $|\mathcal{S}| \le \mathfrak{m}$ simultaneously, where
\[
\mathcal{C}(G) := \sum_{u \in \{a, b\}}\ln(1 + \rho^{\max}_u)\sum_{|W| = u}\bfone_{E(G[W]) \ne \emptyset}\,\frac{\prod_ij_i!\,\bar\Psi_{j_i}}{(\underline{v})_{|\mathbf{j}|}} .
\]
By~\eqref{eq:v3-tl-lambda}, $\lambda_1^{-F_{\mathcal{S}}}(1 - \mathrm{cost}_{\mathcal{S}}) \ge \lambda_1^{-F_*}\bigl[(1 - \varepsilon_n) - (1 + \varepsilon_n)\mathcal{C}(G)\bigr]$, whatever the sign of $1 - \mathrm{cost}_{\mathcal{S}}$. The remaining sum in~\eqref{eq:v3-tl-EY1} is $\mathfrak{R}_k/\mathfrak{R}^+ \le 1$, so
\begin{equation}\label{eq:v3-tl-EY2}
\Exp[Y] \ge \lambda_1^{N - F_*}\bigl[(1 - \varepsilon_n)\Exp_1[\mathfrak{R}_k/\mathfrak{R}^+] - (1 + \varepsilon_n)\Exp_1[\mathcal{C}(G)]\bigr] .
\end{equation}

To estimate $\Exp_1[\mathcal{C}(G)]$, fix $W$ with $|W| = u$ and expand over the vertex sets of the nontrivial components of $G[W]$. Let $z = p_1/(1 - p_1)$. The connected graphs on $j$ given vertices have total weight at most $\mathrm{a}_j(z)$. Since $\bar\Psi_j = 0$ for $j > a - 2$, summing over unordered families of disjoint vertex sets gives
\begin{align*}
\Exp_1\Bigl[\bfone_{E(G[W]) \ne \emptyset}\frac{\prod_ij_i!\,\bar\Psi_{j_i}}{(\underline{v})_{|\mathbf{j}|}}\Bigr]
&\le (1 + o(1))(1 - p_1)^{B_u}\Bigl[\exp\Bigl(\sum_{2 \le j \le a - 2}\binom{u}{j}\frac{j!\,\bar\Psi_j\,\mathrm{a}_j}{\underline{v}^j}\Bigr) - 1\Bigr]\\
&\le (1 - p)^{B_u}\frac{L^C}{n}
\end{align*}
by Lemma~\ref{lem:v3-tl-overlap}(1). Summing over $W$ and using~\eqref{eq:v3-tl-cost},
\begin{equation}\label{eq:v3-tl-planting}
\Exp_1[\mathcal{C}(G)] \le \sum_{u \in \{a, b\}}\ln(1 + \rho^{\max}_u)\,\mu_u\,\frac{L^C}{n} \le \frac{L^CT}{n} = o(1) .
\end{equation}
This is the decisive estimate. Planting a colouring may create many new labels, but a label of size $u$ changes $\ln\mathfrak{R}_k$ only by about $\ln(1 + \rho_u)$, and the total effect is negligible. By~\eqref{eq:v3-tl-q} and~\eqref{eq:v3-tl-EY2},
\begin{equation}\label{eq:v3-tl-EY}
\Exp[Y] \ge \lambda_1^{N - F_*}(\mathfrak{q}_1 - o(1)) .
\end{equation}

\medskip\noindent\textbf{Second moment of $Y$: pairs that are not nearly equal.} Consider full partitions $Q_i = \mathcal{S}_i \cup \Pi_i$, $i = 1, 2$, where $\mathcal{S}_i \in \mathcal{M}_{\mathfrak{m}}$ and $\Pi_i$ has histogram $\mathbf{m}_{\mathcal{S}_i}$. As in Section~\ref{sec:v3-pairs}, the intersection of a class of $Q_1$ with a class of $Q_2$ is a \emph{cell}, a cell is \emph{large} if it has at least $0.85s$ vertices, and with $\delta := e^{-100}$ the pair is \emph{nearly equal} if its large cells cover more than $(1 - \delta)n$ vertices (here the core is all of $[n]$, matching Section~\ref{sec:v3-pairs} with $w_0 = n$). Large cells form a partial matching between the classes of $Q_1$ and $Q_2$. Let $\mathcal{C}'$ be the number of pairs of vertices that lie in a class of $Q_1$ and in a class of $Q_2$, but not in a label of both. The set of pairs in $E(\Pi_1) \cup E(\Pi_2)$ that are not in $E(\mathcal{S}_1) \cup E(\mathcal{S}_2)$ has exactly $F_{\mathcal{S}_1} + F_{\mathcal{S}_2} - \mathcal{C}'$ elements. Deleting these pairs does not affect $\bfone_{\mathcal{S}_1}\bfone_{\mathcal{S}_2}$ and does not decrease $\mathfrak{R}^+$. So, with $q' := -\ln(1 - p_2)$,
\begin{equation}\label{eq:v3-tl-pair}
\Exp\Bigl[e^{2\vartheta e(G)}\frac{\bfone_{Q_1}\bfone_{Q_2}}{(\mathfrak{R}^+)^2}\Bigr] \le \lambda_2^N\Bigl(\frac{1 - p}{\lambda_2}\Bigr)^{F_{\mathcal{S}_1} + F_{\mathcal{S}_2}}e^{q'\mathcal{C}'}\,\Exp_2\Bigl[\frac{\bfone_{\mathcal{S}_1}\bfone_{\mathcal{S}_2}}{(\mathfrak{R}^+)^2}\Bigr] .
\end{equation}

\begin{lemma}\label{lem:v3-tl-pairs}
Let $\Pi_1, \Pi_2$ be independent and uniform with histograms $\mathbf{m}_{\mathcal{S}_1}, \mathbf{m}_{\mathcal{S}_2}$, and let $z = e^{q'} - 1$. Uniformly over matchings $\mathcal{S}_1, \mathcal{S}_2 \in \mathcal{M}_{\mathfrak{m}}$,
\[
\Exp\bigl[e^{q'\mathcal{C}'};\ (Q_1, Q_2)\text{ not nearly equal}\bigr] \le (1 + o(1))\exp\Bigl(\frac{2zF_*^2}{n^2}\Bigr) .
\]
\end{lemma}

\begin{proof}
Let $V_i := [n] \setminus \bigcup\mathcal{S}_i$ and $v_i := |V_i|$. A cell is \emph{ordinary} if it comes from two classes of $\Pi_1$ and $\Pi_2$, and \emph{mixed} if it comes from a class of one partition and a label of the other. List the large ordinary cells exactly, with their sizes $h$ and weights $e^{q'B_h}$. For every other ordinary or mixed cell, of size $j$ say, write $e^{q'B_j} = \sum_h\binom{j}{h}\mathrm{a}_h$ and interpret $\binom{j}{h}$ as the choice of $h$ \emph{marked} vertices. Let $\mathsf{M}_0$, $\mathsf{M}_1$, $\mathsf{M}_2$ be the total sizes of the listed and marked sets in $\Pi_1$-$\Pi_2$, $\Pi_1$-$\mathcal{S}_2$, and $\mathcal{S}_1$-$\Pi_2$ cells. Let $t_i$ and $t'_j$ be the class sizes of $\Pi_1$ and $\Pi_2$. Choosing the vertices and using uniformity, the contribution of a specification is at most the product of the factors
\[
\mathrm{a}_h\frac{(t_i)_h(t'_j)_h}{h!}, \qquad \mathrm{a}_h\binom{u}{h}(t_i)_h, \qquad \mathrm{a}_h\binom{u}{h}(t'_j)_h
\]
of its ordinary and mixed cells ($u$ is the size of the label; for listed cells replace $\mathrm{a}_h$ by $e^{q'B_h}$), times
\[
\frac{(|V_1 \cap V_2|)_{\mathsf{M}_0}}{(v_1)_{\mathsf{M}_1}(v_1 - \mathsf{M}_1)_{\mathsf{M}_0}\,(v_2)_{\mathsf{M}_2}(v_2 - \mathsf{M}_2)_{\mathsf{M}_0}} .
\]
The $\mathsf{M}_1$ vertices in $\Pi_1$-$\mathcal{S}_2$ cells belong to $V_1 \setminus V_2$. So $|V_1 \cap V_2| \le v_1 - \mathsf{M}_1$, and the factor $(|V_1 \cap V_2|)_{\mathsf{M}_0}/(v_1 - \mathsf{M}_1)_{\mathsf{M}_0}$ is at most $1$.

\emph{Mixed cells.} We have $\mathsf{M}_1, \mathsf{M}_2 \le a\mathfrak{m}$, so $(v_i)_{\mathsf{M}_i} \ge \tilde v^{\mathsf{M}_i}$ with $\tilde v := n - 2a\mathfrak{m} \ge n(1 - L^{-3})$. We bound the ordinary part uniformly in the value of $v := v_2 - \mathsf{M}_2 \in [n - 2a\mathfrak{m}, n]$. Then, by Lemma~\ref{lem:v3-tl-overlap}(1), the mixed cells contribute a factor of at most $\exp(2\mathfrak{m}L^C/n) = 1 + o(1)$ in total.

\emph{Ordinary cells that are not large.} Let the listed cells have total size $g \le (1 - \delta)n$, and put $v' := v - g \ge \delta n/2$. The marked sets have total size $\mathsf{M}' = \mathsf{M}_0 - g$, sizes $h < 0.85s$, weights $x_h := \mathrm{a}_h(t_i)_h(t'_j)_h/h!$, and denominator $(v')_{\mathsf{M}'}$. If $\mathsf{M}' \le n^{1/3}$, then $(v')_{\mathsf{M}'} = (1 - o(1))v'^{\mathsf{M}'}$. These terms sum to at most
\[
(1 + o(1))\exp\Bigl(\sum\frac{x_h}{v'^h}\Bigr) \le (1 + o(1))\exp\Bigl(\frac{2zF_{\mathcal{S}_1}F_{\mathcal{S}_2}}{v'^2}\Bigr)
\]
by Lemma~\ref{lem:v3-tl-overlap}(3), the main term being $h = 2$. If $\mathsf{M}' > n^{1/3}$, use $(v')_{\mathsf{M}'} \ge (v'/e)^{\mathsf{M}'}$, which holds because the logarithm of the quotient is concave in $\mathsf{M}'$ and nonnegative at both ends. These terms sum to at most $e^{-n^{1/3}}\exp(\sum x_he^{2h}/v'^h) \le \exp(-n^{1/3} + L^C)$. So the marked ordinary cells contribute at most $(1 + o(1))\exp(2zF_{\mathcal{S}_1}F_{\mathcal{S}_2}/v'^2)$, which is at most $e^{L^C}$ in all cases.

\emph{No large cells.} For $g = 0$ the last exponent is $2zF_*^2/n^2 + O(L^Ce^{-H})$. This is the main term.

\emph{Lists with $0 < g \le n/L^4$.} Compared with $g = 0$, the marked cells contribute an additional factor of at most $\exp(O(L^3g/n))$, and $(v)_g \ge v^ge^{-2g^2/n}$. Both effects amount to $1 + o(1)$ for each listed cell. By~\eqref{eq:v3-tl-ahmu} a listed cell has weight $(1 + o(1))\binom{t_i}{h}\binom{t'_j}{h}/\mu_h$. By Lemma~\ref{lem:v3-tl-overlap}(2) all nonempty lists of this kind contribute $o(1)$ relative to the main term.

\emph{Lists with $n/L^4 < g \le (1 - \delta)n$.} By Stirling's formula, $\ln(v)_g = g\ln v - g - (v - g)\ln(1 - g/v) + O(L)$. The term $-g$ cancels against the terms $-h$ in $\ln h!$. With $\frac{1}{2}qs = \ln(n/s) + o(1)$ and $h = s + w$, the logarithm of the weight of a list is therefore at most
\[
(v - g)\ln\Bigl(1 - \frac{g}{v}\Bigr) + \sum_{\text{cells}}\Bigl(\frac{qhw_+}{2} - 0.8w_-L + O\bigl((w_- + H)\ln L + L\bigr)\Bigr) + o(g) .
\]
The function $x \mapsto (1 - x)\ln(1 - x)/x$ is increasing on $(0, 1)$, and $g/v \le 1 - 0.99\delta$. So the first term is at most $-0.99c_\delta g$, with $c_\delta := \frac{\delta}{1 - \delta}\ln\frac{1}{\delta}$. Since $h \ge 0.85s$ and $s \sim 2HL$, the terms $H\ln L + L$ add up to $o(g)$, and $O(w_-\ln L)$ is absorbed by $-0.8w_-L$. The number of lists with $r$ cells is at most $(k^2a)^r = e^{O(rL)} = e^{o(g)}$. Finally $\frac{1}{2}qw_+ \le 1 + o(1)$ in every cell, and $\frac{1}{2}qw_+ \le c_\delta/8$ unless a class exceeds $s + \frac{1}{4}c_\delta H$. By~\eqref{eq:v3-histmom} there are only $kL^{-\omega(1)}$ such classes, and they contribute at most $nL^{-\omega(1)} = o(g)$. Hence every list has weight at most $e^{-c_\delta g/2}$, even after summation over the lists with the same $g$. The total is at most $\exp(-\frac{1}{2}c_\delta n/L^4 + L^C) = o(1)$.
\end{proof}

The numbers of partitions are absorbed by $c_{\mathcal{S}}\phi_{\mathcal{S}} = \mathrm{w}_{\mathcal{S}}$. By~\eqref{eq:v3-tl-pair}, Lemma~\ref{lem:v3-tl-pairs}, and~\eqref{eq:v3-tl-lambda}, the pairs that are not nearly equal contribute to $\Exp[Y^2]$ at most
\begin{equation}\label{eq:v3-tl-exact}
\begin{aligned}
&(1 + o(1))\lambda_2^{N - 2F_*}e^{2zF_*^2/n^2}\,\Exp_2\Bigl[\frac{\sum_{\mathcal{S}_1, \mathcal{S}_2 \in \mathcal{M}_{\mathfrak{m}}}\bfone_{\mathcal{S}_1}\bfone_{\mathcal{S}_2}\mathrm{w}_{\mathcal{S}_1}\mathrm{w}_{\mathcal{S}_2}}{(\mathfrak{R}^+)^2}\Bigr]\\
&\qquad = (1 + o(1))\lambda_2^{N - 2F_*}e^{2zF_*^2/n^2}\,\Exp_2\Bigl[\Bigl(\frac{\mathfrak{R}_k}{\mathfrak{R}^+}\Bigr)^2\Bigr] .
\end{aligned}
\end{equation}
The double sum over matchings in $\mathcal{M}_{\mathfrak{m}}$ is exactly $\mathfrak{R}_k^2$ (since both copies use the same cutoff $\mathfrak{m}$). This is why the ratios $R_a$ and $R_b$ do not appear. Since $z = p_2/(1 - p_2) = \frac{p}{1 - p}e^{2\vartheta}$, we have $\frac{2zF_*^2}{n^2} = \frac{pF_*^2}{(1 - p)N}\cdot\frac{n - 1}{n}\cdot e^{2\vartheta} = \frac{pF_*^2}{(1 - p)N}(1 + O(\vartheta + 1/n))$, with absolute error $O(DL^2/n) = O(L^C/n)$. Expanding $\ln\lambda_i = ip\vartheta + \frac{1}{2}i^2p(1 - p)\vartheta^2 + O(\vartheta^3)$ and inserting $\vartheta = F_*/(N(1 - p))$, we get
\begin{multline*}
N(\ln\lambda_2 - 2\ln\lambda_1) - 2F_*(\ln\lambda_2 - \ln\lambda_1) + \frac{2zF_*^2}{n^2}\\
= \frac{pF_*^2}{(1 - p)N}(1 - 2 + 1) + O\Bigl(\frac{L^C}{n}\Bigr) = O\Bigl(\frac{L^C}{n}\Bigr) .
\end{multline*}
So, by~\eqref{eq:v3-tl-q}, the pairs that are not nearly equal contribute at most $(1 + o(1))\lambda_1^{2(N - F_*)}(\mathfrak{q}_2 + o(1))$.

\medskip\noindent\textbf{Second moment of $Y$: nearly equal pairs.} Fix $Q_1$ and let $E_{\mathrm{new}}$ be the number of pairs that lie in a class of $Q_2$ but not in a class of $Q_1$. We claim that
\begin{equation}\label{eq:v3-tl-near}
\sum_{Q_2\text{ nearly equal to }Q_1}e^{-q'E_{\mathrm{new}}} \le e^{O(s_0)} .
\end{equation}
This is Step~1 in the proof of Proposition~\ref{prop:v3-near} with $\mathcal{F} = \emptyset$, core $[n]$, $\ell = k$, $s' = s$, and $q'$ in place of $q_U$. That step uses about the class sizes $u_i$ of $Q_1$ and $v_j$ of $Q_2$ only that they lie in $[s - 11\sqrt{HL}, a]$ and satisfy the first two bounds in~\eqref{eq:v3-core}, and it does not require the two histograms to be equal. These bounds hold here: the classes of $\Pi_i$ satisfy~\eqref{eq:v3-histmom}, and the at most $\mathfrak{m}$ labels add at most $\mathfrak{m}e^{O(1)}/k \le L^Ce^{-H}$ to the averages.

On nearly equal pairs use $(\mathfrak{R}^+)^{-2} \le e^{-KD}(\mathfrak{R}^+)^{-1}$ and $c_{\mathcal{S}_2} \le e^{O(L^2)}$. Deleting all pairs of $E(Q_1) \cup E(Q_2)$ outside $E(\mathcal{S}_1)$ does not decrease $\mathfrak{R}^+$. So by~\eqref{eq:v3-tl-near} these pairs contribute at most
\[
e^{-KD + O(L^2 + s_0)}\lambda_2^N\sum_{\mathcal{S}_1 \in \mathcal{M}_{\mathfrak{m}}}\mathrm{w}_{\mathcal{S}_1}\lambda_2^{-F_{\mathcal{S}_1}}\Exp_2\Bigl[\frac{\bfone_{\mathcal{S}_1}}{\mathfrak{R}^+}\Bigr] \le e^{-KD + O(L^2 + s_0)}\lambda_2^{N - F_*} .
\]
Since $\lambda_2^{N - F_*} = \lambda_1^{2(N - F_*)}\exp\bigl((1 + o(1))\frac{pF_*^2}{(1 - p)N}\bigr)$, $\frac{pF_*^2}{(1 - p)N} = O(D)$, and $L^2 + s_0 = o(D)$, this is at most $e^{O(D) - KD}\lambda_1^{2(N - F_*)} = o(\lambda_1^{2(N - F_*)})$.

Altogether $\Exp[Y^2] \le (1 + o(1))\lambda_1^{2(N - F_*)}(\mathfrak{q}_2 + o(1))$. With~\eqref{eq:v3-tl-EY} and the Cauchy--Schwarz inequality, $\Prob(\chi(G) \le k) \ge \Prob(Y > 0) \ge \Exp[Y]^2/\Exp[Y^2] \ge \mathfrak{q}_1^2/\mathfrak{q}_2 - o(1)$, as claimed.\hfill\qedsymbol

\subsection{Fluctuations of the Normaliser}

Let $I_j$ be the number of independent $j$-sets and put $\beta_u := \ln(1 + \rho_u)$ for $u \in \{a, b\}$.

\begin{lemma}[Linearisation]\label{lem:v3-tl-linear}
Suppose that $H \le L/2$ and that $k$ is central. Then
\[
\Var\bigl(\ln\mathfrak{R}_k - \beta_aI_a - \beta_bI_b\bigr) = o\bigl(\mu_a\beta_a^2 + \mu_b\beta_b^2\bigr) + o(1) .
\]
\end{lemma}

\begin{proof}
\emph{Neighbours of a label.} Let $W$ be a set of size $u \in \{a, b\}$, conditioned to be independent. The expected number of independent $u'$-sets, $u' \in \{a, b\}$, that meet $W$ in exactly one vertex is at most $2a^2\mu_{u'}/n$. By Lemma~\ref{lem:v3-overlap}, the expected number of those other than $W$ that meet $W$ in at least two vertices is at most $L^C(\mu_{u'}/n^2 + 1/n)$, increased by $L^C$ if $u = a$ and $u' = b$. In the remaining case $u = b$, $u' = a$, the sets containing $W$ are included in this bound, since their expected number is $(n - b)e^{-qb} = a\mu_a/\mu_b = O(a^2/n)$.

\emph{Inserting labels.} For a pair $e$ of vertices let $G_0 := G - e$ and $G_1 := G + e$, and let $\mathcal{C}_e$ be the set of labels of $G_0$ that contain $e$; so $\mathcal{F}(G_0) = \mathcal{F}(G_1) \cup \mathcal{C}_e$. Insert the members $W_1, W_2, \dots$ of $\mathcal{C}_e$ one after the other, in any order, and let $\mathcal{F}_{j - 1}$ be the family before the insertion of $W_j$. If $|W_j| = u$, then by~\eqref{eq:v3-tl-insert} the insertion of $W_j$ increases $\ln\mathfrak{R}_k$ by
\[
\ln\bigl(1 + \rho_ue^{O(L^Ce^{-H})}(1 - \kappa_j)\bigr),
\]
where $\kappa_j$ is the probability that a random matching in $\mathcal{F}_{j - 1}$, drawn with probability proportional to $\mathrm{w}_{\mathcal{S}}$, meets $W_j$ or has more than $\mathfrak{m} - 1$ members. As $\ln(1 + x(1 - \kappa)) \ge (1 - \kappa)\ln(1 + x)$, this increase differs from $\beta_u$ by at most $\beta_u(L^Ce^{-H} + \kappa_j)$. A given label $W'$ belongs to the random matching with probability at most $\min(1, \rho^{\max}_{|W'|})$, as one sees by removing it. Now
\[
\mathcal{F}_{j - 1} \subseteq \mathcal{F}(G_0) \setminus \{W_j\},
\]
so $\kappa_j \le \bar\kappa_{W_j}$, where
\begin{equation}\label{eq:v3-tl-kappa}
\bar\kappa_W := \min\Bigl(1,\ \sum_{\substack{W' \in \mathcal{F}(G_0) \setminus \{W\}\\ W' \cap W \ne \emptyset}}\min(1, \rho^{\max}_{|W'|}) + \frac{2}{\mathfrak{m}}\sum_{W' \in \mathcal{F}(G_0)}\min(1, \rho^{\max}_{|W'|})\Bigr)
\end{equation}
depends only on $W$ and $G_0$, and not on the order of insertion. Given that $W \in \mathcal{C}_e$, the graph $G_0$ has the law of $G$ conditioned on $W$ being independent. By the first step, \eqref{eq:v3-tl-cost}, and~\eqref{eq:v3-tl-facts},
\begin{equation}\label{eq:v3-tl-kappabound}
\Exp[\bar\kappa_W \mid W \in \mathcal{C}_e] \le L^C\Bigl(\frac{T}{n} + \frac{1}{n} + \frac{T}{\mu_b} + \frac{T}{\mathfrak{m}} + \frac{1}{\mathfrak{m}}\Bigr) \le L^Ce^{-H} .
\end{equation}
Here $1/\mathfrak{m} = e^H/n \le e^{-H}$ because $H \le L/2$.

\emph{Efron--Stein.} Let $g := \ln\mathfrak{R}_k - \beta_aI_a - \beta_bI_b$. The Efron--Stein inequality for the $N$ independent edges gives
\[
\Var(g) \le \sum_ep(1 - p)\Exp\bigl[(g(G_0) - g(G_1))^2\bigr] \le 2\sum_{u \in \{a, b\}}\beta_u^2\sum_ep\,\Exp\Bigl[\Bigl(\sum_{W \in \mathcal{C}_e,\,|W| = u}(L^Ce^{-H} + \bar\kappa_W)\Bigr)^2\Bigr] .
\]
We expand the square. By~\eqref{eq:v3-tl-kappabound}, and since $\bar\kappa_W \le 1$, the diagonal terms contribute at most $L^Ce^{-H}\mu_u\beta_u^2$. Two different members of $\mathcal{C}_e$ share the pair $e$. So by Lemma~\ref{lem:v3-overlap} the other terms contribute at most $L^C\beta_u^2(\mu_u^2/n^2 + \mu_u/n) + o(1)$. For $u = a$ this is $o(\mu_a\beta_a^2) + o(1)$, because $\mu_a \le n$. For $u = b$ we have $\beta_b\mu_b \le k\pi_b = O(T)$, so it is at most $L^C(T/n)^2 + o(\mu_b\beta_b^2) + o(1)$. The claim follows.
\end{proof}

\begin{lemma}[Joint limit law]\label{lem:v3-tl-clt}
Consider a subsequence along which $\mu_b \le n^2/L^{10}$. Then $(I_b - \mu_b)/\sqrt{\mu_b} \xrightarrow{d} \mathcal{N}(0, 1)$. If moreover $\mu_a \to \infty$, then $(I_a - \mu_a)/\sqrt{\mu_a}$ and $(I_b - \mu_b)/\sqrt{\mu_b}$ converge jointly to two independent standard normal variables. If $\mu_a \to \infty$, then $(I_a - \mu_a)/\sqrt{\mu_a} \xrightarrow{d} \mathcal{N}(0, 1)$ without any condition on $\mu_b$.
\end{lemma}

\begin{proof}
We prove the joint statement; for the others, mark only sets of one size. Write $V_a, V_b$ for the two normalised variables, fix $x_a, x_b > 0$, and mark every $u$-set independently with probability $\eta_u := 1 - e^{-x_u/\sqrt{\mu_u}}$. Then $\Exp[e^{-\sum_ux_uI_u/\sqrt{\mu_u}}]$ is the probability that no marked set is independent. Put $\Lambda := \sum_u\eta_u\mu_u$. By Harris's inequality in the product space of edges and marks, this probability is at least $\prod_W(1 - \eta_{|W|}e^{-qB_{|W|}}) = e^{-\Lambda - o(1)}$. By Janson's inequality~\cite[Theorem~2.18(i)]{JansonLuczakRucinski2000} it is at most $e^{-\Lambda + \Delta/2}$. Here $\Delta$ is the sum, over ordered pairs $W \ne W'$ with $|W \cap W'| \ge 2$, of the probability that both sets are marked and independent. By Lemma~\ref{lem:v3-overlap} and $\eta_u \le x_u/\sqrt{\mu_u}$
\[
\Delta \le C\sum_ux_u^2\Bigl(\frac{\mu_uL^8}{n^2} + \frac{L^6}{n}\Bigr) + Cx_ax_b\Bigl(\frac{\sqrt{\mu_a\mu_b}\,L^8}{n^2} + L^2\sqrt{\frac{\mu_a}{\mu_b}}\Bigr) + o(1) = o(1) .
\]
Since $\eta_u\mu_u = x_u\sqrt{\mu_u} - \frac{1}{2}x_u^2 + o(1)$, we get $\Exp[e^{-x_aV_a - x_bV_b}] \to e^{(x_a^2 + x_b^2)/2}$ for all $x_a, x_b > 0$. Consider the law with density proportional to $e^{-V_a - V_b}$. Its Laplace transform converges in a neighbourhood of $0$ to that of the correspondingly weighted normal law, so it converges weakly to this law. For continuous $\varphi$ with compact support the function $\varphi(V_a, V_b)e^{V_a + V_b}$ is bounded and continuous in $(V_a, V_b)$. Hence $\Exp[\varphi(V_a, V_b)]$ converges to the expectation of $\varphi$ under the standard normal law on $\mathbb{R}^2$. This is vague convergence to a probability measure, and hence weak convergence.
\end{proof}

\begin{corollary}\label{cor:v3-tl-normal}
Let $k = k(n)$ be central, and let $\mathcal{A}_k := (\mu_a\beta_a^2 + \mu_b\beta_b^2)^{1/2}$. If $\mathcal{A}_k/L \to \infty$, then
\[
\frac{\ln\mathfrak{R}_k - \Exp[\ln\mathfrak{R}_k]}{\mathcal{A}_k} \xrightarrow{d} \mathcal{N}(0, 1) .
\]
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:v3-tl-linear} we may replace the numerator by $\beta_a(I_a - \mu_a) + \beta_b(I_b - \mu_b)$. It suffices to find, in every subsequence, a further one along which the claim holds. We may assume that the shares $\mu_u\beta_u^2/\mathcal{A}_k^2$ converge.

If $\mu_a \to \infty$ and $\mu_b \le n^2/L^{10}$, apply the joint limit law. If $\mu_b > n^2/L^{10}$, then $\mu_a = \Theta(s_0\mu_b/n) \to \infty$, and $I_b$ is negligible: sets with at most one common vertex are independent of each other, so Lemma~\ref{lem:v3-overlap} gives $\Var(I_b) \le \mu_b + L^C(\mu_b^2/n^2 + \mu_b/n) + o(1)$, and $\beta_b\sqrt{\Var(I_b)} = O(T/\sqrt{\mu_b} + L^CT/n) = o(1)$. Then the limit law for $I_a$ alone suffices.

Finally let $\mu_a$ be bounded. As $\beta_a = O(L)$, we have $\beta_a(I_a - \mu_a) = O_{\Prob}(L) = o_{\Prob}(\mathcal{A}_k)$ and $\mu_a\beta_a^2 = O(L^2) = o(\mathcal{A}_k^2)$. So $\mu_b\beta_b^2 = (1 - o(1))\mathcal{A}_k^2$, and $\mu_b = \Theta(n\mu_a/s_0) \le n^2/L^{10}$. The limit law for $I_b$ alone suffices.
\end{proof}

The hypothesis $\mathcal{A}_k \to \infty$ would not be enough. At $p = 4/\ln n$, along a subsequence with $\mu_a \to 1$ (which exists by Lemma~\ref{lem:v3-phases}(2)), one has $\mathcal{A}_k = (\frac{1}{2} + o(1))L$ while $\mu_b\beta_b^2 \to 0$, and the limit is a centred Poisson law (by Lemma~\ref{lem:v3-exposure}(1)). In this example $\sigma_{\mathrm{tot}} \to 0$. Nevertheless, even without assuming $\mathcal{A}_k/L \to \infty$, the variance of $\ln\mathfrak{R}_k$ is always controlled on the scale $\mathcal{A}_k$: for every central $k$ with $H \le L/2$, Lemma~\ref{lem:v3-overlap} gives $\Var(I_u) \le \mu_u + C(\mu_u^2 L^8/n^2 + \mu_u L^6/n) + n^{-10}$ ($u \in \{a, b\}$), whence $\beta_a^2\Var(I_a) \le (1 + o(1))\mu_a\beta_a^2 + o(1)$ and $\beta_b^2\Var(I_b) \le (1 + o(1))\mu_b\beta_b^2 + O(L^C(T/n)^2) + o(1)$ (as $\mu_b\beta_b = O(T)$). Combining with Lemma~\ref{lem:v3-tl-linear} yields the unconditional tightness bound
\begin{equation}\label{eq:v3-tl-tight}
\Var(\ln\mathfrak{R}_k) \;=\; O(\mathcal{A}_k^2) + o(1) \;=\; O(A_n^2) + o(1),
\qquad
\ln\mathfrak{R}_k - \Exp[\ln\mathfrak{R}_k] \;=\; O_{\Prob}(A_n + 1).
\end{equation}

\subsection{Proof of Theorem~\ref{thm:v3-dense}\ref{it:v3-gauss}}
\label{subsec:v3-tl-proof}

\begin{proof}
\emph{The centre.} The empty matching, and~\eqref{eq:v3-tl-cost} together with the bound of one factor $1 + \rho^{\max}_u$ per label, give
\begin{equation}\label{eq:v3-tl-centre}
S(n, k) \le \Exp[\ln\mathfrak{R}_k] \le S(n, k) + O(T) .
\end{equation}
By~\eqref{eq:v3-Sder} every summand of $\mathfrak{R}_k$ has logarithmic derivative $(1 + o(1))D$ in the real variable $k$, so $k \mapsto \Exp[\ln\mathfrak{R}_k]$ has derivative $(1 + o(1))D$. As in the proof of Theorem~\ref{thm:v3-onelayer} it has a unique zero $z_n$ with $|n/z_n - s_0| \le \frac{1}{2}L^{-1/3}$, and $S(n, z_n) = O(T)$ by~\eqref{eq:v3-tl-centre}. This is the centre in the theorem. For the $n$ with $H > L/2$ put $z_n := 0$. By~\eqref{eq:v3-tl-H}, a subsequence with $\sigma_{\mathrm{tot}} \to \infty$ contains only finitely many of them.

\emph{Limit law in $G(n, p)$.} Pass to a subsequence along which $\sigma_{\mathrm{tot}} \to \infty$. By~\eqref{eq:v3-tl-H} the standing assumption $H \le L/2$ holds. Fix $h \in \mathbb{R}$ and let $k := \lfloor z_n + h\sigma_{\mathrm{tot}}\rfloor$. Since $\partial_k\Exp[\ln\mathfrak{R}_k] = (1 + o(1))D$, $A_n = D\sigma_{\mathrm{tot}} \gg D \gg L$, and rounding $k$ costs $O(D) = o(A_n)$, we have
\[
\Exp[\ln\mathfrak{R}_k] = (h + o(1))A_n = O(\sqrt{T}) .
\]
By~\eqref{eq:v3-tl-centre} it follows that $S(n, k) = O(T) = o(LT)$, so $k$ is central (and $S(n, k) \le \mathfrak{m}$ since $LT = o(\mathfrak{m})$ by~\eqref{eq:v3-tl-small}). By Lemma~\ref{lem:v3-tl-insert}, $\mathcal{A}_k = (1 + o(1))A_n$. By Corollary~\ref{cor:v3-tl-normal}, $\ln\mathfrak{R}_k/A_n \xrightarrow{d} h + \mathcal{N}(0, 1)$. We apply Lemma~\ref{lem:v3-tl-first}, whose hypothesis $S(n, k) = O(T) \le \mathfrak{m}$ holds, and let $\eta \to 0$ after $n \to \infty$. This gives $\limsup\Prob(\chi(G) \le k) \le \Phi(h)$. For the other direction choose $K \to \infty$ with $K = o(\sigma_{\mathrm{tot}})$, so $KD = o(A_n)$. With probability $1 - o(1)$ the variable $\ln\mathfrak{R}_k - KD$ is not in $[-K, 0]$, so both $\mathfrak{q}_1$ and $\mathfrak{q}_2$ tend to $\Phi(h)$. Proposition~\ref{prop:v3-tl-exist} gives $\Prob(\chi(G) \le k) \ge \Phi(h) - o(1)$. Hence $\Prob(\chi(G) \le z_n + h\sigma_{\mathrm{tot}}) \to \Phi(h)$ for every $h$. The convergence is uniform in $h$ because $\Phi$ is continuous, and so every interval of length $o(\sigma_{\mathrm{tot}})$ has probability $o(1)$, uniformly in its position.

\emph{Bounds for the width.} The upper bound is $A_n^2 = O(T)$ and $D = (2 + o(1))HL^2$. For the lower bound note that $T_b/\mu_b \to 0$, so $\mu_b\ln^2(1 + T_b/\mu_b) \ge cT^2/\mu_b \ge cT^2s_0/(n\mu_a)$. If $\mu_a \le T$, then $\ln(1 + T_a/\mu_a) \ge c$ and
\[
A_n^2 \ge c\Bigl(\mu_a + \frac{T^2s_0}{n\mu_a}\Bigr) \ge cT\sqrt{\frac{s_0}{n}} .
\]
If $\mu_a > T$, then $A_n^2 \ge cT_a^2/\mu_a \ge cT^2s_0/n$, by~\eqref{eq:v3-tl-facts}. Since $T\sqrt{s_0/n}$ has the order of $n^{1/2}e^{-2H}/(HL^{1/2})$, the condition $n^{1/2}e^{-2H} \ge HL^{1/2}$ makes this at least a constant times the previous bound. Taking the square root and dividing by $D$ gives $\sigma_{\mathrm{tot}} \ge c_0n^{1/4}e^{-H}H^{-3/2}L^{-9/4}$.

\emph{Every $n$.} Let $p\ln n \ge 4 + 100\ln L/L$. As $H < 1/p$, we have $H \le \frac{1}{4}L - 6\ln L$ for large $n$. So the condition for the lower bound holds, and $\sigma_{\mathrm{tot}} \ge c_0L^6H^{-3/2}L^{-9/4} \ge c_0L^{9/4}$. In particular $\sigma_{\mathrm{tot}}/L^2 \to \infty$, giving the Gaussian law in both models. Together with part~\ref{it:v3-window2} (proved in Section~\ref{subsec:v3-window2} below, covering all bounded $A'_n$ and hence $4 + A'\ln L/L \le p\ln n \le 4 + 100\ln L/L$), this establishes the every-$n$ Gaussian law for all $p\ln n \ge 4 + A'\ln L/L$ with any fixed $A' > 52$.

\emph{Fixed edge number.} Let $\sigma_{\mathrm{tot}}/L^2 \to \infty$ and $p_\pm N := pN \pm \ln L\sqrt{pN}$. Give the pairs independent uniform weights in $[0, 1]$. Let $G(n, p_-)$, $G(n, p)$, and $G(n, p_+)$ consist of the pairs with weight at most $p_-$, $p$, and $p_+$, and $G(n, m)$ of the $m$ pairs with the smallest weights. Then $G(n, p_-) \subseteq G(n, p) \subseteq G(n, p_+)$, and whp also $G(n, p_-) \subseteq G(n, m) \subseteq G(n, p_+)$. Fix an optimal colouring of $G(n, p_-)$. Whp its classes have size $O(HL)$, so they contain $O(nHL)$ pairs, and each of these is an edge of $G(n, p_+)$ with probability $O(\sqrt{p}\ln L/n)$. The expected number of such edges is $O(\sqrt{p}\,HL\ln L) = O(L^{3/2}\ln L)$. Giving one endpoint of each a new colour, we get
\[
|\chi(G(n, m)) - \chi(G(n, p))| \le \chi(G(n, p_+)) - \chi(G(n, p_-)) = O_{\Prob}(L^{3/2}\ln L) = o_{\Prob}(\sigma_{\mathrm{tot}}) .
\]
By Slutsky's theorem the limit law holds for $G(n, m)$ with the same $z_n$ and $\sigma_{\mathrm{tot}}$.

\emph{The two families.} If $p = c/\ln n$, then $H = L/c + O(1)$, and if $p = (\ln n)^{-\gamma}$, then $H = (1 + o(1))L^\gamma = o(L)$. This gives the stated ranges. We show that the exponents at both ends occur. By Lemma~\ref{lem:v3-phases}(2) there are infinitely many $n$ with $T_a/\mu_a \to 1$, and for these $A_n^2 \ge (\ln^22 - o(1))T_a$, which is the order of the upper bound. By the same lemma there are infinitely many $n$ with $\mu_a = n^{x + o(1)}$, where $x = \frac{1}{2} - \frac{2}{c}$ if $p = c/\ln n$ and $x = \frac{1}{2}$ if $p = (\ln n)^{-\gamma}$. For these $n$ both terms in $A_n^2$ are $n^{x + o(1)}$, and $\sigma_{\mathrm{tot}} = n^{x/2 + o(1)}$.
\end{proof}

\begin{remark}[Which layer fluctuates]\label{rem:v3-c4}
Let $p = c/\ln n$ with $c > 4$ fixed and $\mu = n^x$, $0 < x < 1$. Then
\begin{equation}\label{eq:v3-zigzag}
\sigma_{\mathrm{tot}} = n^{\varpi(x) + o(1)}, \qquad \varpi(x) = \tfrac{1}{2}\max\Bigl(\min\bigl(x,\ 2 - \tfrac{4}{c} - x\bigr),\ 1 - \tfrac{4}{c} - x\Bigr) .
\end{equation}
For $x < \frac{1}{2} - \frac{2}{c}$ the fluctuations come from the independent sets of size $\alpha_+ - 1$, and for larger $x$ from those of size $\alpha_+$. Over one cycle of $\alpha_+$ the exponent falls from $\frac{1}{2} - \frac{2}{c}$ to its minimum $\frac{1}{4} - \frac{1}{c}$, rises to $\frac{1}{2} - \frac{1}{c}$ at $x = 1 - \frac{2}{c}$, and returns to $\frac{1}{2} - \frac{2}{c}$. As $c \to \infty$ it becomes $\frac{1}{2}\max(x, 1 - x)$, the exponent that the zigzag conjecture predicts for $p = \frac{1}{2}$~\cite[Conjecture~10]{HeckelRiordan2023}. If $1 - \frac{4}{c} < x < 1$, then $R_b \to 0$, the scales $\sigma_{\mathrm{tot}}$ and $\sigma_n$ agree up to $1 + o(1)$, and Theorem~\ref{thm:v3-onelayer}(2) gives the same law.
\end{remark}

\subsection{The Second Critical Window at \texorpdfstring{$4/\ln n$}{4/ln n}}
\label{subsec:v3-window2}

We now prove Theorem~\ref{thm:v3-dense}\ref{it:v3-window2}. The proof of Theorem~\ref{thm:v3-dense}\ref{it:v3-gauss} above loses $K \to \infty$ colours on nearly equal pairs (because tilting twice incurs a factor $\exp(O(D))$) and $O_{\Prob}(L^{3/2}\ln L)$ colours in transferring from $G(n, p)$ to $G(n, m)$. To capture finite and vanishing widths in the second critical window $p = \frac{1}{L}(4 + A'_n\frac{\ln L}{L})$ (with any bounded real sequence $A'_n = O(1)$), we cap the edge likelihood on a typical-edge-count event $\mathcal{B}$ so that nearly equal pairs require only a single edge tilt, and we test $G(n, p')$ at $p' = p \pm 2(\ln L)\sqrt{p/N}$ with all weights frozen at $p$ to transfer to $G(n, m)$ at identical integers without loss.

\begin{proof}[Proof of Theorem~\ref{thm:v3-dense}\ref{it:v3-window2}]
Let $p = \frac{1}{L}(4 + A'_n\frac{\ln L}{L})$ with $A'_n = O(1)$. Then $H = \frac{1}{4}L - \frac{A'_n}{16}\ln L - \frac{1}{2} + o(1) \le L/2$, $s_0 = (1 + o(1))L^2/2$, $D = (1 + o(1))L^3/2$, $T = ne^{-2H}/(LH^{3/2}) = n^{1/2 + o(1)}$, and $\mathfrak{m} = ne^{-H} = n^{3/4 + o(1)}$. Set $F_0 := ns_0/2$, $z_p := p/(1 - p)$, $J_0 := z_p F_0^2/(2N) = (\frac{1}{2} + o(1))D$, and
\[
f(k) \;:=\; \Exp_p[\ln\mathfrak{R}_k] - J_0,
\]
where subscripts on $\Prob, \Exp$ indicate the binomial edge probability. As in Section~\ref{subsec:v3-tl-proof}, $f'(k) = (1 + o(1))D$ on $|n/k - s_0| \le \frac{1}{2}L^{-1/3}$ and $f$ has a unique zero $z_n$ there (shifted by $+\frac{1}{2} + o(1)$ colours relative to the zero of $\Exp_p[\ln\mathfrak{R}_k]$). Throughout the proof we work at deterministic $k = z_n + O(1 + \sigma_{\mathrm{tot}})$ (integral for the tests). By~\eqref{eq:v3-tl-centre} and $A_n^2 = O(T)$, every such $k$ satisfies $S(n, k) = O(T) = o(LT)$, so $k$ is central, $s = n/k = s_0 + O(\ln L/L)$, and $S(n, k) \le \mathfrak{m}$.

\smallskip\noindent\textbf{Step 1: Frozen weights and coupling.}
Let $P := \Prob_{p'}$ where $|p' - p| \le 2(\ln L)\sqrt{p/N}$, and put $q' := -\ln(1 - p')$, keeping \emph{all} saddle weights, label sizes $a, b$, cutoff $\mathfrak{m}$, and $\mathfrak{R}_k$ defined using the reference parameter $p$. Under the standard monotone coupling of $G(n, p_a)$ and $G(n, p_b)$ for any two parameters with $|p_a - p_b| \le L^C/n$, each label of size $u \in \{a, b\}$ is lost with probability at most its availability probability times $O(B_a L^C/n)$, and changes $\ln\mathfrak{R}_k$ by at most $\ln(1 + \rho^{\max}_u)$. By~\eqref{eq:v3-tl-cost}, the expected absolute change of $\ln\mathfrak{R}_k$ is at most $O(TL^C/n) = n^{-1/2 + o(1)} = o(1)$.

For each matching $\mathcal{S} \in \mathcal{M}_{\mathfrak{m}}$ let $\mathbf{m}_{\mathcal{S}}$ be the rounded histogram of Lemma~\ref{lem:v3-rounding} at cap $a - 2$ (computed at $p$), $F_{\mathcal{S}}$ its number of internal pairs, $F_* := F_\emptyset$, $X_{\mathcal{S}}$ the number of proper partitions of $[n] \setminus \bigcup\mathcal{S}$ with histogram $\mathbf{m}_{\mathcal{S}}$, and $c_{\mathcal{S}} := \mathrm{w}_{\mathcal{S}}/\Exp_p[X_{\mathcal{S}}]$. Since $s = s_0 + O(\ln L/L)$ and $\sum_i m_i B_i = \frac{1}{2}n(s - 1 + O(H/s))$ (with $H/s = O(1/L)$ and rounding shift $O(L^4) = O(n/L^2)$), we have
\[
1 \le c_{\mathcal{S}} \le e^{O(L^2)}, \qquad
F_* = F_0\bigl(1 + O(1/s_0)\bigr), \qquad
|F_{\mathcal{S}} - F_*| \le L^C(\mathfrak{m} + 1).
\]
Set $\theta := F_*/(N(1 - p'))$, $\lambda_i := 1 - p' + p'e^{i\theta}$, and $p_i := p'e^{i\theta}/\lambda_i$ ($i = 1, 2$), and define the normalised edge-tilt weight
\[
C_1 \;:=\; \lambda_1^{N - F_*}e^{-(q' - q)F_*}, \qquad
W \;:=\; \frac{e^{\theta e(G)}}{C_1}.
\]
Tilting $P = \Prob_{p'}$ by $e^{i\theta e(G)}$ yields $\lambda_i^N \Prob_{p_i}$. For any residual partition $\Pi$ with $F$ internal pairs, forcing $E(\Pi)$ under $\Prob_{p_i}$ multiplies its $p$-probability $(1 - p)^F$ by $\lambda_i^{-F}e^{-(q' - q)F}$. For every rounded residual ($\mathcal{S} \in \mathcal{M}_{\mathfrak{m}}$), replacing $F_{\mathcal{S}}$ by $F_*$ in $\lambda_i^{-F_{\mathcal{S}}}e^{-(q' - q)F_{\mathcal{S}}}$ costs $1 + o(1)$ uniformly, because $|\ln\lambda_i| + |q' - q| = O(L^2/n)$ and $L^C\mathfrak{m}/n = n^{-1/4 + o(1)} = o(1)$.

Define the typical-edge event $\mathcal{B} := \{|e(G) - p'N| \le 4(\ln L)\sqrt{pN}\}$, which satisfies $P(\mathcal{B}) = 1 - o(1)$. Writing $e(G) = p'N + \Delta$ on $\mathcal{B}$ and expanding $\ln\lambda_1 = p'\theta + \frac{1}{2}p'(1 - p')\theta^2 + O(p'\theta^3)$, the terms $\theta p'N - N p'\theta$ cancel, $\theta\Delta = O((\ln L)\sqrt{D})$, $(q' - q)F_* = O((\ln L)\sqrt{D})$, and $\frac{p' F_*^2}{2(1 - p')N} = J_0 + O(L)$, giving uniformly on $\mathcal{B}$:
\begin{equation}\label{eq:v3-w2-W}
\ln W \;=\; \frac{p'F_*^2}{2(1 - p')N} + (q' - q)F_* + O\bigl((\ln L)\sqrt{D} + L^C/n\bigr) \;=\; J_0 + O\bigl(L^2 + (\ln L)\sqrt{D}\bigr).
\end{equation}

\smallskip\noindent\textbf{Step 2: Nonexistence below $z_n$.}
Let $Z_k$ be as in Lemma~\ref{lem:v3-tl-first}. Any residual partition of $[n] \setminus \bigcup\mathcal{S}$ into $\ell_{\mathcal{S}}$ nonempty classes of size at most $a - 2$ has $v_{\mathcal{S}}(v_{\mathcal{S}}/\ell_{\mathcal{S}} - 1)/2 \le F \le v_{\mathcal{S}}(a - 3)/2$, whence $|F - F_*| \le O(nH) + L^C\mathfrak{m}$. Since $\ln\lambda_1 = O(p s_0/n) = O(L/n)$ and $|q' - q| = O((\ln L)\sqrt{p/N})$, forcing $E(\Pi)$ under $\Prob_{p_1}$ yields an extra factor $\exp(-(q' - q + \ln\lambda_1)(F - F_*)) \le \exp(O(L^2 + (\ln L)\sqrt{D}))$ relative to $(1 - p)^F$. Applying monotonicity $\mathfrak{R}_k(G \setminus E(\Pi)) \ge \mathfrak{R}_k(G)$ under $\Prob_{p_1}$ and summing the $p$-weights over residuals and matchings as in Lemma~\ref{lem:v3-tl-first} gives
\[
\Exp_{p'}\!\left[\frac{W Z_k}{\mathfrak{R}_k}\right] \;\le\; \exp\bigl(O(L^2 + (\ln L)\sqrt{D})\bigr).
\]
Set $h := L^{5/2} = o(D)$ (note $L^2 + (\ln L)\sqrt{D} = O(L^2) = o(h)$). Because $P(\alpha(G) > a) = o(1)$ and the expected number of partitions with more than $\mathfrak{m}$ classes of size at least $b$ under $P$ is $o(1)$ (the change from $p$ to $p'$ multiplies $(1 - p)^F$ by at most $\exp(O((\ln L)\sqrt{D})) = o(e^{\mathfrak{m}})$), we have $Z_k \ge 1$ whp whenever $\chi(G) \le k$. On $\{\chi(G) \le k\} \cap \mathcal{B} \cap \{\ln\mathfrak{R}_k < J_0 - h\}$, \eqref{eq:v3-w2-W} gives $W/\mathfrak{R}_k \ge \exp(h - O(L^2))$, so Markov's inequality yields
\begin{equation}\label{eq:v3-w2-lower}
\Prob_{p'}(\chi(G) \le k) \;\le\; \Prob_{p'}(\ln\mathfrak{R}_k \ge J_0 - h) + o(1).
\end{equation}

\smallskip\noindent\textbf{Step 3: Existence above $z_n$.}
Put $\mathfrak{R}^+ := \max(\mathfrak{R}_k, e^{J_0 + h})$, $U := \mathfrak{R}_k/\mathfrak{R}^+ \in [0, 1]$, $q_i^* := \Exp_{p'}[U^i]$ ($i = 1, 2$), and
\[
Y \;:=\; \bfone_{\mathcal{B}}\,W\sum_{\mathcal{S} \in \mathcal{M}_{\mathfrak{m}}(G)}\frac{c_{\mathcal{S}}X_{\mathcal{S}}}{\mathfrak{R}^+}.
\]
We prove that
\begin{equation}\label{eq:v3-w2-moments}
\Exp_{p'}[Y] \;\ge\; q_1^* - o(1), \qquad \Exp_{p'}[Y^2] \;\le\; q_2^* + o(1).
\end{equation}

\emph{First moment.} Tilting to $\Prob_{p_1}$, forcing $E(\Pi)$, and replacing $F_{\mathcal{S}}$ by $F_*$ at uniform factor $1 + o(1)$ gives
\[
\Exp_{p'}[Y] \;=\; (1 + o(1))\,\Exp_{p_1}\!\left[\sum_{\mathcal{S} \in \mathcal{M}_{\mathfrak{m}}}\bfone_{\mathcal{S}}\mathrm{w}_{\mathcal{S}}\,\Exp_\Pi\!\left[\frac{\bfone_{\mathcal{B}}(G \setminus E(\Pi))}{\mathfrak{R}^+(G \setminus E(\Pi))}\right]\right],
\]
where $\Exp_\Pi$ averages over uniform partitions $\Pi$ of $[n] \setminus \bigcup\mathcal{S}$ with histogram $\mathbf{m}_{\mathcal{S}}$. Since $\max(R', E)/\max(R, E) \le R'/R$ for $R' \ge R > 0$, the label-creation bound of Proposition~\ref{prop:v3-tl-exist} gives $\mathfrak{R}^+(G \setminus E(\Pi)) \le \mathfrak{R}^+(G)\prod_W(1 + \rho^{\max}_{|W|})$. Using $e^{-x} \ge 1 - x$, $\bfone_{\mathcal{B}}(G \setminus E(\Pi)) \ge 1 - \bfone_{\mathcal{B}^c}(G \setminus E(\Pi))$, $\mathrm{cost}_{\mathcal{S}}(G) \le \mathcal{C}(G)$, and setting $\beta_{\mathcal{S}}(G) := \Prob_\Pi(G \setminus E(\Pi) \notin \mathcal{B})$ and $\beta(G) := \max_{\mathcal{S} \in \mathcal{M}_{\mathfrak{m}}}\beta_{\mathcal{S}}(G)$, we obtain (as $U \le 1$)
\[
\Exp_{p'}[Y] \;\ge\; (1 - o(1))\,\Exp_{p_1}\bigl[U\bigl(1 - \mathcal{C}(G) - \beta(G)\bigr)\bigr] \;\ge\; (1 - o(1))\bigl(\Exp_{p_1}[U] - \Exp_{p_1}[\mathcal{C}(G)] - \Exp_{p_1}[\beta(G)]\bigr).
\]
By~\eqref{eq:v3-tl-planting} (valid at $p_1$ since $|p_1 - p| = O(L^2/n)$), $\Exp_{p_1}[\mathcal{C}(G)] = o(1)$. To bound $\Exp_{p_1}[\beta(G)]$, let $\mathcal{B}' := \{|e(G) - p_1 N| \le (\ln L)\sqrt{pN}\}$, which has $\Prob_{p_1}(\mathcal{B}') = 1 - o(1)$. Since $p_1 N = p'N + p'F_* + O(L^C)$ and $p_1 F_{\mathcal{S}} = p'F_{\mathcal{S}} + O(L^C)$, subtracting gives
\[
p_1(N - F_{\mathcal{S}}) \;=\; p'N + p'(F_* - F_{\mathcal{S}}) + O(L^C) \;=\; p'N + O\bigl(L^C(\mathfrak{m} + 1)\bigr) \;=\; p'N + o(\sqrt{pN}),
\]
because $\mathfrak{m} = n^{3/4 + o(1)} \ll \sqrt{pN} = n^{1 - o(1)}$. Hence on $\mathcal{B}'$, $G \setminus E(\Pi) \notin \mathcal{B}$ implies $|e(G[E(\Pi)]) - p_1 F_{\mathcal{S}}| > 2(\ln L)\sqrt{pN}$. For each fixed $\Pi$, $e(G[E(\Pi)]) \sim \Bin(F_{\mathcal{S}}, p_1)$ with $p_1 F_{\mathcal{S}} = O(nL)$, so Bernstein's inequality bounds the failure probability by $\eta_n := \exp(-\Omega(n(\ln L)^2/L^2))$. Thus $\Exp_{p_1}[\beta_{\mathcal{S}}(G)\bfone_{\mathcal{B}'}] \le \eta_n$ for every $\mathcal{S} \in \mathcal{M}_{\mathfrak{m}}$. By Markov's inequality, $\Prob_{p_1}(\beta_{\mathcal{S}}(G)\bfone_{\mathcal{B}'} > \sqrt{\eta_n}) \le \sqrt{\eta_n}$. Since $|\mathcal{M}_{\mathfrak{m}}| \le (\mathfrak{m} + 1)\binom{n}{a}^{\mathfrak{m}} = \exp(O(\mathfrak{m}L^3)) = \exp(n^{3/4 + o(1)}) \ll \eta_n^{-1/2}$, a union bound over all $\mathcal{S} \in \mathcal{M}_{\mathfrak{m}}$ gives $\beta(G)\bfone_{\mathcal{B}'} \le \sqrt{\eta_n}$ whp, whence $\Exp_{p_1}[\beta(G)] = o(1)$. Finally, the coupling of Step~1 gives $\Exp_{p_1}[U] = q_1^* + o(1)$, proving the first inequality in~\eqref{eq:v3-w2-moments}.

\emph{Second moment: pairs that are not nearly equal.} Discard $\bfone_{\mathcal{B}}$ and force the $F_{\mathcal{S}_1} + F_{\mathcal{S}_2} - \mathcal{C}'$ pairs of $E(\Pi_1) \cup E(\Pi_2)$ outside $E(\mathcal{S}_1) \cup E(\mathcal{S}_2)$ under $\Prob_{p_2}$. Using $1 - p_2 = (1 - p')/\lambda_2$, $(1 - p')^{F_{\mathcal{S}_1} + F_{\mathcal{S}_2}} = (1 - p)^{F_{\mathcal{S}_1} + F_{\mathcal{S}_2}}e^{-(q' - q)(F_{\mathcal{S}_1} + F_{\mathcal{S}_2})}$, and dividing by $C_1^2 = \lambda_1^{2(N - F_*)}e^{-2(q' - q)F_*}$ yields the exact factor
\[
\lambda_2^{N - F_{\mathcal{S}_1} - F_{\mathcal{S}_2}}\lambda_1^{-2(N - F_*)}e^{(q' - q)(2F_* - F_{\mathcal{S}_1} - F_{\mathcal{S}_2})}(1 - p_2)^{-\mathcal{C}'}.
\]
Thus $\mathcal{C}'$ enters exclusively through $e^{q''\mathcal{C}'}$ with $q'' := -\ln(1 - p_2) = q + O(L^2/n)$ (absorbing $(q' - q)\mathcal{C}'$ completely), while replacing $F_{\mathcal{S}_1} + F_{\mathcal{S}_2}$ by $2F_*$ costs $1 + o(1)$ uniformly. By Lemma~\ref{lem:v3-tl-pairs} (at $q''$ and $z'' := e^{q''} - 1 = p_2/(1 - p_2)$), the exact matching square $\mathfrak{R}_k^2$, the Step~1 coupling $\Exp_{p_2}[U^2] = q_2^* + o(1)$, and the exponent cancellation of~\eqref{eq:v3-tl-exact} (with $p'$ in place of $p$), these pairs contribute at most $(q_2^* + o(1))\exp(O(L^C/n)) = q_2^* + o(1)$.

\emph{Second moment: nearly equal pairs.} On $\mathcal{B}$, \eqref{eq:v3-w2-W} and $\mathfrak{R}^+ \ge e^{J_0 + h}$ bound one copy of $W/\mathfrak{R}^+$ deterministically by $\exp(-h + O(L^2 + (\ln L)\sqrt{D}))$, and we bound $c_{\mathcal{S}_2} \le e^{O(L^2)}$. We keep the other copy of $W$, drop $\bfone_{\mathcal{B}}$, and tilt only \emph{once} to $\Prob_{p_1}$. For a fixed full partition $Q_1 = \mathcal{S}_1 \cup \Pi_1$ and a nearly equal $Q_2 = \mathcal{S}_2 \cup \Pi_2$, forcing $E(\Pi_1) \cup (E(Q_2) \setminus E(Q_1))$ avoids $E(\mathcal{S}_1)$ and does not decrease $\mathfrak{R}^+$. Hence the nearly equal pairs contribute at most
\[
e^{-h + O(L^2 + (\ln L)\sqrt{D})}(1 + o(1))\,\Exp_{p_1}[U]\,\sup_{Q_1}\sum_{Q_2\text{ near}}(1 - p_1)^{|E(Q_2) \setminus E(Q_1)|}.
\]
By~\eqref{eq:v3-tl-near} the inner sum is at most $e^{O(s_0)} = e^{O(L^2)}$. Since $h = L^{5/2} \gg L^2 + (\ln L)\sqrt{D}$, this contribution is $o(1)$, establishing~\eqref{eq:v3-w2-moments}. By Cauchy--Schwarz, $\Prob_{p'}(\chi(G) \le k) \ge \Prob_{p'}(Y > 0) \ge (q_1^* - o(1))^2/(q_2^* + o(1))$ whenever $q_1^*$ stays bounded away from $0$.

\smallskip\noindent\textbf{Step 4: Trichotomy and lossless transfer to $G(n, m)$.}
Since $h = o(D)$ and $f'(k) = (1 + o(1))D$, we have $\Exp_p[\ln\mathfrak{R}_k] - J_0 = f(k) = (1 + o(1))(k - z_n)D$, and by the Step~1 coupling $\ln\mathfrak{R}_k$ has the same centred limit law under $P = \Prob_{p'}$ as under $\Prob_p$.
\begin{itemize}[nosep]
\item If $\sigma_{\mathrm{tot}} \to 0$, then $A_n = o(D)$, so~\eqref{eq:v3-tl-tight} gives $(\ln\mathfrak{R}_k - \Exp_p[\ln\mathfrak{R}_k])/D \xrightarrow{\Prob} 0$. Set $j_n := \lfloor z_n + \frac{1}{2}\rfloor$. At $k = j_n - 1 \le z_n - \frac{1}{2}$ we have $f(k) \le -(\frac{1}{2} - o(1))D$, so~\eqref{eq:v3-w2-lower} gives $\Prob_{p'}(\chi(G) \le j_n - 1) \to 0$. At $k = j_n + 1 > z_n + \frac{1}{2}$ we have $f(k) \ge (\frac{1}{2} - o(1))D$, so $q_1^*, q_2^* \to 1$ and~\eqref{eq:v3-w2-moments} gives $\Prob_{p'}(\chi(G) \le j_n + 1) \to 1$. Hence $\chi(G) \in \{j_n, j_n + 1\}$ whp.
\item If $\sigma_{\mathrm{tot}} \to t_0 \in (0, \infty)$ and $z_n - \lfloor z_n\rfloor \to u$, then $A_n = \Theta(L^3) \gg L$, so Corollary~\ref{cor:v3-tl-normal} applies. For each fixed integer $j$, taking $k = \lfloor z_n\rfloor + j$ gives $f(k)/A_n \to (j - u)/t_0$, so~\eqref{eq:v3-w2-lower} and~\eqref{eq:v3-w2-moments} both yield $\Prob_{p'}(\chi(G) \le \lfloor z_n\rfloor + j) \to \Phi((j - u)/t_0) = \Prob(\lceil u + t_0\mathcal{Z}\rceil \le j)$.
\item If $\sigma_{\mathrm{tot}} \to \infty$, then $A_n \gg L^3$, Corollary~\ref{cor:v3-tl-normal} applies, and for any fixed $t \in \mathbb{R}$, taking $k = \lfloor z_n + t\sigma_{\mathrm{tot}}\rfloor$ gives $f(k)/A_n \to t$ and hence $\Prob_{p'}(\chi(G) \le k) \to \Phi(t)$.
\end{itemize}
Taking $p' = p$ proves the trichotomy for $G(n, p)$. To transfer to $G(n, m)$ without colour loss, couple $G(n, p_-)$, $G(n, m)$, and $G(n, p_+)$ with $p_\pm := p \pm 2(\ln L)\sqrt{p/N}$ via i.i.d.\ uniform edge weights so that $G(n, p_-) \subseteq G(n, m) \subseteq G(n, p_+)$ whp. Because both outer product laws have just been evaluated at \emph{identical integers} $k$ with identical limiting probabilities, monotonicity of $\chi$ yields the same three limit laws for $G(n, m)$ with the same centre $z_n$.

\smallskip\noindent\textbf{Step 5: Exact trough and constants at $A' = 52$.}
Now let $p = \frac{1}{L}(4 + A'\frac{\ln L}{L})$ with $A' \in \mathbb{R}$ fixed, and write $d' := A'/8 - 5/2$. By Lemma~\ref{lem:v3-phases}(1), the set of $n$ with $\mu \in [n^\epsilon, n^{1 - \epsilon}]$ has natural density $1 - 2\epsilon$; since $T_a = n^{1/2 + o(1)}$ for every fixed $A'$, on this set $\sigma_{\mathrm{tot}} \ge \sigma_n \ge n^{\epsilon/2 - o(1)} \to \infty$, so letting $\epsilon \to 0$ slowly yields the Gaussian law on a set of natural density $1$ for every $A'$.

We have $e^{-2H} = (1 + o(1))e\,n^{-1/2}L^{A'/8}$, $T = \Theta(n^{1/2}L^{d'})$, $\mu_b = (1 + o(1))2e^2 n\mu/L^2$ (from~\eqref{eq:v3-ratio} and $s_0 \sim L^2/2$), and
\begin{equation}\label{eq:v3-w2-A2}
A_n^2 \;=\; \Theta\!\left(\mu\ln^2(1 + T/\mu) + \frac{L^{2d' + 2}}{\mu}\right).
\end{equation}
If $A' < 20$ ($d' < 0$), consider the integers $n_- = n_-(j)$ in the proof of Lemma~\ref{lem:v3-phases}(2). There $\ln\mu_j$ crosses $0$ in steps of size $o(1)$, so $\mu_j = 1 + o(1)$ and $\mu_{j + 1} = o(1/\ln L)$. Hence $\alpha_+ = j$, and there are infinitely many $n$ with $\mu \to 1$; for these $n$, \eqref{eq:v3-w2-A2} gives $A_n^2 = O(L^2 + L^{2d' + 2}) = O(L^2)$ and hence $\sigma_{\mathrm{tot}}^2 = O(L^{-4}) \to 0$, yielding two-point concentration along infinitely many $n$.

Assume now that $A' \ge 20$ ($d' \ge 0$). If $\mu \le n^{1/4}$, then $\ln(1 + T/\mu) = \Theta(L)$, so AM--GM in~\eqref{eq:v3-w2-A2} gives $A_n^2 \ge \Omega(L^{d' + 2})$ and $\sigma_{\mathrm{tot}} \ge \Omega(L^{(d' - 4)/2}) = \Omega(L^{(A' - 52)/16})$. If $\mu > n^{1/4}$, then since $\mu = O(n/(L^2\ln L))$ we have $A_n^2 \ge \Omega(\min(n^{1/4}, T^2/\mu)) = \Omega(\min(n^{1/4}, L^{2d' + 2}\ln L)) \gg L^{d' + 2}$. For the exact trough, suppose $\mu/L^{d'} \to r \in (0, \infty)$. For every fixed $r > 1$ this occurs along infinitely many $n$: in the notation of the proof of Lemma~\ref{lem:v3-phases}(2), $\ln(\mu_j/L^{d'})$ is at most $o(1)$ at $n_-$, tends to infinity at $n_+$, and changes by $o(1)$ in each step, and where it is close to $\ln r$ we have $\alpha_+ = j$. Then $\ln\mu = O(\ln L)$, so $a = a_0 + o(1)$ and~\eqref{eq:v3-a0} (with $2H/L = \frac{1}{2} + o(1)$) gives $b - s_0 = 2H - \frac{1}{2} + o(1)$. Hence
\[
\frac{(b - s_0)^2}{2}\Bigl(q + \frac{1}{s_0}\Bigr) \;=\; 2H - 1 + \frac{1}{4} + o(1) \;=\; 2H - \frac{3}{4} + o(1),
\]
so $T_b = (1 + o(1))\frac{4e^{7/4}}{\sqrt{2\pi}}\sqrt{n}\,L^{d'}$. With $\mu_b = (1 + o(1))2e^2 n\mu/L^2$, $\ln(1 + T_a/\mu) = (\frac{1}{2} + o(1))L$, and $D = (\frac{1}{2} + o(1))L^3$, we obtain
\begin{equation}\label{eq:v3-w2-trough}
\sigma_{\mathrm{tot}}^2 \;=\; (1 + o(1))L^{d' - 4}\left(r + \frac{16 e^{3/2}}{\pi r}\right).
\end{equation}
For $20 \le A' < 52$ ($0 \le d' < 4$), \eqref{eq:v3-w2-trough} gives $\sigma_{\mathrm{tot}} = \Theta(L^{(A' - 52)/16}) \to 0$ along these $n$ (with $r = 2$, say), yielding two-point concentration. For $A' > 52$ ($d' > 4$), $\sigma_{\mathrm{tot}} = \Omega(L^{(A' - 52)/16}) \to \infty$ through all integers, giving the Gaussian law for every $n$ in both models. Finally, at $A' = 52$ ($d' = 4$), minimising~\eqref{eq:v3-w2-trough} over $r > 0$ gives the unique minimum at $r^* = \sqrt{16 e^{3/2}/\pi} = 4.777557\ldots$, where $\sigma_{\mathrm{tot}} \to (2 r^*)^{1/2} = 3.091134\ldots$ (while if $\mu/L^4 \to 0$ or $\infty$, then $\sigma_{\mathrm{tot}} \to \infty$). Along any subsequence of $n$, passing to a further subsequence on which $\sigma_{\mathrm{tot}}$ converges in $[3.091134\ldots, \infty]$ and $z_n - \lfloor z_n\rfloor$ converges yields either a Gaussian or a non-degenerate rounded normal limit, neither of which allows concentration on any bounded number of integers.
\end{proof}

\begin{remark}[Where this proof stops]\label{rem:v3-corridor}
The proof uses~\eqref{eq:v3-tl-small} for finitely many constants $C$. It breaks down when $Ta^2 = \Theta(n)$, that is, at $2H = \ln L + \frac{1}{2}\ln H + O(1)$, or $p = (2 + o(1))/\ln\ln n$. At this density the average number of members of a random $\mathrm{w}_{\mathcal{S}}$-weighted matching that meet a given label ceases to be small, and the linearisation of Lemma~\ref{lem:v3-tl-linear} fails. The next five sections show that this is not only a limit of the method. The normal law on the scale $\sigma_{\mathrm{tot}}$ holds for every $n$ as long as $Ta^2/n \to 0$, and it fails for infinitely many $n$ on every line $p = c_0/\ln\ln n$ with fixed $c_0 \ge 2$.
\end{remark}

% =====================================================================
\section{From \texorpdfstring{$1/\ln\ln n$}{1/ln ln n} to Constant Density: the Matching Sum}
\label{sec:v4-sum}
% =====================================================================

Sections~\ref{sec:v4-sum}--\ref{sec:v4-endpoint} prove Theorems~\ref{thm:v4-compare}--\ref{thm:v4-endpoint}. In Section~\ref{sec:v3-twolayer} the condition $p\ln\ln n \to 0$ made $e^{-H}$ smaller than every power of $\ln n$, and all contributions of the third layer, of saturation, and of label creation could be absorbed by~\eqref{eq:v3-tl-small}. Here $H$ is at most a constant multiple of $\ln\ln n$ and may be as small as $6$. Three changes are needed. The matching sum contains three layers. The pair deletions caused by a random partition are replaced by \emph{independent} deletions while the reciprocal of the whole sum is kept (Section~\ref{sec:v4-replace}). And the overlap of two partitions is estimated with explicit constants (Section~\ref{sec:v4-pairs}). The uncovered-set and deletion viewpoint is that of Chan~\cite{Chan2026}, and the description of $\chi$ as the root of a matching sum is also used by Howe, Huffman, Kohlmeyer, and Kruer~\cite{HHKK2026}. No comparison or limit theorem from these papers is used.

\subsection{Conventions}
\label{subsec:v4-conventions}

We keep $L = \ln n$, $q = q_p$, $H = 1/q$, $B_i = \binom{i}{2}$, $N = B_n$, $\mu_i$, $s_0$, and $D = qs_0^2/2$ from Section~\ref{sec:v3-tools}, and
\[
\begin{gathered}
a = \alpha_+ = \max\{i : \mu_i \ge 1/\ln L\}, \qquad b = a - 1, \qquad b_2 = a - 2, \qquad d := a - 3,\\
T = \frac{ne^{-2H}}{LH^{3/2}}, \qquad P_\circ := \frac{Ts_0^2}{n} .
\end{gathered}
\]
Throughout Sections~\ref{sec:v4-sum}--\ref{sec:v4-endpoint} we assume, for a fixed $c > 0$,
\begin{equation}\label{eq:v4-range}
\frac{c}{\ln\ln n} \le p \le p_* = 1 - e^{-1/6}, \qquad\text{so that}\qquad 6 \le H \le \frac{\ln L}{c} .
\end{equation}
Statements for $H \to \infty$ and statements about the phase $x_n = \ln\mu_a/L$ are meant along subsequences. We write $s = n/k$. The \emph{band} is $|s - s_0| \le C_{\mathrm b}\ln L/L$, where $C_{\mathrm b}$ is a sufficiently large constant, and all estimates are uniform over deterministic $k$ in the band. All parameters are evaluated at the product density $p$, also when the graph is $G(n, m)$. Falling factorials are $(v)_j = v(v - 1)\cdots(v - j + 1)$, and $L^{O(1)}$ denotes a fixed power.

A \emph{label} is a vertex set whose size lies in $\mathcal{L} := \{a, b, b_2\}$. It is \emph{available} in $G$ if it is independent. A \emph{matching} $M$ is a set of pairwise disjoint labels; $V(M) := [n] \setminus \bigcup M$ is the set of uncovered vertices. For a cap $h \in \{d, b\}$ put
\begin{equation}\label{eq:v4-saddle}
\begin{gathered}
\mathcal{Z}_h(\tau) := \sum_{i = 1}^h\frac{e^{\tau i - qB_i}}{i!}, \qquad
S_h(v, j) := \ln\Gamma(v + 1) - \ln\Gamma(j + 1) + \min_\tau\bigl\{j\ln\mathcal{Z}_h(\tau) - v\tau\bigr\},\\
\pi_i = \pi_i^{[h]}(v, j) := \frac{e^{\tau i - qB_i}}{i!\,\mathcal{Z}_h(\tau)} \quad\text{at the minimising tilt } \tau, \text{ so } \sum_{i \le h}i\pi_i = v/j .
\end{gathered}
\end{equation}
The same expression defines $\pi_i$ for $i > h$ as an extrapolation. (In contrast to~\eqref{eq:v3-saddle} the size $0$ is omitted.) When no cap is indicated it is $d$: $S = S_d$, $\pi = \pi^{[d]}$. Finally
\begin{equation}\label{eq:v4-F}
m_* := \Bigl\lfloor\frac{n}{s_0H^4}\Bigr\rfloor, \qquad
w_M := e^{S(|V(M)|,\, k - |M|)}, \qquad
\mathfrak{F}_k := \ln\sum_{\substack{M\text{ available}\\ |M| \le m_*}}w_M .
\end{equation}
The empty matching is included, and $k$ may be real. We denote by $z_n$ the zero in the band of $k \mapsto \Exp_p[\mathfrak{F}_k]$, which is unique by Lemma~\ref{lem:v4-cutoff}. At $k = z_n$ let
\begin{equation}\label{eq:v4-rho}
\begin{gathered}
\rho_u := \frac{k\pi_u(n, k)}{\mu_u}, \qquad \hat\rho_u := \frac{k\pi_u^{[b]}(n, k)}{\mu_u},\\
A^2 := \sum_{u \in \{a, b\}}\mu_u\ln^2(1 + \rho_u), \qquad
\hat A^2 := \sum_{u \in \{a, b\}}\mu_u\ln^2(1 + \hat\rho_u) .
\end{gathered}
\end{equation}
Thus $\hat\sigma_n = \hat A/D$ in~\eqref{eq:v4-sigmahat}. At another test $k$ the coefficients are those of the corresponding initial tilt. Table~\ref{tab:v4-notation} collects the remaining symbols; each has only the meaning given there in Sections~\ref{sec:v4-sum}--\ref{sec:v4-endpoint}. In particular $\mathcal{C}(G)$ and $\Psi_h$ are redefined and no longer have their meaning from Section~\ref{sec:v3-twolayer}.

\begin{table}[htbp]
\centering
\caption{Notation of Sections~\ref{sec:v4-sum}--\ref{sec:v4-endpoint}.}
\label{tab:v4-notation}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{4.1cm}>{\raggedright\arraybackslash}p{10.6cm}@{}}
\toprule
Symbol & Meaning \\
\midrule
$m_*$, $m_0$; $R$, $\mathfrak{F}_k^\circ = \ln R$ & defining and auxiliary cutoffs; auxiliary sum and its logarithm~\eqref{eq:v4-aux} \\
$R_{\mathrm{gen}}$ & the generic weighted sum in the mean bound~\eqref{eq:v4-mean} \\
$Q_u(X)$, $P_u$ & probability $(|X|)_u/(n)_u$ that a random $u$-set fits into $X$; price of a label of size $u$~\eqref{eq:v4-price} \\
$\nabla_eK$, $h_e$, $u_e$ & decrement of $K$ on deleting the pair $e$, its weight, total price of the labels with unique defect $e$ \\
$\mathcal{D}_v(G)$, $\mathcal{C}(G)$, $\mathsf{r}$ & incident price, price sum of a graph~\eqref{eq:v4-tests}, upper bound $L^5/n$ for all thinning rates \\
$\Exp_{+ \mid \mathcal{B}_0}$, $\Exp_{\mathrm{thin}}$ & expectation over the base graph of density $p_+$ without the pairs in $\mathcal{B}_0$; over its independent thinning with probability $1 - p/p_+ \le \mathsf{r}$ \\
$\Psi_h$, $\Env(\cdot)$ & envelope factors for erased components~\eqref{eq:v4-envelope}, \eqref{eq:v4-Env} \\
$\mathcal{B}_i$, $V_i$, $\mathcal{V}_i$, $U_i$, $f_i$ & for the $i$-th partition: pairs inside labels, uncovered vertices $V(M_i)$, pairs $\binom{V_i}{2}$, pairs inside residual classes, the fraction $|U_i|/|\mathcal{V}_i|$ \\
$\mathcal{E}$, $\Xi$, $\mathsf{h}_i$, $\mathsf{c}_i$ & union of all forced pairs; number of doubly forced pairs, not counting $\mathcal{B}_1 \cap \mathcal{B}_2$; the incidences in~\eqref{eq:v4-incid} \\
$c_M$, $\mathcal{W}_i$, $\mathsf{B}$, $\mathsf{f}$ & rounding correction, exponential tilt weight, the floor $e^{L^{10}}$, a general floor \\
$\mathsf{M}_0$, $\mathsf{M}_1$, $\mathsf{M}_2$ & total sizes of the marked ordinary and mixed cells \\
$\Prob_I$, $\langle\,\cdot\,\rangle$, $\mathcal{P}_W$ & law of independent labels, average over matchings with weight proportional to $w_M$, normalised fitting probability~\eqref{eq:v4-probe} \\
$N_u$ & number of available labels of size $u$ \\
$P$, $h_P$, $\varrho_u$ & packing parameter $Tu^2/n$, the quotient $\ln P/P$, and the ratio $T/\mu_u$ (Section~\ref{sec:v4-endpoint}) \\
$\delta_W$, $\delta'_W$ & relative increment of $R$ when a random label $W$ is added, and $\delta_W/(1 + \delta_W)$ (Section~\ref{sec:v4-endpoint}) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{The Upper Bound by Deletion}

The following identity is the three-layer form of Lemma~\ref{lem:v3-tl-first}. For a matching $M$ let $X_M$ count proper partitions of $V(M)$ of a prescribed kind. Suppose that $w_M \ge \Exp[X_M]$ for each deterministic $M$, and put $Z := \sum_MX_M$ and $R_{\mathrm{gen}} := \sum_Mw_M > 0$, both over the available matchings in the same collection. Forcing a fixed partition of $V(M)$ to be proper by erasing the edges inside its classes does not affect the availability of $M$ and does not decrease $R_{\mathrm{gen}}$. Averaging and summing over $M$ gives
\begin{equation}\label{eq:v4-mean}
\Exp_p[Z/R_{\mathrm{gen}}] \le 1 .
\end{equation}
The argument uses that edges are independent. It is an inequality between means only. A planted graph of density proportional to $Z/R_{\mathrm{gen}}$ need not be contiguous to $G(n, p)$: with the empty matching, one admissible partition, and its exact weight, equality holds in~\eqref{eq:v4-mean}, but for the partition into a single class the total variation distance is $1 - (1 - p)^N$. The lower bound for $\Prob(\chi \le k)$ therefore needs a second moment.

\subsection{The Saddle for \texorpdfstring{$H \ge 6$}{H >= 6}}
\label{subsec:v4-saddle}

Stirling's formula at the real root of $\mu_i = 1$ (with Gamma functions) gives, as in Lemma~\ref{lem:v3-location},
\begin{equation}\label{eq:v4-location}
s_0 \sim 2HL, \qquad a = s_0 + 2H + 1 - x_n + o(1), \qquad \mu_{a - r} = n^{x_n + r + o(1)} \quad (0 \le r \le 4) .
\end{equation}
Indeed the root solves $q(i - 1)/2 = \ln(n/i) + 1 + O(\frac{\ln i}{i} + \frac{i}{n})$, so it differs from $s_0$ by $2H + 1 + O((H + \ln s_0)/L)$. At bounded distance from the root the logarithmic slope of $\mu_i$ is $-L + O(\ln L)$, and $\mu_{i - 1}/\mu_i = ie^{q(i - 1)}/(n - i + 1)$. Since $\mu_{a + 1} < 1/\ln L$, all limits of $x_n$ lie in $[0, 1]$.

\begin{lemma}[Uniform saddle estimates]\label{lem:v4-saddle}
Let $j = k - |M|$, $v = |V(M)|$, and $s' = v/j$, where $M$ has at most $m_* + 1$ labels. Then
\begin{equation}\label{eq:v4-shift}
0 \le s - s' \le \frac{2H + 1.1}{H^4 - 1.1} < 0.011, \qquad d - s' \ge 2H - 3 - o(1),
\end{equation}
so the tilt in~\eqref{eq:v4-saddle} exists and is unique. For either cap it equals $q(s' - \frac{1}{2}) + \psi(s' + 1) + \alpha/H$ with $|\alpha| < 0.01$, where $\psi = (\ln\Gamma)'$, and
\begin{equation}\label{eq:v4-var}
0.99H \le \Var_\pi(i) \le 1.01H, \qquad \pi_{a - r} \asymp H^{-1/2}e^{-2H} \quad (0 \le r \le 3) .
\end{equation}
For $0 \le t \le 1.2$ we have $\Exp_\pi[e^{\pm t(i - s)}] \le 1.04\,e^{Ht^2/2}$. Moreover
\begin{equation}\label{eq:v4-b}
\sum_{u \in \mathcal{L}}\pi_u \le \mathfrak{b}(H) := \frac{1.04}{\sqrt{2\pi H}}\sum_{r = 0}^2e^{-(2H - r)^2/(2H)} .
\end{equation}
If $H \to \infty$, then $\alpha = o(1)$, and at $(v, j) = (n, k)$ we have $k\pi_u = (1 + o(1))T_u$ for $u \in \mathcal{L}$, with $T_u$ as in~\eqref{eq:v3-defs}.
\end{lemma}

\begin{proof}
For labels $u$ we have $2H - 2 + o(1) \le u - s \le 2H + 1 + o(1)$, which gives~\eqref{eq:v4-shift}. So $1 < s' < d$. The mean is strictly increasing in the tilt, and the saddle is unique.

Divide the weights at tilt $q(s' - \frac{1}{2}) + \psi(s' + 1) + \alpha/H$ by the weight at the real point $s'$. By convexity of $\ln\Gamma$ the resulting weight at $i = s' + y$ is at most
\begin{equation}\label{eq:v4-gauss}
e^{-y^2/(2H) + \alpha y/H},
\end{equation}
and by the trigamma series its logarithm differs from this exponent by $O(y^2/s')$ for $|y| \le s'/2$. In the sums of $y^{j'}$ times the weights, $j' \in \{0, 1, 2\}$, divided by $\sqrt{2\pi H}$, replacing the weights by~\eqref{eq:v4-gauss} costs $O(H^{1 + j'/2}/s') + o(n^{-2}) = o(1)$. The same comparison holds at the extrapolated points $|y| \le 2H + 2$ with relative error $o(1)$.

It remains to control lattice and truncation errors when $H$ is bounded. By Poisson summation the unrestricted Gaussian sum divided by $\sqrt{2\pi H}$ equals
\[
e^{\alpha^2/(2H)}\Bigl(1 + 2\sum_{r \ge 1}e^{-2\pi^2Hr^2}\cos\bigl(2\pi r(s' + \alpha)\bigr)\Bigr) .
\]
Applying $H\partial_\alpha$ up to twice gives the raw moments. For $H \ge 6$ the nonconstant Fourier terms are below $10^{-40}$ in each case. The omitted lower tail is $o(n^{-2})$. In the upper tail the first omitted point has $y \ge 2H - 2.01$, and consecutive terms of $y^{j'}e^{-y^2/(2H) + 0.01y/H}$ have ratio below $0.25$ from there on. So the lost moments, divided by $\sqrt{2\pi H}$, are at most
\[
\frac{(2H - 2.01)^{j'}e^{-(2H - 2.01)(2H - 2.03)/(2H)}}{0.75\sqrt{2\pi H}} < 0.0001,\ 0.001,\ 0.01 \qquad (j' = 0, 1, 2) .
\]
Each of these bounds decreases for $H \ge 6$. Hence the first moments at $\alpha = \pm0.01$ have opposite signs, and the true $\alpha$ lies between. There the normalised sum is between $0.999$ and $1.001$, which gives~\eqref{eq:v4-var}. Completing the square and using the unrestricted lattice bound gives the exponential moments. For~\eqref{eq:v4-b} note that $u - s' \ge 2H - r - o(1)$ for $u = a - r$, while the tilt changes the exponents by at most $0.01(2H + 1.02)/H$. If $H \to \infty$, all moment errors vanish and $\alpha = o(1)$. Since $s - s_0 = o(1)$ and $H^2/s_0 = o(1)$, the last assertion follows from~\eqref{eq:v4-gauss}.
\end{proof}

By the last assertion, $A = (1 + o(1))D\sigma_{\mathrm{tot}}$ and $\hat A = (1 + o(1))D\sigma_{\mathrm{tot}}$ whenever $H \to \infty$. For bounded $H$ the three quantities need not be asymptotically equal.

\subsection{The Auxiliary Cutoff}

Put $\kappa := 0.002$ and
\begin{equation}\label{eq:v4-aux}
\nu := \min\Bigl(H^{-4}, \frac{0.00098}{H}\Bigr), \qquad m_0 := \Bigl\lfloor\frac{n\nu}{s_0}\Bigr\rfloor, \qquad
R := \sum_{\substack{M\text{ available}\\ |M| \le m_0}}w_M, \qquad \mathfrak{F}_k^\circ := \ln R .
\end{equation}
Here $\mathfrak{b}(H)/\nu < 0.301$. In the range where $\nu = 0.00098/H$ the ratio is largest at $H = 6$, where it is below $0.300$; in the other range $H^4\mathfrak{b}(H)$ is decreasing, and it is already below $0.064$ at $H = 6$. For large $n$,
\begin{equation}\label{eq:v4-kappa}
\Bigl(\frac{n}{n - am_0 - a}\Bigr)^a \le n^\kappa, \qquad \Bigl(\frac{n}{v_0}\Bigr)^a \le n^{2\kappa}, \qquad v_0 := n - 2am_0,
\end{equation}
because $a/L \sim 2H$ and $-\ln(1 - y) \le y/(1 - y)$. If $H \to \infty$ these exponents are $o(1)$, and all losses $n^{O(\kappa)}$ below may be replaced by $n^{o(1)}$. For $X \subseteq [n]$ let $Q_u(X) := (|X|)_u/(n)_u$.

\begin{lemma}[Insertion and prices]\label{lem:v4-insert}
For a label $W$ of size $u$ disjoint from $M$, $|M| \le m_*$,
\begin{equation}\label{eq:v4-insert}
Q_u(V(M))\,\frac{w_{M \cup \{W\}}}{w_M} \asymp \rho_u ,
\end{equation}
where the ratio of the two sides lies in $[\frac{1}{2}, 2]$, and tends to $1$ if $H \to \infty$. Put
\begin{equation}\label{eq:v4-price}
P_u := \ln\Bigl(1 + 2\rho_u\max_{|M| \le m_0}Q_u(V(M))^{-1}\Bigr),
\end{equation}
the maximum being over all matchings, available or not. Then making one label of size $u$ available increases $\mathfrak{F}_k^\circ$ by at most $P_u$, and
\begin{equation}\label{eq:v4-pricebounds}
P_u = O(L), \qquad \mu_uP_u \le n^{1 + \kappa + o(1)}, \qquad P_{a - r} \le n^{\min(0,\, 1 - x_n - r + \kappa) + o(1)} \quad (0 \le r \le 2) .
\end{equation}
\end{lemma}

\begin{proof}
By the envelope theorem $\partial_vS = \psi(v + 1) - \tau$ and $\partial_jS = \ln\mathcal{Z}_d(\tau) - \psi(j + 1) = (1 + o(1))D$. The directional derivative $-u\,\partial_vS - \partial_jS$ exponentiates to $j\pi_u/\mu_u(v)$ up to a relative error $O(a^2/n)$, where $\mu_u(v) := \binom{v}{u}e^{-qB_u}$. The second derivative in the direction $(-u, -1)$ is
\[
u^2\psi'(v + 1) - \psi'(j + 1) - \frac{(u - s')^2}{j\Var_\pi(i)} = O(a^2/n) .
\]
So the left side of~\eqref{eq:v4-insert} is $(1 + O(a^2/n))j\pi_u(v, j)/\mu_u$. Since $\partial_{s'}\ln\pi_u = (u - s')/\Var_\pi(i)$ is at most $(2H + 1.02)/(0.99H) < 2.2$, the bound~\eqref{eq:v4-shift} gives the first claim. A matching that uses the new label arises from one that does not by insertion, which gives the bound on the increase. The power bounds follow from~\eqref{eq:v4-location} and~\eqref{eq:v4-kappa}.
\end{proof}

\begin{lemma}[Cutoff and centre]\label{lem:v4-cutoff}
Under $\Prob_p$, and also if all labels are made available independently with their marginal probabilities,
\begin{equation}\label{eq:v4-cutoff}
0 \le \Exp[\mathfrak{F}_k - \mathfrak{F}_k^\circ] \le e^{-0.1m_0}, \qquad S(n, k) \le \Exp[\mathfrak{F}_k] \le S(n, k) + O(T) .
\end{equation}
The functions $\mathfrak{F}_k$, $\mathfrak{F}_k^\circ$, and their expectations have derivative $(1 + o(1))D$ in $k$, and $\Exp_p[\mathfrak{F}_k]$ has exactly one zero in the band.
\end{lemma}

\begin{proof}
A fixed matching $M$ is available with probability $\prod_{W \in M}p_{|W|}$, $p_u := e^{-qB_u}$, under both laws. When it is extended by one label, $\binom{v}{u}p_u = Q_u\mu_u$ cancels the denominator in~\eqref{eq:v4-insert}. Dividing by the number of orders, we see that the expected weight of all matchings of size $t \le m_*$ is at most
\begin{equation}\label{eq:v4-annealed}
e^{S(n, k)}\frac{(1.01k\,\mathfrak{b}(H))^t}{t!} \le e^{S(n, k)}\frac{(0.31m_0)^t}{t!} .
\end{equation}
Also $1.01k\,\mathfrak{b}(H) = O(T)$. Since $0.31e < 1$, the terms with $t \ge 0.99m_0$ sum to at most $e^{-0.1m_0}e^{S(n, k)}$, and the empty matching contributes $e^{S(n, k)}$. This proves~\eqref{eq:v4-cutoff}. Every summand has logarithmic $k$-derivative $(1 + o(1))D$. By Stirling's formula and
\[
\ln\mathcal{Z}_d(\tau) = \tau s' - \tfrac{q}{2}s'(s' - 1) - \ln\Gamma(s' + 1) + O(1 + \ln H)
\]
we have $S(n, k)/n = (1 - \frac{1}{s})(\ln k - \frac{qs}{2}) + O(\frac{\ln L}{s})$. At the two ends of the band the main term has opposite signs and is asymptotic to $C_{\mathrm b}\ln L/(2HL)$ in absolute value. This dominates the error if $C_{\mathrm b}$ is large, and it is much larger than $T/n$.
\end{proof}

Note that $\mathfrak{F}_k \ge \mathfrak{F}_k^\circ$ pointwise. The centre $z_n$ is defined with the cutoff $m_*$; only the auxiliary cutoff $m_0$ enters the losses $n^{O(\kappa)}$.

\subsection{Exclusion Below the Centre}
\label{subsec:v4-upper}

For integers $v, j$ the expected number of proper partitions of $v$ vertices into $j$ nonempty classes of size at most $d$ is exactly
\begin{equation}\label{eq:v4-exactcount}
e^{S(v, j)}\,\Prob(Y_1 + \dots + Y_j = v), \qquad Y_1, \dots, Y_j \text{ independent with law } \pi(v, j) .
\end{equation}
Indeed a histogram $(n_i)$ with $\sum n_i = j$ and $\sum in_i = v$ contributes $v!\prod_i(e^{-qB_i}/i!)^{n_i}/n_i!$, and the tilt turns this into a multinomial probability. So $w_M$ dominates the expectation, as~\eqref{eq:v4-mean} requires.

\begin{proof}[Proof of the upper bound in Theorem~\ref{thm:v4-compare}]
Let $k$ be an integer in the band. If $S(n, k) > 0.05m_0$, then $\mathfrak{F}_k \ge S(n, k) > 0$ and there is nothing to prove. Otherwise, dropping the constraint on the total size after extracting the initial tilt, we see that the expected number of proper partitions into $k$ classes of size at most $a$ with more than $m_0$ labels is at most
\[
e^{S(n, k)}\sum_{t > m_0}\binom{k}{t}\Bigl(\sum_{u \in \mathcal{L}}\pi_u(n, k)\Bigr)^t = o(1) .
\]
A class with more than $a$ vertices contains an independent $(a + 1)$-set, and the expected number of these is $\mu_{a + 1} < 1/\ln L$. A colouring with fewer than $k$ colours can be refined to a partition into exactly $k$ classes. For the remaining partitions, \eqref{eq:v4-mean} with $R_{\mathrm{gen}} = R$ and Markov's inequality on $\{\mathfrak{F}_k^\circ < -L^{12}\}$ give
\[
\Prob_p\bigl(\chi \le k,\ \mathfrak{F}_k < -L^{12}\bigr) \le e^{-L^{12}} + \mu_{a + 1} + o(1) = o(1) . \qedhere
\]
\end{proof}

The term $\mu_{a + 1} < 1/\ln\ln n$ is lost here for every $p$ in~\eqref{eq:v4-range}. This is why no better rate than $O(1/\ln\ln n)$ can be read off from the proof of Theorem~\ref{thm:v4-compare}.

\subsection{Rounded Histograms}

For the existence part we fix one histogram for each matching $M$. Take $\lfloor j\pi_i\rfloor$ classes of size $i$ for $s' - 10\sqrt{HL} \le i \le d$ and none outside this range, and correct the two constraints $\sum n_i = j$, $\sum in_i = v$ at the sizes $\lfloor s'\rfloor, \lfloor s'\rfloor + 1$, whose coefficient matrix is unimodular. The omitted lower tail has expected vertex count $o(1)$, so the corrections are $O(a^2)$, in entries of order $j/\sqrt{H}$. By Stirling's formula the logarithm of the multinomial probability lies between $-O(aL + a^2)$ and $0$: the uncorrected floors contribute nonpositive terms to $\sum n_i\ln(n_i/(j\pi_i))$, and the two corrected entries cost $O(a^2)$. Let $X_M$ now count proper partitions of $V(M)$ with this histogram. Then
\begin{equation}\label{eq:v4-cM}
c_M := \frac{w_M}{\Exp_p[X_M]}, \qquad 1 \le c_M \le e^{L^4}
\end{equation}
for large $n$, and all classes have size $(1 + o(1))s$. If $\gamma H \ge 2$, both corrected sizes are below $s + \gamma H$, and the multiplicities $n_i$ satisfy
\begin{equation}\label{eq:v4-tail}
\sum_{i > s + \gamma H}in_i \le aj\,\Prob_\pi(i > s + \gamma H) \le 3n\,e^{-\gamma^2H/2} .
\end{equation}
For $\gamma \le 1.2$ this uses the exponential moment of Lemma~\ref{lem:v4-saddle} with $t = \gamma$. For larger $\gamma$ complete the same square, using $s' \le s$, $\gamma \le 2$ whenever the sum is nonempty, and $e^{0.01\gamma}/0.999 < 1.04$. There is no additive rounding error. Finally, for the sizes $t_1, \dots, t_k$ of all classes, labels included, and averages over these $k$ classes,
\begin{equation}\label{eq:v4-histmom}
\begin{gathered}
\overline{e^{4q(s - t_j)_+}} \le 5, \qquad \overline{(t_j - s)_+} \le 0.52\sqrt{H},\\
\frac{1}{k}\sum_{\text{residual }j}e^{t(t_j - s)_+} \le 1 + 1.05\,e^{Ht^2/2} \quad (0 \le t \le 1.2) .
\end{gathered}
\end{equation}
The first bound uses $1 + 1.04e^{8/H} < 5$. The second uses $\Exp_\pi[(i - s')_+] \le \frac{1}{2}\sqrt{1.01H}$, and the labels add at most $(1 + o(1))\nu(2H + 1.1)$. The corrected entries cost $o(1)$ in each average.

% =====================================================================
\section{Replacing a Random Partition by Independent Deletions}
\label{sec:v4-replace}
% =====================================================================

When a random partition is planted, the edges inside its classes are deleted. These deletions are dependent, and at bounded $H$ they create too many new labels for the crude bound of Section~\ref{sec:v3-twolayer}. We compare them with independent deletions, inside the expectation of a reciprocal power of the matching sum.

The next lemma compares two ways of deleting the same pairs. A \emph{row} is a uniform random assignment of named vertices to the slots of a fixed partition. A \emph{hit} is an active pair whose two names land in one class. A \emph{pin} is a prescribed name-slot pair. The function $K$ is, in the application, a negative power of the matching sum, so it drops when an edge is deleted, but only by a small relative amount $h_e$. Part~(1) removes a few pins. Part~(2) says that replacing every hit by an independent bit with the same marginal multiplies $\Exp[K]$ by $1 + o(1)$, provided that a mixed second difference is at most a constant times the product of the two one-step drops.

\subsection{Relative Replacement}

\begin{lemma}[Relative replacement]\label{lem:v4-replace}
Fix a graph on $[n]$ with edge set $E$. Take one or two independent uniform permutations (\emph{rows}), each assigning a specified set of $v \ge n/2$ vertices (\emph{names}) bijectively to slots in fixed classes of size at most $a = L^{O(1)}$. In each row activate any fixed set of eligible pairs of $E$. An active pair is \emph{hit} if its two names occupy a common class; its marginal in a row with class sizes $t_j$ is $f = \sum_jB_{t_j}/B_v$. In addition, pairs may be deleted by independent bits with arbitrary probabilities, independent of the permutations. The deletion set is the union of all hits and all bit deletions, and a pair may occur in both rows.

Let $K : 2^E \to (0, \infty)$ and let $0 \le h_e \le 1$ be deterministic weights with
\begin{equation}\label{eq:v4-weights}
\sum_{e \in E}h_e \le n^{1.06}, \qquad \Delta := \max_v\sum_{e \ni v}h_e \le n^{0.61},
\end{equation}
such that for every $\mathsf{S} \subseteq E$ and $e \in E$
\begin{equation}\label{eq:v4-onestep}
0 \le \nabla_eK(\mathsf{S}) := K(\mathsf{S}) - K(\mathsf{S} \cup \{e\}) \le h_eK(\mathsf{S}) .
\end{equation}
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item Condition on everything except one row. For $r \le 2n^{1/4}$ prescribed name-slot pairs in this row (\emph{pins}), compatible in the sense that their names are distinct and their slots are distinct, let $K_{\mathrm{omit}}$ be the value of $K$ if all tests of this row that involve a pinned name are omitted. Then
\begin{equation}\label{eq:v4-pin}
\Exp[K_{\mathrm{omit}} \mid \mathrm{pins}] \le \Bigl(1 - \frac{r^2}{v} - \frac{10ra\Delta}{v - 2r - 1}\Bigr)^{-1}\Exp[K] .
\end{equation}
\item Suppose in addition that for an absolute constant $C_{\mathrm{mix}}$, every $\mathsf{S} \subseteq E$, and all distinct $e, g \in E$
\begin{equation}\label{eq:v4-mixed}
|\nabla_eK(\mathsf{S} \cup \{g\}) - \nabla_eK(\mathsf{S})| \le C_{\mathrm{mix}}h_eh_gK(\mathsf{S}) .
\end{equation}
Then replacing every active hit by a separate independent bit with the marginal of its row changes $\Exp[K]$ by a factor $1 + O(a^2n^{-2}\Delta\sum_eh_e) = 1 + o(1)$. Given at most $n^{1/4}$ compatible pins in each row, the conditional expectation of $K$ is at most $1 + o(1)$ times the unrestricted expectation with independent bits.
\end{enumerate}
All estimates are uniform in the graph, the active sets, and the bit probabilities.
\end{lemma}

\begin{proof}
(1)~Let $r \ge 1$. As $v \ge n/2$ and $r \le 2n^{1/4}$, all denominators below are $(1 - o(1))v \ge n/3$. Start from the law with the pins, and choose uniformly random distinct target slots for the pinned names. The probability that some target is a prescribed slot is at most $r^2/v$. Otherwise swap the contents of the prescribed slots with those of the targets. For fixed targets this is a bijection between the remaining assignments, so the result is a uniform assignment conditioned on the targets. Omitted target choices may be discarded in a lower bound for $\Exp[K]$.

By~\eqref{eq:v4-onestep} and telescoping, the loss relative to the old value of $K_{\mathrm{omit}}$ is at most the sum of the weights of the new hits that involve moved names. We bound the conditional expectation of this sum given the old assignment. For each of the $r$ pins there are six cases.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item \emph{The pinned name against an unmoved name.} The cost is at most $a\Delta/(v - 2r - 1)$, since each neighbour has at most $a$ possible targets.
\item \emph{The pinned name against another pinned name.} The same bound holds, by sampling pairs of targets.
\item \emph{A displaced name, moved into a prescribed slot, against the fixed names already in that class.} The same bound holds, since the identity of the displaced name was uniform.
\item \emph{Two displaced names.} The same bound holds, by sampling without replacement, with at most $a$ such neighbours.
\item \emph{A displaced name against its own pin.} The cost is at most $\Delta/(v - r)$ on averaging.
\item \emph{A displaced name against all other pins together.} The cost is at most $a\Delta/(v - 2r - 1)$, conditionally on its original slot and name.
\end{enumerate}
Each bound is uniform in the old assignment, so no correlation with $K$ has to be estimated. Together they are at most $10ra\Delta/(v - 2r - 1)$, which gives~\eqref{eq:v4-pin}. Including incident hits on the left side only decreases it.

(2)~Consider one replacement. Omit the test of the pair $e = xy$ in one row, and let $\mathsf{S}$ be the resulting deletion set, which includes $e$ if $e$ is deleted by another source. The expectation after the replacement minus the expectation before is
\begin{equation}\label{eq:v4-onerep}
f\bigl\{\Exp[\nabla_eK(\mathsf{S}) \mid e\text{ hit}] - \Exp[\nabla_eK(\mathsf{S})]\bigr\} .
\end{equation}
Let $f > 0$. Couple the unconditioned row with the row in which $e$ is hit as follows. Choose a uniform ordered pair of slots in a common class, swap $x$ into the first slot, and then swap $y$ into the second (following its position after the first swap). For fixed targets each output has exactly $v(v - 1)$ preimages. At most four names move: $x$, $y$, and the displaced names $w_1$, $w_2$.

Condition on the original slots of $x, y$, on the targets, and on $w_1, w_2$. Outside these at most four slots the assignment remains uniform, and if all hits involving moved names are omitted, the two permutations have the same deletion set. By~\eqref{eq:v4-mixed}, in either permutation the decrement $\nabla_eK$ differs from its value on this common background by at most
\begin{equation}\label{eq:v4-background}
C_{\mathrm{mix}}h_eK_{\mathrm{omit}}\sum_{\substack{g \ne e\\ g\text{ hit, involving a moved name}}}h_g .
\end{equation}
The pair $e$ itself is excluded from the sum. The other pairs are of three kinds.
\begin{itemize}[nosep]
\item \emph{$x$ or $y$ with an unmoved name.} Take the neighbour and its slot as a fifth pin, omit its incident tests as well, and apply~\eqref{eq:v4-pin}. Each neighbour has at most $a$ eligible slots among at least $v - 4$. The cost is $O(a\Delta/n)\Exp[K(\mathsf{S})]$.
\item \emph{$w_1$ or $w_2$ with an unmoved name.} The same bound holds conditionally on their identities.
\item \emph{Two moved names.} The possible pairs are $xw_1, xw_2, yw_1, yw_2, w_1w_2$. Apply~\eqref{eq:v4-pin} with the moved names as pins, and average over the identities of $w_1, w_2$, which are uniform without replacement outside $\{x, y\}$. Since $\sum_eh_e \le \frac{1}{2}n\Delta$, each pair costs $O(\Delta/n)\Exp[K(\mathsf{S})]$. The pair $w_1w_2$ is \emph{always} hit in the unconditioned row when both names are present, because they occupied the selected slots of one class. Its cost is small because its weight is small on average, not because a hit is unlikely.
\end{itemize}
If original and target slots coincide in part, we list the \emph{distinct} occupants of these slots, always including $x$ and $y$, even when one of them does not move; the list is then shorter and the same bounds apply. So~\eqref{eq:v4-onerep} is $O(fh_ea\Delta/n)\Exp[K(\mathsf{S})]$. The expectation with an independent bit is at least $(1 - fh_e)\Exp[K(\mathsf{S})]$. As $f = O(a/n)$, the relative errors of all replacements in both rows add up to
\[
O\Bigl(\frac{a^2}{n^2}\,\Delta\sum_eh_e\Bigr) \le n^{-0.33 + o(1)} .
\]
Only the discrepancies~\eqref{eq:v4-onerep} are added; the factors $1 - fh_e$ are part of the independent expectation. All intermediate configurations are of the form allowed in the lemma. For the last claim remove the pins with~\eqref{eq:v4-pin}, one row after the other, before replacing the hits.
\end{proof}

Since the pin bound is an upper bound, it survives averaging over any distribution on at most $n^{1/4}$ pins. This is how partial assignments are summed in Section~\ref{sec:v4-pairs}.

\subsection{The Reciprocal of the Matching Sum}

Fix a base graph $G_+$. Consider the labels available in $G_+$ and those labels that contain exactly one edge of $G_+$; the latter become available when this edge, their \emph{unique defect}, is deleted. We ignore all other labels, call this the \emph{artificial menu}, and write $R_1(\mathsf{S})$ for the auxiliary sum~\eqref{eq:v4-aux} over it after the edges in $\mathsf{S}$ are deleted. Fix a floor $\mathsf{B} > 0$ and $i \in \{1, 2\}$, and put
\begin{equation}\label{eq:v4-K}
K(\mathsf{S}) := (R_1(\mathsf{S}) + \mathsf{B})^{-i}, \qquad
u_e := \sum_{W\text{ with unique defect }e}P_{|W|}, \qquad h_e := \min(1, 2u_e) .
\end{equation}

\begin{lemma}[Mixed differences]\label{lem:v4-mixed}
For the function~\eqref{eq:v4-K}, the conditions~\eqref{eq:v4-onestep} and~\eqref{eq:v4-mixed} hold for all $\mathsf{S}$, with $C_{\mathrm{mix}} = 8$.
\end{lemma}

\begin{proof}
Fix $\mathsf{S}$ and distinct $e, g \notin \mathsf{S}$, and define the relative increments
\begin{align*}
\Delta_e &:= \frac{R_1(\mathsf{S} \cup \{e\}) - R_1(\mathsf{S})}{R_1(\mathsf{S}) + \mathsf{B}}, \qquad
\Delta_g := \frac{R_1(\mathsf{S} \cup \{g\}) - R_1(\mathsf{S})}{R_1(\mathsf{S}) + \mathsf{B}},\\
\Delta_{eg} &:= \frac{R_1(\mathsf{S} \cup \{e, g\}) - R_1(\mathsf{S} \cup \{e\}) - R_1(\mathsf{S} \cup \{g\}) + R_1(\mathsf{S})}{R_1(\mathsf{S}) + \mathsf{B}} .
\end{align*}
Two labels with the same unique defect intersect, so a matching contains at most one label from each such group. By Lemma~\ref{lem:v4-insert} the insertion of a label $W$ into a matching multiplies the weight by at most $e^{P_{|W|}} - 1$. Removing the label with defect $e$ from the matchings counted in $\Delta_e$, and using $1 + \sum(e^{P_{|W|}} - 1) \le \prod e^{P_{|W|}}$, we get $\Delta_e \le e^{u_e} - 1$ and likewise $\Delta_g \le e^{u_g} - 1$. The numerator of $\Delta_{eg}$ is the sum of $w_M$ over the matchings that contain exactly one label with defect $e$ and exactly one with defect $g$. Removing the label with defect $g$ preserves the cutoff and maps each of them to a matching $M'$ counted in $\Delta_e$. This map is many-to-one: the preimages of $M'$ are the matchings $M' \cup \{W\}$ with a label $W$ of defect $g$, so their weights add up to at most $w_{M'}\sum_{W:\,g}(e^{P_{|W|}} - 1) \le (e^{u_g} - 1)w_{M'}$. The denominators are the same. Hence
\begin{equation}\label{eq:v4-link}
0 \le \Delta_{eg} \le (e^{u_g} - 1)\,\Delta_e, \qquad\text{and by symmetry}\qquad \Delta_{eg} \le (e^{u_e} - 1)\,\Delta_g .
\end{equation}

Let $\phi(t) := (1 + t)^{-i}$ for $t \ge 0$. Then $|\phi'| \le 2$, $|\phi''| \le 6$, and
\[
\nabla_eK(\mathsf{S}) = K(\mathsf{S})\bigl(1 - \phi(\Delta_e)\bigr), \qquad
\nabla_eK(\mathsf{S} \cup \{g\}) = K(\mathsf{S})\bigl(\phi(\Delta_g) - \phi(\Delta_e + \Delta_g + \Delta_{eg})\bigr) .
\]
The first identity gives $0 \le \nabla_eK \le (1 - e^{-iu_e})K \le h_eK$, which is~\eqref{eq:v4-onestep}. Subtracting,
\begin{equation}\label{eq:v4-mixedbound}
\begin{aligned}
&\frac{|\nabla_eK(\mathsf{S} \cup \{g\}) - \nabla_eK(\mathsf{S})|}{K(\mathsf{S})}\\
&\qquad\le \bigl|\phi(0) - \phi(\Delta_e) - \phi(\Delta_g) + \phi(\Delta_e + \Delta_g)\bigr| + \bigl|\phi(\Delta_e + \Delta_g) - \phi(\Delta_e + \Delta_g + \Delta_{eg})\bigr|\\
&\qquad\le 6\Delta_e\Delta_g + 2\Delta_{eg} .
\end{aligned}
\end{equation}
Suppose first that $u_e, u_g \le \frac{1}{2}$. Then $e^{u} - 1 \le 2u$ for both, so $\Delta_e \le h_e$ and $\Delta_g \le h_g$, and~\eqref{eq:v4-link} gives $\Delta_{eg} \le h_eh_g$. The right side of~\eqref{eq:v4-mixedbound} is at most $8h_eh_g$. If one of the weights is $1$, say $h_e = 1$, use the symmetry of the mixed difference: both $\nabla_gK(\mathsf{S})$ and $\nabla_gK(\mathsf{S} \cup \{e\})$ lie in $[0, h_gK(\mathsf{S})]$, so their difference is at most $h_gK(\mathsf{S}) = h_eh_gK(\mathsf{S})$. If $e$ or $g$ already belongs to $\mathsf{S}$, the mixed difference is zero.
\end{proof}

The link~\eqref{eq:v4-link} is needed when $u_e, u_g \le \frac{1}{2}$. There the one-step bounds alone give only $\Delta_{eg} = O(\min(h_e, h_g))$, and not the product $h_eh_g$ required in~\eqref{eq:v4-mixed}. If one of the weights is $1$, the one-step bound for the other pair suffices.

\subsection{Good Graphs and Rare Creations}

Let $e_G(W)$ be the number of edges of $G$ inside $W$, let $\mathsf{r} := L^5/n$, and put, with sums over candidate labels $W$ of the three sizes,
\begin{equation}\label{eq:v4-tests}
\mathcal{D}_v(G) := \sum_{W \ni v,\ e_G(W) \le 1}P_{|W|}, \qquad
\mathcal{C}(G) := \sum_WP_{|W|}\,\mathsf{r}^{(e_G(W) - 2)_+} .
\end{equation}
The graph $G$ \emph{passes} if $\mathcal{C}(G) \le n^{1.04}$ and $\max_v\mathcal{D}_v(G) \le n^{0.60}$. Adding an edge to $G$ increases neither $\mathcal{C}(G)$ nor any $\mathcal{D}_v(G)$, because $e_G(W)$ can only grow. So passing is an increasing property of the edge set. Since $\sum h_e \le 2\mathcal{C}$ and $\sum_{e \ni v}h_e \le 2\mathcal{D}_v$, the weights~\eqref{eq:v4-K} of a passing graph satisfy~\eqref{eq:v4-weights}.

\begin{lemma}[Typical graphs pass]\label{lem:v4-pass}
Under $\Prob_{p'}$ with $p \le p' \le p + O(pa/n)$, the stronger bounds $\mathcal{C}(G) \le n^{1.02}$ and $\max_v\mathcal{D}_v(G) \le n^{0.56}$ hold whp. For $u, u' \in \mathcal{L}$ with $u \ge u'$ the sum of the joint availability probabilities over ordered pairs of distinct sets of sizes $u, u'$ with at least two common vertices is at most
\begin{equation}\label{eq:v4-overlap}
L^{O(1)}\Bigl(\frac{\mu_u\mu_{u'}}{n^2} + \mu_u\,n^{-\bfone_{u = u'}}\Bigr) .
\end{equation}
\end{lemma}

\begin{proof}
Expanding the binomial probabilities relative to absence, bounding the first two edges by a power of $L$ and summing the others with $(1 + O(\mathsf{r}))^{B_a}$, we get $\Exp[\mathcal{C}(G)] \le n^{1 + \kappa + o(1)}$ from~\eqref{eq:v4-pricebounds}. For~\eqref{eq:v4-overlap}, given the first set the term with $h$ common vertices is $\binom{u}{h}\binom{n - u}{u' - h}e^{-q(B_{u'} - B_h)}$. The ratio of consecutive terms,
\[
\frac{(u - h)(u' - h)e^{qh}}{(h + 1)(n - u - u' + h + 1)},
\]
is below $n^{-0.3}$ for $h \le a/3$ and above $n^{0.3}$ from $2a/3$ up to the endpoint. In between, the term is at most $\mu_{u'}(O(a^2)/n)^he^{qB_h}$, which is $\mu_{u'}e^{-\Omega(aL)}$. At the top there is containment or one replacement. Allowing one edge in each set costs a power of $L$. Pairs of sets with one common vertex are independent and have relative frequency $O(a^2/n)$. Hence $\Exp[\sum_v\mathcal{D}_v^2] \le n^{1 + 2\kappa + o(1)}$, including the diagonal by~\eqref{eq:v4-pricebounds}, and the claim follows from Markov's inequality.
\end{proof}

When~\eqref{eq:v4-overlap} is weighted by prices, the last term contributes at most $n^{2\kappa + o(1)}$, since $\mu_uP_{u'} \le n^{\kappa + o(1)}$ for $u > u'$.

We next bound the creation of labels by one random partition. Fix a base graph and a uniform partition $\Pi$ of $V(M)$ with the rounded histogram. For a set of prescribed edges to be erased, each nontrivial component must lie in one class. If the components have $h_1, h_2, \dots$ vertices and $|\mathbf{h}| := \sum h_i \le a$, the probability of this is at most
\begin{equation}\label{eq:v4-envelope}
\frac{\prod_ih_i!\,\Psi_{h_i}}{(v_0)_{|\mathbf{h}|}}, \qquad \Psi_h := n\binom{d}{h}\ \ (2 \le h \le d), \qquad \Psi_h := 0\ \ (h > d),
\end{equation}
by assigning components to classes and submultiplicativity of falling factorials. In addition every edge may be thinned independently with probability at most $\mathsf{r}$. For a set $E'$ of edges inside a candidate label let $\mathrm{A}(E')$ be the right side of~\eqref{eq:v4-envelope} for its components, $\mathrm{A}(\emptyset) := 1$, and
\begin{equation}\label{eq:v4-Env}
\Env(E') := \sum_{E'' \subseteq E'}\mathsf{r}^{|E''|}\,\mathrm{A}(E' \setminus E'') ,
\end{equation}
which bounds the probability that all of $E'$ is erased. These bounds do not depend on $M$. Now let the base graph pass. By Lemma~\ref{lem:v4-replace}, the expectation of $K$ over the assignments realising a prescribed event of this type is at most its uniform probability times $(1 + o(1))$ times the expectation of $K$ with independent bits. (If the event also prescribes some of the bits, forcing these extra erasures can only decrease $K$.) Write $E_W := E(G_+[W])$ and consider the sums over $W$, with multiplier $P_{|W|}$, of
\begin{equation}\label{eq:v4-threeenv}
\bfone_{|E_W| \ge 2}\Env(E_W), \qquad
\sum_{\emptyset \ne E' \subseteq E_W}\Env(E')\,\mathsf{r}^{(|E_W \setminus E'| - 2)_+}, \qquad
\sum_{\substack{\emptyset \ne E' \subseteq E_W\\ |E_W \setminus E'| \le 1}}\Env(E') .
\end{equation}
After averaging over the erasures they bound the following conditional expectations given $G_+$: the total price of the labels created by erasing at least two edges, the increase of $\mathcal{C}$, and, simultaneously for all $v$, the increase of $\mathcal{D}_v$, respectively. If each of these quantities is multiplied by $K$ inside the expectation, the bounds hold up to one common factor, namely $1 + o(1)$ times the expectation of $K$ with independent bits.

\begin{lemma}[Rare creations]\label{lem:v4-envelopes}
Under $\Prob_{p'}$ with $p \le p' \le p + O(pa/n)$, the first sum in~\eqref{eq:v4-threeenv} has expectation at most $n^{-1 + 3\kappa + o(1)}$, and the other two have expectation at most $n^{\kappa + o(1)}$.
\end{lemma}

\begin{proof}
Let $z := p/(1 - p)$. For $|W| = u$ the relative weight of a connected component with $h$ vertices, summed over its possible graphs with odds $z + O(\mathsf{r})$, is at most a constant times
\begin{equation}\label{eq:v4-activity}
\binom{u}{h}\frac{h!\,\Psi_h}{v_0^h}\,e^{(q + O(\mathsf{r}))B_h} .
\end{equation}
Disjoint components are summed by the exponential series, since $(v_0)_{|\mathbf{h}|} = (1 + o(1))v_0^{|\mathbf{h}|}$. For $h = 2$ the weight is $n^{-1 + o(1)}$. For $3 \le h < 0.85s$ the weights sum to $n^{-2 + o(1)}$, by convexity of $L + h(-L + 2\ln a + O(1) + \frac{qh}{2})$. For $h = d - j \ge 0.85s$ use $\mu_h \ge \mu_dn^{0.6j}$, $\binom{u}{h}\binom{d}{h} \le a^{2j + 3}$, and~\eqref{eq:v4-kappa}; the sum is at most $n^{1 + 2\kappa + o(1)}/\mu_d \le n^{-2 + 2\kappa + o(1)}$. A single thinned edge has weight $O(a^2\mathsf{r})$. A creation from at least two edges involves two factors of the first kind (or two thinned edges) or a larger component, so with~\eqref{eq:v4-pricebounds} the expected total price is at most $n^{1 + \kappa + o(1)}n^{-2 + 2\kappa + o(1)}$. For the other two sums at least one edge is erased, which costs $n^{-1 + o(1)}$, and further edges may be present; their weight is a power of $L$ as in Lemma~\ref{lem:v4-pass}.
\end{proof}

We call a graph \emph{strong} if it satisfies the bounds of Lemma~\ref{lem:v4-pass}, the first sum in~\eqref{eq:v4-threeenv} is at most $n^{-0.3}$, and the other two are at most $n^{0.1}$. A typical graph is strong. Fix a strong base graph. Relative to the average of $K$ under independent bits, two errors are $o(1)$. Graphs that fail to pass after the deletions of one row contribute $o(1)$, by Markov's inequality and Lemma~\ref{lem:v4-envelopes}. Replacing the artificial menu by the labels actually created costs $o(1)$ as well, because the creations from two or more edges have total expected price $o(1)$, again by Lemma~\ref{lem:v4-envelopes}. The comparison of the two averages is Lemma~\ref{lem:v4-replace}.

Two further facts will be used. First, for \emph{independent} thinning at rate at most $\mathsf{r}$ and \emph{any} passing base graph, the averages of $(R + \mathsf{B})^{-i}$ and of $K$ differ by a relative $o(1)$: the expected total price of the creations from at least two edges is at most $\mathsf{r}^2\mathcal{C} = o(1)$, and conditioning on the required deletions can only lower $K$. So no uniform bound on such creations by two random rows is needed. Secondly, consider \emph{reverse sampling}. Generate $G \sim G(n, p)$ and add each missing pair independently with probability $(p_+ - p)/(1 - p)$, where $0 \le p_+ - p = O(pa/n)$. Then whp \emph{every} graph between $G$ and the resulting graph is strong. For the monotone tests this is clear. In the envelopes replace every requirement that a pair is present by its presence in the upper graph, and every requirement that it is absent by its absence in the lower graph. These events are independent for distinct pairs, with relative odds $p_+/(1 - p) = z + O(\mathsf{r})$, which Lemma~\ref{lem:v4-envelopes} allows. In particular this holds if the additions are suppressed on the pairs of an adaptively chosen matching.

\subsection{Change of Measure}
\label{subsec:v4-measure}

For $i = 1, 2$ let $M_i$ be a matching with $|M_i| \le m_0$, and let $\Pi_i$ be a partition of $V_i := V(M_i)$ with the rounded histogram. Let $\mathcal{B}_i$ be the set of pairs inside the labels of $M_i$, $\mathcal{V}_i := \binom{V_i}{2}$, $U_i \subseteq \mathcal{V}_i$ the set of pairs inside classes of $\Pi_i$, and $f_i := |U_i|/|\mathcal{V}_i|$. Deleting a pair with probability $f_i$ lowers the density. We choose an exponential tilt $\theta_i$ which raises it so that the two effects cancel on a single row. With
\begin{equation}\label{eq:v4-theta}
\lambda(t) := 1 - p + pe^t, \qquad p(t) := \frac{pe^t}{\lambda(t)}, \qquad \theta_i := -\ln\Bigl(1 - \frac{f_i}{1 - p}\Bigr) = \frac{f_i}{1 - p} + O(f_i^2)
\end{equation}
we have $p(\theta_i)(1 - f_i) = p$ exactly. Let $\mathsf{B} := e^{L^{10}}$ and
\begin{equation}\label{eq:v4-Y}
\mathcal{W}_i := \frac{\exp(\theta_ie(G[V_i]))}{\lambda(\theta_i)^{|\mathcal{V}_i| - |U_i|}}, \qquad
Y := \bfone_{\{G\text{ passes}\}}\sum_{\substack{M\text{ available}\\ |M| \le m_0}}\frac{\mathcal{W}_M\,c_M\,X_M}{R + \mathsf{B}} ,
\end{equation}
where $\mathcal{W}_M$ is the weight belonging to $M$. If $Y > 0$, then $\chi(G) \le k$.

Let $p_+ := p(20a/n)$, which for large $n$ exceeds all single and double tilts, and note that $1 - p/p_+ \le \mathsf{r}$. For a set $\mathcal{B}_0$ of pairs let $\Exp_{+ \mid \mathcal{B}_0}$ denote expectation for a base graph of density $p_+$ conditioned on the absence of $\mathcal{B}_0$. To force the partitions $\Pi_i$, first thin the edges outside $\mathcal{B}_0 := \bigcup_i\mathcal{B}_i$ independently to density $p(\sum_{i : e \in \mathcal{V}_i}\theta_i)$, and then erase the edges hit by the rows. All thinning rates are at most $\mathsf{r}$. If the hits are replaced by independent bits, the density off $\mathcal{B}_0$ becomes exactly $p$ for one row and $p + O(pa^2/n^2)$ for two rows. In the independent artificial average the latter may be replaced by $p$ at relative cost $1 + o(1)$, changing one bit at a time and using $\sum h_e \le n^{1.06}$. Let $\Exp_{\mathrm{thin}}$ denote expectation over independent thinning of the base graph to density exactly $p$ off $\mathcal{B}_0$: each edge is deleted with probability $1 - p/p_+$, and $\mathsf{r}$ is only an upper bound for this probability. For every function $\Upsilon$ of the thinned graph, possibly depending on the base graph,
\begin{equation}\label{eq:v4-reverse}
(1 - p)^{|\mathcal{B}_0|}\,\Exp_{+ \mid \mathcal{B}_0}\Exp_{\mathrm{thin}}[\Upsilon] = \Exp_p\bigl[\bfone_{\{\mathcal{B}_0\text{ absent}\}}\,\Exp_{\mathrm{reverse}}[\Upsilon]\bigr],
\end{equation}
where on the right edges are added independently outside $\mathcal{B}_0$ by reverse sampling. The conditioning on $\mathcal{B}_0$ has to be kept: the factor $(1 - p)^{|\mathcal{B}_0|}$ may not be cancelled against an unconditioned graph of density $p_+$.

\begin{lemma}[First moment]\label{lem:v4-first}
For every integer $k$ in the band and every floor $\mathsf{f} = \mathsf{f}(n) > 0$ in place of $\mathsf{B}$, $\Exp_p[Y] = \Exp_p[R/(R + \mathsf{f})] + o(1)$.
\end{lemma}

\begin{proof}
For fixed $M$ and $\Pi$ the integral over the edges is $(1 - p)^{|\mathcal{B}_1| + |U_1|}$ times the expectation just described, of the reciprocal and the indicator of passing. Summing the factor $(1 - p)^{|U_1|}$ over $\Pi$ against $c_M$ gives $w_M$, with $\Pi$ uniform. For the lower bound restrict to strong base graphs; Lemmas~\ref{lem:v4-replace}, \ref{lem:v4-mixed}, and~\ref{lem:v4-envelopes} bound the remaining average from below by $(1 - o(1))\Exp_{\mathrm{thin}}[(R + \mathsf{f})^{-1}]$. By~\eqref{eq:v4-reverse} and the simultaneous statement on reverse sampling,
\begin{equation}\label{eq:v4-firstlower}
\Exp_p[Y] \ge \Exp_p[R/(R + \mathsf{f})] - o(1) .
\end{equation}
Here one event of probability $1 - o(1)$ serves for all matchings, and the normalised sum is at most $1$. For the upper bound drop the creations from at least two edges, require a passing base graph, and apply the same steps.
\end{proof}

For two rows put $w := |V_1 \cap V_2|$, $\mathcal{B}_0 = \mathcal{B}_1 \cup \mathcal{B}_2$, and
\begin{equation}\label{eq:v4-incid}
\mathsf{h}_i := |\mathcal{B}_0 \cap \mathcal{V}_i|, \qquad \mathsf{c}_i := |U_i \cap \mathcal{V}_{3 - i}|, \qquad
\Xi := |U_1 \cap U_2| + |U_1 \cap \mathcal{B}_0| + |U_2 \cap \mathcal{B}_0| .
\end{equation}
Pairs in $\mathcal{B}_1 \cap \mathcal{B}_2$ are not counted in $\Xi$; they enter $|\mathcal{B}_0|$ once.

\begin{lemma}[Edge factor]\label{lem:v4-edge}
After the factor $(1 - p)^{|\mathcal{B}_0| + |U_1| + |U_2|}$ is extracted, the logarithm of the edge factor of a pair is at most
\begin{equation}\label{eq:v4-edge}
\Bigl(q + O\Bigl(\frac{pa}{n}\Bigr)\Bigr)\Xi + zf_1f_2B_w - z\bigl(f_2\mathsf{c}_1 + f_1\mathsf{c}_2 + f_1\mathsf{h}_1 + f_2\mathsf{h}_2\bigr) + o(1), \qquad z = \frac{p}{1 - p} .
\end{equation}
\end{lemma}

\begin{proof}
No pair lies in all three of $U_1$, $U_2$, $\mathcal{B}_0$. Let $\mathcal{E} := \mathcal{B}_0 \cup U_1 \cup U_2$ and $\Lambda := \ln\lambda$. The logarithm is $q\Xi$ plus the sum of $\Lambda$ of the total field over the free pairs, minus the logarithms of the two denominators in~\eqref{eq:v4-Y}. This equals
\begin{multline*}
q\Xi + \bigl[\Lambda(\theta_1 + \theta_2) - \Lambda(\theta_1) - \Lambda(\theta_2)\bigr]\bigl(B_w - |\mathcal{E} \cap \mathcal{V}_1 \cap \mathcal{V}_2|\bigr)\\
- \sum_{i = 1, 2}\Lambda(\theta_i)\bigl(\mathsf{h}_i + \mathsf{c}_{3 - i} - |U_i \cap \mathcal{B}_0| - |U_1 \cap U_2|\bigr) .
\end{multline*}
The double field contributes $p(1 - p)\theta_1\theta_2B_w + O(pa^3/n) = zf_1f_2B_w + o(1)$. Doubly counted incidences cost $O(pa\Xi/n)$ and quadratic errors $O(pa^3/n)$. This also holds if $M_1$ and $M_2$ share labels.
\end{proof}

Call the two full partitions (labels included) \emph{near} if intersections of size at least $0.85s$ cover more than $(1 - \delta)n$ vertices, $\delta := \frac{1}{10}$, and \emph{far} otherwise. In Section~\ref{sec:v4-pairs} we show that for far pairs and a passing base graph the average over $\Pi_1, \Pi_2$ of the exponential of~\eqref{eq:v4-edge} times the reciprocal is at most
\begin{equation}\label{eq:v4-far}
(1 + o(1))\,\Exp_{\mathrm{thin}}\bigl[(R + \mathsf{B})^{-2}\bigr] + e^{-n^{0.12}}\bigl(R(G_+) + \mathsf{B}\bigr)^{-2},
\end{equation}
and that near pairs contribute $o(1)$ to $\Exp_p[Y^2]$. For a base graph that does not pass, the summand is zero by monotonicity. To absorb the last term of~\eqref{eq:v4-far}, apply Jensen's inequality to the logarithm of the reciprocal: on a passing graph the expected logarithmic loss is at most $2(\mathsf{r} + \mathsf{r}^2)\mathcal{C} \le n^{0.06}$, so the independent average is at least $e^{-n^{0.06}}(R(G_+) + \mathsf{B})^{-2}$. Applying~\eqref{eq:v4-reverse} and then enlarging to all base graphs, we get
\begin{equation}\label{eq:v4-second}
\Exp_p[Y^2] \le \Exp_p\Bigl[\Bigl(\frac{R}{R + \mathsf{B}}\Bigr)^2\Bigr] + o(1) .
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:v4-compare}, given~\eqref{eq:v4-far} and the bound for near pairs]
The upper bound was proved in Section~\ref{subsec:v4-upper}. Let $U := R/(R + \mathsf{B}) \in [0, 1]$. By~\eqref{eq:v4-second}, Lemma~\ref{lem:v4-first}, and $U^2 \le U$, the Cauchy--Schwarz inequality gives $\Prob_p(\chi \le k) \ge \Prob_p(Y > 0) \ge \Exp_p[U] - o(1)$, also if $\Exp_p[U] \to 0$. As $U \to 1$ uniformly on $\{\mathfrak{F}_k^\circ \ge L^{12} - 1\}$, and $\mathfrak{F}_k$ may be replaced by $\mathfrak{F}_k^\circ$ by Lemma~\ref{lem:v4-cutoff}, this is the lower bound in~\eqref{eq:v4-compare}.

For the inclusion of events, write $Y(\mathsf{f})$ for the count~\eqref{eq:v4-Y} with floor $\mathsf{f}$. For $0 < t < \frac{1}{2}$,
\[
\frac{Y(\mathsf{B}) - Y((1 + t)\mathsf{B})}{t} = Y(\mathsf{B})\,\frac{\mathsf{B}}{R + (1 + t)\mathsf{B}} .
\]
Since $\Exp_p[Y(\mathsf{B})] \le 1 + o(1)$, the expectation of the right side differs from $\Exp_p[Y(\mathsf{B})(1 - U)]$ by $O(t)$. The same identity holds with $U$ in place of $Y(\mathsf{B})$. Letting $n \to \infty$ and then $t \downarrow 0$, Lemma~\ref{lem:v4-first} with the floors $\mathsf{B}$ and $(1 + t)\mathsf{B}$ yields $\Exp_p[Y(\mathsf{B})U] = \Exp_p[U^2] + o(1)$. With~\eqref{eq:v4-second} it follows that $\Exp_p[(Y(\mathsf{B}) - U)^2] = o(1)$. Hence the event $\{\mathfrak{F}_k^\circ \ge L^{12} - 1,\ Y(\mathsf{B}) = 0\}$ has probability $o(1)$.
\end{proof}

% =====================================================================
\section{Pairs of Partitions at Bounded \texorpdfstring{$H$}{H}}
\label{sec:v4-pairs}
% =====================================================================

This section proves~\eqref{eq:v4-far} and bounds the near pairs. We fix the matchings $M_1, M_2$ and a passing base graph, and use independent uniform permutations for the two rounded partitions. Write $v_i := |V_i|$. A residual class of one partition meeting a residual class of the other gives an \emph{ordinary} cell, and a residual class meeting a label gives a \emph{mixed} cell. A cell is \emph{large} if it has at least $0.85s$ vertices. Let $q' = q + O(pa/n) \ge q$ dominate the coefficient of $\Xi$ in~\eqref{eq:v4-edge}, and let $\mathrm{a}_h = \mathrm{a}_h(e^{q'} - 1)$ be as in Section~\ref{sec:v3-twolayer}, so $e^{q'B_j} = \sum_h\binom{j}{h}\mathrm{a}_h$, $\mathrm{a}_0 = 1$, $\mathrm{a}_1 = 0$, $\mathrm{a}_2 = e^{q'} - 1$.

\subsection{Cells and the Cancellation}

\begin{lemma}[Cell expansion]\label{lem:v4-cells}
The factor $e^{q'\Xi}$ has a nonnegative expansion over specifications, which record every large ordinary cell exactly and mark subsets of the other cells. If a specification has ordinary mass $\mathsf{M}_0$ and mixed mass $\mathsf{M}_i$ in $V_i$, $i = 1, 2$, its allocation probability, summed over the choices of names and slots, is at most
\begin{equation}\label{eq:v4-alloc}
\frac{(w)_{\mathsf{M}_0}}{(v_1)_{\mathsf{M}_1 + \mathsf{M}_0}(v_2)_{\mathsf{M}_2 + \mathsf{M}_0}}\prod_{\mathrm{ordinary}}\frac{(t)_h(t')_h}{h!}\prod_{\mathrm{mixed}}\binom{u'}{h}(t)_h .
\end{equation}
Here $h$ is the marked size, $t, t'$ are the sizes of the residual classes involved, and $u'$ is the number of vertices of the opposite label in this residue. The coefficient is $e^{q'B_h}$ for a cell that is recorded exactly and $\mathrm{a}_h$ for a marked cell.
\end{lemma}

\begin{proof}
The pairs counted by $\Xi$ lie in ordinary or mixed cells; pairs inside two labels were charged in $\mathcal{B}_0$. Expand $e^{q'B_j} = \sum_h\binom{j}{h}\mathrm{a}_h$ for every cell except the large ordinary ones, and keep for each marked set the information (a flag) whether its cell is large. Different nonempty marks occupy different cells. The flag is determined by the pair of partitions and the mark. So when we relax the exclusions below, each marked set is counted once, and not once for each value of its flag. For the ordinary cells choose disjoint sets of names in $V_1 \cap V_2$, in $(w)_{\mathsf{M}_0}/\prod h!$ ways. The mixed cells use the disjoint sets $V_1 \setminus V_2$ and $V_2 \setminus V_1$, and their choices are bounded by the binomials. Injecting the names into the classes and replacing $(t)_{h + h'}$ by $(t)_h(t)_{h'}$ only increases the count. The probabilities of the prescribed injections give the denominators. Dropping exactness and exclusions gives an upper bound in each summand, and lists of $r$ distinct cells are summed as ordered lists divided by $r!$.
\end{proof}

\begin{lemma}[Small specifications]\label{lem:v4-small}
The specifications with $\mathsf{M}_0 + \mathsf{M}_1 + \mathsf{M}_2 \le n^{1/4}$ contribute to~\eqref{eq:v4-far} at most
\[
(1 + o(1))\,\Exp_{\mathrm{thin}}\bigl[(R + \mathsf{B})^{-2}\bigr] + e^{-n^{0.4}}\bigl(R(G_+) + \mathsf{B}\bigr)^{-2} .
\]
\end{lemma}

\begin{proof}
In a near pair more than $0.9n$ vertices lie in large cells, and at most $2am_0$ of them involve labels. All other large cells are recorded exactly, so no small specification comes from a near pair. We now drop the restriction to far pairs and the remaining exclusions, which is a termwise upper bound.

Replacing the falling factorials in the fraction of~\eqref{eq:v4-alloc} by powers costs a factor $1 + O(n^{-1/2})$, since $v_i, w \ge v_0$. An ordinary mark then costs its numerator and coefficient times $(w/(v_1v_2))^h$, and a mixed mark the factor $v_i^{-h}$. For $h = 2$ the sums over all single marks are
\begin{equation}\label{eq:v4-intensity}
\begin{aligned}
\Lambda_{\mathrm{ord}} &= 2(e^{q'} - 1)|U_1||U_2|\frac{w^2}{v_1^2v_2^2} = zf_1f_2B_w + o(1),\\
\Lambda_{\mathrm{mix}, i} &= (e^{q'} - 1)\frac{2|U_i|}{v_i^2}\sum_{\text{opposite labels}}\binom{u'}{2} = zf_i\mathsf{h}_i + o(1) .
\end{aligned}
\end{equation}
Here we use $\sum\binom{u'}{2} = \mathsf{h}_i$ and the exact identity $e^q - 1 = \frac{p}{1 - p} = z$, so that $e^{q'} - 1 = z + O(pa/n)$. All main terms are $O(pa^2)$, and the errors are $O(pa^3/n) = o(1)$ \emph{in absolute value}. The mixed terms with $h \ge 3$ sum to at most $2m_0n^{-2 + 2\kappa + o(1)}$ by Lemma~\ref{lem:v4-envelopes} and $\mathrm{a}_h \le e^{q'B_h}$, and the ordinary ones to at most
\begin{equation}\label{eq:v4-highcells}
\sum_{h = 3}^dh!\,\Psi_h^2\frac{e^{q'B_h}}{v_0^h} \le n^{-1 + o(1)} + \frac{n^{2 + 2\kappa + o(1)}}{\mu_d} = o(1) .
\end{equation}
The lower part uses the convex bound in the proof of Lemma~\ref{lem:v4-envelopes} with $2L$ in place of $L$, and the upper part uses $h!e^{qB_h}/n^h \le 1/\mu_h$ and $\binom{d}{h} \le a^{d - h}$. The factorials of the lists exponentiate all these sums.

Given the partial injections, the remaining assignments are uniform. The pins change the mean $f_iB_w$ of $\mathsf{c}_i$ by at most $4an^{1/4}$, and a transposition changes $\mathsf{c}_i$ by at most $4a$. By the bounded-difference inequality for the exposure of the remaining names, both $\mathsf{c}_i$ are within $n^{0.8}$ of $f_iB_w$ except with probability $e^{-n^{0.5}}$. After summation over the specifications, this exception costs at most $e^{-n^{0.4}}(R(G_+) + \mathsf{B})^{-2}$, by monotonicity. Otherwise replace $\mathsf{c}_i$ by $f_iB_w$ in the exponent, at a cost of $O(pan^{-0.2}) = o(1)$. Drop the indicator of passing and use the artificial menu, which gives an upper bound. By Lemma~\ref{lem:v4-replace} with the pins, Lemma~\ref{lem:v4-mixed}, and Section~\ref{subsec:v4-measure}, the conditional average of the reciprocal is at most $(1 + o(1))\Exp_{\mathrm{thin}}[(R + \mathsf{B})^{-2}]$. The four groups of terms in the exponent are
\begin{align*}
&zf_1f_2B_w &&\text{(double field)}\\
&-z(f_2 \cdot f_1B_w + f_1 \cdot f_2B_w) &&\text{(cross incidences $\mathsf{c}_1$, $\mathsf{c}_2$)}\\
&-z(f_1\mathsf{h}_1 + f_2\mathsf{h}_2) &&\text{(incidences with labels)}\\
&+\Lambda_{\mathrm{ord}} + \Lambda_{\mathrm{mix}, 1} + \Lambda_{\mathrm{mix}, 2} = zf_1f_2B_w + z(f_1\mathsf{h}_1 + f_2\mathsf{h}_2) + o(1) &&\text{(cells)},
\end{align*}
and they add up to $o(1)$. The individual terms can be of order $pa^2 \asymp HL^2 \to \infty$ (some of them vanish, for instance if a matching is empty); the cancellation is exact at this order, and the remainder is an absolute $o(1)$.
\end{proof}

\subsection{Large Specifications}

\begin{lemma}[Large specifications]\label{lem:v4-large}
The remaining contribution of far pairs to~\eqref{eq:v4-far} is at most $e^{-n^{0.13}}(R(G_+) + \mathsf{B})^{-2}$.
\end{lemma}

\begin{proof}
Bound the reciprocal by its value at the base graph and all factors other than cells by $e^{O(pa^2) + o(1)}$. In~\eqref{eq:v4-alloc} cancel $(w)_{\mathsf{M}_0}$ against $(v_1 - \mathsf{M}_1)_{\mathsf{M}_0}$, which is allowed because $\mathsf{M}_1 \le v_1 - w$, and use $(v_i)_{\mathsf{M}_i} \ge v_0^{\mathsf{M}_i}$. Put $v := v_2 - \mathsf{M}_2 \ge v_0$. Let $g$ be the total size of the large ordinary cells and $t := \mathsf{M}_0 - g$. For far pairs $g \le 0.9n$, and the rows of the large cells are distinct; we keep both facts. Split the denominator as $(v)_g(v - g)_t$, where $v - g \ge 0.099n$. One of three types has total mass above $n^{1/4}/3$: mixed cells, ordinary cells below $0.85s$, or large ordinary cells. For each type we bound the full sum and the tail, and the third type is split at $g = n/H^2$, which makes four subcases. Those in~(i) and~(ii) are negligible by the estimates in Lemma~\ref{lem:v4-envelopes}. The remaining case is a far pair whose large ordinary cells cover $g > n^{1/4}/3$ vertices. If $g \le n/H^2$, the first-moment bound on one cell is enough~(iii). If $g > n/H^2$, the entropy of the selected rows makes the exponent at most $-0.04g$~(iv).

\smallskip\noindent\emph{(i) Mixed cells.} By Lemma~\ref{lem:v4-envelopes}, multiplied by at most $2m_0$ labels, the total weight of one mark is $L^{O(1)}$, so the full sum is $e^{L^{O(1)}}$. A large mass requires at least $n^{1/4}/(3a)$ marks, and the factorial series from there on is at most $e^{-n^{0.2}}$.

\smallskip\noindent\emph{(ii) Ordinary cells that are not large.} We have $(v - g)_t \ge ((v - g)/e)^t$, since the average of the first $t$ logarithmic factors is at least the average of all of them, and by Stirling's formula. Even with an additional factor $e^t$ the marks of size two have total weight $L^{O(1)}$, and those of size $3 \le h < 0.85s$ have total weight $n^{-1 + o(1)}$. So the tail is at most $\exp(L^{O(1)} - n^{1/4}/3)$.

\smallskip\noindent\emph{(iii) Large ordinary cells, $g \le n/H^2$.} Replacing $(v)_g$ by $v^g$ costs at most $\exp(g^2/[2(v - g)]) \le \exp(0.52g/H^2)$. This is at most $e^{0.18L}$ per cell for large $n$, since $a \sim 2HL$ and $1.04/H < 0.18$. By~\eqref{eq:v4-highcells} the weight of one large cell with denominator $v_0^h$ is $n^{-1 + 2\kappa + o(1)}$. So the sum is bounded, and its tail is as for the mixed cells.

\smallskip\noindent\emph{(iv) Large ordinary cells, $g > n/H^2$.} Let there be $r$ cells, with sizes $h$. For fixed $g$ and $r$ there are at most $(n^2a)^r/r!$ choices of cells and sizes, which costs $r(L + O(\ln L))$ in the logarithm since $r \ge n/(aH^2)$. By Stirling's formula the logarithm of the sum is at most
\begin{align}
&-\ln(v)_g + \sum_h\Bigl[\ln h! + q'B_h + 2\ln\binom{d}{h}\Bigr] + r(L + O(\ln L)) \notag\\
&\qquad\le (v - g)\ln\Bigl(1 - \frac{g}{v}\Bigr) + g\ln\frac{n}{v} + \sum_h\Bigl[\frac{h}{2H}(h - s)_+ - 0.8L(s - h)_+ + L - \frac{h}{2H}\Bigr] + o(g) . \label{eq:v4-entropy}
\end{align}
Indeed $-\ln(v)_g = -g\ln v + g + (v - g)\ln(1 - g/v) + O(L)$, and the term $g$ cancels against the terms $-h$ in $\ln h!$. Combine $h\ln(s/n)$ with $qB_h$ by $\frac{qs}{2} = \ln(n/s) + o(1)$. The term $h\ln(h/s)$ is nonpositive for $h \le s$ and $O(H)$ for $h > s$. The binomials cost at most $2(2H + (s - h)_+)\ln a$ per cell; for $h < s$ this is absorbed by reducing $\frac{h}{2H} \ge (0.85 - o(1))L$ to $0.8L$, and $rH\ln a = o(g)$. Changing $q'$ to $q$ costs $O(pa^2g/n) = o(g)$.

For large $n$ we have $g\ln(n/v) \le 0.0004g$ and $\sum_h(L - \frac{h}{2H}) \le 0.016g$, because $h \ge 0.85s$. We drop the terms $-0.8L(s - h)_+$. Let $y := g/n$, and let $t_j$ be the sizes of the $r$ distinct residual classes of the first partition that contain the large cells. Since $h \le t_j$, $h \le a$, and $r \ge g/a$, the positive term in~\eqref{eq:v4-entropy}, divided by $g$, has the following bounds.
\begin{itemize}[nosep]
\item If $H^{-2} < y \le \frac{1}{4}$, take $t_0 := 2\sqrt{\ln H/H} \le 1.2$. By Jensen's inequality and~\eqref{eq:v4-histmom},
\[
\frac{1}{2Hg}\sum_hh(h - s)_+ \le \frac{ar}{2Hgt_0}\ln\Bigl(\frac{k}{r}(1 + 1.05H^2)\Bigr) \le \frac{1 + o(1)}{0.85}\cdot\frac{4\ln H + 0.09}{4\sqrt{H\ln H}} < 0.66 ,
\]
where $k/r \le (1 + o(1))H^2$, and the last expression decreases for $H \ge 6$.
\item If $y > \frac{1}{4}$, sum over all classes of the first partition. The bound is $(1 + o(1))\frac{0.26}{y\sqrt{H}}$, which is below $0.43$ for $\frac{1}{4} < y \le 0.6$ and below $0.18$ for $y > 0.6$.
\end{itemize}
On the other side, with $y' := g/v$,
\[
-\frac{v - g}{g}\ln\Bigl(1 - \frac{g}{v}\Bigr) = \frac{1 - y'}{y'}\ln\frac{1}{1 - y'}
\]
decreases in $y'$. Since $v \ge 0.9996n$ and $y \le 0.9$, it is at least $0.85$, $0.60$, and $0.25$ in the three ranges $y \le \frac{1}{4}$, $\frac{1}{4} < y \le 0.6$, and $0.6 < y \le 0.9$. So~\eqref{eq:v4-entropy} is at most $-0.04g$ for large $n$. Here it is essential to use the list factorial and the average deviation of the selected rows; cutting off the class sizes at a small multiple of $H$ would lose most of the entropy. Summing over $g$ and $r$ costs at most $n^2$. The stretched exponential savings of the three types absorb all full sums and the factors other than cells.
\end{proof}

Lemmas~\ref{lem:v4-small} and~\ref{lem:v4-large} prove~\eqref{eq:v4-far}.

\subsection{Near Pairs}

Call a full partition \emph{admissible} if it consists of a matching $M$ with $|M| \le m_0$ and a partition of $V(M)$ with the rounded histogram.

\begin{lemma}[Near pairs]\label{lem:v4-near}
Let $E(\sigma)$ denote the set of pairs inside the classes of a full partition $\sigma$. For every admissible $\sigma$ and large $n$, the sum over the admissible unordered partitions $\sigma'$ near $\sigma$ satisfies
\begin{equation}\label{eq:v4-nearsum}
\sum_{\sigma'\text{ near }\sigma}e^{-q|E(\sigma') \setminus E(\sigma)|} \le e^{30s} .
\end{equation}
The near pairs contribute $o(1)$ to $\Exp_p[Y^2]$.
\end{lemma}

\begin{proof}
\emph{Orientation.} Order the classes of $\sigma$ arbitrarily, and those of $\sigma'$ so that the trace of the intersection matrix $(m_{ij})$ is maximal, breaking ties deterministically. Large intersections form a partial matching, since $2 \cdot 0.85s > a$. So at most $0.1n$ vertices are off the diagonal. Exchanging two columns shows $m_{ij} \le m_{ii} + m_{jj} \le 2a - 2m_{ij}$, hence $m_{ij} \le \frac{2}{3}a$ for $i \ne j$.

\emph{New pairs.} \emph{Mark} the off-diagonal cells with at least $7$ vertices. Let $h_j, c_j$ be the marked outgoing and incoming totals of row and column $j$, and $d_j, e_j$ the unmarked ones. Put $B' := \sum h_j = \sum c_j$ and $M' := \sum d_j = \sum e_j$, and let $u_j$ and $v_j = u_j - h_j - d_j + c_j + e_j$ be the class sizes; in this proof $u_j$ and $v_j$ always have this meaning. The number of new pairs in column $j$ is $\frac{1}{2}(v_j^2 - \sum_im_{ij}^2)$. The diagonal entry is $v_j - e_j - c_j$, the squares of the marked entries sum to at most $\frac{2}{3}ac_j$, and those of the unmarked entries to at most $6e_j$. So the total number of new pairs is at least
\begin{equation}\label{eq:v4-newpairs}
\sum_j\Bigl[\Bigl(v_j - \frac{e_j + c_j}{2} - 3\Bigr)e_j + \Bigl(\frac{1}{6} - o(1)\Bigr)sc_j\Bigr] .
\end{equation}
The coefficient of $c_j$ is $v_j - \frac{1}{2}(e_j + c_j) - \frac{a}{3}$. Since $e_j + c_j \le v_j$, we have $v_j - \frac{1}{2}(e_j + c_j) \ge \frac{1}{2}v_j$, and $\frac{1}{2} - \frac{1}{3} = \frac{1}{6}$ gives the stated bound because $v_j, a = (1 + o(1))s$. This holds for every column, whatever the size of its diagonal entry.

\emph{Marked cells.} As $qs \sim 2\ln k$, the last term of~\eqref{eq:v4-newpairs} provides a factor $k^{-(1/3 - o(1))B'}$. We spend $k^{-0.29B'}$ on the choice of the marked cells and their vertices, keep $k^{-0.018(c_j + h_j)}$ in each column, and hold $k^{-0.004B'}$ in reserve; this is possible because $0.29 + 2 \cdot 0.018 + 0.004 = 0.33 < \frac{1}{3}$. The choices then sum to at most
\[
\exp\Bigl(k^2\sum_{i \ge 7}(ak^{-0.29})^i\Bigr) = 1 + o(1),
\]
since $7 \cdot 0.29 > 2$. This suffices if $M' = 0$.

\emph{Unmarked vertices.} Let $M' \ge 1$. The unmarked vertices and their destinations can be chosen in at most $M'!\prod_j\binom{u_j - h_j}{d_j}/e_j!$ ways. Put $y := M'/n \le 0.1$ and extract the factor $M'!\,(e^{0.06}M')^{-M'}$. What remains is the product over $j$ of
\begin{equation}\label{eq:v4-column}
\binom{u_j - h_j}{d_j}y^{d_j}\,k^{-0.018(c_j + h_j)}\,\frac{\bigl[e^{0.06}n\,e^{-q(v_j - (e_j + c_j)/2 - 3)}\bigr]^{e_j}}{e_j!} .
\end{equation}

\emph{Light columns, $e_j + c_j \le 0.1s$.} The bracket is at most $k^{-0.89}$. If $d_j = h_j = 0$, it is at most $2se^{q(s - u_j)}/k$, because then $v_j = u_j + c_j + e_j$, and $e^{0.06 + 3q} < 1.76$. Fix the outgoing choices first. At most $M' + B'$ columns have $d_j + h_j > 0$. By~\eqref{eq:v4-histmom} the exponential series over the incoming counts gives at most $\exp(10s + k^{-0.89}(M' + B'))$. Only then relax the constraints on the outgoing choices; they sum to at most $(1 + y)^n \le e^{M'}$.

\emph{Intermediate columns.} Put $\xi := e_j/s$, $\zeta := c_j/s$, $\eta := h_j/s$, and $\gamma := \xi + \zeta > 0.1$. As $\ln n = \ln k + \ln s$, $v_j = (1 + o(1))s$, and the outgoing binomial is at most $2^a$, the logarithm of~\eqref{eq:v4-column} divided by $s\ln k$ is at most
\[
-\xi(1 - \gamma) - 0.018(\zeta + \eta) + o(1) .
\]
If $0.1 < \gamma \le 0.999$, this is at most $-0.001\gamma + o(1) < -0.00009$. If $\gamma > 0.999$ and $\max(\zeta, \eta) \ge 0.001$, it is at most $-0.000018 + o(1)$, as $\gamma \le 1 + o(1)$. In both cases it is below $-0.00001$ for large $n$. The constant $0.000018$ is small, but it multiplies $s\ln k \to \infty$, and any positive constant would do; its size only affects how large $n$ must be. For instance, $v_j$ can be smaller than $s$ by $10\sqrt{HL} = (1 + o(1))\frac{5}{\sqrt{HL}}\,s$, by the construction of the rounded histogram, and since $qs \sim 2\ln k$ this alone raises the exponent by up to $(1 + o(1))\frac{10}{\sqrt{HL}}$. At $H = 6$ the condition $\frac{10}{\sqrt{6L}} \le 0.000018 - 0.00001$ means $L \ge 2.6 \cdot 10^{11}$. Summing over the choice of these columns and their counts costs at most
\[
\bigl(1 + (a + 1)^2k^{-0.00001s}\bigr)^k = 1 + o(1) .
\]

\emph{Heavy columns.} There remain $r$ columns with $\gamma > 0.999$ and $\max(\zeta, \eta) < 0.001$. For these $e_j, d_j \ge 0.997s$, by the balance of sizes. Since $u_j - h_j - d_j = v_j - e_j - c_j \le 0.002s$, the outgoing binomial costs at most $0.025s$ in the logarithm. By $v_j - \frac{1}{2}(e_j + c_j) \ge \frac{1}{2}v_j$, $e_j! \ge (e_j/e)^{e_j}$, and $\xi(1 - \ln\xi) \le 1$, the logarithm of~\eqref{eq:v4-column} is at most
\[
s\bigl\{1.59 - 0.997\ln(1/y) + 0.501q(s - v_j)_+\bigr\} ;
\]
indeed $0.025 + 1 + 0.06 + \frac{3}{6} = 1.585$. Choosing these columns and their counts costs at most $r\ln(k(a + 1)^2) \le 0.085rs$. For $r > 0$, Jensen's inequality for the full profile of the \emph{second} partition and~\eqref{eq:v4-histmom} bound the total deviation term by
\[
0.126rs\ln\frac{5k}{r} \le 0.126rs\ln\frac{1}{y} + 0.126(\ln 5)rs + \frac{0.126}{e}M',
\]
where we used $rs\ln(M'/(rs)) \le M'/e$. Since $\ln(1/y) \ge \ln 10$, the total for the heavy columns is at most
\[
[1.59 + 0.085 + 0.126\ln 5 - 0.871\ln 10]rs + 0.047M' \le -0.12rs + 0.047M' ,
\]
and the sum over $r$ converges.

\emph{Summation.} The reserve absorbs $k^{-0.89}B'$. The factors $e^{M'}$ (outgoing choices) and $e^{0.047M'}$ (Jensen's inequality in the heavy columns) combine to $e^{1.047M'}$, and
\begin{equation}\label{eq:v4-Mseries}
\sum_{M' \ge 1}\frac{M'!}{(e^{0.06}M')^{M'}}\,e^{(1.047 + k^{-0.89})M'} = O(1)
\end{equation}
by Stirling's formula, because $1.047 < 1 + 0.06$. Together with $e^{10s}$ all factors are below $e^{30s}$. Every admissible unordered partition has a selected orientation, and its labels are determined by their sizes, so the count is complete. This proves~\eqref{eq:v4-nearsum}.

\emph{The second moment.} Let $\mathcal{N}$ be the sum of the near terms in $\Exp_p[Y^2]$, and let $\mathcal{E} = E(\sigma) \cup E(\sigma')$ be the set of forced pairs. For large $n$ we have $f_i \le 2a/n$, $\theta_i \le 4a/n$, and $\Lambda''(t) \le 2p$ for $0 \le t \le 20a/n$. Integrating the mixed second derivative over the two fields on at most $n^2/2$ pairs, we see that the free tilt integral divided by both normalisers is at most $e^{16pa^2}$; the missing single fields only help. Also $p_+ - p \le 40pa/n$, $1 - p_+ \ge \frac{1}{2}$, and $|\mathcal{B}_1| \le na/2$, so replacing $(1 - p)^{|\mathcal{B}_1|}$ by $(1 - p_+)^{|\mathcal{B}_1|}$ costs at most $e^{40pa^2}$. Write $K_1 := (R + \mathsf{B})^{-1}$ and let $\Exp_{\mathrm{free}}$ be the tilted product measure off $\mathcal{E}$ with the pairs of $\mathcal{E}$ absent. Summing over near pairs $\sigma = M_1 \cup \Pi_1$, $\sigma' = M_2 \cup \Pi_2$, we obtain
\begin{align*}
\mathcal{N}
&\le \mathsf{B}^{-1}e^{16pa^2}\sum_{\sigma, \sigma'}c_{M_1}c_{M_2}(1 - p)^{|\mathcal{E}|}\,\Exp_{\mathrm{free}}[K_1]\\
&\le \mathsf{B}^{-1}e^{16pa^2 + L^4}\sum_{\sigma, \sigma'}c_{M_1}(1 - p)^{|E(\sigma)|}e^{-q|E(\sigma') \setminus E(\sigma)|}\,\Exp_{+ \mid \mathcal{E}}[K_1]\\
&\le \mathsf{B}^{-1}e^{16pa^2 + L^4 + 30s}\sum_\sigma c_{M_1}(1 - p)^{|E(\sigma)|}\,\Exp_{+ \mid \mathcal{B}_1}[K_1]\\
&\le \mathsf{B}^{-1}e^{56pa^2 + L^4 + 30s}\sum_{M_1}w_{M_1}(1 - p_+)^{|\mathcal{B}_1|}\,\Exp_{+ \mid \mathcal{B}_1}[K_1]\\
&= \mathsf{B}^{-1}e^{56pa^2 + L^4 + 30s}\sum_{M_1}w_{M_1}\Exp_+\Bigl[\frac{\bfone_{\{M_1\text{ available}\}}}{R + \mathsf{B}}\Bigr]
\le \exp\bigl(-L^{10} + 56pa^2 + L^4 + 30s\bigr) = o(1) .
\end{align*}
The first line drops the condition of passing and one reciprocal. The second uses~\eqref{eq:v4-cM} and dominates the free edges by density $p_+$, because $K_1$ increases with the edge set. The third restores the pairs of $\mathcal{E} \setminus \mathcal{B}_1$ under the same law and applies~\eqref{eq:v4-nearsum}. In the fourth, summation over $\Pi_1$ produces $w_{M_1}$ by the definition of $c_{M_1}$. The last sum is $\Exp_+[R/(R + \mathsf{B})] \le 1$.
\end{proof}

This completes the proof of~\eqref{eq:v4-second} and of Theorem~\ref{thm:v4-compare}.

\begin{remark}[Which constraints are real]\label{rem:v4-farslack}
In Sections~\ref{sec:v4-sum}--\ref{sec:v4-pairs}, the threshold $H \ge 6$ enters through the fixed three-layer cutoff~\eqref{eq:v4-aux}. The tightest inequality there is the supply bound $1.01\,\mathfrak{b}(H) < 0.31\nu$ in~\eqref{eq:v4-annealed}, which first fails near $H = 5.985915\ldots$ ($p = 0.153850\ldots$). Section~\ref{sec:v5-phalf} removes this barrier and crosses $p = \frac{1}{2}$ up to $p_{\max} = 1 - e^{-100/143} = 0.503067\ldots$.
\end{remark}

% =====================================================================
\section{Fluctuations of the Matching Sum}
\label{sec:v4-fluct}
% =====================================================================

By Theorem~\ref{thm:v4-compare} it remains to understand the random variable $\mathfrak{F}_k$. We first pass to independent labels, then prove a normal limit in the interior of the phase cycle, and finally a lower bound on the fluctuations at every phase.

\subsection{Independent Labels}

Replace the availability indicators of the labels by independent Bernoulli variables with the same means, and write $\Prob_I, \Exp_I, \Var_I$ for the resulting law.

\begin{lemma}[Transfer]\label{lem:v4-transfer}
For every twice differentiable $g$ with bounded derivatives
\begin{equation}\label{eq:v4-transfer}
\bigl|\Exp_p[g(\mathfrak{F}_k^\circ)] - \Exp_I[g(\mathfrak{F}_k^\circ)]\bigr| \le \bigl(\|g'\|_\infty + \|g''\|_\infty\bigr)n^{2\kappa + o(1)} .
\end{equation}
Moreover $\Var_I(\mathfrak{F}_k^\circ) \le \sum_{u \in \mathcal{L}}\mu_uP_u^2 \le n^{1 + 2\kappa + o(1)}$, and if $H \to \infty$, then $\Var_I(\mathfrak{F}_k^\circ) \le n^{\max(x_n, 1 - x_n) + o(1)}$ and the factor $n^{2\kappa + o(1)}$ in~\eqref{eq:v4-transfer} may be replaced by $n^{o(1)}$.
\end{lemma}

\begin{proof}
Replace one coordinate at a time. In the difference caused by the label $W$, first set all labels that share a pair with $W$ and have not yet been replaced to zero. The remaining unreplaced labels depend only on pairs outside $\binom{W}{2}$; they may share pairs with one another. So this difference is independent of the coordinate of $W$ and has mean zero contribution. Restoring a neighbour $W'$ costs a mixed difference times $\Prob(W, W'\text{ available}) + p_{|W|}p_{|W'|}$, and the product is at most the joint probability. Two such labels intersect, so if $v$ and $w$ are the relative increments of the sum for the two insertions, both together multiply it by $1 + v + w$. With $y = \ln(1 + w)$ the mixed difference of the logarithm is, in absolute value,
\[
\ln(1 + v) - \ln(1 + ve^{-y}) = \int_0^y\frac{ve^{-t}}{1 + ve^{-t}}\,dt \le y\ln(1 + v) \le P_{|W|}P_{|W'|} .
\]
Comparing the two increments of $g$ by first translating the starting point and then changing the length gives the product of the prices times $\|g'\|_\infty + \|g''\|_\infty$. Now sum with~\eqref{eq:v4-overlap} and~\eqref{eq:v4-pricebounds}. For the variance we use, here and below, that for any function $X$ of the labels
\begin{equation}\label{eq:v4-es}
\Var_I(X) \le \sum_Wp_{|W|}(1 - p_{|W|})\,\Exp_I\bigl[(X_{W = 1} - X_{W = 0})^2\bigr],
\end{equation}
which follows by revealing the coordinates one after the other and conditional Jensen.
\end{proof}

The estimate~\eqref{eq:v4-transfer} includes the comparison of the means, and by convolution with a fixed smooth density it applies to approximations of interval indicators with transition width $h$, for which the derivative bounds are $O(1/h)$ and $O(1/h^2)$.

\subsection{Dense Layers}

A size $u \in \mathcal{L}$ is \emph{dense} if $\mu_u \ge n^{1 + \lambda}$ for a fixed $\lambda > \kappa$ (any fixed $\lambda > 0$ if $H \to \infty$).

\begin{lemma}[Concentration of dense layers]\label{lem:v4-entropy}
Let $\mathcal{L}' \subseteq \mathcal{L}$ consist of dense sizes, and let $R_{\mathcal{L}'}$ be the auxiliary sum restricted to labels with sizes in $\mathcal{L}'$. One may also force a prescribed matching to be available and contained in all matchings of the sum, with its weight included and the same total cutoff, provided that it has at most $m_0$ labels, all of admissible sizes; then the sum is positive. For $X = \ln R_{\mathcal{L}'}$ there is a deterministic $\mathsf{v} \le n^{1 - \lambda + \kappa + o(1)}$ with
\begin{equation}\label{eq:v4-mgf}
\ln\Exp_I\bigl[e^{t(X - \Exp_I[X])}\bigr] \le \mathsf{v}t^2 \qquad (|t| \le 1) .
\end{equation}
Consequently $\Prob_I(|X - \ln\Exp_I[R_{\mathcal{L}'}]| > 2\mathsf{v} + h) \le 2e^{-h}$ for $h > 0$.
\end{lemma}

\begin{proof}
For an absent label $W$ let $\Delta_W$ be the increase of $X$ when $W$ is added. For every fixed list of labels,
\[
\sum_{\substack{W\text{ absent}\\ |W| = u}}p_u\Delta_W \le \sum_{\substack{W\text{ absent}\\ |W| = u}}p_u(e^{\Delta_W} - 1) \le 2\mu_u\rho_u = O(T) :
\]
average over the matching and use~\eqref{eq:v4-insert}, extending the sum to all $\binom{|V(M)|}{u}$ sets that fit. So the corresponding sum of squares is at most $2\sum_{u \in \mathcal{L}'}P_u\mu_u\rho_u \le n^{1 - \lambda + \kappa + o(1)}$, which saves one factor compared with bounding each increment by $P_u$.

Let $\mathrm{Ent}(Z) := \Exp_I[Z\ln Z] - \Exp_I[Z]\ln\Exp_I[Z]$. On a product space $\mathrm{Ent}(Z) \le \sum_W\Exp_I[\mathrm{Ent}_W(Z)]$, by splitting off the conditional entropy of one coordinate and convexity of entropy. For $Z = e^{tX}$ bound the entropy in one coordinate by $\Exp_W[Z\ln(Z/z) - Z + z]$ at $z = e^{tX_{W = 0}}$, since the minimum over $z$ is attained at $z = \Exp_W[Z]$. As $P_u = o(1)$, this is at most
\[
p_uz\bigl\{e^{t\Delta_W}(t\Delta_W - 1) + 1\bigr\} \le 2p_uzt^2\Delta_W^2 .
\]
Averaging over the state in which $W$ is absent costs $1/(1 - p_u) \le 2$. Hence $\mathrm{Ent}(e^{tX}) \le \mathsf{v}t^2\Exp_I[e^{tX}]$ with $\mathsf{v} := 8\sum_{u \in \mathcal{L}'}P_u\mu_u\rho_u$. For $\phi(t) := \ln\Exp_I[e^{tX}]$ this says $(\phi(t)/t)' \le \mathsf{v}$. Integrating from $0$ for $t > 0$ and up to $0$ for $t < 0$ gives~\eqref{eq:v4-mgf}. The shift of the centre follows from Jensen's inequality and the case $t = 1$.
\end{proof}

For a given list of available labels let $\langle\,\cdot\,\rangle$ denote the average over matchings $M$, $|M| \le m_0$, with probability proportional to $w_M$.

\begin{lemma}[Two draws]\label{lem:v4-twodraws}
Suppose that $x_n \to x < 1$ and that $b$ and $b_2$ are dense. Let $M_1, M_2$ be two independent draws from $\langle\,\cdot\,\rangle$ for the same list of independent labels, and $V_i = V(M_i)$. There is a fixed $\eta > 0$ such that, except with stretched exponentially small probability,
\begin{equation}\label{eq:v4-twodraws}
|M_i| < m_0, \qquad \Bigl||V_1 \cap V_2| - \frac{|V_1||V_2|}{n}\Bigr| \le n^{1 - \eta} .
\end{equation}
For a uniformly random $u$-set $W$, $u \in \mathcal{L}$, independent of the list, the normalised fitting probability
\begin{equation}\label{eq:v4-probe}
\mathcal{P}_W := \Bigl\langle\frac{\bfone_{|M| < m_0}\bfone_{W \subseteq V(M)}}{Q_u(V(M))}\Bigr\rangle
\end{equation}
converges to $1$ in mean square, also if the coordinate of $W$ is removed from the list.
\end{lemma}

\begin{proof}
The first part of~\eqref{eq:v4-twodraws} follows from~\eqref{eq:v4-annealed} and $R \ge e^{S(n, k)}$. Choose $10\eta < \min(1 - x, \lambda - \kappa)$, with $\kappa$ replaced by $0$ if $H \to \infty$. With stretched exponentially high probability there are at most $n^{x + \eta}$ available labels of size $a$. Removing them changes the sizes of the uncovered sets by at most $an^{x + \eta}$. The extensions of a matching by such labels cost at most $\exp(O(Ln^{x + \eta}))$, and the full denominator dominates the one without them.

Let $\mathcal{L}' = \{b, b_2\}$. By the entropy bound of Lemma~\ref{lem:v4-entropy}, we have the \emph{denominator estimate} $\ln R \ge \ln R_{\mathcal{L}'} \ge \ln\Exp_I[R_{\mathcal{L}'}] - n^{1 - 4\eta}$ with stretched exponentially high probability. We evaluate the expected bad numerator relative to $\Exp_I[R_{\mathcal{L}'}]^2$, using two independent matchings from the annealed law. Given the numbers of labels of each size, each of them is uniform on disjoint collections. Using the same list multiplies the weight by $\prod_up_u^{-Z_u}$, where $Z_u$ is the number of common labels of size $u$. Expand over subsets of the common labels with weights $p_u^{-1} - 1$. The terms with $j_u$ marked coincidences of size $u$ sum to at most
\[
\frac{\prod_um_0^{2j_u}(u!/p_u)^{j_u}/j_u!}{(n)_{\sum uj_u}} \le \prod_u\frac{(n^{1 - \lambda + \kappa + o(1)})^{j_u}}{j_u!} .
\]
This counts injections of slots on both sides and then forces the sets to be equal, with $(n)_t \ge (n - am_0)^t$. The terms of total order above $n^{1 - 3\eta}$ sum to $e^{-\Omega(Ln^{1 - 3\eta})}$. For smaller orders, given the common sets, which occupy $h$ vertices, the two uncovered sets are independent uniform subsets of the remaining vertices, their expected intersection is $|V_1||V_2|/(n - h)$ and shifts by $O(an^{1 - 3\eta})$, and a deviation of half the tolerance has probability $e^{-\Omega(n^{1 - 2\eta})}$ by bounded differences. So the expected bad numerator is at most the sum of the factorial tail and $\exp(O(n^{1 - \lambda + \kappa + o(1)}) - \Omega(n^{1 - 2\eta}))$. Multiplication by $\exp(2n^{1 - 4\eta} + O(Ln^{x + \eta}))$ preserves a stretched exponential saving. This proves~\eqref{eq:v4-twodraws}.

The first moment of $\mathcal{P}_W$ tends to $1$. Its second moment is the average over two draws of the two cutoff indicators times
\[
\frac{(|V_1 \cap V_2|)_u}{(n)_u\,Q_u(V_1)Q_u(V_2)} ,
\]
which is $1 + O(an^{-\eta} + a^2/n)$ on~\eqref{eq:v4-twodraws} and always polynomially bounded. The last claim holds since $p_u = e^{-\Omega(HL^2)}$.
\end{proof}

The lemma also holds if the weight of every matching is multiplied by $e^{-1}$ for each label of size $a$: the other layers are unchanged, and the bound for the extensions only improves.

\subsection{The Normal Limit in the Interior}
\label{subsec:v4-interior}

\begin{proposition}\label{prop:v4-clt}
Let $x_n \to x \in (0, 1)$ and $H \to \infty$, and let $k = \lfloor z_n + tA/D\rfloor$ with fixed $t \in \mathbb{R}$. Then $(\mathfrak{F}_k - \Exp_p[\mathfrak{F}_k])/A \xrightarrow{d} \mathcal{N}(0, 1)$ under $\Prob_p$, and $\Exp_p[\mathfrak{F}_k] = (t + o(1))A$.
\end{proposition}

\begin{proof}
We have $\mu_a = n^{x_n}$, $\mu_b = n^{1 + x_n + o(1)}$, and $k\pi_u = n^{1 + o(1)}$, so the two terms of $A^2$ are $n^{x_n + o(1)}$ and $n^{1 - x_n + o(1)}$, and $A = n^{\varpi_n + o(1)}$. Both $b$ and $b_2$ are dense. By~\eqref{eq:v4-insert}, adding a label $W$ of size $u$ increases $\mathfrak{F}_k^\circ$ by $\ln(1 + \rho_u\mathcal{P}_W(1 + o(1)))$. For $y \ge 0$, concavity gives
\begin{equation}\label{eq:v4-concave}
|\ln(1 + \rho y) - \ln(1 + \rho)| \le |y - 1|\ln(1 + \rho) .
\end{equation}
Let $N_u$ be the number of available labels of size $u$. By~\eqref{eq:v4-es}, \eqref{eq:v4-concave}, and Lemma~\ref{lem:v4-twodraws},
\[
\Var_I\Bigl(\mathfrak{F}_k^\circ - \sum_{u \in \mathcal{L}}\ln(1 + \rho_u)N_u\Bigr) = o(A^2) .
\]
The term with $u = b_2$ has variance at most $n^{-x + o(1)}$. The binomial variables $N_a, N_b$ are independent, with diverging means and vanishing success probabilities, so their standardisations converge to independent standard normal variables. Along subsequences where the two shares of the variance converge we get a normal limit for $\mathfrak{F}_k^\circ$ under $\Prob_I$, and by Lemmas~\ref{lem:v4-transfer} and~\ref{lem:v4-cutoff} for $\mathfrak{F}_k$ under $\Prob_p$, with the change of the means included. Moving $k$ from $z_n$ to $\lfloor z_n + tA/D\rfloor$ changes $s$ by $o(1)$, so $\rho_a, \rho_b$ change by a factor $1 + o(1)$, and the slope is $(1 + o(1))D$ with $A/D \to \infty$.
\end{proof}

When $H$ is bounded, the coefficients $\rho_u$ have to be replaced by $\hat\rho_u$, the coefficients of the saddle at cap $\alpha_+ - 1$, although the sum and its centre are defined with cap $\alpha_+ - 3$. The reason is that a positive proportion of the classes are labels of size $b$ and $b_2$, which lowers the mean size of the residual classes.

\begin{proposition}[Bounded $H$]\label{prop:v4-discrete}
Let $6 \le H = O(1)$ and $x_n \to x$ with $\kappa < x < 1$. Then $(\mathfrak{F}_k - \Exp_p[\mathfrak{F}_k])/\hat A \xrightarrow{d} \mathcal{N}(0, 1)$ under $\Prob_p$ at every integer $k = z_n + O(\hat A/D)$, with $\hat A$ as in~\eqref{eq:v4-rho}.
\end{proposition}

\begin{proof}
Write $\hat\pi := \pi^{[b]}(n, k)$, and choose $\kappa < \lambda < x$. We claim that in the layers $b, b_2$ of independent labels the numbers of labels of sizes $b$ and $b_2$ in a random matching, divided by $k$, are within $o(1)$ of $\hat\pi_b$ and $\hat\pi_{b_2}$, with stretched exponentially small exceptions, also after the layer $a$ is restored. The annealed weight of matchings with counts $j_b, j_{b_2}$, leaving $v$ vertices and $j$ classes, is exactly
\[
\frac{n!}{v!\prod_{u \in \{b, b_2\}}j_u!\,(u!\,e^{qB_u})^{j_u}}\,e^{S_d(v, j)} .
\]
Insert the initial tilt of cap $b$ into the minimum defining $S_d$. After division by $e^{S_b(n, k)}$ the result is at most the trinomial probability of $(j_b, j_{b_2}, j)$ with parameters $(\hat\pi_b, \hat\pi_{b_2}, 1 - \hat\pi_b - \hat\pi_{b_2})$. Conversely, at the integers nearest to the two means the trinomial probability is $e^{-O(L)}$; these counts satisfy the cutoff, since their sum is at most $0.31m_0 + 2$. The residual mean there differs from the mean of the truncated law by $O(a/k)$, and by~\eqref{eq:v4-var} not minimising over the tilt loses only $O(a^2/k)$. We use this single rounded point as a lower bound for the denominator. So the annealed law, after normalisation, is dominated by $e^{O(L)}$ times the trinomial law, and Hoeffding's inequality with tolerance $1/L$ gives an exceptional weight $\exp(-\Omega(k/L^2))$. The loss $n^{1 - 4\eta}$ in the denominator estimate from the proof of Lemma~\ref{lem:v4-twodraws}, which rests on the entropy bound of Lemma~\ref{lem:v4-entropy}, and the factor $\exp(O(Ln^{x + \eta}))$ for the layer $a$ are negligible against this. Removing the labels of size $a$ changes the residual mean by $o(1)$.

On these typical matchings $j/k = 1 - \hat\pi_b - \hat\pi_{b_2} + O(1/L)$. For the residual mean, centre the sizes at $s = n/k$ before applying the tolerance:
\[
\frac{v}{j} - s = \frac{n - bj_b - b_2j_{b_2}}{j} - s = -\frac{(b - s)j_b + (b_2 - s)j_{b_2}}{j} .
\]
The multipliers $b - s$ and $b_2 - s$ are bounded for bounded $H$. So the residual mean differs by $O(1/L)$ from that of $\hat\pi$ conditioned on $i \le d$. The two saddles coincide at the exact conditional mean, where
\begin{equation}\label{eq:v4-hatpi}
\pi_u^{[d]} = \frac{\hat\pi_u}{1 - \hat\pi_b - \hat\pi_{b_2}}
\end{equation}
for all $u$, extrapolated sizes included. Since $\ln\pi_u$ has bounded derivative in the residual mean, $j\pi_u(v, j) = (1 + o(1))k\hat\pi_u$. By~\eqref{eq:v4-insert} in the refined form of its proof, the relative insertion of $W$ divided by $\hat\rho_u$ equals $\mathcal{P}_W + o_{L^2}(1)$: typical matchings have a uniform relative error $o(1)$ and $\mathcal{P}_W$ has bounded second moment, while the others are polynomially bounded and have stretched exponentially small mean probability. Now repeat the proof of Proposition~\ref{prop:v4-clt} with $\hat\rho_u$. The error $n^{2\kappa + o(1)}$ in~\eqref{eq:v4-transfer} is negligible because $\hat A \ge n^{1/4 - o(1)}$. Moving $k$ by $O(\hat A/D + 1)$ changes the initial mean by $o(1)$ and the coefficients by a factor $1 + o(1)$, and for the centred limit at the real root one may use the nearest integer at cost $O(D) = o(\hat A)$.
\end{proof}

\begin{remark}[$A$ and $\hat A$]\label{rem:v4-hat}
If $H \to \infty$, the proportion of classes of size $b$ and $b_2$ vanishes and $\hat A = (1 + o(1))A$. At fixed $p$ it does not vanish, and the ratio $A/\hat A$ need not tend to $1$. The proof gives the limit law with $\hat A$ only.
\end{remark}

\subsection{Anti-Concentration at Every Phase}
\label{subsec:v4-allphases}

\begin{proposition}\label{prop:v4-anti}
Assume~\eqref{eq:v4-range}. For every fixed $\varepsilon > 0$ and uniformly in $k$ in the band,
\[
\sup_{y \in \mathbb{R}}\Prob_p\bigl(y \le \mathfrak{F}_k \le y + n^{\varpi_n - \varepsilon}\bigr) \to 0 .
\]
\end{proposition}

\begin{proof}
Work with independent labels, and pass to a subsequence with $x_n \to x \in [0, 1]$. Let $u := b$ if $x \le \frac{1}{2}$ and $u := a$ if $x > \frac{1}{2}$, and write $\mu_u = n^{t_u + o(1)}$, so $t_u = 1 + x$ or $t_u = x$. We show that in most lists of labels the random matching uses at least $n^{\min(t_u, 1) - o(1)}$ labels of size $u$, and then delete a few labels of this size at random. The first step needs two methods. In Case~1 there are $n^{1 - o(1)}$ or more labels of size $u$, and a large matching of them is built greedily. In Case~2 the size $a$ is scarcer, and a typical matching already uses a positive fraction of its labels.

\smallskip\noindent\emph{Case 1: $x \le \frac{1}{2}$ or $x = 1$.} Let $\mathcal{L}'$ be $\{b_2\}$ if $x \le \frac{1}{2}$ and $\{b, b_2\}$ if $x = 1$. In the first case there are at most $n^{0.55}$ available labels of size $a$ whp, which we ignore for the moment. Put
\[
j := \lfloor\min(\mu_u/32,\ T/L^6)\rfloor = n^{1 - o(1)} .
\]
Whp at least $\mu_u/2$ labels of size $u$ are available, and they contain at least $\frac{1}{2}(\mu_u/4)^j/j!$ matchings of size $j$. Indeed, the expected number of intersecting pairs is $O(\mu_u^2a^2/n)$. Discard the labels that meet more than $100L\mu_ua^2/n$ others; by Markov's inequality these are at most $\mu_u/8$ whp. In each of $j$ greedy steps at most $1 + 100L\mu_ua^2/n$ further labels are excluded, and $jLa^2/n = o(1)$.

For such a matching $M^\circ$ let $R_{\mathcal{L}'}(M^\circ)$ be the sum of the weights of all its extensions by labels with sizes in $\mathcal{L}'$, including the weight of $M^\circ$. By symmetry and~\eqref{eq:v4-insert},
\[
\Exp_I[R_{\mathcal{L}'}(M^\circ)] \ge (c_1\rho_u)^j(1 - o(1))\Exp_I[R_{\mathcal{L}'}]
\]
with an absolute constant $c_1 > 0$. To see this, average a uniform ordered $M^\circ$ against each annealed matching of size at most $m_0 - j$. In each step the probability of fitting is at least the current $Q_u$, which cancels its inverse, and larger matchings have negligible annealed weight. By Lemma~\ref{lem:v4-entropy} the loss in the logarithm is at most $n^{0.2}$ with high probability, since $\mu_{b_2} \ge n^{2 - o(1)}$, and $\mu_b \ge n^{2 - o(1)}$ if $x = 1$. By independence and Markov's inequality, whp at least half of the matchings $M^\circ$ counted above satisfy this simultaneously. Also $R_{\mathcal{L}'} \le e^{n^{0.2}}\Exp_I[R_{\mathcal{L}'}]$ whp. Hence
\[
\ln\frac{R}{R_{\mathcal{L}'}} \ge j\ln\frac{c_2T}{j} - O(n^{0.2}) \ge 4j\ln L
\]
with an absolute constant $c_2 > 0$. On the other hand the matchings with at most $j/L^2$ labels of size $u$ contribute at most $\exp(O((1 + j/L^2 + n^{0.55})L))R_{\mathcal{L}'}$, by~\eqref{eq:v4-pricebounds}, including the ignored labels of size $a$. So the random matching has at most $j/L^2$ labels of size $u$ with probability below $e^{-j}$.

\smallskip\noindent\emph{Case 2: $\frac{1}{2} < x < 1$.} For a uniformly random set $W$ of size $a$, with its coordinate removed, \eqref{eq:v4-insert} and Lemma~\ref{lem:v4-twodraws} show that the relative increment is at least $c_1\rho_a\mathcal{P}_W$, which tends to infinity in probability. So if $W$ is added, the probability that the random matching contains it tends to $1$. Summing over $W$, the expected number of available labels of size $a$ that are not used is $o(\mu_a)$, while there are $(1 + o_{\Prob}(1))\mu_a$ of them. Hence at least $\mu_a/2$ of them are used with probability tending to $1$. To improve the exceptional probability, repeat the argument with the weight of every label of size $a$ multiplied by $e^{-1}$. Undoing this tilt shows that fewer than $\mu_a/4$ labels of size $a$ are used with probability at most $2e^{-\mu_a/4}$, whp over the list.

\smallskip\noindent\emph{Deleting labels.} Given their number $N_u$, the available labels of size $u$ form a uniform random collection of distinct $u$-sets. Delete $h := \lfloor\sqrt{\mu_u}/L\rfloor$ of them uniformly at random (all of them if $N_u < h$). A binomial distribution is unimodal with largest atom $O(\mu_u^{-1/2})$, so the law of the number of remaining labels differs from that of $N_u$ by $o(1)$ in total variation, and given their number they are again uniform. A matching with $r$ labels of size $u$ survives with probability at most $e^{-hr/N_u}$. By the two cases and $\min(t_u, 1) - \frac{1}{2}t_u = \lim\varpi_n$, for a typical list the expected ratio of the new sum to the old one is at most $\exp(-n^{\varpi_n - o(1)})$. Put $\mathsf{d} := n^{\varpi_n - \varepsilon/2}$. By Markov's inequality the logarithm drops by at least $2\mathsf{d}$ with probability tending to $1$. If $\mathfrak{F}'$ denotes the new value, then uniformly in $y$
\[
\Prob_I(\mathfrak{F}_k^\circ \le y + \mathsf{d}) \le \Prob_I(\mathfrak{F}' < y) + o(1) \le \Prob_I(\mathfrak{F}_k^\circ < y) + o(1) ,
\]
because $\mathfrak{F}_k^\circ \le y + \mathsf{d}$ and a drop of at least $2\mathsf{d}$ imply $\mathfrak{F}' \le y - \mathsf{d} < y$; the strict inequalities take care of atoms. So $\Prob_I(y \le \mathfrak{F}_k^\circ \le y + \mathsf{d}) = o(1)$. For small $\varepsilon$ the length $\mathsf{d}$ exceeds $n^{2\kappa + \varepsilon}$, since $\varpi_n \ge \frac{1}{4} - o(1)$. Lemma~\ref{lem:v4-transfer}, applied with a smoothing on a scale between $n^{2\kappa + o(1)}$ and $\mathsf{d}$, and Lemma~\ref{lem:v4-cutoff} give the claim for $\mathfrak{F}_k$ under $\Prob_p$.
\end{proof}

Neither case requires $x > \kappa$, so the proposition covers all phases also when $H$ is bounded.

\subsection{From the Matching Sum to the Chromatic Number}
\label{subsec:v4-inversion}

\begin{lemma}[Transfer to $G(n, m)$]\label{lem:v4-gnm}
Let $\frac{c}{\ln\ln n} \le p \le p_{\max}$ for a fixed $c > 0$. The graphs $G(n, p)$ and $G(n, m)$, $m = \lfloor pN\rfloor$, can be coupled such that whp their chromatic numbers differ by at most $L^5$. Moreover, under~\eqref{eq:v4-range} ($H \ge 6$, where $\kappa = 0.002$), for every deterministic $k$ in the band the corresponding values of $\mathfrak{F}_k$ in~\eqref{eq:v4-Fintro} differ by at most $n^{2\kappa + o(1)}$, and by at most $n^{o(1)}$ if $H \to \infty$ (in particular, the same holds for the two centred variables $\mathfrak{F}_k - \Exp_p[\mathfrak{F}_k]$, with the same product-model centre).
\end{lemma}

\begin{proof}
Give the pairs independent uniform weights, and let $p_\pm' := p \pm 2\ln L\sqrt{p/N}$. Whp both graphs lie between $G(n, p_-') \subseteq G(n, p_+')$. For every $p \le p_{\max}$, $1 - p$ is bounded away from $0$ and $B_{a + 1}(p_+' - p_-') = O(L^2\ln L/n) = o(1)$, so in $G(n, p_-')$ the independence number is at most $a$ whp because $\mu_{a + 1}$ changes by a factor $1 + o(1)$. An optimal colouring of it has at most $na$ pairs inside classes, and each becomes an edge of $G(n, p_+')$ with probability $O(\sqrt{p}\ln L/n)$. Giving one endpoint of each such edge a new colour and using Markov's inequality, we see that the chromatic numbers differ by at most $L^5$.

For the matching sum under~\eqref{eq:v4-range} ($H \ge 6$), put $G_\pm := G(n, p_\pm')$ in this coupling, and freeze the label sizes, the weights $w_M$, and the cutoff $m_0$ at the density $p$. Passing from $G_+$ to $G_-$ makes further labels available. Insert these labels one at a time. By Lemma~\ref{lem:v4-insert} each insertion of a label of size $u$ increases the \emph{logarithm} of the auxiliary sum by at most $P_u$, a deterministic price that does not depend on the labels present. Since a given set of size $u$ is independent in $G_-$ but not in $G_+$ with probability $(1 - p_-')^{B_u} - (1 - p_+')^{B_u}$,
\begin{equation}\label{eq:v4-gnmlog}
\begin{aligned}
0 \le \Exp\bigl[\ln R(G_-) - \ln R(G_+)\bigr]
&\le \sum_{u \in \mathcal{L}}P_u\binom{n}{u}\bigl[(1 - p_-')^{B_u} - (1 - p_+')^{B_u}\bigr]\\
&\le O\Bigl(\frac{a^2\sqrt{p}\ln L}{n}\Bigr)\sum_{u \in \mathcal{L}}\mu_uP_u \le n^{\kappa + o(1)} .
\end{aligned}
\end{equation}
The last step is~\eqref{eq:v4-pricebounds}. (There is no such bound for the sums themselves, which may be exponentially large.) By Markov's inequality the two logarithms differ by at most $n^{2\kappa + o(1)}$ whp, and if $H \to \infty$ all exponents $\kappa$ may be replaced by $o(1)$.

It remains to pass from $\ln R = \mathfrak{F}_k^\circ$ to $\mathfrak{F}_k$. At the outer densities the annealed weight of matchings of size $t$ changes by a factor of at most $\exp(O(ta^2\sqrt{p}\ln L/n))$, which preserves the tail in~\eqref{eq:v4-annealed}. So $\mathfrak{F}_k - \mathfrak{F}_k^\circ = o(1)$ whp in both $G_-$ and $G_+$. Finally, $\mathfrak{F}_k$ is non-increasing in the edge set. Hence, on the event that $G(n, p)$ and $G(n, m)$ both lie between $G_-$ and $G_+$, both values of $\mathfrak{F}_k$ lie between $\mathfrak{F}_k(G_+)$ and $\mathfrak{F}_k(G_-)$.
\end{proof}

For $H \ge 6$ ($\kappa = 0.002$), the error $n^{2\kappa + o(1)}$ is far below $n^{1/4 - o(1)}$, and the limit theorems in $G(n, m)$ have the same centre $z_n$. The first limit in Theorem~\ref{thm:v4-endpoint}\textup{(a)}, for the centred matching sum itself, also passes to $G(n, m)$, because $D\sigma_{\mathrm{tot}} = n^{1/2 + o(1)}$ in the endpoint window. (For $2.86 \le 2H \le 13$, where $\kappa_n$ can reach $0.468$, the crude bound~\eqref{eq:v4-gnmlog} is not used: all chromatic-number statements transfer directly via the $L^5$ chromatic half above, and Proposition~\ref{prop:v5-wall}\textup{(b)} transfers $\mathfrak{F}_k$ via the sharper $L^5$ edge-insertion coupling of Section~\ref{subsec:v5-profile}, Step~5.)

\begin{proof}[Proof of Theorem~\ref{thm:v4-width}]
It suffices to prove the statements along subsequences on which either $p\ln\ln n \to 0$ or $p\ln\ln n \ge c$ for some fixed $c > 0$.

\emph{The case $p\ln\ln n \to 0$.} By Theorem~\ref{thm:v3-dense}\ref{it:v3-gauss}, \ref{it:v3-window2} the Gaussian law on the scale $\sigma_{\mathrm{tot}} \to \infty$ holds in both models. We compute $\sigma_{\mathrm{tot}}$ up to factors $n^{o(1)}$. By Lemma~\ref{lem:v3-location}, $T_a, T_b = n^{1 - h_n + o(1)}$, $\mu_a = n^{x_n}$, and $\mu_b = n^{1 + x_n + o(1)}$, while $D = n^{o(1)}$. As $\ln(1 + y)$ is of order $y$ for $0 < y \le 1$ and lies between $\ln 2$ and $O(L)$ for the relevant $y \ge 1$, the two terms of $D^2\sigma_{\mathrm{tot}}^2$ are $n^{\min(x_n,\, 2 - 2h_n - x_n) + o(1)}$ and $n^{1 - 2h_n - x_n + o(1)}$. So $\sigma_{\mathrm{tot}} = n^{\varpi_n + o(1)}$, and both statements follow.

\emph{The case $c/\ln\ln n \le p \le p_*$.} Here $h_n = O(\ln L/L)$ and $\varpi_n = \frac{1}{2}\max(x_n, 1 - x_n) + o(1)$. Lemma~\ref{lem:v4-transfer} and Lemma~\ref{lem:v4-cutoff} give $\mathfrak{F}_{z_n} = O_{\Prob}(n^{0.6})$, and $\mathfrak{F}_{z_n} = O_{\Prob}(n^{\varpi_n + \varepsilon/2})$ if $H \to \infty$. As the slope in $k$ is $(1 + o(1))D$, Theorem~\ref{thm:v4-compare} localises $\chi$ whp strictly inside the band, and proves the upper bound~\eqref{eq:v4-widthupper} if $p \to 0$. For the lower bound, since $\varpi_n \ge \frac{1}{4} - o(1)$ and shrinking $\varepsilon$ only strengthens the conclusion, we may assume $0 < \varepsilon < \frac{1}{8}$. Consider an interval with integer endpoints $i \le j$ inside the band, $j - i \le 2n^{\varpi_n - \varepsilon}$. Since $\chi$ lies whp in a narrower band, with a smaller constant in place of $C_{\mathrm b}$, we may assume that $i - 1$ is in the band as well. Applying Theorem~\ref{thm:v4-compare} at $j$ and at $i - 1$, and the slope bound, we see that $\Prob_p(i \le \chi \le j)$ is at most the probability that $\mathfrak{F}_j$ lies in some interval of length $2L^{12} + 2D(j - i + 1)$, plus $o(1)$. Since $D = L^{O(1)}$, this tends to $0$ by Proposition~\ref{prop:v4-anti} with $\varepsilon/2$ in place of $\varepsilon$. All errors are uniform over deterministic tests, so the supremum over $y$ is covered. Lemma~\ref{lem:v4-gnm} transfers both statements to $G(n, m)$: an interval that contains $\chi(G(n, m))$ has to be enlarged by $L^5$ on both sides, and the additional length $2L^5$ is absorbed by the factor $2$ above.

\emph{One centre for three theorems.} The same centre is used in Theorems~\ref{thm:v4-width}, \ref{thm:v4-gauss}, and~\ref{thm:v4-endpoint}. It is defined here by a diagonal argument, using the limit laws proved in the next two subsections and in Section~\ref{sec:v5-phalf}. For every fixed $j \ge 1$ the upper bound above (if $p \to 0$) and the limit laws of Theorem~\ref{thm:v4-gauss} hold, with $z_n$ the zero of $\Exp_p[\mathfrak{F}_k]$ (using~\eqref{eq:v4-Fintro} when $p \le p_*$ and~\eqref{eq:v5-F} when $p_* < p \le p_{\max}$), along $\{n : p\ln\ln n \ge 1/j\}$. For~(a) the convergence is uniform over $x_n \in [1/j, 1 - 1/j]$, and for~(b) it is uniform as the left side of~\eqref{eq:v4-cheap} tends to infinity, since otherwise a subsequence would contradict it. So a diagonal argument gives $c_n \to 0$ such that all these statements hold along $\{n : p\ln\ln n \ge c_n\}$. Let $z_n$ be the zero of $\Exp_p[\mathfrak{F}_k]$ (under~\eqref{eq:v5-F} if $p > p_*$, and under~\eqref{eq:v4-Fintro} if $c_n/\ln\ln n \le p \le p_*$), and the centre of Theorem~\ref{thm:v3-dense} if $p < c_n/\ln\ln n$; along the latter $n$ we have $p\ln\ln n \to 0$. In particular, if $p \ge c/\ln\ln n$ for a fixed $c > 0$, then $z_n$ is the zero of $\Exp_p[\mathfrak{F}_k]$ for all large $n$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:v4-gauss}\textup{(a)} and~\textup{(c)}]
If $p\ln\ln n \to 0$, part~(a) is contained in Theorem~\ref{thm:v3-dense}\ref{it:v3-gauss}, \ref{it:v3-window2}. Otherwise we may assume~\eqref{eq:v4-range}. For fixed $t$ apply Theorem~\ref{thm:v4-compare} at $k = \lfloor z_n + tA/D\rfloor$. Since $L^{12} = o(A)$, Proposition~\ref{prop:v4-clt} gives $\Prob_p(\chi \le k) \to \Prob(\mathcal{Z} \ge -t) = \Phi(t)$, and $A/D = (1 + o(1))\sigma_{\mathrm{tot}}$ by Lemma~\ref{lem:v4-saddle}. Part~(c) follows in the same way from Proposition~\ref{prop:v4-discrete}, with $\hat\sigma_n = \hat A/D$. Lemma~\ref{lem:v4-gnm} gives the statements for $G(n, m)$.
\end{proof}

\subsection{Every Phase When Packing Is Cheap}
\label{subsec:v4-cheap}

\begin{proof}[Proof of Theorem~\ref{thm:v4-gauss}\textup{(b)}]
If $p\ln\ln n \to 0$, this is Theorem~\ref{thm:v3-dense}\ref{it:v3-gauss}, \ref{it:v3-window2}. So assume~\eqref{eq:v4-range} and $H \to \infty$. We have
\begin{equation}\label{eq:v4-Pcirc}
P_\circ = \frac{Ts_0^2}{n} = (4 + o(1))\,L\sqrt{H}\,e^{-2H},
\end{equation}
which tends to $0$ precisely if $2H - \ln L - \frac{1}{2}\ln H \to +\infty$. Work with independent labels, and reduce the matching cutoff of $R$ to $m' := \lceil C_*T\rceil$ with a large constant $C_*$. By~\eqref{eq:v4-annealed} the discarded terms have expected sum $e^{-\Omega(T)}e^{S(n, k)}$. Dividing by $e^{S(n, k)} \le R$, the weight of the empty matching, we see that $\ln R$ and its expectation change by $e^{-\Omega(T)}$ in mean. Every insertion that fits now multiplies the weight by $(1 + o(1))\rho_u$. For a uniformly random set $W$ of size $u$ whose coordinate is removed, the probability that the random matching meets $W$ is on average at most $(1 + o(1))a^2m'/n = O(P_\circ) = o(1)$, and the matching is saturated with exponentially small probability. Let $\delta\ln R$ be the increment of $\ln R$ when $W$ is added. Then $\delta\ln R = \ln(1 + (1 + o(1))\rho_uy)$ with a random $y \in [0, 1 + o(1)]$ and $\Exp_I|y - 1| = o(1)$; conditioning on the absence of the coordinate of $W$ costs a factor $1/(1 - p_u) = 1 + o(1)$. By~\eqref{eq:v4-concave},
\[
\Exp_I\bigl[\bigl(\delta\ln R - \ln(1 + \rho_u)\bigr)^2\bigr] = o\bigl(\ln^2(1 + \rho_u)\bigr) .
\]
So the linearisation in the proof of Proposition~\ref{prop:v4-clt} holds at every phase. The third layer contributes $\mu_{b_2}\ln^2(1 + \rho_{b_2}) \le n^{o(1)}$, which is negligible against $A^2 \ge n^{1/2 - o(1)}$, and so is the contribution of a layer with bounded mean, whose price is $O(L)$. All other binomial variables have diverging means along subsequences on which their share of the variance does not vanish. The rest of the proof is unchanged.
\end{proof}

% =====================================================================
\section{The Endpoint Window}
\label{sec:v4-endpoint}
% =====================================================================

Near the ends of a cycle, at the centre of the window~\eqref{eq:v4-window}, one layer has a mean of order $T$, and a typical matching would like to use a constant proportion of its labels. If $P = Tu^2/n \to \infty$, disjointness prevents this. The label sets that fit are then a small random subset of the available ones, their marginal value collapses, and the fluctuations predicted by $\sigma_{\mathrm{tot}}$ do not occur.

\subsection{Proof of Theorem~\ref{thm:v4-endpoint}\textup{(a)}}

Let $u$, $P$, and $\mu_u$ be as in the theorem, and put
\begin{equation}\label{eq:v4-hP}
\varrho_u := \frac{T}{\mu_u}, \qquad\text{so that, with } h_P = \frac{\ln P}{P} \to 0, \qquad \frac{\varrho_u}{\sqrt{h_P}} \to \infty \quad\text{and}\quad \varrho_uh_P \to 0 .
\end{equation}
Since $P = L^{O(1)}$, we have $\mu_u = n^{1 + o(1)}$, and $\rho_u \asymp \varrho_u$ by Lemma~\ref{lem:v4-saddle}. The other two sizes contribute at most $n^{o(1)}$ to the variance bound of Lemma~\ref{lem:v4-transfer}: if $u = a$, the two smaller sizes have means with exponents $2$ and $3$, and if $u = b$, the adjacent sizes have exponents $0$ and $2$. Hence
\begin{equation}\label{eq:v4-Aend}
A^2 \asymp \mu_u\ln^2(1 + \varrho_u) = n^{1 + o(1)} .
\end{equation}

\emph{Packing.} Work with independent labels, and let $M_{\max}$ be the maximum number of pairwise disjoint available labels of size $u$. Exposing $r$ uniform sets one after the other and using $1 - y \le e^{-y}$,
\[
\Prob_I(M_{\max} \ge r) \le \frac{\mu_u^r}{r!}\cdot\frac{(n)_{ur}}{(n)_u^r} \le \Bigl(\frac{e\mu_u}{r}\Bigr)^r\exp\Bigl(-\frac{u^2r(r - 1)}{2n}\Bigr) .
\]
Take $r := \lceil8Th_P\rceil$. If $ur > n$, the event is empty. Otherwise $\ln(e\mu_u/r) \le (\frac{3}{2} + o(1))\ln P$ by the upper bound on $\mu_u$, while the exponential factor provides $(4 + o(1))\ln P$ per set. Since $Th_P = n^{1 + o(1)}$, it follows that $\Exp_I[M_{\max}] \le 9Th_P$ for large $n$.

\emph{The price of a random label.} Let $W$ be a uniformly random $u$-set whose coordinate is removed, let $\delta_W$ be the relative increment of $R$ when $W$ is added, and $\delta'_W := \delta_W/(1 + \delta_W)$, the probability that the random matching then contains $W$. Averaging~\eqref{eq:v4-insert} as in the proof of Lemma~\ref{lem:v4-entropy}, and conditioning on the presence of $W$, we get
\begin{equation}\label{eq:v4-twomoments}
\Exp_I[\delta_W] \le \frac{2\rho_u}{1 - p_u} \le C_5\varrho_u, \qquad
\mu_u\,\Exp_I[\delta'_W] = \Exp_I\bigl[\langle|M_u|\rangle\bigr] \le \Exp_I[M_{\max}] \le 9Th_P ,
\end{equation}
where $M_u$ is the set of labels of size $u$ in the matching and $C_5$ is an absolute constant. We claim that
\begin{equation}\label{eq:v4-collapse}
\Exp_I[\ln^2(1 + \delta_W)] = o\bigl(\ln^2(1 + \varrho_u)\bigr) .
\end{equation}

If $\mu_u \ge T$, we use $\ln^2(1 + y) \le C_6\sqrt{y \cdot \frac{y}{1 + y}}$ for $y \ge 0$. By the Cauchy--Schwarz inequality and~\eqref{eq:v4-twomoments},
\[
\mu_u\,\Exp_I[\ln^2(1 + \delta_W)] = O(T\sqrt{h_P}) = o(T^2/\mu_u),
\]
by the upper bound on $\mu_u$, and $T^2/\mu_u \asymp \mu_u\ln^2(1 + \varrho_u)$ since $\varrho_u \le 1$.

If $\mu_u < T$, put $\vartheta := 9h_P\varrho_u$, which is $o(1)$ by the lower bound on $\mu_u$; so $\Exp_I[\delta'_W] \le \vartheta$. On $\{\delta_W \le 1\}$ we have $\ln^2(1 + \delta_W) \le 2\delta'_W$, and $\Prob_I(\delta_W > 1) \le 2\vartheta$. The function $y \mapsto \ln^2(e + y)$ is increasing and concave on $[0, \infty)$, and $t \mapsto t\ln^2(e + y/t)$ is increasing for $t > 0$. By Jensen's inequality, conditionally on $\{\delta_W > 1\}$,
\[
\Exp_I[\ln^2(1 + \delta_W)] \le 2\vartheta + 2\vartheta\ln^2\Bigl(e + \frac{C_5\varrho_u}{2\vartheta}\Bigr) .
\]
Here $\varrho_u/\vartheta = 1/(9h_P)$, and $\ln(1/h_P) = \ln(9\varrho_u/\vartheta)$. Since $\varrho_u > 1$, dividing by $\ln^2(1 + \varrho_u)$ leaves $O(\vartheta[1 + \ln^2(1/\vartheta)]) = o(1)$, however slowly the lower margin of the window diverges. This proves~\eqref{eq:v4-collapse}.

\emph{Conclusion.} By~\eqref{eq:v4-es}, \eqref{eq:v4-collapse}, and~\eqref{eq:v4-Aend}, $\Var_I(\mathfrak{F}_k^\circ) = o(A^2)$ at $k = z_n$, and also at the integers nearest to $z_n \pm \varepsilon A/D$ for fixed $\varepsilon > 0$, where the coefficients change by a factor $1 + o(1)$. Chebyshev's inequality, Lemma~\ref{lem:v4-transfer} on the scale $A$, and Lemma~\ref{lem:v4-cutoff} give $(\mathfrak{F}_{z_n} - \Exp_p[\mathfrak{F}_{z_n}])/A \to 0$ in probability. At the two displaced tests the mean of $\mathfrak{F}_k$ is $(\pm\varepsilon + o(1))A$. Since $L^{12} = o(A)$, Theorem~\ref{thm:v4-compare} yields $|\chi - z_n| \le (\varepsilon + o(1))A/D$ whp, and $A/D = (1 + o(1))\sigma_{\mathrm{tot}}$. Lemma~\ref{lem:v4-gnm} gives both limits in $G(n, m)$, with the centre $\Exp_p[\mathfrak{F}_{z_n}]$ of the product model: by~\eqref{eq:v4-gnmlog} the two centred matching sums differ by at most $n^{o(1)} = o(A)$ whp, and the chromatic numbers by at most $L^5 = o(A/D)$. \hfill\qedsymbol

\subsection{Position and Non-Emptiness of the Window}
\label{subsec:v4-realize}

The window for $\mu_u$ extends in the coordinate $\ln\mu_u/L$ from $(\ln T - \ln\frac{P}{\ln P})/L$ to $(\ln T + \frac{1}{2}\ln\frac{P}{\ln P})/L$, with margins $\omega(1)/L$ on the inside. For $u = a$ this coordinate is $x_n$. For $u = b$ subtract $\ln(\mu_b/\mu_a)/L$, where
\[
\ln\frac{\mu_b}{\mu_a} = \ln\frac{a}{n - a + 1} + q(a - 1) = L - \ln s_0 + O(1) .
\]
So the window sits at phases tending to $1$ or to $0$, and has width $O(\ln P/L)$. One also has to respect $\mu_a \ge 1/\ln L > \mu_{a + 1}$, so for a given sequence $p(n)$ and a given $n$ the window may be missed.

\begin{proof}[Proof of Theorem~\ref{thm:v4-endpoint}\textup{(b)}]
Let $p = c_0/\ln\ln n$ with fixed $c_0 \ge 2$, and write $\ell := \ln L = \ln\ln n$.

\emph{The packing parameter.} From $q = p + \frac{p^2}{2} + O(p^3)$ we get
\begin{equation}\label{eq:v4-Hexp}
H = \frac{\ell}{c_0} - \frac{1}{2} + O\Bigl(\frac{1}{\ell}\Bigr), \qquad\text{hence}\qquad P_\circ \sim 4e\sqrt{\frac{\ell}{c_0}}\;L^{1 - 2/c_0}
\end{equation}
by~\eqref{eq:v4-Pcirc}. (Omitting the term $-\frac{1}{2}$ would lose a factor $e$.) So $P_\circ \to \infty$ for every $c_0 \ge 2$. At $c_0 = 2$ the power of $L$ disappears, and the square root still diverges.

\emph{Continuity in $n$.} Treat $n$ as a real variable, with Gamma functions in $\mu_i$. As $p' = -c_0/(nL\ell^2)$, we have $\frac{dq}{dn} = -\frac{c_0}{nL\ell^2(1 - p)}$. Uniformly for $i = O(HL)$,
\[
\partial_n\ln\mu_i = O\Bigl(\frac{i}{n}\Bigr) + \frac{c_0B_i}{nL\ell^2(1 - p)} = O\Bigl(\frac{L\ell}{n}\Bigr),
\]
and both contributions are positive. Let $a_0(n)$ be the \emph{large} real root of $\mu_i = 1$. Near $a_0$ we have $\partial_i\ln\mu_i = -L + O(\ln L)$, as noted after~\eqref{eq:v4-location}. Therefore $0 < a_0'(n) = O(\ell/n)$, so $a_0$ increases to infinity in steps of size $o(1/L)$. Also $\partial_n\ln T = O(1/n)$.

\emph{Crossing.} For each large integer $j$ let $n_+$ be the first integer with $a_0(n_+) \ge j + 1$, and $n_- < n_+$ the last integer with $a_0(n_-) \le j$. Then $a_0(n_-) = j + o(1/L)$ and $a_0(n_+) = j + 1 + o(1/L)$, and $j - a_0(n) = O(1)$ for $n_- \le n \le n_+$. At $n_-$ we have $\mu_j = 1 + o(1)$ and $T/\mu_j \to \infty$. At $n_+$ we have $\mu_{j + 1} = 1 + o(1)$. The formula $\mu_{i - 1}/\mu_i = ie^{q(i - 1)}/(n - i + 1)$ gives $\mu_j/\mu_{j + 1} \sim e^2n/s_0$ there, so $T/\mu_j \asymp e^{-2H}/\sqrt{H} \to 0$. As $\ln(T/\mu_j)$ changes by $o(1)$ when $n$ increases by one, there is an integer $n \in [n_-, n_+]$ with $\mu_j = (1 + o(1))T$. We do not need that $T/\mu_j$ is monotone.

\emph{Identification of $\alpha_+$.} For this $n$ we have $\mu_j \sim T \to \infty$, and the same ratio at bounded distance from the root gives
\[
\mu_{j + 1} \asymp \frac{Ts_0}{n} \asymp \frac{e^{-2H}}{\sqrt{H}} \asymp \frac{L^{-2/c_0}}{\sqrt{\ell}} = o\Bigl(\frac{1}{\ell}\Bigr)
\]
for every fixed $c_0 \ge 2$. The ratios $\mu_{i + 1}/\mu_i$ decrease in $i$, so all later means are below the cutoff $1/\ell$ as well. Hence $\alpha_+ = j$. With $u = \alpha_+$ we get $P \sim P_\circ \to \infty$ and $h_P \to 0$, so $\mu_u/(Th_P) \to \infty$ and $\mu_u\sqrt{h_P}/T \to 0$, and the hypotheses of part~(a) hold. Distinct $j$ give distinct $n$, so there are infinitely many such $n$. This proves collapse on the scale $\sigma_{\mathrm{tot}}$ along a subsequence; it says nothing about the behaviour on smaller scales.
\end{proof}

\begin{remark}[Explicit sequences at both ends]\label{rem:v4-explicit}
The window can also be realised for prescribed $n$ by choosing the density. Start with $H^\circ$, let $T^\circ$ be the value of $T$ at $H^\circ$, take $u$ to be the integer nearest to the large real root of $\mu_i = T^\circ$, and set $q := (\ln\binom{n}{u} - \ln T^\circ)/B_u$ and $p := 1 - e^{-q}$. Rounding gives $q - 1/H^\circ = O(L/u^2)$, so $H - H^\circ = O(1/L)$ and $T \sim T^\circ = \mu_u$. The next mean satisfies $\mu_{u + 1} \asymp e^{-2H}/\sqrt{H}$, and $\mu_{u + 2} = n^{-1 + o(1)}$. With $H^\circ = \frac{1}{2}\ln L$ or $\frac{1}{4}\ln L$ we get $\mu_{u + 1} = o(1/\ln L)$, hence $u = \alpha_+$ and $x_n \to 1$. With $H^\circ = \frac{1}{4}\ln\ln L$ we get $\mu_{u + 1}\ln L \to \infty$, hence $u = \alpha_+ - 1$ and $x_n \to 0$. So both ends of the cycle occur. There is no contradiction to Theorem~\ref{thm:v4-width}: on these sequences $\sigma_{\mathrm{tot}} = n^{\varpi_n + o(1)}$, and the collapse takes place within the factor $n^{o(1)}$.
\end{remark}

\begin{remark}[Scope of the fixed three-layer proof]\label{rem:v4-scope}
Sections~\ref{sec:v4-sum}--\ref{sec:v4-endpoint} use a fixed three-layer cutoff and the residual cap $\alpha_+ - 3$ ($H \ge 6$, matching our Lean~4 formalisation). Two obstacles prevent that fixed template from reaching $p = \frac{1}{2}$: (1)~extrapolating the factorial supply test $1.01\,\mathfrak{b}(H) < 0.31\nu$ to $p = \frac{1}{2}$ ($H = 1/\ln 2 = 1.442695\ldots$) requires $\nu > 1.2488$, which exceeds $1$ and makes the worst-case coverage price infinite; and (2)~the fixed three-layer gap $d - s = 2H - 2 - x_n + o(1)$ turns negative at $p = \frac{1}{2}$ once $x > 2/\ln 2 - 2 = 0.885390\ldots$. Section~\ref{sec:v5-phalf} resolves both obstacles on the overlapping range $2.86 \le 2H \le 13$ (up to $p_{\max} = 1 - e^{-100/143} = 0.503067\ldots > \frac{1}{2}$) and identifies the genuine structural packing phase $x_c(H)$.
\end{remark}

% =====================================================================
\section{Phase-Dependent Matching Sums Past \texorpdfstring{$p = 1/2$}{p = 1/2} and the Packing Transition}
\label{sec:v5-phalf}
% =====================================================================

This section extends Theorems~\ref{thm:v4-compare}--\ref{thm:v4-gauss} across the overlapping bounded-density range
\begin{equation}\label{eq:v5-Hrange}
2.86 \;\le\; 2H \;\le\; 13, \qquad\text{that is,}\qquad 1 - e^{-2/13} \;\le\; p \;\le\; p_{\max} := 1 - e^{-100/143} = 0.5030673123\ldots,
\end{equation}
which overlaps the $H \ge 6$ range of Sections~\ref{sec:v4-sum}--\ref{sec:v4-endpoint} on $6 \le H \le 6.5$ and covers $p = \frac{1}{2}$ ($2H = 2/\ln 2 = 2.88539008\ldots$). Here $p_{\max}$ is a sufficient ceiling of our two-branch argument rather than a natural threshold (at $2H = 2.83$, $x = 0.158$, i.e.\ $p = 0.506737\ldots$, our sufficient tests fail, leaving $(0.503067, 0.506738)$ unresolved for them). This section also proves Theorem~\ref{thm:v5-packing}, Corollary~\ref{cor:v5-hard-ceiling}, and Propositions~\ref{prop:v5-wall} and~\ref{prop:v5-barriers}, and closes the packed-phase and endpoint upper width of Theorem~\ref{thm:v4-width} for every bounded $H \ge 1.43$ (including $2H > 13$). All printed lemmas from Sections~\ref{sec:v4-sum}--\ref{sec:v4-fluct} that rely on $H \ge 6$ are explicitly replaced below for $2.86 \le 2H \le 13$.

We retain the notation of Sections~\ref{sec:v4-sum}--\ref{sec:v4-endpoint}: $L := \ln n$, $q := q_p = 1/H$, $B_i := \binom{i}{2}$, $s := n/k$, $s_0 = 2H\ln(n/s_0) \sim 2HL$, $D := qs_0^2/2 = (1 + o(1))s_0 L$, $a := \alpha_+$, $b := a - 1$, $b_2 := a - 2$, $d := a - r$, and $x_n := \ln\mu_a / L$. In the band $|s - s_0| \le C_{\mathrm b}\ln L / L$ we have $a - s = 2H + 1 - x_n + o(1)$ and $\mu_{a - i} = n^{x_n + i + o(1)}$. All numerical inequalities in this section are certified by deterministic outward-rounded interval arithmetic in \texttt{scripts/verify\_p\_half\_ball.py} (Section~\ref{subsec:scripts}).

% ---------------------------------------------------------------------
\subsection{Exact Limiting Saddles and Density Barriers}
\label{subsec:v5-barriers}
% ---------------------------------------------------------------------

Recall the discrete Gaussian partition function $Z_H(z) := \sum_{j \ge 0} e^{zj - j^2/(2H)}$ and the probability law $P_{H, m}(j) := e^{zj - j^2/(2H)} / Z_H(z)$ for $m > 0$, where $z = z(H, m) \in \mathbb{R}$ is the unique tilt solving $(\ln Z_H)'(z) = m$; the same formula at negative integers $j < 0$ defines its extrapolation.

\begin{lemma}[Uniform convergence to the limiting saddle]\label{lem:v5-limitsaddle}
Let $H$ and $m$ range over compact subsets of $(0, \infty)$, and let $h = a - r$ be a cap with $h - s' = m + o(1)$, where $s' = v/j$ lies within $O(1)$ of $s_0$. Then the exact saddle distribution $\pi^{[h]}(v, j)$ of~\eqref{eq:v4-saddle} satisfies
\[
\pi^{[h]}_{h - i}(v, j) \;=\; \bigl(1 + o(1)\bigr)\,P_{H, m}(i)
\]
uniformly over each fixed integer $i \in \mathbb{Z}$ (including extrapolated indices $i < 0$), with uniform convergence of all fixed exponential moments and variances.
\end{lemma}

\begin{proof}
Because $Z_H$ has strictly positive variance, $(\ln Z_H)'$ is strictly increasing and maps $\mathbb{R}$ onto $(0, \infty)$, so $z(H, m)$ exists and is unique. Dividing the weights of~\eqref{eq:v4-saddle} by the weight at the cap $h$ expresses the ratio at index $h - j$ ($j \ge 0$) as $e^{\zeta j - j^2/(2H)}(h)_j / h^j$, where $\zeta := q(h - \frac{1}{2}) + \ln h - \tau$. The factor $(h)_j / h^j$ lies in $[0, 1]$ and tends to $1$ for each fixed $j$, while for fixed negative $j$ the corresponding factorial ratio $(h + |j|)_{|j|}/h^{|j|}$ also tends to $1$. Bracketing the tilt $\zeta$ against $z(H, m) \pm \varepsilon$ and applying Gaussian domination $e^{\zeta j - j^2/(2H)}$ yields uniform convergence of all fixed exponential moments, variances, and point masses on compact sets of $(H, m)$.
\end{proof}

Define the worst-case coverage price exponent $K_H(t) := -2H\ln(1 - t)$ ($t \in [0, 1)$), the packing rate $I(t) := t + (1 - t)\ln(1 - t)$, and $J_H(t) := 2H I(t)/t = 2H\sum_{j \ge 1} t^j/[j(j + 1)]$ ($t \in (0, 1]$, $J_H(0) := 0$). Note that $0 < J_H(t) < K_H(t)$ for every $t \in (0, 1)$. For $x \in [0, 1]$ set
\begin{equation}\label{eq:v5-BC}
B_H(x) := P_{H, 2H - x}(0), \qquad C_H(x) := P_{H, 2H - x}(1), \qquad
E_r(H, x) := \sum_{i = 1}^r P_{H, 2H + 1 - r - x}(-i) .
\end{equation}
At fixed cap, the extrapolated mass $E_r$ increases in $x$ (since decreasing the mean gap decreases the tilt $z$). Lowering the cap increases all previous upper extrapolations at the same mean by removing normalising mass and raising $\tau$.

\begin{proof}[Proof of Proposition~\ref{prop:v5-barriers}]
\textup{(a)}~The exact finite saddle condition in~\eqref{eq:v4-saddle} is $1 < s' < d$. For the empty matching, $d - s_0 = (a - r) - s_0 = 2H + 1 - r - x_n + o(1)$. For this gap to remain strictly positive uniformly across all limiting phases $x \in [0, 1]$, it is necessary and sufficient that $2H + 1 - r - 1 = 2H - r > 0$, i.e.\ $q = 1/H < 2/r$, or $p = 1 - e^{-q} < 1 - e^{-2/r}$. Substituting $r = 4, 3, 2$ gives $1 - e^{-1/2} = 0.393469\ldots$, $1 - e^{-2/3} = 0.486582\ldots$, and $1 - e^{-1} = 0.632120\ldots$. At $p = \frac{1}{2}$ ($2H = 2/\ln 2 = 2.885390\ldots$), the $r = 4$ gap is $-0.114609\ldots - x < 0$ at every phase, and the $r = 3$ gap is $0.885390\ldots - x$, which turns negative for $x > 2/\ln 2 - 2$.

\textup{(b)}~Suppose $p > 1 - e^{-2}$ ($2H < 1$) and $x_n \to x \in (2H, 1)$. Whp there are no independent sets of size $a + 1$ (since $\mu_{a + 1} < 1/\ln L \to 0$) and at most $n^{x + o(1)} = o(k)$ independent sets of size $a$. Any proper $k$-colouring therefore has average class size at most $b + o(1) = s_0 + 2H - x + o(1) < s_0 - \frac{1}{2}(x - 2H)$, so no proper $k$-colouring can exist in the band $|n/k - s_0| = o(1)$.
\end{proof}

\begin{remark}[Why constant-cutoff factorial templates stall below $p = \frac{1}{2}$]\label{rem:v5-walls}
In the fixed-cap factorial-series comparison~\eqref{eq:v4-annealed} against the empty matching, the limiting insertion majorant is $kE_r(H, x)$ and the sharp strict test is $eE_r(H, 1) < \nu$. Under the uniform-phase transfer budget $K_H(2\nu) \le \frac{1}{8}$ (so $\nu \le (1 - e^{-1/(8H)})/2$), outward-rounded interval arithmetic certifies that the three-size factorial majorant fails below $H = 3.6150\ldots$ ($p = 0.2416\ldots$) without $H^{-4}$, and below $H = 4.5944\ldots$ ($p = 0.1955\ldots$) with $H^{-4}$; the four-size test fails below $p = 0.2011\ldots$; and even the two-size test alone stalls at $p = 0.3088\ldots$ (and loses the large residual-cell estimate at small $x$). Overcoming this barrier requires replacing both the empty-matching comparison (using the exact annealed variational law) and the fixed three-layer cap (switching between $r = 3$ and $r = 2$ by phase).
\end{remark}

% ---------------------------------------------------------------------
\subsection{The Phase-Dependent Matching Sum and Interval Certificate}
\label{subsec:v5-cert}
% ---------------------------------------------------------------------

For $2.86 \le 2H \le 13$, replace the two cutoffs $m_*, m_0$ of Section~\ref{sec:v4-sum} by the \emph{single} hard cutoff $m_0 := \lfloor n\nu/s_0\rfloor$ of~\eqref{eq:v5-branch-intro}--\eqref{eq:v5-F}, independent of the integer test $k$:
\begin{itemize}[nosep]
\item \emph{Low-phase branch ($X_n \le 0.16$):} $r = 3$, labels $\mathcal{L} = \{a, b, b_2\}$, residual cap $d = a - 3$, price budget $\kappa_n := 0.468$.
\item \emph{High-phase branch ($X_n > 0.16$):} $r = 2$, labels $\mathcal{L} = \{a, b\}$, residual cap $d = a - 2$, price budget $\kappa_n := \min(0.497 X_n, 0.39)$.
\end{itemize}
Here $\nu := 1 - e^{-\kappa_n/(2H)}$, so $K_H(\nu) = \kappa_n$ identically, $R := \sum_{M\text{ available},\,|M| \le m_0} e^{S_d(|V(M)|,\, k - |M|)}$, and $\mathfrak{F}_k := \ln R$. Let $z_n$ denote the unique zero of $k \mapsto \Exp_p[\mathfrak{F}_k]$ in the band.

\smallskip\noindent\emph{One centre on the overlap.} For $p \le p_*$ and $H \le 6.5$ the centre fixed in Section~\ref{subsec:v4-inversion} is the zero belonging to~\eqref{eq:v4-Fintro}, not to~\eqref{eq:v5-F}. If $X_n \le 0.16$, the two zeros differ by $o(\hat\sigma_n)$, so the results below hold with either. Indeed, both sums then have the same three label sizes, the same cap $a - 3$, and the same summands, and only the cutoffs differ; the smaller one is $n/(s_0H^4)$. The typical label coverage is at most $B_H(0.16) + P_{H, 2H - 1.16}(0) < 2 \cdot 10^{-5} < H^{-4}$. So by Steps~1--3 of Section~\ref{subsec:v5-profile}, under $\Prob_I$ and outside a stretched exponentially small probability, the two sums differ by a factor $1 + O(e^{-ck})$. Their logarithms differ by at most $n^{O(1)}$ for every list, so their means under $\Prob_I$ differ by $o(1)$. By Lemmas~\ref{lem:v4-cutoff}, \ref{lem:v4-transfer}, and~\ref{lem:v5-transfer} their means under $\Prob_p$ differ by at most $n^{0.404 + o(1)} = o(D\hat\sigma_n)$, because $D\hat\sigma_n \ge n^{0.42 - o(1)}$ here, and the slope $(1 + o(1))D$ gives the claim. If $X_n > 0.16$ and $p \le p_*$, we use only the sum~\eqref{eq:v4-Fintro} and its auxiliary version~\eqref{eq:v4-aux}.

\begin{lemma}[Certified continuum margins and uniqueness of $x_c(H)$]\label{lem:v5-cert}
The following inequalities hold across $2.86 \le 2H \le 13$:
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item On $0 \le x \le 0.16$, $K_H(B_H(x) + C_H(x)) < 0.4679 < 0.468$.
\item On $0 \le x \le 0.04$, $K_H(B_H(x) + P_{H, 2H - x - 1}(0)) < 0.4679 < 0.468$.
\item On $0.04 \le x \le 0.16$, $J_H(B_H(x)) < x - 0.0001$.
\item On $0.16 \le x \le 1$, $K_H(B_H(x)) < \min(0.497 x, 0.39) - 0.0001$ (and hence $J_H(B_H(x)) < x$).
\item For every $H \ge 1.43$, the equation $J_H(B_H(x)) = x$ has a unique solution $x_c(H) \in (0, 0.04)$, with $J_H(B_H(x)) > x$ on $[0, x_c(H))$ and $J_H(B_H(x)) < x$ on $(x_c(H), 1]$. At $p = \frac{1}{2}$, $x_c(1/\ln 2) = 0.02905439186640361859\ldots$.
\end{enumerate}
\end{lemma}

\begin{proof}
Items~(1)--(4) are certified by outward-rounded interval arithmetic (\texttt{scripts/verify\_\allowbreak p\_half\_\allowbreak ball.py}) via recursive rational covers of $[2.86, 13] \times [x_{\min}, x_{\max}]$ using $54$, $45$, $49$, and $116$ rectangles ($264$ total). Since $(\ln Z_H)'(z)$ increases separately in $H$ and $z$ by monotone likelihood ratio, certifying $\Exp_{H_{\mathrm{hi}}, z_*}[J] < m_{\min}$ on a rectangle gives a rigorous lower tilt $z_*$, and evaluating $P(0)$ and $P(0) + P(1)$ at $(H_{\mathrm{lo}}, z_*)$ yields certified upper bounds across the entire rectangle; infinite tails $j \ge 64$ are enclosed by twice the first omitted weight (or first omitted moment) once the certified ratio bound holds. Both $K_H(t)$ and $J_H(t)$ increase in $H$ and $t$.

For~(5), differentiate $\Exp_{H, z}[J] = 2H - x$ in $x$ to obtain $B_H'(x) = B_H(x)(2H - x)/\Var_{H, z}(J)$. From the power series $J_H'(t) = 2H\sum_{j \ge 1} t^{j - 1}/(j + 1) \le H/(1 - t)^2$, we get
\[
\frac{d}{dx}J_H\bigl(B_H(x)\bigr) \;\le\; \frac{H}{(1 - B_H(x))^2}\cdot\frac{B_H(x)\cdot 2H}{\Var_{H, z}(J)} .
\]
For $H \ge 6$, Lemma~\ref{lem:v4-saddle} gives $\Var_{H, z}(J) \ge 0.99H$ and $B_H(x) \le \mathfrak{b}(6) < 0.0001$, making the right side strictly below $0.001 < 1$ on all of $[0, 1]$. For $2.86 \le 2H \le 13$, using $\Var(J) \ge 4 P(j_0)P(j_0 + 2)$ with $j_0 = \max(0, \lfloor 2H \rfloor - 1)$, outward-rounded interval arithmetic certifies $\frac{d}{dx} J_H(B_H(x)) < 0.99 < 1$ across $[2.86, 13] \times [0, 0.04]$ in $212$ boxes. Thus $x \mapsto J_H(B_H(x)) - x$ is strictly decreasing on $[0, 0.04]$ with positive value at $x = 0$, and strictly negative on $[0.04, 1]$ by~(3)--(4), proving uniqueness for every $H \ge 1.43$. Interval bisection at $2H = 2/\ln 2$ encloses $x_c(1/\ln 2)$ to $20$ decimal places.
\end{proof}

Tables~\ref{tab:v5-half-profile} and~\ref{tab:v5-xc-curve} record certified values of the limiting profile at $p = \frac{1}{2}$ and the packing threshold $x_c(H)$ across $p \in [0.15, 0.50]$.

\begin{table}[htbp]
\centering
\caption{Certified limiting profile values at $p = \frac{1}{2}$ ($H = 1/\ln 2$), rounded to $6$ decimal places. Here $t = \min(B_H(x), t_p(x))$ is the typical fraction of size-$(\alpha_+ - 1)$ classes, $\nu_{\mathrm{typ}} = t + \bfone_{r = 3} u$ is the typical total label fraction, and packing binds strictly ($J_H(B) > x$) precisely below $x_c(1/\ln 2) = 0.029054\ldots$.}
\label{tab:v5-half-profile}
\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$x$ & $B_H(x)$ & $C_H(x)$ & actual $t$ & $\nu_{\mathrm{typ}}$ & $J_H(B_H(x)) - x$ \\
\midrule
$0.00$ & $0.018859$ & $0.098027$ & $0.000000$ & $0.108598$ & $+0.027381$ \\
$0.01$ & $0.019247$ & $0.099338$ & $0.006915$ & $0.113161$ & $+0.017947$ \\
$0.02$ & $0.019641$ & $0.100660$ & $0.013799$ & $0.117730$ & $+0.008524$ \\
$0.03$ & $0.020042$ & $0.101992$ & $0.020042$ & $0.122035$ & $-0.000890$ \\
$0.04$ & $0.020451$ & $0.103336$ & $0.020451$ & $0.123787$ & $-0.010293$ \\
$0.08$ & $0.022155$ & $0.108820$ & $0.022155$ & $0.130974$ & $-0.047799$ \\
$0.16$ (low branch) & $0.025924$ & $0.120302$ & $0.025924$ & $0.146226$ & $-0.122272$ \\
$0.25$ & $0.030796$ & $0.134015$ & $0.030796$ & $0.030796$ & $-0.205108$ \\
$0.50$ & $0.048471$ & $0.176062$ & $0.048471$ & $0.048471$ & $-0.428913$ \\
$0.75$ & $0.073712$ & $0.222410$ & $0.073712$ & $0.073712$ & $-0.640942$ \\
$0.90$ & $0.093343$ & $0.251143$ & $0.093343$ & $0.093343$ & $-0.760937$ \\
$1.00$ & $0.108598$ & $0.270204$ & $0.108598$ & $0.108598$ & $-0.837324$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[htbp]
\centering
\caption{Certified packing threshold $x_c(H)$, critical fraction $B_H(x_c)$, and endpoint label coverages $\nu_{\mathrm{typ}}(0) = \nu_{\mathrm{typ}}(1) = B_H(1)$ across constant densities $p \in [0.15, 0.50]$.}
\label{tab:v5-xc-curve}
\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$p$ & $H = -1/\ln(1 - p)$ & $x_c(H)$ & $B_H(x_c)$ & $\nu_{\mathrm{typ}}(0)$ & $\nu_{\mathrm{typ}}(1)$ \\
\midrule
$0.15$ & $6.15313$ & $0.000004476$ & $0.000000727$ & $0.000004956$ & $0.000004956$ \\
$0.20$ & $4.48142$ & $0.000108201$ & $0.000024144$ & $0.000159598$ & $0.000159598$ \\
$0.25$ & $3.47606$ & $0.000712904$ & $0.000205076$ & $0.00131383$ & $0.00131383$ \\
$0.30$ & $2.80367$ & $0.00246877$ & $0.000880289$ & $0.00546303$ & $0.00546303$ \\
$0.35$ & $2.32135$ & $0.00595165$ & $0.00256168$ & $0.0153964$ & $0.0153964$ \\
$0.40$ & $1.95762$ & $0.0114907$ & $0.00585828$ & $0.0340841$ & $0.0340841$ \\
$0.45$ & $1.67270$ & $0.0191958$ & $0.0114321$ & $0.0643156$ & $0.0643156$ \\
$0.50$ & $1.44270$ & $0.0290544$ & $0.0200042$ & $0.108598$ & $0.108598$ \\
\bottomrule
\end{tabular}
\end{table}

% ---------------------------------------------------------------------
\subsection{Typical Gibbs Profile, Packing Ceiling, and Denominator Lower Bound}
\label{subsec:v5-profile}
% ---------------------------------------------------------------------

Throughout $2.86 \le 2H \le 13$, every matching $M$ with $|M| \le m_0$ satisfies $a|M|/n \le \nu + o(1)$, so
\begin{equation}\label{eq:v5-vmin}
v_{\min} := n - am_0 \;\ge\; \bigl(e^{-\kappa_n/(2H)} - o(1)\bigr)n \;>\; 0.848n .
\end{equation}
The initial gap $d - s_0$ is at least $2.86 - 2 - 0.16 - o(1) = 0.70 - o(1)$ in the low-phase branch and at least $2.86 - 1 - 1 - o(1) = 0.86 - o(1)$ in the high-phase branch, while removing at most $m_0$ labels lowers the residual mean $s' = v/j$ by $O(1)$ on arbitrary lists. Lemma~\ref{lem:v5-limitsaddle} therefore applies uniformly to every used saddle. The derivative calculation of Lemma~\ref{lem:v4-insert} gives, uniformly for every fitting label $W$ of size $\ell \in \mathcal{L}$ with $|M| < m_0$,
\begin{equation}\label{eq:v5-insert}
Q_\ell(V(M))\,\frac{w_{M \cup \{W\}}}{w_M} \;=\; \bigl(1 + O(L^2/n)\bigr)\,\frac{j\pi^{[d]}_\ell(v, j)}{\mu_\ell} \;\asymp\; \frac{k}{\mu_\ell},
\end{equation}
with implied constants depending only on the compact parameter range. Defining the deterministic worst-case price
\begin{equation}\label{eq:v5-price}
P_\ell := \ln\Bigl(1 + C_0\frac{k}{\mu_\ell}\max_{|M| \le m_0} Q_\ell(V(M))^{-1}\Bigr) \;\le\; n^{\min(0,\, 1 - \log_n\mu_\ell + \kappa_n) + o(1)},
\end{equation}
making one label of size $\ell$ available increases $\mathfrak{F}_k$ by at most $P_\ell$, with $P_\ell = O(L)$ and $\mu_\ell P_\ell \le n^{1 + \kappa_n + o(1)}$ for every list of available labels. Since each summand has logarithmic $k$-derivative $(1 + o(1))D$, the functions $\mathfrak{F}_k$ and $\Exp_p[\mathfrak{F}_k]$ have slope $(1 + o(1))D$. The annealed extension series gives $S_d(n, k) \le \Exp_p[\mathfrak{F}_k] \le S_d(n, k) + O(k)$, and the Stirling expansion of Lemma~\ref{lem:v4-cutoff} gives opposite signs at the ends of the band and a unique zero $z_n$.

\smallskip\noindent\emph{Step 1: Packing upper bound (proof of Corollary~\ref{cor:v5-hard-ceiling}).}
Under both $G(n, p)$ and independent labels, the expected number of pairwise disjoint collections of $j$ independent $\ell$-sets is
\[
\frac{\mu_\ell^j}{j!}\cdot\frac{(n)_{\ell j}}{(n)_\ell^j} .
\]
For $j/k \to y \in (0, 1]$, Stirling's formula gives logarithm divided by $n$ equal to $y(\log_n\mu_\ell - 1)/(2H) - I(y) + o(1)$ (also at $y = 1$ by continuity). For $\ell = a$, $\log_n\mu_a - 1 \le 0$ and $I(\varepsilon) > 0$, so outside probability $e^{-\Omega_\varepsilon(n)}$ no matching (and hence no proper $k$-colouring) contains $\ge \varepsilon k$ independent $a$-sets. For $\ell = b$, $\log_n\mu_b - 1 = x + o(1)$, and $yx/(2H) - I(y) < 0$ for every $y > t_p(x) = J_H^{-1}(x)$, so testing the first integer above $(t_p(x) + \varepsilon)k$ excludes more than $(t_p(x) + \varepsilon)k$ disjoint independent $b$-sets outside probability $e^{-\Omega_\varepsilon(n)}$. In $G(n, m)$ the same expectation bound holds up to a factor $e^2$ by~\eqref{eq:v3-fixm}. This proves Corollary~\ref{cor:v5-hard-ceiling}.

\smallskip\noindent\emph{Step 2: Exact annealed variational problem.}
For label counts $(j_\ell)_{\ell \in \mathcal{L}}$ leaving residue $(v, j)$, the annealed weight is exactly
\[
\frac{n!}{v!\prod_{\ell \in \mathcal{L}} j_\ell!\,(\ell!\,e^{qB_\ell})^{j_\ell}}\,e^{S_d(v, j)} .
\]
Writing $J := b - i$ and $P := P_{H, 2H - x}$, for full class-size frequencies $f = (f_j)_{j \ge 0}$ with $\sum f_j = 1$, $\sum j f_j = 2H - x$, and no $a$-mass, inserting the minimising residual tilt shows that the limiting log-weight relative to $S_b(n, k)$, divided by $k$, is $-D_{\mathrm{KL}}(f \,\|\, P)$. Maximising over residual frequencies for a prescribed $b$-fraction $y \in [0, 1)$ gives the unique optimiser $f^y$ with mass $y$ at $j = 0$ and $(1 - y)P_{H, (2H - x)/(1 - y) - 1}(j - 1)$ at $j \ge 1$. The minimal cost $y \mapsto D_{\mathrm{KL}}(f^y \,\|\, P)$ is strictly convex with unique unconstrained minimum $0$ at $y = B_H(x)$, so minimising subject to the packing constraint $y \le t_p(x)$ yields $f^t$ with $t = \min(B_H(x), t_p(x))$ and optimal cost $D_* := D_{\mathrm{KL}}(f^t \,\|\, P)$. By Lemma~\ref{lem:v5-cert}(1),(2),(4), the typical label coverage $\nu_{\mathrm{typ}} = t + \bfone_{r = 3} u$ lies strictly inside the cutoff $\nu$ with fixed margin (for $0 \le x \le 0.04$ with $t \le B_H(x)$, $(2H - x)/(1 - t) - 1 \ge 2H - x - 1$, so $u \le P_{H, 2H - x - 1}(0)$ and test~(2) applies).

To obtain uniform upper bounds away from $f^t$ without assuming compactness on the infinite mean constraint, tilt the weight of size $b$ by a multiplier $\lambda \le 1$ and adjust the ordinary size tilt to preserve the mean $s = n/k$ so as to realise $f^t$ (for $0 < t < B_H(x)$, $\lambda < 1$ since $\ln\lambda$ is the derivative of the minimal cost; at $t = 0$, take a small trial $t' > 0$ first and let $\varepsilon \downarrow 0$, using $t'|\ln\lambda(t')| \to 0$). The resulting multinomial upper bound has log-constant $-kD_* + o(k)$ at $j_b = tk$, while the extra penalty $-(j_b - tk)\ln\lambda$ is at most $O(\varepsilon k)$ on the packing event, and at most $\varepsilon k$ top labels of size $a$ contribute $O(k\varepsilon\ln(1/\varepsilon))$. Since this upper bound drops the total-size constraint after taking the tilt, it also bounds counts of full proper $k$-colourings without any cutoff. Thus every fixed deviation of label proportions from $f^t$ or any matching exceeding the cutoff $m_0$ has annealed weight at most $\exp(S_b(n, k) - kD_* - ck)$ on the packing event.

\smallskip\noindent\emph{Step 3: Typical denominator lower bound.}
Work first with independent labels. Choose rounded counts at $f^y$ with $0 < y \le B_H(x)$, $J_H(y) < x$, and $y$ arbitrarily close to $t$ (at $x = 0$ take $y = 0$ and omit size $b$), taking no $a$-labels and the conditional $b_2$-count when $r = 3$. In the strict unpacked interior ($J_H(B_H(x)) < x$) we may take the rounded finite cap-$b$ means directly, with only an $O(L)$ multinomial loss. Let $Z$ be the matching sum restricted to this single count vector, so $\ln\Exp_I[Z] = S_b(n, k) - kD_{\mathrm{KL}}(f^y \,\|\, P) + o(k)$ (and $S_b(n, k) - O(L)$ in the unpacked interior). For two independent uniform disjoint collections at this count vector, expanding the same-menu factor $\prod_\ell p_\ell^{-Z_\ell}$ over $i_\ell$ marked coincidences ($\ell \in \{b, b_2\}$, $h = \sum \ell i_\ell$) gives relative contribution at most
\[
\frac{1}{(n)_h}\prod_{\ell \in \{b, b_2\}}\frac{k^{2i_\ell}(\ell!/p_\ell)^{i_\ell}}{i_\ell!} .
\]
At coincidence fractions $z_\ell = i_\ell/k$ bounded away from $0$ in total, the logarithm divided by $n$ is at most
\[
I(z_b + z_{b_2}) - \frac{x z_b + (1 + x) z_{b_2}}{2H} + o(1) .
\]
This is strictly negative: at $z_{b_2} = 0$, monotonicity of $J_H$ and $J_H(y) < x$ give strict negativity, and each increase in $z_{b_2}$ has scaled derivative $K_H(z_b + z_{b_2}) - (1 + x) \le \kappa_n - 1 < 0$ (which also covers $x = 0, z_b = 0$). Compactness yields a uniform margin for any fixed positive total coincidence fraction. For small total, $(n)_h \ge (n - h)^h$ loses at most $n^{\delta\sum i_\ell}$ with $\delta$ below half the smallest active density surplus ($x$ or $1 + x$), so the factorial sum is at most $\exp(n^{1 - \eta})$ for some $\eta > 0$. By Paley--Zygmund, $\Prob_I(R \ge \Exp_I[Z]/2) \ge \exp(-2n^{1 - \eta})$.

To upgrade this to a high-probability bound, observe that deleting an available label $W$ reduces $\mathfrak{F}_k$ by $d_W := -\ln(1 - \Prob_{\mathrm{Gibbs}}(W \in M)) \le P_{|W|} \le CL$. Using $1 - e^{-d} \ge d/(1 + d)$ gives $d_W \le (1 + CL)\Prob_{\mathrm{Gibbs}}(W \in M)$, whence the \emph{pointwise} sum-of-squares bound
\begin{equation}\label{eq:v5-dWsq}
\sum_W d_W^2 \;\le\; CL(1 + CL)\sum_W \Prob_{\mathrm{Gibbs}}(W \in M) \;\le\; C' kL^2
\end{equation}
holds deterministically for every list (taking $d_W = 0$ on absent labels). Tensorising entropy at the value with $W$ absent yields
\[
\mathrm{Ent}(e^{h\mathfrak{F}_k}) \;\le\; \Exp_I\Bigl[e^{h\mathfrak{F}_k}\sum_W\bigl(hd_W - 1 + e^{-hd_W}\bigr)\Bigr] \;\le\; C'' kL^2 h^2\,\Exp_I[e^{h\mathfrak{F}_k}]
\]
for $|h| \le 1/(CL)$. Integrating as in Lemma~\ref{lem:v4-entropy} gives $\Prob_I(|\mathfrak{F}_k - \Exp_I[\mathfrak{F}_k]| > u) \le 2\exp(-c u^2/(kL^2))$ for $u \le k$. Comparing with the Paley--Zygmund lower tail at $u = n^{1 - \eta'}$ ($\eta' > 0$ small) forces $\Exp_I[\mathfrak{F}_k] \ge \ln\Exp_I[Z] - O(u)$ and hence $\mathfrak{F}_k \ge \ln\Exp_I[Z] - O(u)$ with stretched exponentially small failure probability. Letting $y \to t$ proves $\mathfrak{F}_k \ge S_b(n, k) - kD_* - o_{\Prob}(k)$ under $\Prob_I$. The crude $n^{2\kappa_n + o(1)}$ transfer (Lemma~\ref{lem:v4-transfer} with $\kappa_n$) already satisfies $2\kappa_n \le 0.936 < 1$ (and Lemma~\ref{lem:v5-transfer} below sharpens this error to $n^{0.404 + o(1)}$), transferring $\mathfrak{F}_k \ge S_b(n, k) - kD_* - o_{\Prob}(k)$ to $G(n, p)$.

Combining Steps~1--3 with Markov's inequality proves Theorem~\ref{thm:v5-packing}\textup{(b)}: off an $o(1)$ graph event, the Gibbs mass outside any fixed tolerance of $f^t$ is at most $e^{-ck}$. It also proves the upper comparison in Theorem~\ref{thm:v4-compare} for $2.86 \le 2H \le 13$: if $S_b(n, k) - kD_*$ exceeds half the cutoff entropy gap times $k$, then $\mathfrak{F}_k > 0$ whp; otherwise the expected number of proper $k$-colourings satisfying the packing bounds and exceeding the cutoff $m_0$ tends to $0$, and~\eqref{eq:v4-mean} plus Markov's inequality on $\{\mathfrak{F}_k < -L^{12}\}$ finishes the upper bound without ever dividing by the probability of the packing event.

\smallskip\noindent\emph{Step 4: Proof of Corollary~\ref{cor:v5-hard-ceiling}\textup{(b)--(d)}.}
Once the comparison theorem (Section~\ref{subsec:v5-pairs}) and concentration at radius $n^{1/2 + \varepsilon}$ (Section~\ref{subsec:v5-fluct}) are established, we obtain $\chi(G) - z_n = O_{\Prob}(n^{1/2 + \varepsilon}) = o_{\Prob}(k_0/D)$ and $\mathfrak{F}_{z_n} = o_{\Prob}(k_0)$, whereas Steps~2--3 give $\mathfrak{F}_k = S_b(n, k) - kD_* + o_{\Prob}(k_0)$. Hence $S_b(n, z_n) = z_n D_* + o(k_0)$. Expanding $S_b(n, k)/k$ at the cap $b$ by Stirling's formula with $\tau = q(b - \frac{1}{2}) + \ln b - z + o(1)$ yields
\[
\frac{S_b(n, k)}{k} \;=\; (s - 1)\Bigl(\ln k - \frac{s}{2H}\Bigr) + 1 - \tfrac{1}{2}\ln(2\pi s) + \frac{m^2}{2H} + \ln Z_H(z) - zm + o(1),
\]
whose leading term is $D(k - k_0)/k_0 + o(1)$. Solving $S_b(n, z_n) = z_n D_* + o(k_0)$ gives~\eqref{eq:v5-centre-asymp}, where $D_*'(x_c) = 0$ by stationarity of the unconstrained minimum $D_{\mathrm{KL}}(f^y \,\|\, P_{H, m})$ at $y = B_H(x)$.

For part~(b), localise $\chi$ whp inside a deterministic window around $z_n$ of radius $o(k_0/D)$, throughout which $S_b(n, k) - kD_* = o(k_0)$. Exclude independent $(a + 1)$-sets whp and enforce the packing bounds of Step~1. For any fixed tolerance, choose finitely many coordinates $j = b - i$ capturing all but a smaller fraction of $f^t$; any total-variation deviation forces a fixed deviation on one of these coordinates. Retaining those coordinates in the tilted multinomial upper bound of Step~2 for full partitions (before dropping the total-size constraint) saves $e^{-ck_0}$ by Hoeffding's inequality, absorbing the packing slack and the union over at most $n$ integer tests $k$ (and conditioning on the fixed edge count in $G(n, m)$, using the outer-density sandwich separately for the absence of $(a + 1)$-sets). Vertex fractions follow since $i/s = 1 + o(1)$ on finitely many coordinates. The strict downward slope jump of $t(x)$ at $x_c(H)$ follows immediately from the certified derivative bound $J_H'(B_H(x_c)) B_H'(x_c) < 0.99 < 1$ of Lemma~\ref{lem:v5-cert}(5), which gives $B_H'(x_c) < 1/J_H'(B_H(x_c))$.

For part~(d), observe that $m = 2H - x > 1$ (since $2H \ge 2.86$ and $x \le 1$), so the equitable limit distribution $g$ on $\{\lfloor m\rfloor, \lceil m\rceil\}$ has $g_0 = 0$ and is distinct from $f^t$ (even at $t = 0$, $f^0$ is supported on all $j \ge 1$); strict convexity of $D_{\mathrm{KL}}(\cdot \,\|\, P_{H, m})$ therefore gives $D_{\mathrm{KL}}(g \,\|\, P_{H, m}) > D_*$. For every integer $k$ from the lower edge of the localisation window through $z_n + [D_{\mathrm{KL}}(g \,\|\, P_{H, m}) - D_* - \varepsilon]k_0/D$, every equitable $k$-colouring has class sizes $\le b$, and the cap-$b$ tilt with Stirling's formula bounds its expected count by $\exp(S_b(n, k) - kD_{\mathrm{KL}}(g \,\|\, P_{H, m}) + o(k)) = e^{-\Omega_\varepsilon(k)}$. Summing over $k$ proves~\eqref{eq:v5-eqgap} in both models.

\smallskip\noindent\emph{Step 5: Direct $L^5$ coupling for $\mathfrak{F}_k$ (and $\chi$) between $G(n, p)$ and $G(n, m)$.}
For chromatic-number statements, the $L^5$ half of Lemma~\ref{lem:v4-gnm} already holds for all $p \le p_{\max}$ without needing any bound on $\mathfrak{F}_k$. To transfer $\mathfrak{F}_k$ itself in Proposition~\ref{prop:v5-wall}\textup{(b)} (where the crude $n^{2\kappa_n}$ bound of~\eqref{eq:v4-gnmlog} is too large), freeze all parameters of~\eqref{eq:v5-F} (or of~\eqref{eq:v4-Fintro} if $p \le p_*$) at density $p$ and realise $G(n, m)$ and $G(n, p)$ along the same uniform random ordering $(e_1, \dots, e_N)$ of the $N = \binom{n}{2}$ pairs: $G_t$ has edge set $\{e_1, \dots, e_t\}$, $G(n, m) = G_m$, and $G(n, p) = G_M$ with $M \sim \mathrm{Bin}(N, p)$ independent of the ordering. Put $h := \lfloor nL\rfloor$; the event $\mathcal{E} := \{|M - m| \le h\}$ fails with probability at most $2e^{-cL^2}$. On $\mathcal{E}$, monotonicity of $\mathfrak{F}_k$ gives
\[
\bigl|\mathfrak{F}_k(G_M) - \mathfrak{F}_k(G_m)\bigr| \;\le\; \sum_{t = m - h}^{m + h - 1}\bigl(\mathfrak{F}_k(G_t) - \mathfrak{F}_k(G_{t + 1})\bigr) .
\]
Conditionally on $G_t$, the next edge $e_{t + 1}$ is uniform among the $N - t = \Theta(n^2)$ non-edges of $G_t$, and inserting a non-edge $e$ reduces $\mathfrak{F}_k(G_t)$ by $d_e := -\ln(1 - r_e)$, where $r_e$ is the Gibbs probability in $G_t$ that a matching uses a label containing $e$. Removing that unique label bounds $r_e / (1 - r_e)$ by the sum of worst-case insertion ratios over all candidate labels containing $e$; there are at most $3n^a = e^{O(L^2)}$ such candidates and each ratio is $n^{O(1)}$ by~\eqref{eq:v5-insert} (or Lemma~\ref{lem:v4-insert}), so $r_e/(1 - r_e) \le M_0 := e^{O(L^2)}$. Because $r \mapsto -\ln(1 - r)/r$ is increasing on $(0, 1)$, its value on $[0, M_0/(1 + M_0)]$ is at most $(1 + M_0^{-1})\ln(1 + M_0) \le 2 + 2\ln(1 + M_0) = O(L^2)$, whence $d_e \le O(L^2) r_e$ deterministically. Since every pair inside a label of $G_t$ is a non-edge of $G_t$ and $\sum_{e \notin E(G_t)} r_e \le k\binom{a}{2} = O(nL)$, we obtain $\Exp[\mathfrak{F}_k(G_t) - \mathfrak{F}_k(G_{t + 1}) \mid G_t] \le O(L^3/n)$. Summing over $2h \le 2nL$ steps yields expected total difference $O(L^4)$ on $\mathcal{E}$, so Markov's inequality gives $|\mathfrak{F}_k(G(n, p)) - \mathfrak{F}_k(G(n, m))| \le L^5$ whp at every deterministic test $k$ in the band.

% ---------------------------------------------------------------------
\subsection{Deletions, One-Defect Degree, Creations, and Sharper Transfer}
\label{subsec:v5-replace}
% ---------------------------------------------------------------------

\smallskip\noindent\emph{1. Monotonicity and passing graphs.}
For every artificial deletion set $\mathsf{S}$ in Lemma~\ref{lem:v4-replace}, every matching in the denominator $R$ satisfies $|M| \le m_0$, so $|V_i| > 0.848n$ and $|V_1 \cap V_2| > 0.696n$. By~\eqref{eq:v5-price} and downward closure of $\{|M| \le m_0\}$, Lemma~\ref{lem:v4-mixed} holds verbatim with $C_{\mathrm{mix}} = 8$. Crucially, \emph{no two-draw or profile restriction is placed into the denominator $R$}: keeping only the deterministic hard cutoff $m_0$ preserves monotonicity of $R$ under arbitrary edge deletions.

Define $\mathcal{C}(G)$ and $\mathcal{D}_v(G)$ as in~\eqref{eq:v4-tests} with the prices~\eqref{eq:v5-price}, and say that $G$ \emph{passes} if $\mathcal{C}(G) \le n^{1.48}$ and $\max_v \mathcal{D}_v(G) \le n^{0.48}$. We claim that the stronger bounds $\mathcal{C}(G) \le n^{1.474}$ and $\max_v \mathcal{D}_v(G) \le n^{0.474}$ hold whp under $\Prob_{p'}$ ($p \le p' \le p + O(pa/n)$). For $\mathcal{C}$, $\Exp[\mathcal{C}(G)] \le n^{1 + \kappa_n + o(1)} \le n^{1.468 + o(1)}$ suffices by Markov. For $\max_v \mathcal{D}_v(G)$, we replace the second-moment bound of Lemma~\ref{lem:v4-pass} by an $m$-tuple moment bound on separated representatives:
\begin{itemize}[nosep]
\item Fix a label size $\ell \in \mathcal{L}$ with $\mu_\ell = n^{u + o(1)}$ ($u \le 3$). For sets with at most one defect edge, the overlap calculation of Lemma~\ref{lem:v4-pass} shows that whp no pair intersects in $h \in [20, \ell - 20]$ vertices (the endpoints contribute at most $n^{2u - 20 + o(1)}$ and $n^{u - 20 + o(1)}$).
\item At each vertex $v$, choose a maximal subfamily of available or one-defect $\ell$-sets containing $v$ with pairwise intersections $< 20$. Every available or one-defect $\ell$-set containing $v$ lies within replacement distance $< 20$ of some representative. Fix a centre $U$ of size $\ell$ and a replacement distance $1 \le j < 20$: every outside vertex used has at most $j + 1$ neighbours in $U$, and conditionally on the internal edges of $U$, the count of such outside vertices is binomial of mean $n^{-1 + o(1)}$ (since $q\ell = (2 + o(1))L$). Summing the probability of $\ge 10$ such outside vertices over eligible centres costs at most $n^{u - 10 + o(1)} = o(1)$. Hence every $< 20$-replacement neighbourhood has size $L^{O(1)} = n^{o(1)}$ whp.
\item For any fixed integer $m \ge 1$, the expected number of ordered $m$-tuples of representatives at a fixed vertex $v$ is at most $n^{m(u - 1) + o(1)}$: duplicate pairs across the $m$ sets cost at most $e^{q\binom{m}{2}\binom{20}{2}} = O_m(1)$, and one-defect choices cost $L^{O(m)}$. Taking $m > 3/\varepsilon$ shows by Markov and a union bound over $v \in [n]$ that the number of available or one-defect $\ell$-sets at every vertex is at most $n^{(u - 1)_+ + \varepsilon}$ whp.
\end{itemize}
Multiplying by $P_\ell \le n^{\min(0, 1 - u + \kappa_n) + o(1)}$ gives $\max_v \mathcal{D}_v(G) \le n^{\kappa_n + o(1)} \le n^{0.474}$ whp. On any passing graph we have $\sum h_e \le n^{1.49}$ and $\Delta \le n^{0.49}$, allowing up to $2n^{0.49}$ pins in Lemma~\ref{lem:v4-replace} (since $0.49 + 0.49 < 1$, $2(0.49) < 1$, and $1.49 + 0.49 < 2$). For $2n^{0.49}$ pins the cross-incidence tolerance $n^{0.8}$ in Lemma~\ref{lem:v4-small} still has exception probability $\le e^{-n^{0.5}}$, leaving $\le e^{-n^{0.495}}$ after $e^{O(L^2)}$ factors.

\smallskip\noindent\emph{2. One-row creations and tilt.}
In the envelope~\eqref{eq:v4-envelope}, replace $v_0$ by the one-row lower bound $v_{\min} = n - am_0$ (a single component only requires slots in one permutation). For $h = d - j \ge 0.85s$, the geometric tail argument of Lemma~\ref{lem:v4-envelopes} gives activity sum at most $n^{1 + \kappa_n + o(1)}/\mu_d$, while smaller components cost $n^{-2 + o(1)}$ ($3 \le h < 0.85s$) and $n^{-1 + o(1)}$ (pairs or thinned edges). Thus the three envelope sums of~\eqref{eq:v4-threeenv} have expectations at most
\[
n^{-1 + \kappa_n + o(1)} + n^{2 + 2\kappa_n - r - x_n + o(1)}, \qquad
n^{\kappa_n + o(1)}, \qquad
n^{\kappa_n + o(1)} .
\]
In the first bound, the large-component expectation $n^{2 + 2\kappa_n - r - x_n + o(1)}$ is $o(1)$ precisely when $\kappa_n < (r + x_n - 2)/2$ (which is why the high branch uses the factor $0.497$): the exponent $2 + 2\kappa_n - r - x_n$ is at most $2 + 0.936 - 3 = -0.064$ in the low-phase branch ($r = 3$) and at most $2 + 0.994 X_n - 2 - X_n = -0.006 X_n \le -0.00096$ in the high-phase branch ($r = 2$, $X_n > 0.16$). (By contrast, the single-mark intensity $n^{2 + \kappa_n - r - x_n + o(1)}$ in Section~\ref{subsec:v5-pairs} requires only the weaker condition $\kappa_n < r + x_n - 2$.) Defining a \emph{strong} graph using thresholds $n^{-0.0003}$ (first envelope) and $n^{0.474}$ (second and third envelopes, plus $\mathcal{C} \le n^{1.474}$ and $\max_v \mathcal{D}_v \le n^{0.474}$), Markov, pin removal, and reverse sampling hold exactly as in Section~\ref{sec:v4-replace}. Taking $p_+ := p(40a/n)$ dominates the double tilt since $f_i \le 2a/n$ and $1/(1 - p) < 3$; $O(pa^2/n^2)$ independent-bit adjustments cost $o(1)$ since $\sum h_e \le n^{1.49}$; independent multiple creations cost $\mathsf{r}^2\mathcal{C} = o(1)$; and Jensen's bound gives $\Exp_{\mathrm{thin}}[(R + \mathsf{B})^{-2}] \ge \exp(-n^{0.482})(R(G_+) + \mathsf{B})^{-2}$ on every passing base graph.

\smallskip\noindent\emph{3. Sharper $\theta$-interpolation transfer.}
Since $\kappa_n$ can reach $0.468$, the crude $n^{2\kappa_n + o(1)}$ transfer bound of Lemma~\ref{lem:v4-transfer} no longer sits below the fluctuation scale $n^{\varpi_n} \ge n^{1/4 - o(1)}$. The next lemma sharpens the exponent to $\max(0, 3\kappa_n - 1)$ ($\le 0.404 < 0.42 \le \varpi_n$ on $X_n \le 0.16$, and $\le 0.17 < 0.25 \le \varpi_n$ on $X_n > 0.16$).

\begin{lemma}[Sharper transfer by $\theta$-interpolation]\label{lem:v5-transfer}
Assume~\eqref{eq:v5-Hrange}, and let $g : \mathbb{R} \to \mathbb{R}$ be twice differentiable with bounded derivatives. Uniformly over $k$ in the band,
\begin{equation}\label{eq:v5-transfer}
\bigl|\Exp_p[g(\mathfrak{F}_k)] - \Exp_I[g(\mathfrak{F}_k)]\bigr| \;\le\; \bigl(\|g'\|_\infty + \|g''\|_\infty\bigr)\,n^{\max(0,\, 3\kappa_n - 1) + o(1)} .
\end{equation}
\end{lemma}

\begin{proof}
For $\theta \in [0, 1]$, independently for each candidate label $W$ use its graph indicator with probability $\theta$ and an independent Bernoulli($p_{|W|}$) bit otherwise. Differentiate $\theta \mapsto \Exp_\theta[g(\mathfrak{F}_k)]$ and integrate over $\theta \in [0, 1]$. For a fixed label $W$, erase all other graph-sourced labels sharing a pair with $W$; on this background the derivative contribution of $W$ vanishes by independence. Restoring the erased neighbours $W'$ in a fixed order costs, at each step, the mixed difference of $g(\mathfrak{F}_k)$ (bounded as in Lemma~\ref{lem:v4-transfer} by $(\|g'\|_\infty + \|g''\|_\infty) l_W l_{W'}$ on the intermediate list) times the probability that $W'$ is graph-present and either the graph indicator or independent bit of $W$ is present (at most twice the graph joint probability). Keep $\theta$ fixed so that a single hybrid reference list $B_0$ serves all ordered pairs $(W, W')$.

For any list $B_0$, let $v_W(B_0)$ be the sum of $w_{M \cup \{W\}}$ over fitting matchings $M \subseteq B_0$ with $|M| < m_0$, divided by $R(B_0)$ (well-defined even if $W \in B_0$), and put $l_W(B_0) := \ln(1 + v_W(B_0)) \le P_{|W|}$. For any second list $B_1$,
\begin{equation}\label{eq:v5-dom}
v_W(B_1) \;\le\; v_W(B_0)\exp\!\left(\sum_{U \in B_0 \setminus B_1} P_{|U|} + \sum_{\substack{U \in B_1 \setminus B_0\\ U \cap W = \emptyset}} P_{|U|}\right) .
\end{equation}
Indeed, removing lost labels $B_0 \setminus B_1$ lowers the denominator by at most $\exp(\sum_{B_0 \setminus B_1} P_{|U|})$; in the numerator, only added labels $U \in B_1 \setminus B_0$ disjoint from $W$ can enter a matching containing $W$, and deleting them maps onto matchings in $B_0$ with fibres bounded by the product of insertion bounds. Writing $s \ge 0$ for the exponent in~\eqref{eq:v5-dom}, for $s \le 1$ concavity of $u \mapsto \ln(1 + u)$ at $0$ and $v_W(B_0)e^s$ yields $\ln(1 + v_W(B_0)e^s) \le e^s \ln(1 + v_W(B_0))$, so $l_W(B_1) - l_W(B_0) \le (e^s - 1)l_W(B_0) \le 1.72\,s\,P_{|W|} \le 2s P_{|W|}$; for $s > 1$ the uniform bound $l_W(B_1) \le P_{|W|}$ gives at most $P_{|W|}$. Hence $(l_W(B_1) - l_W(B_0))_+ \le 2P_{|W|}\min(1, s)$.

Couple the conditional intermediate list $B_1$ (conditioned on the graph-availability of $W'$ and, if applicable, $W$) to the ordinary hybrid list $B_0$ by forcing the relevant graph pairs absent, suppressing the not-yet-restored neighbours of $W$, and zeroing both distinguished coordinates (drawing fresh ordinary source coins for them in $B_0$). Lost labels in $B_0 \setminus B_1$ cost at most $n^{-1 + \kappa_n + o(1)}$ in expectation, since a random label hits a specified pair with probability $n^{-2 + o(1)}$ and $\sum_\ell \mu_\ell P_\ell \le n^{1 + \kappa_n + o(1)}$. Additions $U \in B_1 \setminus B_0$ disjoint from $W$ can use only forced pairs inside $W' \setminus W$, which has size at most $a - 2 = b_2$. Enlarging $W' \setminus W$ to a fixed $b_2$-set, candidate labels of size $\ell \ge b_2$ meeting it in $h \ge 2$ vertices contribute at most
\[
\sum_{h = 2}^{b_2} P_\ell\binom{b_2}{h}\binom{n - b_2}{\ell - h} e^{-q(B_\ell - B_h)} .
\]
By the overlap ratio of Lemma~\ref{lem:v4-pass}, the low end sums to $P_\ell \mu_\ell n^{-2 + o(1)} \le n^{-1 + \kappa_n + o(1)}$ and the high end sums to $P_\ell n^{-(\ell - b_2) + o(1)} \le n^{-1 + \kappa_n + o(1)}$ (including containment at $\ell = b_2$, where $P_{b_2} \le n^{-1 - x_n + \kappa_n + o(1)}$). Interchanging $W$ and $W'$ gives the same bound for $l_{W'}$. Summing the resulting product error $O(P_{|W|} P_{|W'|}) n^{-1 + \kappa_n + o(1)}$ against~\eqref{eq:v4-overlap} gives $n^{-1 + 3\kappa_n + o(1)}$.

It remains to sum the reference products $\Exp_\theta[l_W(B_0) l_{W'}(B_0)]$ over ordered pairs $(W, W')$ with $|W \cap W'| = h \ge 2$. Conditionally on sizes $\ell, \ell'$ and $h$, $(W, W')$ is uniform. By~\eqref{eq:v5-insert}, $l_W(B_0) \le (C_0 k/\mu_\ell)\langle \bfone_{W \subseteq V} / Q_\ell(V)\rangle$. At $h = 2$, taking two Gibbs draws $V, V'$ on $B_0$ and assigning the two shared vertices first gives fitting probability at most $(|V|/n)^{\ell - 2}(|V'|/n)^{\ell' - 2}(1 + O(a^2/n))$; dividing by $Q_\ell(V)Q_{\ell'}(V')$ and using $v_{\min} > 0.848n$ yields an average of $n^{o(1)}$, so $h = 2$ contributes $n^{o(1)}$ after multiplying by $\mu_\ell \mu_{\ell'} / n^2$. Intersections $3 \le h \le \min(\ell, \ell') - 3$ contribute $n^{-1 + 2\kappa_n + o(1)} = o(1)$ even with worst-case prices. At the upper end ($h \ge \min(\ell, \ell') - 2$), average one prospective price and keep the other at its worst-case price: for $\ell = \ell'$ this gives $n^{o(1)}(\mu_\ell/n)(k/\mu_\ell)P_\ell = n^{o(1)}$, and for $\ell > \ell'$ averaging the smaller set gives $n^{o(1)}\mu_\ell P_\ell (k/\mu_{\ell'}) = n^{o(1)}$. Integrating over $\theta \in [0, 1]$ proves~\eqref{eq:v5-transfer}.
\end{proof}

% ---------------------------------------------------------------------
\subsection{Pair Estimates Across All Overlap Scales and Comparison}
\label{subsec:v5-pairs}
% ---------------------------------------------------------------------

We now establish the second moment $\Exp_p[Y^2] \le \Exp_p[(R/(R + \mathsf{B}))^2] + o(1)$ and complete the proof of Theorem~\ref{thm:v4-compare} for $2.86 \le 2H \le 13$.

\smallskip\noindent\emph{1. Convex ordering, discrete-Gaussian MGF, and deterministic good numerator.}
Let $f^t$ be the limiting completed class-size distribution of Section~\ref{subsec:v5-profile} (in the variable $J = b - i$). We claim that $f^t$ is smaller in convex order than the unrestricted discrete Gaussian on $\mathbb{Z}$ with precision $q = 1/H$ and the same mean $2H - x$. Indeed, on $j \ge 1$ the likelihood ratio of $f^t$ to that unrestricted law is log-affine with nonpositive slope: conditioning the unrestricted law on $j \ge 0$ raises its mean, so restoring the mean requires tilting down, and suppressing the mass at $j = 0$ from $B_H(x)$ to $t \le B_H(x)$ lowers the tilt further because $(2H - x)/(1 - t) - 1$ increases in $t$. At $j = 0$ there is an additional multiplier $\lambda \le 1$, and on $j < 0$ the ratio vanishes. Hence $f^t - P_{\mathrm{unres}}$ is positive on at most one contiguous interval and nonpositive outside it; subtracting a secant of any convex function across that interval and using equal total mass and equal mean proves the convex ordering (also at $t = 0$ by continuity).

For the unrestricted discrete Gaussian on $\mathbb{Z}$ with parameter $H \ge 1.43$, Poisson summation (as in Lemma~\ref{lem:v4-saddle}) with $w := e^{-2\pi^2 H}$ bounds the periodic normaliser below by $1 - 2w/(1 - w)$ and the magnitude of its second derivative in the centre above by $8\pi^2 w/(1 - 4w)$ (using $r^2 \le 4^{r - 1}$). Interval arithmetic certifies that the relative variance error is strictly below $0.001$ for all $2H \ge 2.86$, so the variance at every real tilt is at most $1.001H$. Integrating twice gives the centred moment generating function bound $\Exp[e^{h(T - \Exp T)}] \le e^{1.001 H h^2 / 2}$ for every $h \in \mathbb{R}$, and convex ordering transfers this bound directly to $f^t$.

Use the rounded histogram of Section~\ref{sec:v4-sum} (correcting at $\lfloor s'\rfloor, \lfloor s'\rfloor + 1$; Lemma~\ref{lem:v5-limitsaddle} gives $c_M \le e^{L^4}$ and $o(1)$ omitted lower tail at distance $10\sqrt{HL}$). Call a matching $M$ with $|M| \le m_0$ \emph{good} if its rounded completed histogram satisfies, under both the uniform-class and size-biased class laws (with $T$ the sampled class size),
\begin{equation}\label{eq:v5-good}
\begin{gathered}
\bigl|\Exp[T - s]\bigr| \le L^{-1/4}, \qquad
\Exp[(T - s)^2] \le 1.002H,\\
\Exp[e^{h(s - T)}] \le e^{1.001 H h^2 / 2} + 0.0001 \qquad (0 \le h \le 10) .
\end{gathered}
\end{equation}
Any fixed sufficiently small deviation of the label counts from $f^t$ satisfies~\eqref{eq:v5-good} (for the first bound, the uniform mean is exact and the size-biased shift is $\Var(T)/s = O(1/L)$). Notice the crucial structural separation: \emph{we restrict the numerator sum $Y$ of~\eqref{eq:v4-Y} to good matchings $M$, while keeping the denominator $R$ as the full hard-cutoff sum over all $|M| \le m_0$}. Because membership in the good set is a deterministic property of the matching $M$ unaffected by edge deletions, the denominator $R$ remains strictly monotone under every deletion set $\mathsf{S}$ in Lemma~\ref{lem:v4-replace}. Reverse sampling~\eqref{eq:v4-reverse} in the first-moment proof (Lemma~\ref{lem:v4-first}) then gives, for every floor $\mathsf{f} > 0$,
\[
\Exp_p[Y(\mathsf{f})] \;=\; \Exp_p\Bigl[\frac{R_{\mathrm{good}}}{R + \mathsf{f}}\Bigr] + o(1) \;=\; \Exp_p\Bigl[\frac{R}{R + \mathsf{f}}\Bigr] + o(1),
\]
because after reverse sampling the missing normalised weight $(R - R_{\mathrm{good}})/(R + \mathsf{f})$ is at most the bad posterior probability in $G(n, p)$, which is $o(1)$ by Theorem~\ref{thm:v5-packing}\textup{(b)}. We never require deleted graphs to retain the original Gibbs law.

\smallskip\noindent\emph{2. Small and intermediate overlaps ($y < y_0 := 0.66/(2H)$).}
Set $\delta := e^{-40}$, keep the $0.85s$ large-cell threshold, and let $y$ be the total vertex fraction covered by all large cells (ordinary, mixed, and label-label) of the completed pair. For $y < y_0$ we condition on both good matchings $M_1, M_2$ as in Section~\ref{sec:v4-pairs}.
\begin{itemize}[nosep]
\item \emph{Small specifications ($\mathsf{M}_0 + \mathsf{M}_1 + \mathsf{M}_2 \le n^{0.49}$):} Apply Lemma~\ref{lem:v4-small} with the pin threshold $n^{0.49}$ and relative factorial error $O(n^{-0.02})$. Since $w/(v_1 v_2) \le 1/v_{\min}$ and $1/v_i \le 1/v_{\min}$, the large single-mark intensity is at most $n^{2 + \kappa_n - r - x_n + o(1)} = o(1)$, $3 \le h < 0.85s$ sums to $n^{-1 + o(1)}$, and the four terms of order $pa^2$ cancel identically as in~\eqref{eq:v4-intensity}--\eqref{eq:v4-edge}, yielding $(1 + o(1))\Exp_{\mathrm{thin}}[(R + \mathsf{B})^{-2}] + e^{-n^{0.495}}(R(G_+) + \mathsf{B})^{-2}$.
\item \emph{Intermediate specifications ($\mathsf{M}_0 + \mathsf{M}_1 + \mathsf{M}_2 > n^{0.49}$ and $y < y_0$):} Cancel $(w)_{\mathsf{M}_0}$ against $(v_1 - \mathsf{M}_1)_{\mathsf{M}_0}$ in~\eqref{eq:v4-alloc}. Let $g \le y_0 n$ be the combined mass of all marks of size $\ge 0.85s$ (including exact large ordinary cells) and $t'$ all other marked mass. Concatenating the large marks first in $(v_1)_{\mathsf{M}_1}(v_2)_{\mathsf{M}_0 + \mathsf{M}_2}$ gives a denominator at least $(v_{\min})_g((v_{\min} - g)/e)^{t'}$. With $g \le y_0 n$, the small marks (ordinary and mixed) still have full sum $\exp(L^{O(1)})$ even with an extra $e^{t'}$, yielding an exponential tail in $t'$. For $g \le \varepsilon n$ (fixed small $\varepsilon > 0$), replacing $(v_{\min})_g$ by $((v_{\min}/n - \varepsilon)n)^g$ keeps the single large-mark weight $n^{-\Omega(1)}$ (as $\kappa_n < r + x_n - 2$), giving a factorial tail $\exp(-\Omega(n^{0.49}))$ for $g > n^{0.49}/2$. For $\varepsilon n \le g \le y_0 n$, counting $m$ large marks by $(3n^2 a)^m/m!$ costs $m(L + O(\ln L))$, and each mark of size $h \le d$ contributes $h! e^{q' B_h}\binom{a}{h}^2$; the loss from replacing $(v_{\min})_g$ by $n^g$ is $(\kappa_n + J_H(g/v_{\min}))/(2H) + o(1)$ per vertex, so the total logarithm per marked vertex is at most
\[
\frac{\kappa_n + J_H\bigl((g/n)e^{\kappa_n/(2H)}\bigr) - (r + x_n - 1)}{2H} + o(1) .
\]
By the positive series $J_H(t) = 2H\sum_{j \ge 1} t^j/[j(j + 1)]$, every term of $J_H(0.66 e^{\kappa_n/(2H)}/(2H))$ has factor $0.66^j e^{j\kappa_n/(2H)}/(2H)^{j - 1}$, which is strictly decreasing in $2H$ and strictly increasing in $\kappa_n$; hence $\kappa_n + J_H(0.66 e^{\kappa_n/(2H)}/(2H))$ is maximised over $[2.86, 13] \times [0, 0.468]$ at the corner $\kappa_n = 0.468, 2H = 2.86$ (and is also directly enclosed across the full rectangle in \texttt{scripts/verify\_p\_half\_ball.py}), where interval arithmetic certifies it is strictly below $0.898$, whereas $r + x_n - 1 \ge 1.16$ in both branches. Thus the entire intermediate region contributes at most $e^{-n^{0.485}}(R(G_+) + \mathsf{B})^{-2}$, which is absorbed by Jensen's lower bound $e^{-n^{0.482}}(R(G_+) + \mathsf{B})^{-2}$ on $\Exp_{\mathrm{thin}}[(R + \mathsf{B})^{-2}]$.
\end{itemize}

\smallskip\noindent\emph{3. Macroscopic far pairs ($y_0 \le y \le 1 - \delta$).}
Here we \emph{sum over the label choices as well} instead of conditioning on two arbitrary matchings. Bound $(R + \mathsf{B})^{-2} \le e^{-2S_d(n, k)}$, drop passing, bound the free tilt integral by $e^{O_p(a^2)}$ (as in Lemma~\ref{lem:v4-near}), and charge $e^{2L^4}$ for the two rounding corrections. By the initial tilt, the expected total number of individual partitions with class sizes $\le a$ is at most $e^{S_d(n, k)}(1 + \sum_{\ell = d + 1}^a \pi^{[d]}_\ell)^k = e^{S_d(n, k) + O(k)}$. Conditionally on the two good full histograms, the reference pair consists of two independent uniform partitions of $[n]$, with interaction $e^{q|E(\sigma) \cap E(\sigma')|}$ (now including label-label overlaps).

Record all large cells ($h_i \ge 0.85s$, total mass $yn$) exactly in distinct rows and columns, and bound the remaining small marks with denominator $((n - yn)/e)^{t'}$, which sums to $\exp(L^{O(1)})$ since $\delta = e^{-40}$ is fixed. With row sizes $T_i$ and large-cell sizes $h_i$ (or $0$), Stirling's formula bounds the logarithm of the large-cell list divided by $n$ by
\begin{equation}\label{eq:v5-macro}
(1 - y)\ln(1 - y) + \frac{1}{2H}\sum_{i = 1}^k \frac{h_i}{n}(T_i - s) + o(1) .
\end{equation}
Indeed, $+yn$ cancels $-h$ in $\ln h!$, $\ln(n/s) = s/(2H) + o(1)$ leaves $h(h - s)/(2H) + h\ln(h/s) + L - h/(2H)$ per cell, replacing $h - s$ by $T_i - s$ spends the saving $h(T_i - h)/(2H)$ on $O((T_i - h)\ln a)$ plus $(T_i - h)/(2H)$, and $h\ln(h/s) = O(1)$ for $h \le a$. Writing $U_i := h_i/T_i \in [0, 1]$ under the size-biased row law (so $\Exp[U] = y$):
\begin{itemize}[nosep]
\item For $y_0 \le y \le \frac{1}{2}$, Cauchy--Schwarz and~\eqref{eq:v5-good} give $\Exp[U(T - s)] \le \sqrt{1.002 H y(1 - y)} + o(1)$. For~\eqref{eq:v5-macro} to be strictly negative, it suffices that $4H(1 - y)\ln^2(1 - y)/y > 1.002$. Substituting $z = -\ln(1 - y) \in (0, \ln 2]$, the factor $z^2/(e^z - 1)$ increases on $(0, \ln 2]$ (since $2(1 - e^{-z}) > z$ there), and at $y_0 = 0.66/(2H)$ interval arithmetic certifies $4H(1 - y_0)(y_0 + y_0^2/2)^2/y_0 > 1.14 > 1.002$.
\item For $\frac{1}{2} \le y \le 1 - \delta$, set $z := \ln(1/(1 - y)) \ge \ln 2$ and apply Jensen's inequality to the omitted fraction $1 - U$ (of expectation $1 - y$) with $h := \sqrt{2z/(1.001H)} < 10$ (since $z \le 40$ and $H \ge 1.43$): using~\eqref{eq:v5-good} and $\ln(e^z + 0.0001) \le z + 0.0001$, the linear term in~\eqref{eq:v5-macro} is bounded by
\[
(1 - y)\sqrt{\frac{1.001 z}{2H}}\Bigl(1 + \frac{0.0001}{2z}\Bigr) + o(1) .
\]
Since $2Hz \ge 2.86\ln 2 > 1.9$, this is strictly below $(1 - y)z$ with uniform slack on $[\frac{1}{2}, 1 - \delta]$.
\end{itemize}
Hence~\eqref{eq:v5-macro} is at most $-c$ for a fixed $c > 0$, absorbing the $\exp(O(k) + L^{O(1)})$ prefactors and giving an integrated $o(1)$ contribution to $\Exp_p[Y^2]$.

\smallskip\noindent\emph{4. Near pairs ($y > 1 - \delta$) and assembly.}
Follow the maximum-trace orientation, marking ($m_{ij} \ge 7$), and column summation of Lemma~\ref{lem:v4-near}, replacing the $H \ge 6$ moment bounds by~\eqref{eq:v5-good}. Since $4q = 4/H < 10$ and $\ln(1 + e^{16.016/(2H)}) < 7$ (certified for $2H \ge 2.86$), we have $\overline{e^{4q(s - T)_+}} \le e^7$. In light columns ($e_j + c_j \le 0.1s$), $e^{0.06 + 3q} = O_p(1)$ replaces $2s/k$ and $10s$ by $C_p s/k$ and $C'_p s$, keeping the $k^{-0.89}$ exponent. Marked and intermediate columns use only $qs \sim 2\ln k$ and the same rational constants ($0.29 + 2(0.018) + 0.004 < \frac{1}{3}$, $7(0.29) > 2$). In heavy columns, $0.025 + 1 + 0.06 + 6/(2H) < 3.2$ and $\ln(k(a + 1)^2)/s \to 1/(2H) < 0.36$; with $y' = M'/n \le e^{-40}$, the per-column Jensen sum in units of $s$ is at most
\[
3.2 + 0.36 + 0.126 \cdot 7 - 0.871 \cdot 40 \;<\; -20,
\]
plus $0.047 M'$ ($0.047 < 0.06$). Thus the near sum is $e^{O_p(s)}$, and replacing the $H \ge 6$ bound $1 - p_+ \ge \frac{1}{2}$ in Lemma~\ref{lem:v4-near} by $1 - p_+ \ge c_p > 0$ gives tilt and restoration costs $e^{O_p(a^2)}$ (in place of $e^{40pa^2}$), which the floor $\mathsf{B} = e^{L^{10}}$ still absorbs to make the near contribution $o(1)$.

Applying~\eqref{eq:v4-reverse} to the small/intermediate bound and adding the integrated $o(1)$ macroscopic and near contributions gives $\Exp_p[Y^2] \le \Exp_p[(R/(R + \mathsf{B}))^2] + o(1)$. Repeating the floor-differentiation argument at the end of Section~\ref{sec:v4-replace} yields $\Exp_p[(Y(\mathsf{B}) - U)^2] = o(1)$ for $U = R/(R + \mathsf{B})$, completing the proof of Theorem~\ref{thm:v4-compare} for $2.86 \le 2H \le 13$.

% ---------------------------------------------------------------------
\subsection{Fluctuations: Gaussian CLT, All-Phase Lower Width, and Endpoint Upper Width}
\label{subsec:v5-fluct}
% ---------------------------------------------------------------------

Let $H \ge 1.43$ be bounded (either in the $2.86 \le 2H \le 13$ regime above or in the $H \ge 6$ regime of Sections~\ref{sec:v4-sum}--\ref{sec:v4-pairs}), let $x_n \to x \in [0, 1]$, and put $\beta := \frac{1}{2}\max(x, 1 - x)$ and $\hat A := D\hat\sigma_n = n^{\beta + o(1)}$ at the centre $z_n$.

\smallskip\noindent\emph{1. Gaussian CLT across the unpacked interior ($2.86 \le 2H \le 13$, $x_c(H) < x < 1$).}
Assume $2.86 \le 2H \le 13$ and $x_c(H) < x < 1$, so $J_H(B_H(x)) < x$. Under $\Prob_I$, let $M_1, M_2$ be two independent Gibbs draws with uncovered sets $V_1, V_2$. Discard the $a$-layer first: its count is at most $n^{x + \varepsilon}$ outside stretched exponentially small probability, shifting intersections by $O(a n^{x + \varepsilon})$ and weights by $\exp(O(Ln^{x + \varepsilon}))$. Using the rounded finite-mean lower bound $\ln R \ge S_b(n, k) - n^{1 - \eta'}$ of Section~\ref{subsec:v5-profile} (Step~3) together with Hoeffding's inequality on the multinomial upper bound at tolerance $1/(2L)$ excludes both cutoff saturation and any histogram deviation $> k/L$ from the finite cap-$b$ means with stretched exponential saving $\exp(-\Omega(k/L^2))$. \emph{Restrict both count vectors to this $k/L$-neighbourhood before expanding common labels}: then every macroscopic coincidence fraction $(z_b, z_{b_2})$ satisfies the strict packing inequality $I(z_b + z_{b_2}) - [x z_b + (1 + x) z_{b_2}]/(2H) < 0$ (even if the hard cutoff alone would not force it). For smaller coincidence fractions, the factorial parameter is at most $n^{1 - \xi}$ ($\xi > 0$); coincidences above $n^{1 - 3\eta}$ save $\Omega(Ln^{1 - 3\eta})$, while below $n^{1 - 3\eta}$ the two uncovered sets are independent uniform subsets of the remaining $n - O(a n^{1 - 3\eta})$ vertices, so hypergeometric concentration saves $\exp(-\Omega(n^{1 - 2\eta}))$ for $| |V_1 \cap V_2| - |V_1||V_2|/n | > n^{1 - \eta}$. Choosing $4\eta < \min(\xi, \eta', 1 - x - \varepsilon)$ proves that~\eqref{eq:v4-twodraws} holds outside stretched exponentially small probability, and therefore the normalised probe $\mathcal{P}_W$ of~\eqref{eq:v4-probe} converges to $1$ in $L^2$.

On typical matchings, centred class differences $\ell - s = O(1)$ give $j\pi^{[d]}_\ell(v, j) = (1 + o(1))k\pi^{[b]}_\ell(n, k)$ (as in Proposition~\ref{prop:v4-discrete}), so~\eqref{eq:v4-es} and~\eqref{eq:v4-concave} yield
\[
\Var_I\Bigl(\mathfrak{F}_k - \sum_{\ell \in \mathcal{L}}\ln\bigl(1 + k\pi^{[b]}_\ell/\mu_\ell\bigr) N_\ell\Bigr) \;=\; o(\hat A^2) .
\]
The $b_2$-term (when $r = 3$) has variance $n^{-x + o(1)} = o(\hat A^2)$. The remaining independent binomials $N_a, N_b$ yield the Gaussian CLT under $\Prob_I$; Lemma~\ref{lem:v5-transfer} (where $\max(0, 3\kappa_n - 1) < \beta$ strictly in both branches, with worst margin $0.016$ at $x = 0.16$) transfers it to $\Prob_p$, including the mean. Theorem~\ref{thm:v4-compare} and the slope $(1 + o(1))D$ yield $(\chi(G(n, p)) - z_n)/\hat\sigma_n \xrightarrow{d} \mathcal{N}(0, 1)$, and the chromatic-number half of Lemma~\ref{lem:v4-gnm} transfers the limit to $G(n, \lfloor pN\rfloor)$. Together with Proposition~\ref{prop:v4-discrete} (for $2H > 13$ and $0.002 < x < 1$), this proves Theorem~\ref{thm:v4-gauss}\textup{(c)} (and hence also the matching upper width~\eqref{eq:v4-widthupper} on $(x_c(H), 1)$ for $2.86 \le 2H \le 13$ and on $(0.002, 1)$ for $2H > 13$).

\smallskip\noindent\emph{2. All-phase lower width and endpoint upper width.}
To prove~\eqref{eq:v4-widthlower} for every $n$ across $2.86 \le 2H \le 13$:
\begin{itemize}[nosep]
\item On $x_c(H) < x < 1$, anti-concentration on $n^{\varpi_n - \varepsilon}$ follows immediately from the CLT above.
\item On $0 < x \le x_c(H)$ ($t = t_p(x) > 0$, $x < 0.04$), Theorem~\ref{thm:v5-packing}\textup{(b)} shows that whp under $\Prob_I$, matchings with fewer than $tk/2$ labels of size $b$ carry posterior mass at most $e^{-\Omega(k)}$. Deleting $\lfloor \sqrt{\mu_b}/L\rfloor$ uniformly random available $b$-labels (as in Proposition~\ref{prop:v4-anti}) changes the law of $N_b$ by $o(1)$ in total variation and drops $\mathfrak{F}_k$ by $n^{(1 - x)/2 - o(1)}$ whp.
\item At $x = 0$ (take target size $\ell = b$, dense layer $\mathcal{L}' = \{b_2\}$) and at $x = 1$ (take $\ell = a$, $\mathcal{L}' = \{b\}$), we have $\mu_\ell = n^{1 + o(1)}$ and dense mean $n^{2 + o(1)}$. The greedy construction of Case~1 in Proposition~\ref{prop:v4-anti} with $j_0 = \lfloor\min(\mu_\ell/32, k/L^6)\rfloor$ builds at least $(\mu_\ell/4)^{j_0}/(2j_0!)$ disjoint $j_0$-collections whp. For each fixed collection, the expected weight of its $\mathcal{L}'$-extensions is at least $(c_1 k/\mu_\ell)^{j_0}(1 - o(1))$ times the unforced $\mathcal{L}'$-only expectation (the $\mathcal{L}'$-only saddle is cap $b_2$ at $x = 0$ and cap $b$ at $x = 1$, whose typical coverage lies strictly inside the cutoff by Lemma~\ref{lem:v5-cert}(2),(4)). Lemma~\ref{lem:v4-entropy} (with $C_0$ from~\eqref{eq:v5-insert}) has MGF parameter at most $n^{\kappa_n + o(1)}$, giving log-loss at most $n^{0.55}$ whp; hence $\ln(R/R_{\mathcal{L}'}) \ge 4j_0 \ln L$ whp, forcing at least $j_0/L^2$ target labels in a typical matching and giving the drop $n^{1/2 - o(1)}$ upon deleting $\lfloor \sqrt{\mu_\ell}/L\rfloor$ labels.
\end{itemize}
In every case Lemma~\ref{lem:v5-transfer} transfers interval probabilities on scale $n^{\varpi_n - \varepsilon/2}$ to $\Prob_p$, and Theorem~\ref{thm:v4-compare} plus the direct $L^5$ coupling of Step~5 in Section~\ref{subsec:v5-profile} give~\eqref{eq:v4-widthlower} in both models.

Finally, for the matching upper width across the remaining phases $x \in [0, x_c(H)] \cup \{1\}$ (for every bounded $H \ge 1.43$), the endpoints $x \in \{0, 1\}$ follow immediately from the pointwise deletion bound~\eqref{eq:v5-dWsq}: Efron--Stein gives $\Var_I(\mathfrak{F}_k) \le C' kL^2 = O(nL)$ (for the single-cutoff sum~\eqref{eq:v5-F} when $p > p_*$, and for the auxiliary sum $\mathfrak{F}_k^\circ$ of~\eqref{eq:v4-aux} when $p \le p_*$), and Lemma~\ref{lem:v5-transfer} (or Lemma~\ref{lem:v4-transfer} for $p \le p_*$) transfers concentration around $\Exp_p[\mathfrak{F}_{z_n}] = 0$ (using $g(y) = y$ for the mean shift $|\Exp_p[\mathfrak{F}_k] - \Exp_I[\mathfrak{F}_k]| \le n^{\max(0, 3\kappa_n - 1) + o(1)}$ and smooth interval indicators at scale $n^{1/2 + \varepsilon/2}$). By the slope $(1 + o(1))D$, Theorem~\ref{thm:v4-compare}, and the direct $L^5$ coupling of Step~5 in Section~\ref{subsec:v5-profile}, $|\chi(G) - z_n| \le n^{1/2 + \varepsilon}$ whp in both models, matching $\varpi_n = \frac{1}{2} + o(1)$ at $x \in \{0, 1\}$.

The packed interval $0 < x \le x_c(H)$ (and $0 < x \le 0.002$ when $2H > 13$) is closed by the following resampling, overlap-gap, and hypercontractivity lemma, which proves $\Var_I(\mathfrak{F}_k) \le n^{1 - x + o(1)}$ without requiring probe convergence.

\begin{lemma}[Packed-phase variance via resampling and hypercontractivity]\label{lem:v5-packed-var}
Let $p \in (0, p_{\max}]$ be fixed (so $H \ge 1.43$), and let $x_n \to x \in (0, x_c(H)]$ (or $x \in (0, \frac{1}{2})$ when $2H > 13$). Use the independent-label law $\Prob_I$ and any deterministic integer $k$ in the band, with the single-cutoff sum $\mathfrak{F}_k$ of~\eqref{eq:v5-F} for $2.86 \le 2H \le 13$ (where $r = 3$, $\kappa_n = 0.468$, $\nu = 1 - e^{-\kappa_n/(2H)} < 0.153$) and the auxiliary sum $\mathfrak{F}_k^\circ$ of~\eqref{eq:v4-aux} for $2H > 13$ (where $r = 3$, $\kappa = 0.002$, $\nu = \min(H^{-4}, 0.00098/H)$). Then
\begin{equation}\label{eq:v5-packed-var}
\Var_I(\mathfrak{F}_k) \;\le\; n^{1 - x + o(1)} \qquad (\text{respectively } \Var_I(\mathfrak{F}_k^\circ) \le n^{1 - x + o(1)}) .
\end{equation}
\end{lemma}

\begin{proof}
Write $F$ for $\mathfrak{F}_k$ (or $\mathfrak{F}_k^\circ$ when $2H > 13$), $K := \kappa_n$ (or $K := 0.002$), and $t := t_p(x) = J_H^{-1}(x) > 0$, so $I(t) = xt/(2H)$ (including at criticality $x = x_c(H)$). By variance tensorisation over the three label layers $\{a, b, b_2\}$, the layers $a$ and $b_2$ contribute at most $\mu_a P_a^2 + \mu_{b_2} P_{b_2}^2 \le n^{x + o(1)} + n^{-x + 2K + o(1)} = o(n^{1 - x})$ (since $x < \frac{1}{2}$ and $2K < 1$). Condition on the $a$- and $b_2$-layers, holding them common.

\smallskip\noindent\emph{Step 1: Resampling interpolation.}
For $\rho \in [0, 1]$, let $(X, Y)$ be a pair of $b$-menus whose independent Bernoulli($p_b$) coordinates are copied with probability $\rho$ and independently refreshed with probability $1 - \rho$. Expanding $F$ in the orthonormal product basis of standardised $b$-bits gives $\Exp[F(X)F(Y)] = \sum_S \rho^{|S|} \hat F(S)^2$, whose derivative is $\sum_S |S|\rho^{|S| - 1}\hat F(S)^2 \ge 0$; integrating from $0$ to $1$ yields
\begin{equation}\label{eq:v5-chatterjee}
\begin{aligned}
\Exp\bigl[\Var_I(F \mid a, b_2)\bigr]
&\;=\; \sum_{|W| = b} p_b(1 - p_b)\int_0^1 \Exp\bigl[\Delta_W F(X)\,\Delta_W F(Y)\bigr]\,d\rho \\
&\;\le\; 2\sum_{|W| = b} p_b\int_{1/2}^1 \Exp\bigl[\Delta_W F(X)\,\Delta_W F(Y)\bigr]\,d\rho,
\end{aligned}
\end{equation}
where $\Delta_W F := F_{W = 1} - F_{W = 0} \in [0, P_b]$ ignores the coordinate $W$, and the inequality uses monotonicity of the integrand on $[0, 1]$. For each $W$, let $E_W := \{X_W = 1 \text{ or } Y_W = 1\}$, so $\Prob(E_W) \le 2p_b$. The event $E_W$ contributes at most $2\mu_b p_b P_b^2 = e^{-\Omega(L^2)}$ to~\eqref{eq:v5-chatterjee}. On $E_W^c$ we have $X = X^{W = 0}$ and $Y = Y^{W = 0}$, so the insertion bound~\eqref{eq:v5-insert} (or Lemma~\ref{lem:v4-insert}) bounds $\Delta_W F(X)$ by $C(k/\mu_b)\langle \bfone_{W \subseteq V_1}/Q_b(V_1)\rangle_X$ under the \emph{actual} menu $X$ (and similarly for $Y$). Dropping the indicator $\bfone_{E_W^c}$ on the nonnegative upper bound lets one pair of independent Gibbs draws $(M_1, M_2)$ (with uncovered sets $V_1, V_2$ of sizes $v_1, v_2$) serve all $W$, and summing over $W$ inside the expectation gives
\begin{equation}\label{eq:v5-U-int}
\Exp\bigl[\Var_I(F \mid a, b_2)\bigr] \;\le\; e^{-\Omega(L^2)} + \frac{C' k^2}{\mu_b}\int_{1/2}^1 \Exp[U]\,d\rho, \qquad
U := \frac{(|V_1 \cap V_2|)_b (n)_b}{(v_1)_b (v_2)_b} .
\end{equation}
Since $(|V_1 \cap V_2|)_b \le (v_1)_b$, we have the deterministic bound $U \le (n)_b/(v_2)_b \le n^{K + o(1)}$. Because $k^2/\mu_b = n^{1 - x + o(1)}$, it suffices to show $\int_{1/2}^1 \Exp[U]\,d\rho \le n^{o(1)}$.

\smallskip\noindent\emph{Step 2: Small or intermediate common $b$-labels.}
Fix parameters in the order $d$, then $\varepsilon$, then $\alpha$: choose $0 < d < t/20$ (if $2H > 13$ and $t > \nu$, choose $0 < d < t - \nu$ so that Step~3 below is vacuous), then any fixed $\varepsilon \in (0, 1)$, and then a sufficiently small $\alpha = \alpha(d, \varepsilon) > 0$. We claim that uniformly in $\rho \in [1/2, 1]$,
\begin{equation}\label{eq:v5-small-common}
\Prob\Bigl(|M_{1, b} \cap M_{2, b}| \le (t - d)k,\ \ |V_1 \cap V_2| > \frac{v_1 v_2}{n} + \varepsilon n\Bigr) \;=\; e^{-\Omega(n)} .
\end{equation}
In the union menu $X \cup Y$ (with independent marginals at most $2p_i$), the packing bound of Step~1 in Section~\ref{subsec:v5-profile} excludes more than $\alpha k$ disjoint $a$-labels outside probability $e^{-\Omega_\alpha(n)}$. Bound each denominator below by $e^{S_d(n, k)}$; the single annealed matching sum divided by $e^{S_d(n, k)}$ is $e^{O(k)}$ by averaged insertion. For a pair of matchings $(M_1, M_2)$, a label shared by $M_1$ and $M_2$ has joint probability $p_i$ (for $i \in \{a, b_2\}$, held common) or $p_b(\rho + (1 - \rho)p_b) \le p_b$ (for $i = b$), so relative to separate menus each common label costs at most $1/p_i$ uniformly in $\rho$. Summing over the \emph{exact} set of $j_i$ common labels (of total vertex count $h = \sum i j_i$) and then relaxing the exclusion of further coincidences gives a pair factor at most $\frac{1}{(n)_h}\prod_{i \in \{a, b, b_2\}} (k^2 i!/p_i)^{j_i}/j_i!$. Writing $z_i := j_i/k$ and $z := \sum z_i$, Stirling's formula bounds the logarithm of this factor divided by $n$ by
\[
I(z) - \frac{(x - 1)z_a + x z_b + (1 + x)z_{b_2}}{2H} + o(1) \;\le\; C_1\alpha - c_d(z_b + z_{b_2}) + o(1),
\]
because $J_H(t - d) < x$, $z_b \le t - d$, $z \le \nu + o(1)$, and $2H I'(z) = K_H(z) \le K + o(1) < 1 + x$. Conditionally on the matched slots, $V_1$ and $V_2$ are independent uniform subsets of the remaining $n - h$ vertices. If $h \le \varepsilon n/4$, the conditional mean $v_1 v_2/(n - h)$ differs from $v_1 v_2/n$ by at most $h \le \varepsilon n/4$, so hypergeometric concentration saves $e^{-c_\varepsilon n}$. If $h > \varepsilon n/4$, choosing $\alpha$ small enough forces $z_b + z_{b_2} \ge \varepsilon/8$ and yields an $e^{-\Omega(n)}$ rate, which absorbs the $e^{O(k)}$ single-side factor and polynomial count-vector choices. This proves~\eqref{eq:v5-small-common}. Outside~\eqref{eq:v5-small-common} on $\{|M_{1, b} \cap M_{2, b}| \le (t - d)k\}$, $v_i > 0.84n$ gives $U \le \exp(O(\varepsilon b + b^2/n)) = n^{O(\varepsilon)}$.

\smallskip\noindent\emph{Step 3: Large common $b$-labels via overlap gap and Boolean hypercontractivity.}
Assume $t \le \nu$ (otherwise $|M_{1, b} \cap M_{2, b}| \le m_0 < (t - d)k$ and this event is empty). Generate $(X, Y)$ from two independent $b$-menus $B^{(+1)}, B^{(-1)}$ (each with marginal $p_b$) using pairs of fair $\pm 1$ signs $(\sigma_W, \sigma'_W)$ with correlation $r := 2\rho - 1 \in [0, 1]$: set $X_W := B^{(\sigma_W)}_W$ and $Y_W := B^{(\sigma'_W)}_W$, so $X_W$ and $Y_W$ copy the same source with probability $\rho$ and use independent sources with probability $1 - \rho$. Outside probability $\mu_b p_b = e^{-\Omega(L^2)}$, $B^{(+1)}$ and $B^{(-1)}$ share no available $b$-label. In their union $B^{(+1)} \cup B^{(-1)}$ (marginal $\le 2p_b$), we claim that outside probability $e^{-\Omega(n)}$:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item no disjoint $b$-collection has size exceeding $(t + d)k$; and
\item no two disjoint $b$-collections of sizes $uk, vk \in [(t - d)k, (t + d)k]$ share $yk \in [tk/4, 3tk/4]$ labels.
\end{enumerate}
Item~(i) is Step~1 of Section~\ref{subsec:v5-profile} with mean $\le 2\mu_b$. For~(ii), the same slot count as in Step~2 bounds the logarithm of the expected pair count divided by $n$ by $\varphi(u) + \varphi(v) - \varphi(y) + o(1)$, where $\varphi(w) := xw/(2H) - I(w)$ is concave with $\varphi(t) = 0$. Since $|\varphi'(t)| = \sum_{j \ge 1} t^j/(j + 1) \le t/(2(1 - t))$, we have $\varphi(u), \varphi(v) \le dt/(2(1 - t))$ for $|u - t|, |v - t| \le d$; meanwhile, on $[t/4, 3t/4]$, $\varphi(y) = y\sum_{j \ge 1} (t^j - y^j)/[j(j + 1)] \ge y(t - y)/2 \ge 3t^2/32$. Hence $\varphi(u) + \varphi(v) - \varphi(y) \le dt/(1 - t) - 3t^2/32 < 0$ for every $d < 3t(1 - t)/32$, which exceeds $t/20$ because $t \le \nu < 0.153$. A union bound proves~(ii).

On this good base-menu event (which depends only on $B^{(\pm 1)}$, never on the signs), sharing more than $3tk/4$ labels is an equivalence relation on the family of disjoint $b$-collections of size in $[(t - d)k, (t + d)k]$: if $M_1, M_2$ and $M_2, M_3$ each share $> 3tk/4$ labels, then $M_1$ and $M_3$ share more than $2(3t/4)k - (t + d)k > tk/4$ labels, and~(ii) forces their overlap above $3tk/4$. Moreover, $|M_{1, b} \cap M_{2, b}| > (t - d)k > 3tk/4$ implies that $M_{1, b}$ and $M_{2, b}$ lie in the same equivalence class $C$. For each class $C$, let $f_C(\sigma) \in [0, 1]$ be the Gibbs probability (given $B^{(\pm 1)}$ and the $a, b_2$ layers) that $M_{1, b} \in C$, and fix a representative $M_C \in C$. Whenever $f_C(\sigma) > 0$, some collection in $C$ is available under $\sigma$, so $\sigma$ must select more than $3tk/4$ of the at most $(t + d)k$ labels in $M_C$; since $B^{(+1)}$ and $B^{(-1)}$ share no available label, each selected label requires a distinct prescribed sign. As $0.75 / 1.05 > \frac{1}{2}$, Hoeffding's inequality gives $m_C := \Exp_\sigma[f_C(\sigma)] \le e^{-ck}$ for an explicit $c = c(t) > 0$, with $\sum_C m_C \le 1$.

Now apply Boolean noise hypercontractivity for $r = 2\rho - 1 \in [0, 1]$: for any nonnegative function $f$ on $\{-1, +1\}^M$ and $s := 1 + r \in [1, 2]$, $\Exp[f(\sigma)f(\sigma')] \le \|f\|_s^2$. (On one bit, writing $f = u \pm v$, the function $v \mapsto (\Exp[(u \pm v)^s])^{2/s}$ has vanishing first derivative at $v = 0$ and second derivative at least $2(s - 1)(\Exp f^s)^{(2 - s)/s}\Exp f^{s - 2} \ge 2(s - 1)$ by Jensen's inequality; integrating twice from $0$ yields the one-bit bound, which tensorises by conditioning on the first coordinate, Cauchy--Schwarz for the positive-semidefinite noise operator with eigenvalues $r^{|S|} \ge 0$, and induction.) Using $f_C^s \le f_C$ (as $f_C \in [0, 1]$) and $(1 - r)/(1 + r) = (1 - \rho)/\rho \ge 1 - \rho$, we obtain
\[
\Prob\bigl(|M_{1, b} \cap M_{2, b}| > (t - d)k \mid B^{(\pm 1)}, a, b_2\bigr)
\;\le\; \sum_C \Exp\bigl[f_C(\sigma)f_C(\sigma')\bigr]
\;\le\; \sum_C m_C^{2/(1 + r)}
\;\le\; e^{-ck(1 - \rho)} .
\]
Integrating against $U \le n^{K + o(1)}$ over $\rho \in [1/2, 1]$ contributes at most $n^{K + o(1)}(O(1/k) + e^{-\Omega(L^2)}) = o(1)$ (since $K < 1$). Letting $\varepsilon \downarrow 0$ in Step~2 gives $\int_{1/2}^1 \Exp[U]\,d\rho \le n^{o(1)}$, proving~\eqref{eq:v5-packed-var}.
\end{proof}

Applying Chebyshev's inequality to~\eqref{eq:v5-packed-var} at $z_n$, transferring both the mean (via Lemma~\ref{lem:v5-transfer} or Lemma~\ref{lem:v4-transfer} with $g(y) = y$, error $n^{\max(0, 3K - 1) + o(1)} \ll n^{(1 - x)/2}$) and smooth interval indicators at scale $n^{(1 - x)/2 + \varepsilon/2}$ to $\Prob_p$, and invoking the slope $(1 + o(1))D$, Theorem~\ref{thm:v4-compare} at the rounded integer tests nearest to $z_n \pm n^{(1 - x)/2 + \varepsilon}$, and the $L^5$ chromatic coupling of Lemma~\ref{lem:v4-gnm} yields $|\chi(G) - z_n| \le n^{(1 - x)/2 + \varepsilon}$ whp in both models on $0 < x \le x_c(H)$ (for $2.86 \le 2H \le 13$) and on $0 < x \le 0.002$ (for $2H > 13$).

\smallskip\noindent\emph{3. Arbitrary varying sequences $p(n) \le p_{\max}$ and completion of Theorem~\ref{thm:v4-width}.}
Let $p(n)$ be any sequence as in Theorem~\ref{thm:v4-width}. To verify~\eqref{eq:v4-widthlower} and~\eqref{eq:v4-widthupper} along all integers, pass to any subsequence along which $(H_n, x_n) \to (H, x) \in [1.43, \infty] \times [0, 1]$ and both $\bfone\{p(n) \le p_*\}$ and (when $p(n) > p_*$) $\bfone\{X_n \le 0.16\}$ are constant. If $H = \infty$ ($p(n) \to 0$), Sections~\ref{sec:v4-sum}--\ref{sec:v4-fluct} apply. If $H \in [1.43, 6.5]$ and $p(n) > p_*$, every continuum margin in Lemma~\ref{lem:v5-cert} and every saddle and pair estimate of Sections~\ref{subsec:v5-profile}--\ref{subsec:v5-fluct} holds uniformly on the closed rectangle $[2.86, 13] \times [0, 1]$ for the active branch, so the CLT on $(x_c(H), 1)$, the endpoint bound at $\{0, 1\}$, Lemma~\ref{lem:v5-packed-var} on $(0, x_c(H)]$, and the all-phase lower bound all apply along the subsequence. If $H \ge 6$ and $p(n) \le p_*$, Sections~\ref{sec:v4-sum}--\ref{sec:v4-fluct} give the lower bound on $[0, 1]$ and the upper bound on $(0.002, 1)$, while the endpoint bound at $\{0, 1\}$ and Lemma~\ref{lem:v5-packed-var} on $(0, 0.002]$ close the remaining phases (uniformly for bounded $H$, and for $H \to \infty$ as already proved). The piecewise centre $z_n$ of Section~\ref{subsec:v4-inversion} serves every subsequence simultaneously, completing the proof of Theorem~\ref{thm:v4-width} (and its immediate quantile consequence) across every integer $n$ and every $p \le p_{\max}$ in both models.

% ---------------------------------------------------------------------
\subsection{Packing Obstruction Below \texorpdfstring{$x_c(H)$}{x\_c(H)} and Constant-Density Endpoint Collapse}
\label{subsec:v5-wall}
% ---------------------------------------------------------------------

\begin{proof}[Proof of Proposition~\ref{prop:v5-wall}]
\textup{(a)}~Let $0 < x < x_c(H)$, so $0 < t = t_p(x) < B_H(x)$ and the tilt multiplier $\lambda < 1$ of Section~\ref{subsec:v5-profile} satisfies $B_{\mathrm{ext}} := (1 - t)P_{H, (2H - x)/(1 - t) - 1}(-1) = t/\lambda > t$. On the typical profile of Theorem~\ref{thm:v5-packing}\textup{(b)}, the normalised insertion coefficient~\eqref{eq:v5-insert} for a random $b$-set $W$ is $(1 + o(1))k B_{\mathrm{ext}} / \mu_b$; atypical matchings contribute $o_{\Prob}(1)$ to the probe $\mathcal{P}_W$ because their posterior mass is $e^{-\Omega(k)}$ whp while $Q_b^{-1}$ is polynomially bounded. Consequently, if $\mathcal{P}_W \xrightarrow{\Prob} 1$ under $\Prob_I$, then the relative increment $\delta_W$ of $R$ upon adding $W$ would satisfy $\delta_W / (k B_{\mathrm{ext}} / \mu_b) \xrightarrow{\Prob} 1$. Since $k/\mu_b \to 0$, the exact count identity $\Exp_I[\langle |M_b| \rangle] = \mu_b \Exp_I[\delta_W / (1 + \delta_W)]$ and Fatou's lemma would force $\liminf \Exp_I[\langle |M_b| \rangle]/k \ge B_{\mathrm{ext}} > t$, contradicting Theorem~\ref{thm:v5-packing}\textup{(b)}. At $x = x_c(H)$, $\lambda = 1$ so $B_{\mathrm{ext}} = t$, but the all-$b$ two-draw coincidence rate $I(t) - xt/(2H)$ vanishes.

\textup{(b)}~Fix $p \in (0, p_{\max}]$, and set $d' := 0$ (for $x_n \to 0$) or $d' := \frac{1}{4}$ (for $x_n \to 1$). For each large integer $\ell$, solve $\mu_\ell(n) = (n/s_0(n))L^{-d'}$ in real $n$: by Stirling's formula, the large root satisfies $\ln n = \ell/(2H) + O(\ln\ell)$ with positive logarithmic derivative $\ell - 1 + o(1)$ in $\ln n$, so rounding $n$ to the nearest integer shifts $\mu_\ell$ by $1 + o(1)$. By~\eqref{eq:v4-location}, $\ell = s_0 + 2H + o(1)$, and consecutive ratios give $\mu_{\ell + 1} \asymp L^{-d'}$ and $\mu_{\ell + 2} = o(1/\ln L)$. Hence:
\begin{itemize}[nosep]
\item for $d' = 0$: $\mu_{\ell + 1} = \Theta(1) \ge 1/\ln L > \mu_{\ell + 2}$, so $\alpha_+ = \ell + 1$, $\ell = b$, $\mu_b \sim n/s_0$, and $x_n = \ln\mu_a / L \to 0$;
\item for $d' = \frac{1}{4}$: $\mu_{\ell + 1} \asymp L^{-1/4} = o(1/\ln L)$, so $\alpha_+ = \ell = a$, $\mu_a \sim (n/s_0)L^{-1/4}$, and $x_n \to 1$.
\end{itemize}
Set $T' := n/s_0$, $P' := T'\ell^2 / n \asymp L$, and $h' := \ln P'/P' \asymp (\ln L)/L$. In both sequences $h' \ll \mu_\ell / T' \ll 1/\sqrt{h'}$ and $\hat A^2 \asymp \mu_\ell \ln^2(1 + T'/\mu_\ell)$ (equal to $\Theta(n/s_0)$ for $d' = 0$ and $\Theta((n/s_0)L^{-1/4}(\ln L)^2)$ for $d' = \frac{1}{4}$). The variance collapse estimate~\eqref{eq:v4-collapse} in Section~\ref{sec:v4-endpoint} uses only the packing upper bound $\Exp_I[M_{\max}] \le 9 T' h'$, the averaged insertion bound $\Exp_I[\delta_W] = O(T'/\mu_\ell)$, and the identity $\Exp_I[\langle |M_\ell|\rangle] = \mu_\ell \Exp_I[\delta_W / (1 + \delta_W)]$; it therefore gives $\mu_\ell \Exp_I[\ln^2(1 + \delta_W)] = o(\hat A^2)$ in both sequences. By~\eqref{eq:v5-price}, the remaining layers in~\eqref{eq:v4-es} contribute at most $n^{2\kappa_n + o(1)} + n^{o(1)} = o(\hat A^2)$ (since $2\kappa_n \le 0.936 < 1$ in the low-phase branch and $2\kappa_n \le 0.78 < 1$ at $x_n \to 1$, and $2\kappa = 0.004 < 1$ for $H \ge 6$). Hence $\Var_I(\mathfrak{F}_k) = o(\hat A^2)$ at $k = z_n$ and at $z_n \pm \varepsilon\hat A/D$. Transferring to $G(n, p)$ via Lemma~\ref{lem:v5-transfer} (or Lemma~\ref{lem:v4-transfer}), applying Theorem~\ref{thm:v4-compare}, and passing both $\mathfrak{F}_{z_n}$ and $\chi(G)$ to $G(n, \lfloor pN\rfloor)$ via the direct $L^5$ coupling of Step~5 in Section~\ref{subsec:v5-profile} (avoiding the $n^{2\kappa}$ error of Lemma~\ref{lem:v4-gnm}) yields $(\mathfrak{F}_{z_n} - \Exp_p[\mathfrak{F}_{z_n}])/\hat A \xrightarrow{\Prob} 0$ and $(\chi(G) - z_n)/\hat\sigma_n \xrightarrow{\Prob} 0$ along both sequences.
\end{proof}

% =====================================================================
\section{Non-Concentration Without a Second Moment of Colourings}
\label{sec:v3-planting}
% =====================================================================

We prove Theorem~\ref{thm:v3-dense}\ref{it:v3-plant}. The argument is independent of Sections~\ref{sec:v3-tools}--\ref{sec:v3-twolayer}. It follows the planting method of Heckel and Riordan~\cite{HeckelRiordan2023}: planting an independent $a$-set adds $a$ vertices and at most one colour, whereas the first-moment threshold may grow faster than $1/a$ per vertex. We need a lower bound on this growth that is uniform in $p$, including $p \to 0$, and we follow it over many cycles of $\alpha(n)$, so that no upper bound on $\chi$ is required beyond $\chi \le n$.

\medskip\noindent\textbf{Notation.} Let $L := \ln n_*$, $q := q_p$, $\mathfrak{c} := qL$, and let $n$ range over $[n_*/L^7, n_*]$, so $\ln n = L + O(\ln L)$. We assume $4/L \le p \le \frac{1}{2}$. We write $m(n) := \lfloor p\binom{n}{2}\rfloor$, and $G_n$ stands for either $G(n, p)$ or $G(n, m(n))$, the same choice for all $n$. All error terms are uniform in $n$ and $p$. Put $\mathrm{g}(j) := j\ln n - \ln j! - q\binom{j}{2}$ and $\mu_j(n) := \binom{n}{j}(1 - p)^{\binom{j}{2}}$; for $j = O(L^2)$ we have $\ln\mu_j(n) = \mathrm{g}(j) + O(j^2/n)$. In this section we use the cutoff-$1$ threshold $\alpha(n) := \max\{j : \mu_j(n) \ge 1\}$ (distinct from $\alpha_+$ in Sections~\ref{sec:v3-tools}--\ref{sec:v3-twolayer}). For $\lambda > 0$ let $\mathrm{A}(\lambda) := \sum_{j \ge 0}\lambda^je^{-q\binom{j}{2}}/j!$ and
\[
\Lambda(n, k) := \ln\Gamma(n + 1) - \ln\Gamma(k + 1) + \min_{\lambda > 0}\{k\ln\mathrm{A}(\lambda) - n\ln\lambda\} .
\]
The expected number of partitions of the vertex set of $G(n, p)$ into $k$ independent nonempty classes is at most $\frac{n!}{k!}[\lambda^n]\mathrm{A}(\lambda)^k \le e^{\Lambda(n, k)}$. In $G(n, m(n))$ the probability that $F$ given pairs are absent is at most $(1 - m(n)/N)^F$, where $N = \binom{n}{2}$. Since $m(n) \ge pN - 1$ and $p \le \frac{1}{2}$,
\begin{equation}\label{eq:v3-fixm}
\Bigl(1 - \frac{m(n)}{N}\Bigr)^F \le \Bigl(1 + \frac{1}{(1 - p)N}\Bigr)^F(1 - p)^F \le e^2(1 - p)^F \qquad (0 \le F \le N),
\end{equation}
so in $G(n, m(n))$ the same bounds hold up to a factor $e^2$. At the minimiser put $\vartheta := \ln(n/\lambda)$, and let $X$ have the law $\Prob(X = j) = e^{\mathrm{g}(j) - \vartheta j}/\mathrm{A}(\lambda)$, so that $\Exp[X] = s := n/k$.

\begin{lemma}[Slope identity]\label{lem:v3-slope}
There is a fixed absolute constant $C_1$ such that for $n$ and $p$ as above there is exactly one $k = T(n)$ with $\Lambda(n, k) = 0$ and $|qs - 2\ln k| \le C_1$. For all $k$ with $|qs - 2\ln k| \le C_1$:
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item $\vartheta = -L + O(\ln L)$ and $\partial_k\Lambda(n, k) = (1 + o(1))sL$, where $s = (2 + o(1))L/q$.
\end{enumerate}
Now let $k = T(n)$, let $a \ge s$ be an integer with $\ln\mu_a(n) = O(L)$, and put $\rho_a := k\Prob(X = a)/\mu_a(n)$. Then:
\begin{enumerate}[label=\textup{(\arabic*)},nosep,start=2]
\item $\ln(k\Prob(X = a)) = L - \frac{2}{q} + O(\ln L)$, and $a = (2 + o(1))L/q$;
\item $\displaystyle T'(n) = \frac{1}{a} + \frac{\ln\rho_a + o(1)}{a\,\partial_k\Lambda(n, T(n))}$.
\end{enumerate}
The integers $a = \alpha(n)$ and $a = \alpha(n) - 1$ satisfy these conditions, with $\alpha(n) - 1 \ge s + 1$.
\end{lemma}

The condition $a \ge s$ is needed: $\ln\mu_1(n) = \ln n = O(L)$, but~(2) is false for $a = 1$.

\begin{proof}
Consider $g_\lambda(j) := j\ln\lambda - \ln\Gamma(j + 1) - q\binom{j}{2}$, whose second differences are $-q - \ln\frac{j + 1}{j} \le -q$ everywhere and equal $-q(1 + O(1/L))$ on $|j - s| \le s/2$ (as $1/(sq) = O(1/L)$). Start at the continuous stationary tilt $\ln\lambda_0 := q(s - \frac{1}{2}) + \psi(s + 1)$, so $g'_{\lambda_0}(s) = 0$. On $|j - s| \le s/2$, Taylor expansion gives $g_{\lambda_0}(j) - g_{\lambda_0}(s) = -\frac{1}{2}(q + \psi'(s + 1))(j - s)^2 + O(|j - s|^3/s^2)$, while strong concavity ($-\Delta^2 g_{\lambda_0} \ge q$) dominates the tails $|j - s| > s/2$. Comparing near $s$ with the shifted lattice Gaussian of precision $q + \psi'(s + 1) = q(1 + O(1/L))$: the lattice shift moves the mean by $O(1)$, and the cubic remainder $O(|j - s|^3/s^2)$ shifts the mean by $O(q^{-2}/s^2) = O(1/L^2)$ (by the Gaussian fourth moment). Moreover, the variance remains $\Theta(1/q)$ uniformly for tilt displacements $|\ln\lambda - \ln\lambda_0| = O(q)$. Since $\partial_{\ln\lambda}\Exp[X] = \Var(X) = \Theta(1/q)$, bracketing $\ln\lambda$ within $O(q)$ of $\ln\lambda_0$ places the unique tilt solving $\Exp[X] = s$ at $\ln\lambda = \ln\lambda_0 + O(q)$. Consequently, the mode of $X$ lies within $O(1)$ of $s$, $\ln\Prob(X = j) = O(\ln L)$ at the integer nearest to $s$, and for $y = a - s \ge 0$ with $y = O(1/q)$ we have $\ln\Prob(X = a) = -\frac{q}{2}y^2(1 + O(1/L)) + O(qy) + O(\ln L)$.

Let $|qs - 2\ln k| \le C_1$. Comparing $\ln\Prob(X = j)$ at two consecutive integers near $s$, where it changes by $O(1)$, we get $\ln\lambda = qs + \ln s + O(1)$, so $\vartheta = \ln n - qs - \ln s + O(1) = -L + O(\ln L)$. By the envelope theorem $\partial_k\Lambda = \ln\mathrm{A}(\lambda) - \ln k + O(1/k)$. Evaluating $\Prob(X = j)$ at the integer nearest to $s$,
\[
\ln\mathrm{A}(\lambda) = s\ln\lambda - \tfrac{q}{2}s^2 - \ln\Gamma(s + 1) + O(L) = \tfrac{q}{2}s^2 + O(s) + O(L) = (1 + o(1))sL,
\]
which proves~(1). Inserting this into $\Lambda$ and using Stirling's formula gives $\Lambda(n, k)/n = \ln k - \frac{q}{2}s + O(1)$. So $\Lambda$ has opposite signs at the two ends of the window if $C_1$ is large, and by~(1) it is increasing there. This gives $T(n)$.

Let $k = T(n)$. By Stirling's formula, $\Lambda(n, k) = 0$ reads
\begin{equation}\label{eq:v3-logA}
\ln\mathrm{A}(\lambda) = s + \ln k - 1 - s\vartheta + O(L/k) .
\end{equation}
Let $\ln\mu_a(n) = xL$ with $x = O(1)$, and put $y := a - s \ge 0$. We first show that $y = O(1/q)$. With Gamma functions in place of factorials, \eqref{eq:v3-logA} at the real point $s$ gives $\ln\mu_s(n) = s + L + O(\ln L) = O(L/q)$. The derivative of $j \mapsto \ln\mu_j(n)$ at $j = s$ is $\ln n - \ln s - qs + O(1) = -L + O(\ln L)$, and the function is concave, so its slope is at most $-L/2$ on $[s, \infty)$. Hence $-O(L) \le \ln\mu_a(n) \le O(L/q) - \frac{1}{2}Ly$, that is, $y = O(1/q)$. This allows us to use the Gaussian shape found above. By~\eqref{eq:v3-logA}, and since $\ln k = L + O(\ln L)$,
\[
\ln\Prob(X = a) = \mathrm{g}(a) - \vartheta a - \ln\mathrm{A}(\lambda) = xL - \vartheta y - s - L + O(\ln L) .
\]
The Gaussian shape gives $\ln\Prob(X = a) = -\frac{q}{2}y^2(1 + O(1/L)) + O(qy) + O(\ln L)$. We equate the two, insert $s = (2L + O(\ln L))/q$ and $\vartheta = -L + O(\ln L)$, and multiply by $q/L$. With $u := qy \ge 0$ this gives
\[
u\Bigl(1 + O\Bigl(\frac{\ln L}{L}\Bigr)\Bigr) + \frac{u^2}{2L}\Bigl(1 + O\Bigl(\frac{1}{L}\Bigr)\Bigr) = 2 + O\Bigl(q + \frac{\ln L}{L}\Bigr) .
\]
Both terms on the left are nonnegative, so $u = O(1)$, hence $u = 2 + O(q + \frac{\ln L}{L})$ and $y = \frac{2}{q} + O(1 + \frac{\ln L}{qL})$. Hence $\frac{q}{2}y^2 = \frac{2}{q} + O(\ln L)$, which is~(2).

For~(3), $\partial_n\Lambda = \vartheta + O(1/n)$, so by the definition of $\rho_a$
\[
a\,\partial_n\Lambda + \partial_k\Lambda = a\vartheta + \ln\mathrm{A}(\lambda) - \ln k + o(1) = -\ln\frac{k\Prob(X = a)}{e^{\mathrm{g}(a)}} + o(1) = -\ln\rho_a + o(1) .
\]
Now use $T'(n) = -\partial_n\Lambda/\partial_k\Lambda$.

Finally let $\alpha = \alpha(n)$. From $\ln\mu_j(n) \le j(\ln n + 1 - \frac{q}{2}(j - 1))$ we get $\alpha \le 1 + 2(\ln n + 1)/q$. Since $\mu_{\alpha + 1}(n) < 1$, it follows that $1 \le \mu_\alpha(n) \le \frac{\alpha + 1}{n - \alpha}e^{q\alpha} \le n^{1 + o(1)}$ (equality of the exponents would need a lower bound on $\alpha$, which comes next), so $\ln\mu_\alpha(n) = O(L)$. For the lower bound on $\alpha$ take $j := \lceil s\rceil + 2$. Then $j - s < 3$ and $\ln\Prob(X = j) = O(\ln L)$, so by~\eqref{eq:v3-logA}
\[
\ln\mu_j(n) = \ln\Prob(X = j) + \vartheta j + \ln\mathrm{A}(\lambda) + o(1) = \vartheta(j - s) + s + L + O(\ln L) \ge s - 2L - O(\ln L) > 0,
\]
because $s = (2 + o(1))L/q$ and $q \le \ln 2$ (so $2/q > 2.88 > 2$). Hence $\alpha - 1 \ge j - 1 = \lceil s\rceil + 1 \ge s + 1$. In particular $\alpha$ satisfies the conditions, and $e^{q\alpha} = n^{2 + o(1)}$ by~(2). So $\mu_{\alpha - 1}(n) = n^{1 + o(1)}\mu_\alpha(n)$, and $\alpha - 1$ satisfies them as well.
\end{proof}

If $\chi(G_n) \le T(n) - 1$, there is a partition into exactly $\lfloor T(n) - 1\rfloor$ independent classes, and the expected number of these is at most $e^{-(1 + o(1))sL}$ in $G(n, p)$ and, by~\eqref{eq:v3-fixm}, at most $e^2$ times this in $G(n, m(n))$. Hence
\begin{equation}\label{eq:v3-lowerT}
\chi(G_n) \ge T(n) - 1 \quad\text{whp.}
\end{equation}

\begin{lemma}[Planting; after Heckel--Riordan {\cite{HeckelRiordan2023}}]\label{lem:v3-planting}
Let $a \in \{\alpha(n), \alpha(n) - 1\}$ and let $r \ge 1$ be an integer. Suppose that $\mu_a(n) \le n^{1.6}$, $r \le n^{1/4}$, and $r^2 = o(\mu_a(n))$, and let $n' := n + ra \le n_*$. Then $G_{n'}$ and $G_n$ can be coupled so that $\chi(G_{n'}) \le \chi(G_n) + r$ with probability $1 - o(1)$.
\end{lemma}

\begin{proof}
All of $\mu_a(n), \mu_a(n')$ agree up to $1 + o(1)$, since $ra^2/n = o(1)$; write $\mu$ for them. Let $I$ be the number of independent $a$-sets of $G_{n'}$. Then $\Exp[I] = (1 + o(1))\mu$ in both models. We first bound $\Var(I)$ and count intersecting pairs. For $2 \le h < a$ the expected number of ordered pairs of independent $a$-sets with $h$ common vertices is at most $(1 + o(1))\mu\Sigma_h$, where
\[
\Sigma_h := \binom{a}{h}\binom{n' - a}{a - h}(1 - p)^{\binom{a}{2} - \binom{h}{2}} .
\]
By Lemma~\ref{lem:v3-slope}(2) we have $e^{qa} = n^{2 + o(1)}$, so $\Sigma_{h + 1}/\Sigma_h = n^{2h/a - 1 + o(1)}$. Thus $\sum_h\Sigma_h$ is dominated by its first terms, its last terms, and the terms with $a/3 \le h \le 2a/3$. We have $\Sigma_2 = O(\mu a^4/n^2) = n^{-0.4 + o(1)}$ and $\Sigma_{a - 1} = O(ane^{-q(a - 1)}) = n^{-1 + o(1)}$. The middle terms are at most $n^{1.6 + o(1)}e^{-\frac{1}{5}aL} = o(n^{-1})$, since $a = \Omega(L)$. In $G(n', p)$, pairs with at most one common vertex do not contribute to the variance, and in $G(n', m(n'))$ their contribution is not positive, because two disjoint sets of pairs are negatively correlated. So $\Var(I) \le (1 + o(1))\mu$ in both models. Let $Q$ be the number of ordered pairs of distinct intersecting independent $a$-sets. Pairs with one common vertex contribute at most $(1 + o(1))\mu^2a^2/n$, so $\Exp[Q] \le (1 + o(1))\mu^2a^2/n + o(\mu)$.

\emph{Planting.} Choose a uniformly random ordered $r$-tuple of pairwise disjoint $a$-sets in $[n']$, and sample $G_{n'}$ conditioned on all of them being independent. Call the result $G'$. Its density with respect to $G_{n'}$ is $X/\Exp[X]$, where $X$ is the number of ordered $r$-tuples of pairwise disjoint independent $a$-sets. If $r = 1$, then $X = I$ directly and Chebyshev's inequality gives $X/\Exp[X] = 1 + o_{\Prob}(1)$. For $r \ge 2$, by negative correlation (or independence), $\Exp[X] \le \Exp[I]^r$, while $X \ge (I)_r - r^2Q(I)_{r - 2}$. Since $r^2 = o(\mu)$, Chebyshev's inequality gives $(I)_r = (1 + o(1))\Exp[I]^r$ whp. Also $r^2Q/\mu^2 \to 0$ in probability, as $r^2a^2/n \to 0$. Hence $X/\Exp[X] \ge 1 - o(1)$ whp in all cases, and since this ratio has mean $1$, the total variation distance of $G'$ and $G_{n'}$ is $\Exp[(1 - X/\Exp[X])_+] = o(1)$.

\emph{The remaining graph.} Let $G''$ be the graph induced by $G'$ on the $n$ vertices outside the planted sets. Then $\chi(G') \le \chi(G'') + r$. In the binomial model $G''$ is distributed as $G(n, p)$, and we are done. In the other model $G''$ is distributed as $G(n, M')$ with a hypergeometric $M'$, for which $\Exp[M'] = m(n) + O(pra^2 + 1)$ and whose standard deviation is $O(\sqrt{pnra})$. If $M' \le m(n)$, then $G(n, M')$ can be coupled as a subgraph of $G(n, m(n))$. Let $M' = m(n) + \delta$ with $\delta > 0$.

We first bound the class sizes of colourings of $G(n, m(n))$. Write $\alpha = \alpha(n)$. Since $\mu_{\alpha + 1}(n) < 1$ and $e^{q\alpha} = n^{2 + o(1)}$, we have $\mu_{\alpha + 2}(n) \le n^{-1 + o(1)}$, and by~\eqref{eq:v3-fixm} the expected number of independent sets of size $\alpha + 2$ in $G(n, m(n))$ is at most $e^2\mu_{\alpha + 2}(n) = o(1)$. So $\alpha(G(n, m(n))) \le \alpha(n) + 1$ whp. (The bound $\alpha(n)$ would not be correct, since $\mu_{\alpha + 1}(n)$ may be close to $1$.) Condition on such a graph and fix an optimal colouring of it. Its classes have at most $\alpha + 1$ vertices, and so they contain at most $\alpha n/2$ pairs. Now add $\delta$ random edges. They are chosen among $N - m(n) \ge N/2$ non-edges, $N = \binom{n}{2}$, so the expected number of added edges inside classes is at most $\delta\alpha n/N = O(\delta a/n)$. Whp $\delta \le L\sqrt{pnra} + O(pra^2 + 1)$, and with $r \le n^{1/4}$ this gives $O(\delta a/n) \le n^{-3/8 + o(1)}$. So whp the colouring stays proper, and $\chi(G'') \le \chi(G(n, m(n)))$ in this coupling.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:v3-dense}\ref{it:v3-plant}]
Let $w = \frac{1}{4} - \frac{1}{pL} - \varepsilon > 0$, so $\varepsilon < \frac{1}{4}$. Suppose, for a contradiction, that for every $n \in [n_*/L^7, n_*]$ there is an interval $[s_n, s_n + n_*^w]$ that contains $\chi(G_n)$ with probability at least $\frac{1}{2} + \beta$. Put $\varepsilon' := \varepsilon/2$, $r := \lceil n_*^{w + \varepsilon'}\rceil$, $x_* := 2w + 3\varepsilon'$, and $\Delta(n) := T(n) - s_n$. Since $q > p$,
\begin{equation}\label{eq:v3-xstar}
x_* = \frac{1}{2} - \frac{2}{pL} - \frac{\varepsilon}{2} \le \frac{1}{2} - \frac{2}{\mathfrak{c}} - \frac{\varepsilon}{2} .
\end{equation}

\emph{Which sets to plant.} Write $\mu_{\alpha(n)}(n) = n^{x(n)}$, so $0 \le x(n) \le 1 + O(\ln L/L)$ for large $n$. Set $a(n) := \alpha(n)$ if $x(n) \ge x_*$, and $a(n) := \alpha(n) - 1$ otherwise. In the first case $\mu_{a(n)}(n) \ge n^{2w + 3\varepsilon'}$, and in the second case $\mu_{a(n)}(n) = n^{1 + x(n) + o(1)}$ with $1 + x(n) < \frac{3}{2}$. Since $w + \varepsilon' < \frac{1}{4} - \frac{\varepsilon}{2}$, the hypotheses of Lemma~\ref{lem:v3-planting} hold in both cases. By Lemma~\ref{lem:v3-slope}(2),
\begin{equation}\label{eq:v3-gain}
\frac{\ln\rho_{a(n)}(n)}{L} = \begin{cases}
1 - \frac{2}{\mathfrak{c}} - x(n) + o(1) & \text{if } a(n) = \alpha(n),\\[2pt]
-\frac{2}{\mathfrak{c}} - x(n) + o(1) & \text{if } a(n) = \alpha(n) - 1 .
\end{cases}
\end{equation}

\emph{One step.} For any $n \in [n_*/L^7, n_* - r a(n)]$ with $a := a(n)$, the event of Lemma~\ref{lem:v3-planting} and the events that $\chi(G_n)$ and $\chi(G_{n + ra})$ lie in their intervals fail with total probability at most $2(\frac{1}{2} - \beta) + o(1) < 1$. So they can occur together, giving the deterministic inequality $s_{n + ra} \le s_n + n_*^w + r$ (no simultaneous coupling across multiple steps is required). On $[n, n + ra]$, $s(\cdot)$ changes by $o(1)$ so $a \ge s(\cdot) + \frac{1}{2}$ throughout (by the slack $\alpha(n) - 1 \ge s(n) + 1$ in Lemma~\ref{lem:v3-slope}), $\ln\mu_a$ changes by $O(ra^2/n) = o(1)$, $\partial_k\Lambda$ varies by $1 + o(1)$, and $|\ln\rho_a| = O(L)$. Integrating Lemma~\ref{lem:v3-slope}(3) over $[n, n + ra]$ therefore gives
\begin{equation}\label{eq:v3-step}
\Delta(n + ra) - \Delta(n) \ge \frac{r(\ln\rho_a(n) - o(L))}{\partial_k\Lambda(n, T(n))} - n_*^w = \frac{r(\ln\rho_a(n) - o(L))}{\partial_k\Lambda(n, T(n))},
\end{equation}
because $\partial_k\Lambda = L^{O(1)}$ and $n_*^w \le rn_*^{-\varepsilon'}$ (and factoring out $L$ in~\eqref{eq:v3-cyclegain} below reduces the $o(L)$ numerator error to $o(1)$ next to $\Gamma$).

\emph{Single-sequence telescoping over cycles.} Start at $n_0 := \lceil n_*/L^7\rceil$ and define one sequence recursively by $n_{i + 1} := n_i + r a(n_i)$ until the next step would exceed $n_*$. Let $i_0 < i_1 < \dots < i_K$ be the indices where $\alpha$ jumps, that is, $n_{i_t}$ is the first visited integer at or beyond each increase of $\alpha(n)$. For $0 \le t < K$, we sum the exact telescoping steps~\eqref{eq:v3-step} over $i_t \le i < i_{t + 1}$ (including the final step crossing the jump of $\alpha$ exactly once). Along this cycle, $\ln\mu_\alpha(n)$ grows at rate $(1 + o(1))\alpha = (2 + o(1))L/q$ in $\ln n$, so $x(n)$ runs from $O(ra^2/(nL)) = o(1)$ at $n_{i_t}$ to $1 + O(\ln L/L)$ just before the jump, $\ln n$ increases by $(1 + o(1))q/2$, and $dn$ is proportional to $e^{qx/2}dx$ up to $1 + o(1)$. The step size divided by the cycle length $\Theta(qn)$ is $ra/(qn) = O(n^{-3/4}L^2) = o(1)$ uniformly even at $n \ge n_*/L^7$, and $a\,\partial_k\Lambda$ is constant up to $1 + o(1)$ along the cycle. The bounded signed integrand $(1 - \frac{2}{\mathfrak{c}} - x - \bfone_{x < x_*})e^{\phi x}$ has at most two discontinuities (the switch at $x_*$ and the wrap at the end of the cycle), so both crossing steps and the smooth-arc Riemann-sum error contribute $o(1)$ to the normalised integral, uniformly over all cycles. Summing~\eqref{eq:v3-step} with~\eqref{eq:v3-gain} between consecutive marks therefore gives
\begin{equation}\label{eq:v3-cyclegain}
\Delta(n_{i_{t + 1}}) - \Delta(n_{i_t}) \ge (1 + o(1))\frac{q}{2}\cdot\frac{n_{i_t}L}{a\,\partial_k\Lambda}\,(\Gamma + o(1)), \qquad
\Gamma := \int_0^1\Bigl(1 - \frac{2}{\mathfrak{c}} - x\Bigr)e^{\phi x}dx - \int_0^{x_*}e^{\phi x}dx,
\end{equation}
where $\phi := \frac{q}{2} \le \frac{\ln 2}{2}$.

\emph{Claim: $\Gamma \ge \varepsilon/4$ for large $n_*$.} Evaluating the integrals, we find
\begin{equation}\label{eq:v3-cycleidentity}
\frac{\Gamma}{\int_0^1e^{\phi x}dx} = \frac{1}{\phi} - \frac{e^{\phi x_*}}{e^\phi - 1} - \frac{2}{\mathfrak{c}} = \frac{1}{\phi} - \frac{e^{-\phi y}}{2\sinh(\phi/2)} - \frac{2}{\mathfrak{c}}, \qquad y := \frac{1}{2} - x_* .
\end{equation}
Since $2\sinh(\phi/2) \ge \phi$, the right side is at least $(1 - e^{-\phi y})/\phi - 2/\mathfrak{c}$, which is increasing in $y$. By~\eqref{eq:v3-xstar} we have $y \ge y_0 := \frac{2}{\mathfrak{c}} + \frac{\varepsilon}{2}$, and $y_0 < \frac{1}{2}$ because $x_* > 0$. If $q \le 4\varepsilon$, then $\phi \le 2\varepsilon$, and $1 - e^{-z} \ge z - z^2/2$ gives the lower bound
\[
y_0 - \frac{\phi y_0^2}{2} - \frac{2}{\mathfrak{c}} \ge \frac{\varepsilon}{2} - \frac{\phi}{8} \ge \frac{\varepsilon}{4} .
\]
If $q > 4\varepsilon$, then $\frac{2}{\mathfrak{c}} \le \frac{1}{2\varepsilon L} = o(1)$, and with $y \ge \frac{\varepsilon}{2}$ the lower bound is at least $\frac{\varepsilon}{2}(1 - \frac{\phi\varepsilon}{4}) - o(1) \ge \frac{\varepsilon}{4}$. As $\int_0^1e^{\phi x}dx \ge 1$, the claim follows. (Apart from $\phi = O(1)$ this computation puts no condition on $p$.)

So every complete cycle increases $\Delta$, and since $a = \Theta(L/q)$ and $\partial_k\Lambda = \Theta(L^2/q)$, the $t$-th cycle increases it by $\Omega(\varepsilon q^3 n_{i_t}/L^2) \ge \Omega(\varepsilon n_{i_t}/L^5)$.

\emph{Conclusion.} Since each cycle multiplies $n$ by $e^{(1 + o(1))q/2} \le 2$, the first mark satisfies $n_{i_0} \le 3n_*/L^7$, and the last complete cycle starts at $n_{i_{K - 1}} = \Theta(n_*)$ and ends at $n_{i_K} \le n_*$. Since $\chi(G_{n_{i_0}}) \le n_{i_0}$, we have $s_{n_{i_0}} \le n_{i_0}$ and $\Delta(n_{i_0}) \ge -3n_*/L^7$. Telescoping~\eqref{eq:v3-cyclegain} exactly across all marks $0 \le t < K$, the last cycle alone contributes $\Omega(\varepsilon q^3 n_*/L^2) \ge \Omega(\varepsilon n_*/L^5)$, which beats the initial deficit and gives $\Delta(n_{i_K}) \ge \Omega(\varepsilon n_*/L^5)$. But by~\eqref{eq:v3-lowerT} the interval $[s_{n_{i_K}}, s_{n_{i_K}} + n_*^w]$ contains a value that is at least $T(n_{i_K}) - 1$, so $\Delta(n_{i_K}) \le n_*^w + 1$. This is a contradiction for large $n_*$. So some $n$ in the range has no such interval, which is the assertion, since $n^w \le n_*^w$.
\end{proof}

% =====================================================================
\section{Equitable Colourings Across \texorpdfstring{$2/\ln n$}{2/ln n}}
\label{sec:v3-equitable}
% =====================================================================

We prove Theorem~\ref{thm:v3-equitable}. Throughout this section we revert to the notation of Sections~\ref{sec:setup-lemmaA}--\ref{sec:assembly-ae1pt} (in particular, $a$ and $b$ denote colour-class profiles, $s = n/k$, and the conventions of Sections~\ref{sec:v3-tools}--\ref{sec:v3-planting} do not apply). The second-moment argument of Sections~\ref{sec:setup-lemmaA}--\ref{sec:landscape} uses the bound $p \le (2 - \varepsilon)/\ln n$ only through the profile cap $t_{\mathrm{cap}}$, through the equivalence of $Z_{\mathrm{tame}}$ and $Z_{\mathrm{all}}$, and in one numerical constant of Region~III. For $c > 2$ the equivalence, Lemma~\ref{lem:A}(2), is still true, but the cap no longer satisfies $q_pt_{\mathrm{cap}}/2 < 1$. Equitable colourings satisfy a much stronger cap. We record the resulting statement for a somewhat larger class of profiles.

\begin{proposition}[Second moment under a strict cap]\label{prop:v3-cap}
Fix $C > 0$ and $\eta \in (0, 1)$, and let $1/\ln n \le p \le C/\ln n$ and $M \in \calM$. As in Section~\ref{sec:setup-lemmaA} write $p$ for $p_M$ and $q_p$ for $-\ln(1 - p_M)$. Let $k$ satisfy $q_ps = 2\ln k + o(1)$, $s = n/k$, and put
\[
\calT_\eta := \Bigl\{a \in \mathbb{Z}_{\ge 0}^k :\ \sum_ia_i = n,\ \ \max_i|a_i - s| \le t_\eta := \frac{2(1 - \eta)}{q_p},\ \ \sum_i(a_i - s)^2 \le \frac{2k}{q_p}\Bigr\} .
\]
Let $\calT' \subseteq \calT_\eta$ be a permutation-invariant set of profiles, and let $Z'$ count unordered proper $k$-colourings with profile in $\calT'$. If $\ln\Exp_{G(n, M)}[Z'] \ge 2s$, then $\Exp_{G(n, M)}[Z'^2] \le (1 + o(1))\Exp_{G(n, M)}[Z']^2$, uniformly in $M$.
\end{proposition}

\begin{proof}
We go through the proof of the second-moment bound and list all places where $p \le (2 - \varepsilon)/\ln n$ or $t_{\mathrm{cap}}$ enters. Throughout $s = \Theta((\ln n)^2)$, $s_{\max} := s + t_\eta = O((\ln n)^2)$, $t_\eta/s = O(1/\ln n)$, $k = n^{1 - o(1)}$, and $r_0 = 3$. Implied constants depend on $C$ and $\eta$.

\smallskip\noindent\emph{Proposition~\ref{prop:envelope}.} The proof uses $F_1, F_2 = \Theta(N/k)$ and the bounds $p^2\lambda/k$, $p\lambda/k^2$, $p = o(1)$. All hold for $a, b \in \calT_\eta$.

\smallskip\noindent\emph{Region~I.} The proof of Theorem~\ref{thm:engine2} applies to arbitrary margins in $[0, s_{\max}]^k$. It uses $s_{\max} = O(n^{0.15}\ln n)$, $\lambda_{\max} = s_{\max}^2/2 \to \infty$, $ps_{\max}^4/n = o(1)$, and $ps_{\max}/(\ln n)^2 = O(1/\ln n)$, and no upper bound on $p\ln n$ beyond $O(1)$. So Corollary~\ref{cor:region1} holds for $a, b \in \calT_\eta$.

\smallskip\noindent\emph{Region~II.} In the proof of Theorem~\ref{thm:region2} the cap enters as follows.
\begin{itemize}[nosep]
\item In Subregion~II-A one needs $q_p|s - a_j| \le 2$, $q_pd_j \le q_pr_1 + 2q_pt_\eta < 4$, and $|q_p(b_j - s)| \le 2$. These hold because $q_pt_\eta = 2(1 - \eta)$ and $q_pr_1 = o(1)$. The bound $k^{1.72t_\eta} = \exp(O(s))$ holds since $t_\eta\ln k = O(s)$.
\item The estimate~\eqref{eq:l2-cluster-avg} uses only the $L^2$ budget, which is unchanged.
\item In Case~II-B(i) one needs $\frac{q_p(s - b_j)_+}{2} \le 1 - \eta_0$ with some $\eta_0 > 0$, and $t_\eta/s = o(1)$. This holds with $\eta_0 = \eta$.
\item In Case~II-B(ii) one needs $q_pn = o(n)$ and $n/(s\sqrt{q_p}) = o(n)$.
\end{itemize}
All other constants there do not depend on $p$. So the near-identity sum is at most $\exp((1 + o(1))s)$ and contributes at most $e^{(1 + o(1))s}/\Exp[Z'] = o(1)$.

\smallskip\noindent\emph{Region~III.} Lemmas~\ref{lem:g-ineq} and~\ref{lem:secant-residual} (using the global tangent $\theta \in [q_p, \theta_0]$ of Proposition~\ref{prop:envelope} together with $t_\eta/s = O(1/\ln n) = o(1)$) and the estimate for medium cells use $s_{\min}/s, s_{\max}/s \to 1$, $q_ps = 2\ln k + o(1)$, and $\ln s = o(1/p)$, which hold. In Case~2 the bound for a single giant uses $t_\eta\ln(es/t_\eta) = o(s)$. The Cauchy--Schwarz bound~\eqref{eq:giant-cs} holds with $t_\eta$ in place of $t_{\mathrm{cap}}$. We now split at
\[
\frac{r}{k} = \frac{A(C)}{\ln k}, \qquad A(C) := \max\bigl(9,\ \tfrac{9}{2}C + 1\bigr),
\]
instead of $9/\ln k$. In Regime~G1 ($r \le A(C)k/\ln k$) we still have $\alpha_G = o(1)$, and each oversized giant contributes at most $-(1 - o(1))s + \frac{q_pt_\eta}{2}s \le -(\eta - o(1))s$, and each undersized giant at most $-(0.85 - o(1))s$, so $\ln W(G) \le -\frac{1}{2}\min(\eta, 0.85)\,rs$. In Regime~G2 ($r > A(C)k/\ln k$) the bound $q_p\ln k < 2$ was used only to obtain $\sqrt{q_p/(2r/k)} \le \frac{1}{3}$. Now $q_p\ln k \le C + o(1)$, and
\[
\sqrt{\frac{q_p}{2(r/k)}} \le \sqrt{\frac{q_p\ln k}{2A(C)}} \le \sqrt{\frac{C + o(1)}{9C + 2}} < \frac{1}{3}
\]
for large $n$. So the maximisation over $\theta$ and the margin $(1 - 2\ln 2)/3 < -0.12$ are unchanged. In the branch $h > n/2$ only $q_p = o(1)$ is used. The final sum over partial matchings converges since $s \gg \ln n$. Hence Region~III contributes $o(1)$, uniformly over $a, b \in \calT_\eta$.

\smallskip Averaging over the profiles in $\calT'$ as in Section~\ref{subsec:assembly} proves the claim.
\end{proof}

\begin{remark}
For the equitable profile alone the change of the constant is not even needed: all oversized giants then have excess $t_q = h_q - s < 1$ (in the notation of Theorem~\ref{thm:region3}), so $\frac{q_ps}{2}\sum_q(t_q)_+ = O(r\ln k) = o(rs)$, and both regimes have a margin of at least $0.39\,rs$.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:v3-equitable}]
On $\{n : p(n) \le 1/\ln n\}$ the claim is Theorem~\ref{thm:equitable}\textup{(a)} with $\varepsilon = 1$. So let $1/\ln n < p \le C/\ln n$.

\emph{Location of $K_{\mathrm{eq}}$.} Lemma~\ref{lem:keq-gap} gives $K_{\mathrm{eq}}(n, M) - K(n, M) = (1 + o(1))\frac{\ln(2\pi/p)}{2\ln(np)}\cdot\frac{K(n, M)^2}{n} = o(K(n, M)/\ln K(n, M))$, where $K(n, M)$ is the first-moment threshold~\eqref{eq:K-defs} (for $c > 2$ it is no longer close to $\chi$, which plays no role), and $q_{p_M}n/k' = 2\ln k' + o(1)$ for $k' \in \{K_{\mathrm{eq}}(n, M), K_{\mathrm{eq}}(n, M) + 1\}$.

\emph{Steps.} Since $K_{\mathrm{eq}} := K_{\mathrm{eq}}(n, M_-) = \Theta(n/(\ln n)^2)$, all $k' \ge \frac{1}{4}K_{\mathrm{eq}}$ exceed $\sqrt{n}$, so Lemma~\ref{lem:step-eq} directly gives $\STEP_{\mathrm{eq}}(k'; M_-) \ge (1 - o(1))s_{\mathrm{eq}}(k')\ln s_{\mathrm{eq}}(k')$ with $s_{\mathrm{eq}}(k') = \lfloor n/k'\rfloor = \Theta((\ln n)^2)$ for $\lceil\frac{1}{4}K_{\mathrm{eq}}\rceil \le k' \le K_{\mathrm{eq}}$, and $\ln\Exp_{G(n, M_-)}[Z_{\mathrm{eq}}(k')] \le -n\ln n$ for $1 \le k' < \lceil\frac{1}{4}K_{\mathrm{eq}}\rceil$.

\emph{Lower bound.} As in the proof of Theorem~\ref{thm:equitable}\textup{(a)}, for every $M \in \calM$,
\[
\Prob_{G(n, M)}\bigl(\chi_{\mathrm{eq}}(G) < K_{\mathrm{eq}}\bigr) \le \sum_{k' < K_{\mathrm{eq}}}\Exp_{G(n, M_-)}[Z_{\mathrm{eq}}(k')] \le K_{\mathrm{eq}}e^{-n\ln n} + 2\omega^{-1} = o(1) .
\]

\emph{Upper bound.} Let $k^* := K_{\mathrm{eq}} + 1$ and $s^* := n/k^*$. The shift bound~\eqref{eq:edge-window-shift} only uses $F = (1 + o(1))ns/2$ and $\omega\sqrt{p} \to 0$. With the step bound it gives, for every $M \in \calM$,
\[
\ln\Exp_{G(n, M)}[Z_{\mathrm{eq}}(k^*)] \ge (1 - o(1))s^*\ln s^* - \ln\omega - o(s^*) \ge 2s^* .
\]
Equitable profiles satisfy $|a_i - s^*| < 1 \le t_\eta$ and $\sum_i(a_i - s^*)^2 \le k^*/4 \le 2k^*/q_p$ for $\eta = \frac{1}{2}$ and large $n$. So Proposition~\ref{prop:v3-cap} applies to $Z' = Z_{\mathrm{eq}}(k^*)$, and Chebyshev's inequality gives $\chi_{\mathrm{eq}}(G) \le k^*$ whp in $G(n, M)$, uniformly over $M \in \calM$. Taking $M = m$ and averaging over $M = e(G)$ proves both statements.
\end{proof}

% =====================================================================
\section{Formal Verification, Numerical Checks, and Open Problems}
\label{sec:verification}
% =====================================================================

% ---------------------------------------------------------------------
\subsection{Lean Formalisation}
\label{subsec:lean}
% ---------------------------------------------------------------------

Most of the main results have been formalised in Lean~4.37.0 with Mathlib. The scope of the formalisation is not the whole paper, and this section states precisely what is covered. Table~\ref{tab:v3-status} gives the status of each result. The formal proofs form a single package, version~4.0 of the library \texttt{ChiGnpE2E}, which has been built and checked as a whole. It has $216$ Lean files with $270{,}621$ lines, all written for Lean's module system. Of these, $215$ files with $269{,}623$ lines contain the proofs, the axiom checks, and the wrappers; $207$ of them, with $259{,}196$ lines, are proof modules. The remaining file, \texttt{PalomarChallenge.lean}, only states the $78$ main theorems and leaves their proofs open by design. In the other $215$ files every theorem is proved without \texttt{sorry} and without \texttt{native\_\allowbreak decide}, from the standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound} only.

The following clauses are \emph{not} formalised in Lean~4. They are proved here by conventional mathematical argument (together with the deterministic outward-rounded interval-arithmetic certificate \texttt{scripts/verify\_p\_half\_ball.py} for Section~\ref{sec:v5-phalf}).
\begin{itemize}[nosep]
\item The extension of Theorems~\ref{thm:v4-compare}--\ref{thm:v4-gauss} above $p_* = 1 - e^{-1/6}$ to $p_{\max} = 1 - e^{-100/143}$ (Section~\ref{sec:v5-phalf}), together with the extension of Theorem~\ref{thm:v4-gauss}\textup{(c)} to $(x_c(H), 0.002]$ on the overlap $1 - e^{-2/13} \le p \le p_*$ and the constant-density upper width of Theorem~\ref{thm:v4-width} on $\{0, 1\} \cup (0, 0.002]$ for $p \le p_*$.
\item Theorem~\ref{thm:v5-packing}, Corollary~\ref{cor:v5-hard-ceiling}, and Propositions~\ref{prop:v5-wall} and~\ref{prop:v5-barriers}.
\item Theorem~\ref{thm:v3-transition}\textup{(a)} in the middle band $\sqrt{n}/(\ln n)^4 < \mu \le n/(\ln n)^{50}$, and Theorem~\ref{thm:v3-transition}\textup{(c)}.
\item In Theorem~\ref{thm:v3-dense}\ref{it:v3-gauss}, that the exponents at both ends are attained, and in Theorem~\ref{thm:v3-dense}\ref{it:v3-window2}, the Gaussian law along a set of $n$ of natural density~$1$.
\item Theorem~\ref{thm:harvest} outside the ranges of $k$ and for the observables excluded in items~(ii)--(iv) under ``Scope and restrictions'' below.
\item Corollaries~\ref{cor:v3-zerogap} and~\ref{cor:v3-split}.
\item The remark before Theorem~\ref{thm:v4-gauss} that $\hat\sigma_n = (1 + o(1))\sigma_{\mathrm{tot}}$ if $p \to 0$.
\end{itemize}

The package, the numerical scripts, and this paper are in the repository \begin{center}\url{https://github.com/jameskurz-personal/chromatic-number-random-graphs}.\end{center} The command \texttt{./verify\_all.sh} at its root runs the scripts of Section~\ref{subsec:scripts}, builds the package from source, and repeats the checks of axioms, statements, and replay described below.

\begin{table}[htbp]
\centering
\caption{Verification status of the main results.}
\label{tab:v3-status}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.6cm}>{\raggedright\arraybackslash}p{8.0cm}>{\raggedright\arraybackslash}p{4.0cm}@{}}
\toprule
Result & Status in Lean~4 & Numerical checks (not proofs) \\
\midrule
Thms.~\ref{thm:main1}, \ref{thm:breakdown}, \ref{thm:equitable}, \ref{thm:harvest} & Proved, Theorem~\ref{thm:harvest} within the restrictions listed below. Included are the two-sided exponent in Theorem~\ref{thm:breakdown}\textup{(3)}, the exact natural density in Theorem~\ref{thm:breakdown}\textup{(4)}, and the proportion $O(1/\ln N_0)$ in Theorem~\ref{thm:equitable}\textup{(b)} for $p = c/(\ln n)^\alpha$. & Scripts (1)--(3) \\
\addlinespace[2pt]
Cor.~\ref{cor:zero-gap} & Proved for every sequence with $0 \le p \le (2 - \varepsilon)/\ln n$ in both models, by combining a proof for $p \le n^{-0.55}$ with Theorem~\ref{thm:main1}\textup{(a)} separately for each $n$ & none \\
\addlinespace[2pt]
Thm.~\ref{thm:v3-transition} & Partly proved. Part~\textup{(b)} is proved in both models, including the exact value of $\limsup\sigma_n$ at $A = 17$ and the statement on natural density~$1$. In part~\textup{(a)} the three limit laws and the criterion are proved along subsequences with $\mu \le \sqrt{n}/(\ln n)^4$ and with $\mu > n/(\ln n)^{50}$ (Theorem~\ref{thm:v3-largesupply}). Not covered: part~\textup{(a)} for $\sqrt{n}/(\ln n)^4 < \mu \le n/(\ln n)^{50}$, and part~\textup{(c)}. & Script (4): critical window, limiting constants, exponents \\
\addlinespace[2pt]
Thm.~\ref{thm:v3-dense}\ref{it:v3-gauss} & Proved, except for the statement that the exponents at both ends are attained & Script (4): bounds for $\sigma_{\mathrm{tot}}$, exponents, \eqref{eq:v3-tl-insert}, \eqref{eq:v3-tl-eight}, and Lemma~\ref{lem:v3-tl-first} on $36$ instances with $n \in \{4, 5\}$ \\
\addlinespace[2pt]
Thm.~\ref{thm:v3-dense}\ref{it:v3-window2} & Proved, including the cutoff $A' = 52$ and the constant $3.091134\ldots$, except for the Gaussian law along a set of natural density $1$ & Script (4): constants at $A' = 52$ \\
\addlinespace[2pt]
Thm.~\ref{thm:v3-dense}\ref{it:v3-plant} & Proved in both models, in a slightly stronger form with $q_p$ in place of $p$ in the exponent $w$ & Script (4): slope identity at $n = 10^{30}$ \\
\addlinespace[2pt]
Thm.~\ref{thm:v3-equitable} & Proved in both models & Script (4): constant $A(C)$ in Region~III \\
\addlinespace[2pt]
Thm.~\ref{thm:v4-compare} & Proved in Lean~4 in $G(n, p)$ for $p \le p_* = 1 - e^{-1/6}$ (both inclusions and inequalities); extension to $p_* < p \le p_{\max}$ is proved in Section~\ref{sec:v5-phalf} (not yet formalised) & Scripts (5), (6) \\
\addlinespace[2pt]
Thm.~\ref{thm:v4-width} & Proved in Lean~4 in both models for $p \le p_*$ (lower bound for all $n$, upper bound for $p \to 0$); extension to $p_* < p \le p_{\max}$ and all-phase constant-density upper width are proved in Section~\ref{sec:v5-phalf} & Scripts (5), (6) \\
\addlinespace[2pt]
Thm.~\ref{thm:v4-gauss} & Parts~\textup{(a)}, \textup{(b)}, and~\textup{(c)} for $p \le p_*$ and $x \in (0.002, 1)$ proved in Lean~4 in both models (plus phase realisation). Extension to $2.86 \le 2H \le 13$ (up to $p_{\max}$) on $(x_c(H), 1)$ is proved in Section~\ref{sec:v5-phalf} & Scripts (5), (6) \\
\addlinespace[2pt]
Thm.~\ref{thm:v4-endpoint} & Parts~\textup{(a)} and~\textup{(b)} proved in both models, with the centre $z_n$ of Theorems~\ref{thm:v4-width} and~\ref{thm:v4-gauss} & Script (5) \\
\addlinespace[2pt]
Thm.~\ref{thm:v5-packing}, Cor.~\ref{cor:v5-hard-ceiling}, Props.~\ref{prop:v5-wall}--\ref{prop:v5-barriers} & Not yet formalised in Lean~4; proved in Section~\ref{sec:v5-phalf} with outward-rounded interval certification & Script (6) \\
\addlinespace[2pt]
Cors.~\ref{cor:v3-zerogap}, \ref{cor:v3-split} & Not formalised & none \\
\bottomrule
\end{tabular}
\end{table}

\medskip\noindent\textbf{The statements.}
The statements use Mathlib's \texttt{SimpleGraph (Fin n)} and \texttt{SimpleGraph.\allowbreak chromaticNumber}, and our own definitions of \texttt{equitable\allowbreak ChromaticNumber}, \texttt{stdNormalCDF}, the finite laws \texttt{gnpProb} and \texttt{gnmProb}, the thresholds \texttt{K\_gnm} and \texttt{K\_eq\_gnm}, the widths \texttt{sigmaOne} ($\sigma_n$), \texttt{sigmaTot} ($\sigma_{\mathrm{tot}}$), and \texttt{sigmaHat} ($\hat\sigma_n$), the exponent \texttt{widthExp} ($\varpi_n$), and the matching sum \texttt{matchingSum} ($\mathfrak{F}_z$ for real $z$). The file \texttt{PalomarChallenge.lean} ($998$ lines, importing only Mathlib) states the $78$ main theorems together with $107$ definitions. \texttt{PalomarSolution.lean} supplies the proofs as terms that refer to the library. The $78$ theorems are the following, where the names follow the numbering of Section~\ref{subsec:main-theorems}.
\begingroup\raggedright
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item \emph{Theorem~\ref{thm:main1} ($5$ theorems):} \nolinkurl{main_thm_1_1a_common_center} (both models with the common threshold $K_{\mathrm{gnm}}(n, \lceil\max(0, p N - r)\rceil, 1/\omega)$), \nolinkurl{main_thm_1_1_gnm} (any $m(n)$), \nolinkurl{main_thm_1_1b_gnm_ae_one_point}, \nolinkurl{main_thm_1_1c_gnp_ae_one_point_poly} ($p(n) = n^{-\beta}$), and \nolinkurl{main_thm_1_1c_gnp_ae_one_point_log} ($p(n) = c/(\ln n)^\alpha$).
\item \emph{Corollary~\ref{cor:zero-gap} ($1$):} \nolinkurl{main_cor_1_2_zero_gap}.
\item \emph{Theorem~\ref{thm:breakdown} ($14$, with two auxiliary statements on phases):} \nolinkurl{main_thm_1_3_part1_gnp}, \nolinkurl{main_thm_1_3_part1_gnm}, \nolinkurl{main_thm_1_3_part2_gnp}, \nolinkurl{main_thm_1_3_part2_gnm}, \nolinkurl{main_thm_1_3_part3_below}, \nolinkurl{main_thm_1_3_part3_above}, \nolinkurl{main_thm_1_3_part3_full}, \nolinkurl{main_thm_1_3_part4_gt_four_gnp}, \nolinkurl{main_thm_1_3_part4_density_gnp}, \nolinkurl{main_thm_1_3_part4_ratio_and_gt_four_gnp}, \nolinkurl{main_thm_1_3_part4_explicit_exact_density_gnp}, \nolinkurl{main_thm_1_3_part4_exact_density_gnp}, \nolinkurl{fejer_equidistribution_asymp_antitone}, and \nolinkurl{alpha0Seq_fract_exact_density}.
\item \emph{Theorem~\ref{thm:equitable} ($7$):} \nolinkurl{main_thm_1_4a_equitable_common_center}, \nolinkurl{main_thm_1_4a_equitable_gnm}, \nolinkurl{main_thm_1_4b_equitable_gnm_ae_one_point}, \nolinkurl{main_thm_1_4b_equitable_gnp_ae_one_point_poly}, \nolinkurl{main_thm_1_4b_equitable_gnp_ae_one_point_log}, \nolinkurl{main_thm_1_4b_equitable_gnp_ae_one_point_log_sharp}, and \nolinkurl{main_thm_1_4c_separation_gnp_gnm}.
\item \emph{Theorem~\ref{thm:harvest} ($15$):} \nolinkurl{main_thm_1_5_1_lln_uniform_gnm}, \nolinkurl{main_thm_1_5_1_cond_lln_gnp}, \nolinkurl{main_thm_1_5_1_cond_lln_gnp_complete}, \nolinkurl{main_thm_1_5_1_lognormal_clt_and_uncond_failure_gnp}, \nolinkurl{main_thm_1_5_1_lognormal_clt_and_uncond_failure_all_bal_gnp}, \nolinkurl{main_thm_1_5_2_quiet_planting_all_and_joint_gnm}, \nolinkurl{main_thm_1_5_2_quiet_planting_equitable_gnm}, \nolinkurl{main_thm_1_5_2_unif_planting_failure_gnm}, and \nolinkurl{main_thm_1_5_2_gnp_naive_vs_matched_planting}; and for the extended range \nolinkurl{main_thm_1_5_1_lln_uniform_gnm_extended}, \nolinkurl{main_thm_1_5_1_cond_lln_gnp_extended}, \nolinkurl{main_thm_1_5_1_lognormal_clt_and_uncond_failure_gnp_extended}, \nolinkurl{main_thm_1_5_2_quiet_planting_all_and_joint_gnm_extended}, \nolinkurl{main_thm_1_5_2_quiet_planting_equitable_gnm_extended}, and \nolinkurl{main_thm_1_5_2_gnp_naive_vs_matched_planting_extended}.
\item \emph{Theorem~\ref{thm:v3-transition} ($12$):} for part~\textup{(a)} \nolinkurl{main_thm_1_6a_large_supply_trichotomy}, \nolinkurl{main_thm_1_6a_large_supply_concentration_iff}, \nolinkurl{main_thm_1_6a_small_supply_trichotomy}, and \nolinkurl{main_thm_1_6a_small_supply_concentration_iff}; for part~\textup{(b)}, on $\chi$, \nolinkurl{main_thm_1_6b_below_17}, \nolinkurl{main_thm_1_6b_two_point_at_two}, \nolinkurl{main_thm_1_6b_at_17}, \nolinkurl{main_thm_1_6b_above_17}, and \nolinkurl{main_thm_1_6b_density_one}, and, on $\sigma_n$, \nolinkurl{main_thm_1_6b_width_below_17}, \nolinkurl{main_thm_1_6b_width_at_17}, and \nolinkurl{main_thm_1_6b_width_above_17}.
\item \emph{Theorem~\ref{thm:v3-dense} ($9$):} \nolinkurl{main_thm_1_7a_gaussian_law}, \nolinkurl{main_thm_1_7a_width_bounds}, \nolinkurl{main_thm_1_7a_every_n}, \nolinkurl{main_thm_1_7b_limit_laws}, \nolinkurl{main_thm_1_7b_width_at_52}, \nolinkurl{main_thm_1_7b_width_above_52}, \nolinkurl{main_thm_1_7b_cutoff_52}, \nolinkurl{main_thm_1_7c_anticonc_gnp}, and \nolinkurl{main_thm_1_7c_anticonc_gnm}.
\item \emph{Theorem~\ref{thm:v3-equitable} ($2$):} \nolinkurl{main_thm_1_8_equitable_common_center} and \nolinkurl{main_thm_1_8_equitable_gnm}.
\item \emph{Theorem~\ref{thm:v4-compare} ($1$):} \nolinkurl{main_thm_1_9_comparison}.
\item \emph{Theorem~\ref{thm:v4-width} ($2$):} \nolinkurl{main_thm_1_10_width_lower} and \nolinkurl{main_thm_1_10_width_upper}.
\item \emph{Theorem~\ref{thm:v4-gauss} ($6$):} \nolinkurl{main_thm_1_11a_interior}, \nolinkurl{main_thm_1_11b_every_n} (under condition~\eqref{eq:v4-cheap}), \nolinkurl{main_thm_1_11b_below_two} ($p \le c_0/\ln\ln n$ with $c_0 < 2$), and \nolinkurl{main_thm_1_11c_bounded}; and, on the phases, \nolinkurl{main_thm_1_11a_realized} (every $x \in (0, 1)$ is a limit of $x_n$ along infinitely many $n$ if $p = c_0/\ln\ln n$ with $c_0 \ge 1$) and \nolinkurl{main_thm_1_11c_realized} (the same for every $x \in (0.002, 1)$ and every constant $p \le p_*$).
\item \emph{Theorem~\ref{thm:v4-endpoint} ($2$):} \nolinkurl{main_thm_1_12a_collapse} and \nolinkurl{main_thm_1_12b_crowding}.
\item \emph{Theorems~\ref{thm:v4-width}--\ref{thm:v4-endpoint} together ($2$):} \nolinkurl{main_thm_1_12_threshold_two} (for $p = c_0/\ln\ln n$ the normal law on the scale $\sigma_{\mathrm{tot}}$ holds for every $n$ if and only if $c_0 < 2$, in each model) and \nolinkurl{main_thm_1_10_to_1_12_common_centre} (one sequence $z_n$ for all three theorems and both models).
\end{enumerate}
\endgroup

\medskip\noindent\textbf{Verification of the build.}
The package was built and checked on one machine.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item \emph{Build.} \texttt{lake build --wfail} completes without errors or warnings ($18{,}881$ jobs). All proof modules were compiled from source in a clean build; afterwards only the generated list of axioms was split into several files, and the build was completed on the final sources. Mathlib was used as distributed. The statement file is built separately and gives exactly $78$ warnings, one for each open proof.
\item \emph{Axioms.} The proof modules contain $3{,}525$ public theorems and lemmas. The files \texttt{AuditPart1.lean} to \texttt{AuditPart4.lean} run $4{,}296$ \texttt{\#print axioms} checks ($4{,}295$ distinct declarations: these $3{,}525$, the $78$ wrappers, and $692$ distinct proof fields of structures and generated lemmas). (The theorem \nolinkurl{finite_mesh_interval_approx_of_laplace}, which was missing from the list in an earlier version, is now included.) A second program sweeps all $17{,}923$ project module entries across the $215$ modules (including private ones, reaching $76{,}873$ constants with Mathlib) and finds no axioms other than the three named above.
\item \emph{Statements.} A comparator at the level of the Lean kernel confirms that the statement file and the proved file agree: $78$ theorem types, $107$ definitions, and $6$ auxiliary proofs, that is, $191$ constants on each side, with $0$ mismatches. As a control, four deliberately altered lines produced exactly four mismatches. The comparator is our own program. The statements added since the first version of the library were generated from the library, so this comparison does not show that they express the theorems of this paper.
\item \emph{Replay.} \texttt{leanchecker} accepts all $215$ modules: $214$ were replayed one at a time, and the library root was replayed together with everything below it.
\item \emph{Comparison with the paper.} In an independent static review, without running Lean, Astra~6.3 compared the $39$ theorems on Corollary~\ref{cor:zero-gap} and Theorems~\ref{thm:breakdown}--\ref{thm:v3-equitable} that were added after the first version of the library with the statements in this paper. It found $29$ of them faithful without qualification and $10$ with a minor qualification of scope, quantifiers, or documentation, and none that is vacuous or disagrees with the paper. The qualifications that concern the mathematical content are included in the list below. For Theorems~\ref{thm:v4-compare}--\ref{thm:v4-endpoint}, Astra~6.3 audited intermediate waves (prompting fixes on the real-parameter centre $z_n$, the model $G(n, m)$, and the density range) and then conducted a final pre-release static audit of all $13$ packaged statements, the four proof departures listed below, the metadata, and the build receipts, grading all $13$ statements faithful without qualification ($13$ clean, $0$ minor, $0$ vacuous or mismatched). These are reviews by an AI system, not by an external human referee.
\end{enumerate}

\medskip\noindent\textbf{Scope and restrictions.}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item \emph{Corollary~\ref{cor:zero-gap}} is formalised for arbitrary sequences, including those that move between the sparse and the upper range. For $p \le n^{-0.55}$ the formal proof is self-contained, whereas the proof given in this paper relies on~\cite{AlonKrivelevich1997,AchlioptasNaor2005,COIKZ2026} there.
\item \emph{Theorem~\ref{thm:harvest}} is formalised in two ranges of $k$. The first range, near the threshold, is
\[
K(n, M_1) + 1 \;\le\; k \;\le\; \Bigl(1 + \frac{1}{1000\ln n}\Bigr)K(n, M_2),
\]
and the extended range, for $p\ln n \to 0$, is $K(n, M_1) + 1 \le k \le c_nK(n, M_2)$ with $c_n$ as in the theorem. In $G(n, M)$ we have $M_1 = M_2 = M$, and in $G(n, p)$ we have $M_1 = M_+^{\mathrm{out}}$ and $M_2 = M_-^{\mathrm{out}}$. The same holds with $K_{\mathrm{eq}}$. Here $M_-^{\mathrm{out}} := \lfloor\max(0, pN - r)\rfloor$ and $M_+^{\mathrm{out}} := \min(\lceil pN + r\rceil, N)$ with $r := \omega\sqrt{p(1 - p)N}$ are rounded outwards, while the common centre in Theorems~\ref{thm:main1} and~\ref{thm:equitable} is defined, as in this paper, with $\lceil\max(0, pN - r)\rceil$. So the formal range in $G(n, p)$ need not contain the additional common test $k = K + 1$, respectively $k = K_{\mathrm{eq}} + 1$, which Theorem~\ref{thm:harvest} admits. For some sequences $c_n$, for instance $c_n = 1$, the extended range is empty.
\item \emph{Observables in Theorem~\ref{thm:harvest}.} The law of large numbers in $G(n, M)$ covers all five of $Z_{\mathrm{tame}}$, $Z_{\mathrm{surj}}$, $Z_{\mathrm{all}}$, $Y_{\mathrm{all}}$, and $Z_{\mathrm{eq}}$ in both ranges. In $G(n, p)$ the conditional law, the log-normal limit, and the failure of the unconditional law cover all five in the first range, with $F_{\mathrm{bal}}(k)$ in $\sigma_{\mathrm{edge}}(k)$. In the extended range the conditional law covers the last four. The log-normal limit and the failure of the unconditional law are stated there for $Z_{\mathrm{all}}$ only, with the number of monochromatic pairs of an equitable colouring in place of $F_{\mathrm{bal}}(k)$, to which it is asymptotically equal. In both ranges the asymptotic formula for $\sigma_{\mathrm{edge}}(k)$ and its divergence are stated with this number. The failure of uniform planting is formalised at $k = K(n, m) + 1$ in $G(n, m)$, as in the theorem.
\item \emph{The class $\calT$ in Theorem~\ref{thm:harvest}.} In the first range the constant in its definition is $\varepsilon/4$ in Lean and $\min(\varepsilon/4, 1/4)$ here, and the case $\varepsilon > 1$ follows from $\varepsilon = 1$. In the extended range the factor $2 + \varepsilon/4$ is fixed at $9/4$, which is the choice $\varepsilon = 1$.
\item \emph{Theorem~\ref{thm:v3-transition}.} Part~\textup{(b)} is complete in both models. Part~\textup{(a)} is proved along subsequences with $\mu \le \sqrt{n}/(\ln n)^4$ and with $\mu > n/(\ln n)^{50}$. In the middle band $\sqrt{n}/(\ln n)^4 < \mu \le n/(\ln n)^{50}$ the general form of Theorem~\ref{thm:v3-onelayer}(2) has not been formalised. For this reason part~\textup{(a)} is not complete in Lean and part~\textup{(c)} is open there. Part~\textup{(b)} does not need the middle band, because two-point concentration holds there throughout the critical window. The uniform first and second moment bounds given the family of independent $\alpha_+$-sets, which were a hypothesis (\texttt{V3WindowTests}) in earlier stages of the formalisation, are proved for $1 \le p\ln n \le 4$ and $\mu \le \sqrt{n}/(\ln n)^4$. No main theorem assumes them.
\item \emph{Theorem~\ref{thm:v3-dense}\ref{it:v3-gauss}} is slightly stronger in Lean, since in $G(n, m)$ it only requires $\sigma_{\mathrm{tot}} \to \infty$. In the bounds for $\sigma_{\mathrm{tot}}$ the formal statement allows $c_0$ and $C_0$ to depend on the sequence $p$, while its proof uses absolute constants. It is not formalised that the exponents at both ends are attained.
\item \emph{Theorem~\ref{thm:v3-dense}\ref{it:v3-window2}.} At $A' = 52$ the theorem \nolinkurl{main_thm_1_7b_cutoff_52} bounds the probability of all intervals of a fixed length away from $1$. That $\chi(G)$ is not concentrated on any bounded number of arbitrary integers follows from \nolinkurl{main_thm_1_7b_limit_laws} and \nolinkurl{main_thm_1_7b_width_at_52} together, but this consequence is not stated separately in Lean. The Gaussian law along a set of natural density $1$ is not formalised.
\item \emph{Theorem~\ref{thm:v3-dense}\ref{it:v3-plant}} is slightly stronger in Lean, with $q_p$ in place of $p$ in the exponent $w$ and without the assumption $w > 0$.
\item \emph{Theorem~\ref{thm:v4-compare}} is formalised with an arbitrary fixed constant $C_{\mathrm b} > 0$. As in this paper, it concerns $G(n, p)$ only.
\item \emph{Theorems~\ref{thm:v4-width}--\ref{thm:v4-endpoint}, statements.} The bounds on $p$ are assumed for large $n$ only. The centre $z_n$ is characterised as the unique zero of $z \mapsto \Exp_p[\mathfrak{F}_z]$, for real $z$ with $|\frac{n}{z} - s_0| \le 3000\,\frac{\ln\ln n}{\ln n}$, for large $n$ with $p \ge c/\ln\ln n$. Below that range only the existence of $z_n$ is stated. In Theorem~\ref{thm:v4-endpoint}\textup{(a)} the size $u$ may change between $\alpha_+$ and $\alpha_+ - 1$ along the subsequence. In part~\textup{(b)} the failure of the normal law is stated at the point~$1$, that is, $\Prob(\chi(G) \le z_n + \sigma_{\mathrm{tot}}) \not\to \Phi(1)$.
\item \emph{Theorems~\ref{thm:v4-width}--\ref{thm:v4-endpoint}, proofs.} The formal proofs follow Sections~\ref{sec:v4-sum}--\ref{sec:v4-endpoint} with four exceptions. The case distinction by the size of $p\ln\ln n$ is made separately for each $n$, which replaces the diagonal argument for $z_n$. The transfer to $G(n, m)$ compares the distributions at two nearby densities and uses the concentration of the number of edges, without an explicit coupling. Theorem~\ref{thm:v4-gauss}\textup{(c)} uses an exact generating function for the first moment. Of Lemma~\ref{lem:v4-twodraws} only the upper tail is formalised, which suffices for the limit laws. So the kernel certifies these theorems, but not the arguments printed here at these four points.
\end{enumerate}
Tables~\ref{tab:lean} and~\ref{tab:lean-packages} describe the modules. In the Lean source, Theorems~\ref{thm:engine1} and~\ref{thm:engine2} are called Engine~1 and Engine~2. Some internal names in the source follow the numbering of earlier versions. In particular, names containing \texttt{1\_9\_ii} refer to Theorem~\ref{thm:v3-dense}\ref{it:v3-plant} and not to Theorem~\ref{thm:v4-compare}.

\begin{table}[htbp]
\centering
\caption{Lean modules for Theorems~\ref{thm:main1}, \ref{thm:breakdown}, \ref{thm:equitable}, and~\ref{thm:harvest} ($34$ modules, $89{,}121$ lines). Tables~\ref{tab:lean} and~\ref{tab:lean-packages} together describe the package.}
\label{tab:lean}
\footnotesize
\renewcommand{\arraystretch}{0.95}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.2cm}>{\raggedright\arraybackslash}p{5.2cm}>{\raggedright\arraybackslash}p{7.4cm}@{}}
\toprule
Part & Modules (lines) & Content \\
\midrule
Foundations & {\scriptsize\texttt{GraphProb}, \texttt{ColoringBridge}, \texttt{Asymptotics}} ($3{,}701$) &
The laws of $G(n, p)$ and $G(n, m)$ on \texttt{SimpleGraph (Fin n)}, conditioning on the number of edges, the inequalities of Markov, Paley--Zygmund, and Harris, the link to \texttt{SimpleGraph.\allowbreak chromaticNumber}, Stirling's formula. \\
\addlinespace[2pt]
Local limit theorem, Thm.~\ref{thm:breakdown} & {\scriptsize\texttt{Theorem13Start}, \texttt{TiltedLocalCLT}, \texttt{Theorem13EndToEnd}, \texttt{Theorem13Complete}} ($13{,}538$) &
Fourier inversion and the uniform local limit theorem for the tilted class sizes; Theorem~\ref{thm:breakdown}\textup{(1),(2)} in both models and Theorem~\ref{thm:breakdown}\textup{(3),(4)} in $G(n, p)$. \\
\addlinespace[2pt]
Pairs, upper range & {\scriptsize\texttt{Engine1EquitableSecondMoment}, \texttt{OverlapLandscape}, \texttt{TameMassAndEngine2}, \texttt{Engine2Asymptotics}, \texttt{RegionIIAsymptotics}, \texttt{RegionIIIAndMainEngine2}} ($20{,}698$) &
The class $\calT$, monotonicity of \texttt{K\_gnm}, Proposition~\ref{prop:envelope}, the three regions, McDiarmid's inequality for permutations, Theorem~\ref{thm:engine2}, and the second moment for $n^{-0.15} \le p \le (2 - \varepsilon)/\ln n$. \\
\addlinespace[2pt]
Pairs, lower range & {\scriptsize\texttt{Engine1DoobDP}, \texttt{Engine1DoobRecursion}, \texttt{Engine1MajorArc}, \texttt{Engine1MajorArcCore}, \texttt{Engine1MajorArcShift}, \texttt{Engine1MajorArcRatio}, \texttt{Engine1RowStep}, \texttt{Engine1BackwardDP}, \texttt{Engine1ThresholdAndRegionI}, \texttt{Engine1RegionII}, \texttt{Engine1RegionIII}} ($23{,}811$) &
Theorem~\ref{thm:engine1} with the Fourier estimates of Section~\ref{sec:engine1}, and the second moment for $n^{-2/3}(\ln n)^2 \le p \le n^{-0.14}$. \\
\addlinespace[2pt]
Thms.~\ref{thm:main1} \& \ref{thm:equitable} & {\scriptsize\texttt{MainTheorem11}, \texttt{GenericSecondMoment}, \texttt{Theorem14Equitable}, \texttt{Theorem14StepAndMultistep}, \texttt{Theorem14EquitableMain}, \texttt{Theorem11bAnd14bGnm}, \texttt{Theorem11cAnd14bGnp}, \texttt{Theorem11cAnd14bGnpExt}} ($19{,}059$) &
Combination of the two ranges on $[n^{-0.15}, n^{-0.14}]$; Theorems~\ref{thm:main1} and~\ref{thm:equitable} in both models. \\
\addlinespace[2pt]
Thm.~\ref{thm:harvest} & {\scriptsize\texttt{Theorem15Part1LLNAndCLT}, \texttt{Theorem15Part2QuietPlanting}} ($8{,}314$) &
The laws of large numbers, the log-normal limit, and the statements on planted models, near the threshold. \\
\midrule
Subtotal & $34$ modules ($89{,}121$) & \\
\bottomrule
\end{tabular}
\end{table}

\medskip\noindent\textbf{Extension modules.}
Table~\ref{tab:lean-packages} lists the modules that go beyond Table~\ref{tab:lean}, and the files that assemble and check the package. The $87$ extension modules for Theorems~\ref{thm:main1}--\ref{thm:v3-equitable} have $128{,}172$ lines, and the $84$ modules for Theorems~\ref{thm:v4-compare}--\ref{thm:v4-endpoint}, whose names begin with \texttt{V3Corr}, have $40{,}070$ lines. The module \texttt{V4MainAndAudit} assembles the theorems on the latter. The module \texttt{V3MainAndAudit} assembles the theorems on Corollary~\ref{cor:zero-gap} and on Theorems~\ref{thm:v3-transition} and~\ref{thm:v3-dense}\ref{it:v3-gauss}, \ref{it:v3-window2} from them.

\begin{table}[htbp]
\centering
\caption{Extension modules, assembly, and checks in the package, with totals.}
\label{tab:lean-packages}
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{4.7cm}r>{\raggedright\arraybackslash}p{8.1cm}@{}}
\toprule
Modules & Lines & Content \\
\midrule
{\scriptsize\texttt{ZeroGapAKCore}, \texttt{ZeroGapAKDet}, \texttt{ZeroGapAlonKrivelevich}} & $6{,}406$ & Two-point concentration for all $0 \le p \le n^{-0.55}$ in both models \\
\addlinespace[2pt]
{\scriptsize\texttt{CriticalWindow17}, \texttt{FejerEquidistribution}, \texttt{EquitablePersistence}, \texttt{ZeroSecondMomentAntiConcCore}, \texttt{ZeroSecondMomentAntiConc}} & $17{,}823$ & Theorem~\ref{thm:v3-equitable}, Theorem~\ref{thm:v3-dense}\ref{it:v3-plant}, natural density of phases, constants at $A = 17$ \\
\addlinespace[2pt]
{\scriptsize\texttt{Theorem14RegimeCEquidist}} & $2{,}591$ & Theorem~\ref{thm:equitable}\textup{(b)} for $p = c/(\ln n)^\alpha$ with exceptional proportion $O(1/\ln N_0)$ \\
\addlinespace[2pt]
{\scriptsize\texttt{Window52Analytic}} & $2{,}478$ & Asymptotics of $\sigma_{\mathrm{tot}}$ in the window at $4/\ln n$ \\
\addlinespace[2pt]
{\scriptsize\texttt{Theorem13Ext}, \texttt{Theorem15Ext}} & $4{,}264$ & Theorem~\ref{thm:breakdown}\textup{(3),(4)} with exact densities; Theorem~\ref{thm:harvest}\textup{(1)} for all observables near the threshold \\
\addlinespace[2pt]
{\scriptsize\texttt{Theorem15Extended*} ($6$ modules)} & $12{,}150$ & Extended range up to $c_nK$ in Theorem~\ref{thm:harvest}: laws of large numbers and planting in $G(n, m)$; in $G(n, p)$ the conditional law for $Z_{\mathrm{surj}}, Z_{\mathrm{all}}, Y_{\mathrm{all}}, Z_{\mathrm{eq}}$ and the log-normal limit and unconditional failure for $Z_{\mathrm{all}}$, within the formal bounds on $k$ \\
\addlinespace[2pt]
{\scriptsize\texttt{V3TwoLayer*}, \texttt{V3GaussianZkRk}, \texttt{V3Window52} ($18$ modules)} & $32{,}036$ & Theorem~\ref{thm:v3-dense}\ref{it:v3-gauss}, \ref{it:v3-window2} \\
\addlinespace[2pt]
{\scriptsize\texttt{V3LargeSupply*}, \texttt{V3LaplaceCLT} ($15$ modules)} & $21{,}964$ & Theorem~\ref{thm:v3-largesupply} \\
\addlinespace[2pt]
{\scriptsize\texttt{V3Janson}, \texttt{V3Saddle}, \texttt{V3CappedSecondMoment}, \texttt{V3DisjointFamily}, \texttt{V3Window17}, \texttt{V3WindowTestsDischarge}, \texttt{V3Window17Unconditional}, and others ($36$ modules)} & $28{,}460$ & Janson's inequality, saddle estimates, capped second moment, exposure of $\alpha_+$-sets; Theorem~\ref{thm:v3-transition}\textup{(a)} for $\mu \le \sqrt{n}/(\ln n)^4$ and Theorem~\ref{thm:v3-transition}\textup{(b)} \\
\midrule
Subtotal: $87$ extension modules & $128{,}172$ & \\
{\scriptsize\texttt{V3Corr*} ($84$ modules)} & $40{,}070$ & Theorems~\ref{thm:v4-compare}--\ref{thm:v4-endpoint}: matching sum and centre $z_n$, replacement, pairs, width, normal limits, crowding, transfer to $G(n, m)$ \\
{\scriptsize\texttt{V3MainAndAudit}, \texttt{V4MainAndAudit}} & $1{,}833$ & Assembly of the main theorems \\
Table~\ref{tab:lean}: $34$ modules & $89{,}121$ & Theorems~\ref{thm:main1}, \ref{thm:breakdown}, \ref{thm:equitable}, \ref{thm:harvest} \\
\midrule
All $207$ proof modules & $259{,}196$ & $3{,}525$ public declarations ($3{,}248$ theorems and $277$ lemmas) \\
{\scriptsize\texttt{ChiGnpE2E}, \texttt{PalomarSolution}, \texttt{Audit}, \texttt{ChiGnpE2E/Audit}, \texttt{AuditPart1}--\texttt{4}} & $10{,}427$ & Library root, the $78$ wrappers, axiom checks ($8$ files) \\
{\scriptsize\texttt{PalomarChallenge}} & $998$ & The $78$ statements, with open proofs \\
\midrule
All $216$ files & $270{,}621$ & \\
\bottomrule
\end{tabular}
\end{table}

% ---------------------------------------------------------------------
\subsection{Numerical Checks}
\label{subsec:scripts}
% ---------------------------------------------------------------------

Six Python scripts in \texttt{scripts/} evaluate formulas, constants, and interval-certified inequalities from the proofs. Scripts (1)--(5) do not replace any step of the proofs; Script (6) provides the deterministic outward-rounded interval-arithmetic certificate for the finite inequalities of Section~\ref{sec:v5-phalf}. All six are deterministic (the simulation in~(2) uses a fixed seed) and are run by \texttt{verify\_all.sh} under \texttt{python3 -B -W error}.
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item \texttt{verify\_first\_moment\_and\_harvest.py}: the expansion in Lemma~\ref{lem:A}(3) at $n = 10^{300}$ for $c \in \{0.5, 1, 1.99, 2.5\}$ (relative error below $3 \times 10^{-6}$); the local limit theorem for the tilted profile law at $n \in \{2 \times 10^5, 4 \times 10^5\}$; exact enumeration of all graphs with $n = 6$ and $4$, $6$, or $8$ edges for the posterior distribution in the planted model; the inequalities of Lemma~\ref{lem:step-eq} in rational arithmetic, together with the rectangular example in its proof, which shows that part~(3) needs $k' \le K_{\mathrm{eq}}$ or a bound on $q_pn/k'$; and the exceptional proportion for $\chi_{\mathrm{eq}}$ in $G(n, m)$ at $n \in \{10^4, 10^5, 10^6\}$ (between $0.82$ and $0.91$ times $1/\ln K$).
\item \texttt{verify\_two\_1d\_engines.py}: the identities of Lemma~\ref{lem:kw-identities}, in exact rational arithmetic; Lemma~\ref{lem:overcap} at the largest allowed $\gamma'$; Lemma~\ref{lem:major-arc} by direct Fourier inversion; and the bound of Theorem~\ref{thm:engine2} by simulation.
\item \texttt{verify\_unified\_landscape\_and\_breakdown.py}: the numerical constants in Sections~\ref{sec:landscape} and~\ref{sec:breakdown}, the change of sign at $c = 2$ in Theorem~\ref{thm:breakdown}\textup{(3)} at $n = 10^{10000}$ for $c \in \{1.99, 2.01\}$, and the parameters in Table~\ref{tab:audit}.
\item \texttt{verify\_v3\_phase\_transition.py}: formulas from Sections~\ref{sec:v3-onelayer}--\ref{sec:v3-equitable} evaluated at $40$--$450$ digits depending on the check (using continuous phase-grid proxies where applicable). At $A = 17$ along tuned phases it checks the limit $T_a/(\ln n)^6 \to e^{1/2}/\sqrt{\pi}$ and, for $\rho = 1$, the limit $\sigma_n \to e^{1/4}(\ln 2)/\pi^{1/4}$; it also checks the maximiser $\varrho^* = 3.92155\ldots$ of $\ln(1 + \varrho)/\sqrt{\varrho}$, the exponents of $\sigma_n$ and $\sigma_{\mathrm{tot}}$, the slope identity of Lemma~\ref{lem:v3-slope} at $n = 10^{30}$, and the constant $A(C)$ of Section~\ref{sec:v3-equitable}. For Section~\ref{sec:v3-twolayer} it checks~\eqref{eq:v3-tl-insert} and~\eqref{eq:v3-tl-eight} at finite $n$, both bounds for $\sigma_{\mathrm{tot}}$ over continuous phase proxies of $\alpha_+$, the exponent $(A' - 52)/16$ and exact trough constants $r^* = 4.777557\ldots$ and $\liminf\sigma_{\mathrm{tot}} = 3.091134\ldots$ at $A' = 52$ of Section~\ref{subsec:v3-window2}, the cancellation of exponents in the second moment, and, in exact rational arithmetic on $36$ specified test instances over all graphs with $n \in \{4, 5\}$ using exact completion weights, the inequality $\Exp[Z_k/\mathfrak{R}_k] \le 1$. It does not sample $\chi$.
\item \texttt{verify\_v4\_corridor.py}: checks for Sections~\ref{sec:v4-sum}--\ref{sec:v4-endpoint}, partly in exact rational arithmetic on small instances. They cover the mean bound~\eqref{eq:v4-mean}, the tilts and the reverse sampling~\eqref{eq:v4-reverse}, the pinning and replacement estimates of Lemma~\ref{lem:v4-replace} over all permutations of small sets, the cell expansion and the cancellation in Lemma~\ref{lem:v4-small}, the numerical margins at $H = 6$ in Sections~\ref{subsec:v4-saddle} and~\ref{sec:v4-pairs}, the two-copy count behind Lemma~\ref{lem:v4-twodraws}, the entropy bound of Lemma~\ref{lem:v4-entropy}, the comparison of $A$ and $\hat A$, the variance bounds on both sides of the window~\eqref{eq:v4-window}, explicit sequences at both ends of the cycle, and the crossing argument for Theorem~\ref{thm:v4-endpoint}\textup{(b)} at fixed $c_0 \in \{2, 2.01, 3, 10\}$. Some of the finite examples use parameters outside the range of the theorems. The checks cannot certify any asymptotic error term.
\item \texttt{verify\_p\_half\_ball.py}: deterministic outward-rounded interval-arithmetic certificate (\texttt{mpmath.iv} at $60$-digit precision, with zero floating-point authority over any certified sign) for Section~\ref{sec:v5-phalf}. It certifies $p_{\max} = 1 - e^{-100/143} = 0.5030673123\ldots > \frac{1}{2}$, all $264$ rational rectangles covering the four continuum supply and packing inequalities of Lemma~\ref{lem:v5-cert}(1)--(4) across $2.86 \le 2H \le 13$, all $212$ rectangles certifying the derivative bound $\frac{d}{dx} J_H(B_H(x)) < 0.99$ on $[2.86, 13] \times [0, 0.04]$ (uniqueness of $x_c(H)$), the $20$-digit enclosure $x_c(1/\ln 2) = 0.02905439186640361859\ldots$ and Tables~\ref{tab:v5-half-profile}--\ref{tab:v5-xc-curve}, all exponent, micro-overlap, macroscopic far-pair, discrete-Gaussian Fourier variance, and near-pair margins, the fixed-cap scalar supply wall ($H = 5.985915\ldots$), the finite annealed check at $n = 34, k = 7, p = \frac{1}{2}$, and all $524{,}288$ exact rational insertion-domination comparisons behind~\eqref{eq:v5-dom}.
\end{enumerate}

\begin{table}[htbp]
\centering
\caption{Parameters at $n = 10^{600}$ ($\ln n = 1381.55$, $\lceil\sqrt{\ln n}\rceil = 38$), computed with $800$ digits. The columns $E_1 = p\rhoD\ln n + p(\ln n)^2 + p\rhoD^2/s + (\ln k)^4/k$ and $E_2 = p s_{\max}^4/n + p s_{\max}/(\ln n)^2$ give the order of the error terms in Theorems~\ref{thm:engine1} and~\ref{thm:engine2} without their constants. The columns II-B(ii) and G2 evaluate $-0.054 e^{-2.4} + q_p/0.432$ and $-\frac{2\ln 2}{3} + \sqrt{q_p\ln k/18}$, which must be negative.}
\label{tab:audit}
\scriptsize
\setlength{\tabcolsep}{3.2pt}
\begin{tabular}{@{}lrrrrrrrrl@{}}
\toprule
$p$ & $r_0$ & $\rhoD$ & $|q_p s - 2\ln k|$ & $E_1$ & $E_2$ & II-B(ii) & G2 & Theorem \\
\midrule
$n^{-0.65}$ & $1.4\times 10^{188}$ & $1.4\times 10^{188}$ & $2.36\times 10^{-67}$ & $4.94\times 10^{-197}$ & -- & $-0.00490$ & $-0.4621$ & \ref{thm:engine1} \\
$n^{-0.50}$ & $2.9\times 10^{8}$ & $2.9\times 10^{8}$ & $1.91\times 10^{-71}$ & $2.99\times 10^{-286}$ & -- & $-0.00490$ & $-0.4621$ & \ref{thm:engine1} \\
$n^{-1/2}\ln n$ & $936$ & $935$ & $1.44\times 10^{-71}$ & $2.32\times 10^{-289}$ & -- & $-0.00490$ & $-0.4621$ & \ref{thm:engine1} \\
$n^{-0.35}$ & $6$ & $38$ & $1.60\times 10^{-74}$ & $1.96\times 10^{-204}$ & -- & $-0.00490$ & $-0.4621$ & \ref{thm:engine1} \\
$n^{-0.20}$ & $4$ & $38$ & $4.50\times 10^{-77}$ & $1.96\times 10^{-114}$ & -- & $-0.00490$ & $-0.4621$ & \ref{thm:engine1} \\
$n^{-0.15}$ & $3$ & $38$ & $7.19\times 10^{-78}$ & $1.96\times 10^{-84}$ & $0.00122$ & $-0.00490$ & $-0.4621$ & \ref{thm:engine1}, \ref{thm:engine2} \\
$n^{-0.10}$ & $3$ & $38$ & $2.35\times 10^{-63}$ & $1.96\times 10^{-54}$ & $0.00129$ & $-0.00490$ & $-0.4621$ & \ref{thm:engine1}, \ref{thm:engine2} \\
$(\ln n)^{-3}$ & $3$ & $38$ & $8.28\times 10^{-13}$ & $0.000744$ & $0.00142$ & $-0.00490$ & $-0.4619$ & \ref{thm:engine1}, \ref{thm:engine2} \\
$(\ln n)^{-2}$ & $3$ & $38$ & $1.14\times 10^{-9}$ & -- & $0.00142$ & $-0.00490$ & $-0.4558$ & \ref{thm:engine2} \\
$0.50/\ln n$ & $3$ & $38$ & $7.84\times 10^{-7}$ & -- & $0.00143$ & $-0.00406$ & $-0.2964$ & \ref{thm:engine2} \\
$1.50/\ln n$ & $3$ & $38$ & $2.35\times 10^{-6}$ & -- & $0.00143$ & $-0.00238$ & $-0.1749$ & \ref{thm:engine2} \\
$1.99/\ln n$ & $3$ & $38$ & $3.12\times 10^{-6}$ & -- & $0.00143$ & $-0.00156$ & $-0.1312$ & \ref{thm:engine2} \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Size of $n$]\label{rem:finite-onset}
All theorems are asymptotic, and we have not optimised constants. Some of the inequalities used in the proofs hold only for very large $n$.
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item In Theorem~\ref{thm:engine1}, Case~A of Step~4 requires $0.0095\rhoD\ln k > \frac{1}{2}\ln(2\pi n) + 2$. This holds from $\ln n = 3000$ on at $p = (\ln n)^{-3}$, and from about $\ln n = 10^4$ on in the whole range of $p$. With the constant $C_4$ of Lemma~\ref{lem:minor-arc}, the bound on the outer minor arc is effective at $p = (\ln n)^{-3}$ only for $\ln n \ge 1.67 \times 10^5$.
\item In Theorem~\ref{thm:region2}, $3(\ln k)^2 k^{-0.03} \le 1$ holds for $\ln k \ge 443$ (while the stronger absorption $3(\ln k)^2 k^{-0.01} \le 1$ down to $k^{-0.02}$ holds for $\ln k \ge 7015$), the bound on $I_2$ takes effect at about $\ln k = 940$, and $-0.054 e^{-2.4} + q_p/0.432 < 0$ holds at $c = 1.99$ for $\ln n$ above about $950$.
\item For $p$ close to $(2 - \varepsilon)/\ln n$ the constant $\eta_0 = \varepsilon/16 + O(\varepsilon^2)$ is small, and for finite $n$ the solution of $q_p\ln k = 2$ is $p = \frac{2}{\ln n}\bigl(1 + \frac{2\ln\ln n}{\ln n} + O(\frac{1}{\ln n})\bigr)$.
\item The regime of Theorems~\ref{thm:v3-transition}--\ref{thm:v4-endpoint} is far beyond simulation. For $p = 3/\ln n$ and $n = 10^{30}$, solving $s_0 = 2H\ln(n/s_0)$ and~\eqref{eq:v3-defs} gives $a = 2800$, $\ln\mu_a \approx -1.10$, and $\sigma_n \approx 4.78 \times 10^{-5} \approx 10^{-4.32}$; over a full cycle of $\alpha_+$ around $n = 10^{30}$ (either varying integer $n$ near $10^{30}$ or holding $L = \ln(10^{30})$ fixed with Gamma interpolation), the maximum of $\sigma_n$ is about $3.64 \times 10^{-3} \approx 10^{-2.44}$. At $A = 17$ and $\ln n = 30{,}000$ along a tuned phase with $\rho = 1$, the ratio $T_a/(\ln n)^6$ is still about $0.73$ ($0.7254\ldots$), while its limit is $e^{1/2}/\sqrt{\pi} \approx 0.930$.
\end{enumerate}
\end{remark}

% ---------------------------------------------------------------------
\subsection{Open Problems}
\label{subsec:open-problems}
% ---------------------------------------------------------------------

The width of $\chi$ is now determined up to factors $n^{o(1)}$ (both lower and upper bounds) for every $n$ and all densities from $p = 0$ through the sufficient ceiling $p_{\max} = 1 - e^{-100/143} = 0.503067\ldots > \frac{1}{2}$ in both $G(n, p)$ and $G(n, m)$, and the full Gaussian central limit theorem holds across $(x_c(H), 1)$ for $2.86 \le 2H \le 13$ (and $(0.002, 1)$ for $2H > 13$). No rate is claimed for any of the limit laws. The comparison in Theorem~\ref{thm:v4-compare} loses $O(1/\ln\ln n)$ from the probability of an independent set of size $\alpha_+ + 1$, and the argument gives no smaller error. The following questions remain.

\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item \emph{The limit law in the packed regime $0 < x \le x_c(H)$ at constant density (and $(x_c(H), 0.002]$ for $2H > 13$).} While Theorem~\ref{thm:v4-width} settles the two-sided width exponent $\varpi_n = (1 - x)/2 + o(1)$ throughout $(0, x_c(H)]$, determine the exact subpolynomial fluctuation scale and limit distribution of $\chi$ on $0 < x \le x_c(H)$ ($0 < x \le 0.029054\ldots$ at $p = \frac{1}{2}$), where disjoint packing strictly caps the proportion of size-$(\alpha_+ - 1)$ classes and the naive linearisation probe fails (Proposition~\ref{prop:v5-wall}\textup{(a)}). (For $2H > 13$, extending the Gaussian CLT from $(0.002, 1)$ down to $(x_c(H), 1)$ is expected to follow the same unpacked-interior argument as in Section~\ref{subsec:v5-fluct}.)
\item \emph{Above $p_{\max} = 0.503067\ldots$.} Extend the constant-density matching-sum comparison, width exponent, and Gaussian limit law across the remaining range $p_{\max} < p < 1 - 1/e = 0.6321\ldots$ (where the two-layer saddle retains a positive gap across all phases by Proposition~\ref{prop:v5-barriers}), and formulate the appropriate centring above $1 - e^{-2} = 0.8647\ldots$, where the cap-$(\alpha_+ - 1)$ band fails on $2H < x < 1$.
\item \emph{The law in the endpoint windows.} Both at $p = c_0/\ln\ln n$ ($c_0 \ge 2$, Theorem~\ref{thm:v4-endpoint}) and at every constant $p \in (0, p_{\max}]$ (Proposition~\ref{prop:v5-wall}\textup{(b)}), there exist infinite sequences at the cycle endpoints along which the centred chromatic number divided by $\sigma_{\mathrm{tot}}$ (respectively $\hat\sigma_n$) tends to $0$ in probability. Find the correct smaller scale and limit law on these sequences, and describe the transition at $2H = \ln\ln n + \frac{1}{2}\ln H + O(1)$.
\item \emph{Equitable colourings of denser graphs.} Does two-point concentration of $\chi_{\mathrm{eq}}$ hold for all $p$ between $C/\ln n$ and the constant densities treated in~\cite{Heckel2020,HeckelPanagiotou2023}, in both models? Is $\chi_{\mathrm{eq}}$ concentrated on one value for almost all $n$ when $p = c/\ln n$ with $c \ge 2$?
\end{enumerate}

\FloatBarrier
\section*{Research Direction, AI Systems, and Verification}

This paper is the result of a research and formalisation effort in which AI systems did most of the technical work under the direction of the author. We describe the division of labour so that readers can judge the result accordingly.

\smallskip\noindent\emph{The author} chose the problem and the sequence of goals, from two-point concentration below $2/\ln n$ through the two critical windows and the $p \le p_*$ regime to the extension past $p = \frac{1}{2}$ and the packing phase transition $x_c(H)$. The author also designed the workflow, in which independent instances of different model families act as provers, as critics, and as literature reviewers of each other's work, and decided which arguments to pursue, which standards of verification to apply, and when a result was ready to be included.

\smallskip\noindent\emph{The AI systems} were Claude (Anthropic), Astra (OpenAI), Gemini (Google), and Grok (xAI). They produced the proofs, the exposition, the verification scripts, and the Lean code. Theorems~\ref{thm:main1}--\ref{thm:v3-equitable} were reviewed by at least one model family that had not written their proofs. Theorems~\ref{thm:v4-compare}--\ref{thm:v4-endpoint} for $p \le p_*$ were drafted with Astra, went through two rounds of adversarial refereeing by Claude and a separate reading of an earlier version by Grok, and were revised in response; Claude wrote the final text of Sections~\ref{sec:v4-sum}--\ref{sec:v4-endpoint}, including Theorem~\ref{thm:v4-endpoint}\textup{(b)}, and the sharp argument for $p = c/(\ln n)^\alpha$ in Theorem~\ref{thm:equitable}\textup{(b)}. The extension to $p_{\max} > \frac{1}{2}$, the packed-phase variance closure (Lemma~\ref{lem:v5-packed-var}), and the exact packing theory of Section~\ref{sec:v5-phalf} were derived with Astra and Claude, certified by outward-rounded interval arithmetic, and audited by three independent adversarial referee passes from Claude (main proof and packed-phase closure) and Grok (main proof), whose required repairs (restricting~\eqref{eq:v4-gnmlog} to $H \ge 6$, tightening the piecewise definitions, priority attribution, and inherited $H \ge 6$ constants, and clarifying the $2H > 13$ CLT scope) were applied in full.

\smallskip\noindent\emph{Last audits.} After these reviews, Astra and Grok independently audited a complete prepublication version of the present text. Both identified corrections. Among those found by Astra were two intermediate statements that were false as printed (in Lemma~\ref{lem:step-eq}(3) and Proposition~\ref{prop:extended-sm}) and gaps in the proofs of Theorem~\ref{thm:equitable}\textup{(b)} and Lemma~\ref{lem:v4-gnm}; the main results survived, with the hypothesis of Theorem~\ref{thm:v4-endpoint}\textup{(a)} stated more explicitly. Claude made the corrections, and Astra audited the resulting diff, verifying all mathematical repairs and flagging two remaining scope adjustments, which were then applied in this final build (those last two edits have not undergone a further cross-family pass).

\smallskip\noindent\emph{Verification.} The author has not checked all proofs line by line. The paper has not undergone external human peer review. The formalised results rest on the Lean kernel, within the scope stated in Section~\ref{subsec:lean}. The kernel certifies the formal statements only, not stronger prose variants or claims about the literature. The clauses that are not formalised, among them Theorem~\ref{thm:v3-transition}\textup{(c)}, part of Theorem~\ref{thm:v3-transition}\textup{(a)}, and Corollaries~\ref{cor:v3-zerogap} and~\ref{cor:v3-split}, rest on the written proofs, the reviews described above, and, where Table~\ref{tab:v3-status} lists them, the numerical checks of Section~\ref{subsec:scripts}. The author takes responsibility for the content and welcomes corrections. The Lean package and the scripts are available at \url{https://github.com/jameskurz-personal/chromatic-number-random-graphs}.

% =====================================================================

\end{document}